\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=25mm,bottom=25mm,left=26mm,right=26mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl}
\definecolor{navy}{RGB}{22,58,94}
\definecolor{pine}{RGB}{22,91,91}
\usepackage[colorlinks,linkcolor=navy,citecolor=pine,urlcolor=pine,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Vanishing of K4m(Z) through degree 240 and applications to Vandiver's conjecture},pdfauthor={Chung Pang Mok and Huimin Zheng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Sel}{\operatorname{Sel}}
\title[Vanishing through degree 240 and Vandiver's conjecture]{Vanishing of \(K_{4m}(\mathbb Z)\) through degree \(240\)\\
and applications to Vandiver's conjecture}
\author{Chung Pang Mok}
\author{Huimin Zheng}
\thanks{Version 2, 30 December 2026. Revised through degree \(240\), incorporating the fixed-character and cyclotomic-tower arguments.}
\begin{document}
\begin{abstract}
We prove that \(K_{4m}(\mathbb Z)=0\) for \(1\le m\le 60\).
We give a proof of the pointwise Selmer estimate of Alp\"oge
and Claude in the cases needed here, using their results on ordinary
deformations and automorphy. We explain how the marked deformation produces
a common representation for several Hecke tests. The degrees beyond \(120\) use inert and split operators over \(\mathbb Q(\sqrt{-3})\)
and a final test over \(\mathbb Q(i)\).
For every positive even \(e\) we obtain
\(\log\operatorname{rad}|K_{2e}(\mathbb Z)|<e^4/155\).
We incorporate fixed-positive-character vanishing through weight \(34\),
and at weights \(40,44,52\), together with a uniform rank bound and
generation statements in the cyclotomic \(p\)-power tower.
For every odd prime, the positive even components through weight \(120\)
have total \(p\)-rank at most one.
For characters whose indices vary with \(p\), the extended Riemann
hypothesis for Dedekind zeta functions gives an exceptional set of
size \(O_d(X/(\log X)^2)\) in a fixed rational slice.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Vandiver's conjecture asserts that an odd prime \(p\) does not
divide the class number of \(\Q(\zeta_p)^+\). Its reformulation
in algebraic \(K\)-theory interchanges two quantifiers. One can fix
a prime \(p\) and test all even characters, or fix a positive
integer \(m\) and test the character \(\omega^{-2m}\) at every odd
prime. Here \(\omega\) is the Teichm\"uller character at the prime
under consideration. The latter formulation leads to our main result.

\begin{theorem}\label{thm:vanishing}
For every integer \(1\le m\le60\) one has \(K_{4m}(\Z)=0\).
Equivalently, for each odd prime \(p\) the \(p\)-primary class
group of \(\Q(\zeta_p)\) has zero \(\omega^{-2m}\)-part for all
\(1\le m\le60\).
\end{theorem}

The first two degrees are due to Rognes \cite{rognes} and
Dutour Sikiri\'c, Elbaz-Vincent, Kupers and Martinet \cite{dekm}.
Our earlier paper \cite{MZ} treats the range through degree \(120\).
Here we treat all sixty groups in a single argument. A table of finite
checks cannot by itself handle every prime at a given weight.
The essential point is to produce a small list of integers such
that any prime missed by the small-prime calculation must divide
each of them.

\subsection{The source of the integers}
Put \(e=2m\) with \(m\le60\). After the small primes have been
excluded, a hypothetical prime divisor \(\ell>2^{31}\) of the group
order gives a nonzero strict Selmer group for
\((\Q_\ell/\Z_\ell)(-e)\). The pointwise theorem and the deformation argument
that link this group to automorphic forms are due to \emph{Alp\"oge and Claude}
\cite{alpoge}. For a prescribed Galois element \(\sigma\) the
nonvanishing forces a congruence
\[
 \tr\rho(\sigma)\equiv
  1+\chi_\ell(\sigma)^e+\chi_\ell(\sigma)^{-e}
  \pmod{\mathfrak m_{\overline{\Z}_\ell}}
\]
for an admissible representation over an auxiliary imaginary quadratic
field. Here \(\chi_\ell\) denotes the cyclotomic character. We explain
the deformation argument in Section~\ref{sec:pointwise} and the
modularity input in Section~\ref{sec:lifting}. From their results on the
ordinary spaces we deduce integral finiteness at fixed weight in
Proposition~\ref{prop:fixed-finite}. We give a separate verification of the tangent-space rigidity
using Thorne's adjoint theorem and Kato's theorem
\cite{thorne-ad,kato04}. For a
reducible three-dimensional point we construct the two-dimensional
extension explicitly and give a separate modularity argument
using Skinner and Wiles \cite{sw99}. Corollary~\ref{cor:lift-level} determines
the exact level of the corresponding newform.

For higher congruences Proposition~\ref{prop:trace-ideal}
shows that one may minimize the depth separately for each
representation before summing. Its proof uses a single section
of the graded algebra over an unramified coefficient extension.
Corollary~\ref{cor:trace-generators} identifies the ideal measured
by these depths and explains how split primes suffice to generate
it. The finite computations use explicit primes and require no
effective estimate for those generators.

Three types of eigensystems enter. The reducible case is tested on
classical modular forms of weight \(2e+1\). A self-dual cuspidal
base change leads to an adjoint lift of weight \(e+1\). For the
remaining systems conjugation gives a second eigensystem, so that
the difference of two vectors lies in the negative space for an
involution on definite unitary forms. At a single prime we take the
product of the necessary factors for all alternatives. We then take
a greatest common divisor over the chosen primes. This order of
operations allows the witness to vary.

\subsection{Comparison with earlier computations}
We recorded the extension through degree \(200\) on 27 November 2026
\cite{MZrecord}; its expanded public version is \cite{MZ200}.
The present revision adds degrees \(204,208,\ldots,240\), using
the \(K_{204}\) control and the nine further targets in
\cite{K240update}. Section~\ref{sec:k240} gives the arithmetic
and the common-representation deduction for these ten degrees. Pintar's work through degree \(104\) supplies part of the finite
arithmetic used below \cite{pintar,pintararchive}. Pintar also gives a
two-field test through degree \(200\) \cite{pintar200,pintar200data}.
His Theorem~1 states the required pointwise estimates over the fields
of discriminants \(-3,-7\) as hypotheses. Section~\ref{sec:remaining}
explains why the original odd-discriminant theorem already supplies
these hypotheses. For the new rows of our own calculation the second
field has discriminant \(-4\). At the split prime \(7\) in the first
field we use a product of operators in the two directions, which
permits a pointwise test. The arithmetic of these rows is different
from a test using a linear combination at several primes.

\subsection{Results in varying weight}
The degree of the negative-space characteristic polynomial over
\(\Q(\sqrt{-3})\) is \(e^3/432+O(e)\). Its roots, after clearing
denominators, have logarithmic size \(O(e)\). This explains why the
method gives a fourth power in a uniform bound. Put
\(R_e=\operatorname{rad}|K_{2e}(\Z)|\), the product of the distinct
prime factors with empty product one.

\begin{theorem}\label{thm:main-bound}
For positive even \(e\),
\[
   \log R_e<e^4/155,\qquad
   \limsup_{\substack{e\to\infty\\2\mid e}}e^{-4}\log R_e
                   \le\frac{\log14}{432}.
\]
\end{theorem}

The single-prime test gives the denominator \(152\). We improve
it to \(155\) by using a common deformation point at two primes.
For the effective bound the only additional computation consists of
69 pairs of integers, checked by two scalar inequalities each.
For the limiting constant we use a successive-minima argument.
These estimates concern prime support and do not bound the
multiplicity of a prime in the group order. They refine the treatment
of the radical in \cite{note}.

Write \(A_j(p)\) for the component of character \(\omega^j\).
Following Qin's reflection--Bernoulli reduction
\cite[Theorems~3.1--3.2]{Qin2024}, we combine standard comparison
and class-field results into a uniform generator bound in the
cyclotomic \(p\)-power tower. The resulting fixed-index range is
every even \(-120\le j\le34\), together with \(40,44,52\), for
every odd prime. The weight-\(34\) input is due to Guo--Tao
\cite[Theorem~1.3]{GT}; we retain the weight-\(40,52\) long products
from \cite{note}. For \(p<67568238839737\) the continuous range
extends to every even \(-120\le j\le70\). The even positive
components through weight \(120\) have total \(p\)-rank at most one;
through weight \(4096\) at most one index can be nonzero.
Section~\ref{sec:fixed-components} states the precise candidate
list and tower conclusions. The last part of the paper returns to
the question of varying the prime and the weight together.
For example, for all but \(O(X/(\log X)^2)\) primes \(5<p\le X\)
with \(p\equiv1\bmod4\), both groups
\[
 K_{4\lfloor(p-1)/8\rfloor}(\Z)/p,\qquad
 K_{4\lfloor3(p-1)/8\rfloor}(\Z)/p
\]
vanish. Here we combine a quantitative version of the argument of
Guo and Tao \cite{GT} with a real-subfield estimate. The use of
Dedekind ERH \cite{erh} is confined to this last part.


\section{From algebraic K-theory to a strict Selmer group}
\label{sec:selmer}\label{sec:inputs}

An unqualified Frobenius is geometric, so
\(\chi_\ell(\operatorname{Frob}_q)=q^{-1}\) at \(q\ne\ell\).
When specifying Deligne's convention we write
\(\operatorname{Frob}^{\rm ar}_q=\operatorname{Frob}_q^{-1}\).
For \(i=4m>0\), \(K_i(\Z)\) is finite by Quillen's finite generation
theorem and Borel's rank calculation \cite{quillen,borel}. Its
two-primary part is zero \cite{rw,weibel}.
Write \(A_j(p)\) for the \(\omega^j\)-part of the \(p\)-primary class
group of \(\Q(\zeta_p)\), with \(j\) taken modulo \(p-1\) and \(\omega\)
the Teichm\"uller character. All logarithms are natural. The standard comparison is due to the work on Vandiver's
conjecture and algebraic K-theory discussed in \cite{kurihara,weibel}.

\begin{proposition}\label{input:comparison}
For every integer \(e>0\) and odd prime \(p\), the spaces \(K_{2e}(\Z)/p\)
and \(A_{-e}(p)/p\) have the same dimension over \(\F_p\).
\end{proposition}
\begin{proof}
Odd-primary Quillen--Lichtenbaum and reduction in cohomological
dimension two \cite[Ch.~VI]{weibel} give
\(K_{2e}(\Z)/p\simeq H^2_{\rm et}(\Z[1/p],\mu_p^{\otimes(e+1)})\).
Over \(F=\Q(\zeta_p)\) the prime over \(p\) is unique and principal,
so inverting it preserves the class group. The \(p\)-part of the
Brauer group of \(\mathcal O_F[1/p]\) vanishes by the sum of local
invariants. Kummer theory and descent through the group
\(\Delta=\operatorname{Gal}(F/\Q)\) of order prime to \(p\) give
\[
  K_{2e}(\Z)/p\simeq
    \big((\operatorname{Cl}(F)/p)\otimes\mu_p^{\otimes e}\big)^\Delta .
\]
This is the indicated eigenspace with a one-dimensional twist.
\end{proof}

Since a finite \(p\)-group is zero precisely when its quotient by
\(p\) is zero, this proves the equivalence in
Theorem~\ref{thm:vanishing}. For fixed \(p\), the classes of \(-2m\)
as \(m\) varies exhaust the even characters and repeat with period
\((p-1)/2\). In particular this is a periodicity of the reductions
at a fixed prime. It gives no periodicity of the orders of the
integral groups.

\subsection{Strict local conditions}
Let \(\ell\) be an odd prime and \(0<2e<\ell-1\). Put
\(M=(\Q_\ell/\Z_\ell)(-e)\), \(V=M[\ell]\), and
\[
 S_\ell(e)=\ker\left(H^1(\Q,M)\longrightarrow
    H^1(\Q_2,M)\oplus H^1(\Q_\ell,M)\oplus
    \prod_{v\nmid 2\ell,\ v\ {\rm finite}} H^1(I_v,M)\right).
\]
We work with continuous cohomology. The real place imposes no
condition because \(\ell\) is odd.

\begin{proposition}\label{prop:selmer}
There is a perfect pairing between \(K_{2e}(\Z)/\ell\) and
\(S_\ell(e)[\ell]\) with values in \(\F_\ell\). In particular,
\(K_{2e}(\Z)[\ell^\infty]=0\) if and only if \(S_\ell(e)=0\).
\end{proposition}
\begin{proof}
The exact sequence \(0\to V\to M\xrightarrow{\ell} M\to0\) gives
\[
 0\longrightarrow H^0(H,M)/\ell
 \xrightarrow{\partial_H} H^1(H,V)
 \longrightarrow H^1(H,M)[\ell]\longrightarrow0
\]
for every closed subgroup \(H\) of the absolute Galois group.
The first term is zero globally and at \(\ell\) since \(\omega^{-e}\)
is nontrivial on inertia at \(\ell\). At \(I_v\), \(v\ne\ell\), the
first term is \(M/\ell M=0\). At the decomposition group at \(2\)
it need not vanish. Instead, for unramified classes the image in
\(H^1(\Q_2,M)\) is zero since
\[
   H^1_{\rm ur}(\Q_2,M)=M/(2^{-e}-1)M=0.
\]
The nonzero scalar acts surjectively on the divisible group, even
when it is not an \(\ell\)-adic unit. Thus at the level of \(V\)
one must require only unramifiedness at \(2\).

Restriction to \(F=\Q(\zeta_\ell)\) now gives
\[
 S_\ell(e)[\ell]\simeq
 \operatorname{Hom}_{\F_\ell[\Gal(F/\Q)]}
       \bigl(\Cl(F)/\ell,\F_\ell(-e)\bigr).
\]
Indeed the restriction is an isomorphism onto equivariant classes
by inflation--restriction. It preserves the unramified conditions
away from \(\ell\), and above \(\ell\) the unique prime is principal,
so that every unramified abelian class splits there. The reverse
implication for the local restriction follows from the prime-to-\(\ell\)
degree. Evaluation against the twist in
Proposition~\ref{input:comparison} is perfect. Any nonzero
\(\ell\)-primary torsion group contains an element of order \(\ell\).
\end{proof}

\subsection{The integral meaning of the length}
\label{sec:integral-pairing}

The preceding comparison suffices to test vanishing. The length
in the pointwise theorem admits a more precise interpretation.
Throughout this subsection \(e>0\) is even and \(2e<\ell-1\).

\begin{proposition}\label{prop:all-level-pairing}
For every \(h\ge 1\) there is a perfect pairing
\[
 S_\ell(e)[\ell^h]\ \times\ K_{2e}(\Z)/\ell^h
       \ \longrightarrow\ \ell^{-h}\Z_\ell/\Z_\ell.
\]
The inclusions on the left are dual to the quotient maps on the
right. In particular,
\begin{equation}\label{eq:integral-length}
       \operatorname{length}_{\Z_\ell} S_\ell(e)
                         = v_\ell\bigl(|K_{2e}(\Z)|\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Put \(T=\{\ell,\infty\}\), and write \(G_T\) for the Galois
group of the maximal extension of \(\Q\) unramified outside \(T\).
For a finite \(\ell\)-primary \(G_T\)-module \(H\) put
\[
 \mathcal D^i_T(H)=
 \ker\left(H^i(G_T,H)\longrightarrow
                     \bigoplus_{v\in T}H^i(\Q_v,H)\right)
                 \quad (i=1,2).
\]
In these degrees the real summand is zero. The two finite modules
we need are
\[
 V_h=M[\ell^h],\qquad
 W_h=\operatorname{Hom}(V_h,\mu_{\ell^h})
                  \simeq(\Z/\ell^h)(e+1).
\]

\emph{The kernel at finite level.}
The connecting map for multiplication by \(\ell^h\) on \(M\)
has source \(H^0(-,M)/\ell^h\). This source vanishes globally,
at \(\ell\), and on inertia at every other prime, for the reasons
in Proposition~\ref{prop:selmer}. In particular, unramifiedness
away from \(\ell\) can be tested on either \(V_h\) or \(M\).
At \(2\) the exact assertion is
\begin{equation}\label{eq:all-level-2}
 \operatorname{im}\bigl(H^0(\Q_2,M)/\ell^h
           \xrightarrow{\partial_{2,h}}H^1(\Q_2,V_h)\bigr)
                     =H^1_{\rm ur}(\Q_2,V_h).
\end{equation}
Indeed every class on the left has zero inertia restriction, and
the right side maps to \(H^1_{\rm ur}(\Q_2,M)=0\).
For example, with \(a=v_\ell(2^e-1)\), the group on either side
has order \(\ell^{\min(a,h)}\), by the unramified Frobenius
quotient. Thus replacing the finite-level local condition at \(2\)
by zero can remove an entire cyclic group of local classes.

It follows that \(S_\ell(e)[\ell^h]=\mathcal D^1_T(V_h)\)
under the natural cohomology identification. Here inflation from
\(G_T\) gives precisely the classes unramified away from \(\ell\).
The coefficient module is trivial on the kernel of this quotient,
and a cocycle zero on the inertia groups away from \(\ell\) is zero
on their closed normal closure.

\emph{Global and local duality.}
The finite-module Poitou--Tate pairing \cite[Ch.~VIII]{nsw} gives
a perfect pairing of \(\mathcal D^1_T(V_h)\) with
\(\mathcal D^2_T(W_h)\). At \(\ell\), local Tate duality identifies
the dual of \(H^2(\Q_\ell,W_h)\) with \(H^0(\Q_\ell,V_h)=0\).
Consequently the second group in this pairing is all of
\(H^2(G_T,W_h)\).

\emph{Reduction on the \(K\)-theory side.}
Use the integral \(\ell\)-adic comparison before taking a quotient.
The localization sequence allows us to invert \(\ell\), since
\(K_{2e}(\F_\ell)=0\) and \(K_{2e-1}(\F_\ell)\) has order
\(\ell^e-1\). In degree \(2e\) the comparison
\cite[Ch.~VI]{weibel} has no degree-zero contribution:
\(H^0(G_T,\Z_\ell(e))=0\) because the cyclotomic character has
infinite image. Thus
\[
        K_{2e}(\Z)\otimes\Z_\ell
                   \simeq H^2(G_T,\Z_\ell(e+1)).
\]
The continuous \(H^3(G_T,\Z_\ell(e+1))\) vanishes. Indeed the
finite-level \(H^3\)'s vanish by cohomological dimension and
the finite \(H^2\)'s have stabilizing images at every fixed level,
so the derived inverse limit is zero. The coefficient sequence for
multiplication by \(\ell^h\) now identifies \(K_{2e}(\Z)/\ell^h\)
with \(H^2(G_T,W_h)\).

Finally the inclusion \(V_h\hookrightarrow V_{h+1}\) is dual to
reduction \(W_{h+1}\to W_h\). Functoriality, with both pairings
valued in \(\Q_\ell/\Z_\ell\), gives
\[
  \langle i s,x\rangle_{h+1}
                  =\langle s,x\bmod\ell^h\rangle_h .
\]
The right-hand groups stabilize because \(K_{2e}(\Z)\) is finite.
The left-hand groups exhaust \(S_\ell(e)\), since a continuous
cocycle from a profinite group to \(M\) has finite image. This
proves \eqref{eq:integral-length}.
\end{proof}

This argument uses a duality over \(\Q\) at each level. Passing
instead to \(\Q(\zeta_{\ell^h})\) would introduce a Galois group
of order divisible by \(\ell\) as soon as \(h>1\). The
prime-to-\(\ell\) descent in Proposition~\ref{input:comparison}
cannot justify such a passage.


Hart, Harvey and Ong \cite{hart} prove Vandiver's assertion for all
odd primes below \(2^{31}\). For \(e\le120\) this leaves only
\(\ell>2^{31}\), and automatically \(2e<\ell-1\).
The uniform estimate later in the paper instead handles the primes
\(\ell\le2e+1\) by an elementary primorial bound.

\subsection{Auxiliary fields and coefficients}
We write \(E_3=\Q(\sqrt{-3})\), \(E_7=\Q(\sqrt{-7})\),
\(E_4=\Q(i)\), and use \(F_d=E_d\) in the finite tests.
Here \(d\) is the absolute discriminant. Fix
\(\iota:\overline{\Q}_\ell\simeq\C\) when comparing eigenvalues with
Galois traces. All congruences of algebraic numbers use
\(\iota^{-1}\) followed by reduction at the chosen place.
At a prime unramified in \(E_d\) we write \(\operatorname{Frob}_q\)
for a lift of geometric Frobenius. The element in \(G_{E_d}\)
is either a Frobenius at a specified split place or the square of
a rational Frobenius at an inert prime.


\section{The pointwise Selmer estimate}\label{sec:pointwise}

We give the specialization of the Alp\"oge--Claude argument
\cite{alpoge} used here.  The length estimate concerns one element
of a Galois group at a time.  Its proof also provides a single
characteristic-zero representation satisfying simultaneous residual
congruences.  We distinguish these conclusions because the second
one uses the deformation space underlying the first.

The proof compares two lengths. A strict Selmer class defines an
infinitesimal deformation of the diagonal representation, hence a
functional on a graded piece of the cotangent space
(Lemma~\ref{lem:pw-lower}). We bound the length of this piece by
intersecting the deformation space with a trace equation.
Only the orbits with matrix entries on both sides of the diagonal
contribute to the upper bound (Proposition~\ref{prop:pw-upper}).
Section~\ref{sec:lifting} identifies the automorphic representations
arising from those orbits.

\subsection{The statement and the auxiliary fields}

Write \(G_F=\operatorname{Gal}(\overline{\Q}/F)\).  Let
\(E=\Q(\sqrt{-3}),\Q(\sqrt{-7})\) or \(\Q(i)\), and put
\(D=|\operatorname{disc}E|\), respectively \(3,7,4\).
Throughout this section \(e\ge2\) is even, \(\ell>2e+1\) is prime
and \(\ell\nmid D\).  Fix
\(\iota:\overline{\Q}_\ell\xrightarrow{\sim}\C\).  Put
\[
 O=\Z_\ell,\quad k=\F_\ell,\quad B=\overline{\Q}_\ell,\quad
 \Psi=\chi_\ell^e,\qquad t(g)=\Psi(g)+1+\Psi(g)^{-1},
\]
where \(\chi_\ell\) is the cyclotomic character.  We use
\(v_\ell(\ell)=1\) on \(B\).  The group \(S_\ell(e)\) is the strict
group of the preceding section, with coefficients
\((\Q_\ell/\Z_\ell)(-e)\).

We call a representation \(\rho:G_E\to\mathrm{GL}_3(B)\)
\emph{admissible} if it satisfies one of the following two predicates
of \cite{alpoge}.  We record the precise predicate names to retain
the local and automorphic compatibility requirements in that source.
\begin{enumerate}
\item \(\mathrm{Adm3U\_s}(\iota,e,2,\rho)\).
Here \(\rho\) is irreducible and \(\rho\chi_\ell^{-1}\) is attached
to a regular algebraic conjugate self-dual cuspidal representation
over \(E\).  The level condition is at modulus \(2\) with weights
\((e,0,-e)\), and the flags above \(\ell\) can be chosen unlinked.
\item \(\mathrm{Adm2A}(\iota,e,2D,\rho)\).
Here \(\rho\simeq{\bf1}\oplus W|_{G_E}\) for an irreducible
\(W:G_{\Q}\to\mathrm{GL}_2(B)\) of finite cyclotomic determinant.
The twist \(W\chi_\ell^{-e}\) is attached to a newform of weight
\(2e+1\).  The level condition on \(W\) is at modulus \(2D\)
with weights \((e,-e)\).
\end{enumerate}
In this terminology a character of modulus \(M\) is trivial on the
subgroup fixing \(\mu_M\).  The level condition requires continuity,
diagonal inertia away from \(\ell\) with characters of modulus \(M\),
and a flag at each place above \(\ell\).  The successive characters
on inertia there are the indicated cyclotomic powers times characters
of modulus \(M\).  The flag characters must be unlinked, meaning that
no one is another times \(\chi_\ell\), or the local representation
must be potentially crystalline.  The first predicate explicitly
requires the unlinked choice.  We retain the two local
compatibility clauses described mathematically in
Section~\ref{sec:lifting}, denoted by \texttt{WitA} for the rank-three twist and
\texttt{WitAQ} for \(W\).  The latter applies \texttt{WitA} to each
imaginary quadratic restriction that stays irreducible.  The modulus
in these definitions controls the characters in the local conditions.
Identifying the classical and definite spaces is a separate step.

\begin{theorem}[Pointwise length estimate]\label{thm:pointwise}
Fix any \(\sigma\in G_E\).  Suppose
\(\operatorname{tr}\rho(\sigma)\ne t(\sigma)\) for every admissible
\(\rho\).  Then \(S_\ell(e)\) has finite \(O\)-length and there is
a finite set \(X\) of pairwise nonisomorphic admissible representations
such that
\begin{equation}\label{eq:pw-bound}
 \operatorname{length}_{O} S_\ell(e)
 \ \le\ 2\sum_{\rho\in X}
    v_\ell\bigl(\operatorname{tr}\rho(\sigma)-t(\sigma)\bigr).
\end{equation}
\end{theorem}

\begin{lemma}[A common representation]\label{lem:common}
If \(S_\ell(e)\ne0\), there is an admissible \(\rho\), for the fixed
\(E,\ell,e,\iota\), such that in a single basis
\[
 \rho(g)\equiv\operatorname{diag}(\Psi(g),1,\Psi(g)^{-1})
 \pmod{\mathfrak m_{\overline{\Z}_\ell}}\qquad(g\in G_E).
\]
In particular the trace congruences hold for all \(g\) simultaneously.
\end{lemma}

\subsubsection{Verification of the global hypotheses}
We check the hypotheses of the arithmetic argument of
\cite{alpoge} in the present situation.  Take the trivial Dirichlet character of even modulus \(N=2\).
Its order is prime to \(\ell\), its local factor has square one, and
its parity agrees with \(e\).  The fields are imaginary quadratic
with class number one, since the Minkowski bound
\(2\sqrt D/\pi\) is less than two.  We have \(\ell\nmid D h_E\),
and \(E\not\subset\Q(\mu_\ell)\) by ramification at the prime dividing
\(D\).  The last two numerical conditions are \(\ell\ne2\) and
\(\ell-1\nmid 2e\).  The latter ensures that the three residual
characters are distinct even on inertia at \(\ell\).
The coefficient ring \(O\) has absolute ramification index one.
In particular the source's \texttt{Vlen} is the ordinary length of
\(S_\ell(e)\), finite also by \eqref{eq:integral-length}.  Indeed the local family
in \texttt{ShaU} contains all inertia groups and the decomposition
groups at the primes dividing \(\ell N\), and the coefficient character
is \(\Psi^{-1}\).  This is the specialization
\texttt{SmallClassNumbers.vlen\_one}.

The original release additionally asks for \((D,N)=1\), which holds
for \(D=3,7\).  For \(D=4\) we use the modification documented in
\cite{gaussian}.  We specify the change since applying the original
statement at \(D=4\) would leave a false hypothesis.  If \(\eta\) is
the quadratic character of \(E\), then every automorphism fixing
\(\mu_D\) belongs to \(\ker\eta\), by the conductor of the quadratic
character.  An automorphism fixing \(\mu_{ND}\) fixes both \(\mu_N\)
and \(\mu_D\), so both the Dirichlet character and \(\eta\) are
trivial on it.  These implications and \(D>0\) suffice at the uses
of coprimality identified in the dependency audit of \cite{gaussian}.
In particular the conductor assertion for the quadratic
character in the Gaussian case can be checked without any
linearly disjoint cyclotomic fields. The group fixing \(\mu_4\)
fixes \(i\), and the character of modulus \(2\) is trivial.
The other uses of coprimality in that audit simply pass the
hypothesis to another presentation of the same data.
Thus the argument retains the same two admissibility predicates,
in particular modulus \(8\) in the second case.  The Gaussian
specialization here uses this audited change to the proof.

\subsection{The marked deformation problem}

Let \(J\) be the \(3\)-by-\(3\) antidiagonal matrix with entries one
on the antidiagonal.  Put
\[
 \theta(h)=J\,{}^t h^{-1}J,\quad
 \mathcal G=\mathrm{GL}_3\rtimes\{1,-1\},\quad
 \tau(z)=\operatorname{diag}(z,1,z^{-1}),
\]
where \(-1\) acts by \(\theta\).  Since \(\theta\) fixes this torus,
\(r_0(g)=(\tau(\Psi(g)),\eta(g))\) is a homomorphism on \(G_\Q\).
Let \(c\) be complex conjugation and choose a mark \(g_1\in G_E\)
with \(\Psi(g_1)^2-1\in O^\times\).  Such elements exist already on
inertia at \(\ell\).  We use a mark supplied by the automorphy and
finiteness theorem below, which imposes this condition as well.
For a lift \(r\) of \(\bar r_0\) with second component \(\eta\),
write \(R(g)\) for its matrix part.  The normalization is
\[
 R(c)=1,\quad Z(r)=R(g_1)-R(cg_1^{-1}c),\qquad
 Z(r)_{12}=Z(r)_{21}=0 .
\]
We number rows from one.  On \(G_E\) one has
\(R(cg^{-1}c)=J\,{}^t R(g)J\).  Thus the two zero entries and
skew symmetry about the antidiagonal force
\(Z(r)=\operatorname{diag}(z,0,-z)\) with
\(z\equiv\Psi(g_1)-\Psi(g_1)^{-1}\) modulo the maximal ideal.
In particular \(z\) is a unit.  Conjugating by \(\tau(t)\) preserves
the normalization, and the \((i,j)\)-entry has weight \(j-i\).

\subsubsection{Why the normalization works integrally}

We spell out the change of coordinates. In particular the constraint
on the mark is imposed on two entries of a skew matrix, even when
the two marked matrices are far from diagonal in the original frame.
Let \(A\) be a complete Noetherian local \(O\)-algebra with residue
field \(k\) and maximal ideal \(\mathfrak m\). Write
\(X^\ast=J\,{}^tXJ\) in this calculation only. A change of frame
is called strict if it reduces to the identity. For a strict matrix
\(P\), its action on the matrix parts is
\[
 R(g)\longmapsto
 \begin{cases}
      PR(g)P^{-1}, & g\in G_E,\\
      PR(g)P^\ast, & g\notin G_E .
 \end{cases}
\]
The second line uses \(\theta(P)^{-1}=P^\ast\).

\begin{lemma}\label{lem:integral-mark}
Any lift of the given residual homomorphism to \(\mathcal G(A)\)
with sign \(\eta\) can be strictly conjugated to satisfy the two
normalizations above. A strict conjugation taking one normalized
lift to another belongs to
\(\{\tau(u):u\in1+\mathfrak m\}\).
\end{lemma}
\begin{proof}
Put \(C=R(c)\). The relation \(c^2=1\) gives
\(C=C^\ast\). Since \(C\) reduces to the identity, we may take
\[
       P_0=\sum_{m\ge0}(-1)^m4^{-m}\binom{2m}{m}(C-I)^m.
\]
The coefficients are integral at every odd prime. The series
converges, is fixed by \(\ast\), and satisfies \(P_0^2C=I\).
The change by \(P_0\) therefore sets \(R(c)=I\).
A further change preserving this condition satisfies \(P^\ast=P^{-1}\).
In particular \(Z\) is now acted on by ordinary conjugation.

In the new frame \(Z^\ast=-Z\), so write
\[
 Z=\alpha H+\beta X_+ + \gamma X_-,\qquad
 H=\operatorname{diag}(1,0,-1),\quad
 X_+=E_{12}-E_{23},\quad X_-=E_{21}-E_{32}.
\]
These three matrices are a basis of the skew matrices, with
\([H,X_\pm]=\pm X_\pm\). The reduction of \(\alpha\) is
\(\overline{\Psi}(g_1)-\overline{\Psi}(g_1)^{-1}\ne0\), and
\(\beta,\gamma\in\mathfrak m\).
Assume by induction that \(\beta,\gamma\in\mathfrak m^n\).
Set
\[
 Y_n=\alpha^{-1}(\beta X_+-\gamma X_-),\qquad
 P_n=(I+Y_n/2)(I-Y_n/2)^{-1}.
\]
As \(Y_n^\ast=-Y_n\), we have \(P_n^\ast=P_n^{-1}\), and
\(P_n\equiv I+Y_n\bmod\mathfrak m^{2n}\). Consequently
\[
 P_n Z P_n^{-1}
   \equiv Z+[Y_n,\alpha H]
   =\alpha H \pmod{\mathfrak m^{n+1}}.
\]
The new diagonal coefficient remains a unit. The ordered products
\(P_n\cdots P_1P_0\) converge to the required strict change of frame.

For uniqueness, a strict matrix carrying \(zH\) into \(z'H\)
satisfies \(PzH=z'HP\). The three elements \(z,z',z+z'\)
are units since \(z,z'\) have the same nonzero reduction and
\(2\) is a unit. The off-diagonal entries vanish, and comparison
at the \(11\) entry gives \(z=z'\). Finally \(P^\ast P=I\)
identifies the last entry as the inverse of the first and makes
the middle entry a square root of one. Strictness forces that root
to be one. Conversely every such \(\tau(u)\) preserves the two
normalizations.
\end{proof}

Without strictness the middle entry could also be \(-1\).
The sign disappears from the action by factoring out the central
matrix \(-I\). This statement concerns conjugation of normalized
matrices with the same residual ordering. It does not say that
arbitrary conjugation by \(\tau(t)\), \(t\in B^\times\), preserves
a given integral model.

The infinitesimal calculation can also be made over \(A\).
At a normalized lift a change \(1+\epsilon Y\), \(\epsilon^2=0\),
changes \(C\) by \(\epsilon(Y+Y^\ast)\).
This maps onto the six-dimensional symmetric summand, since
\(2\) is invertible. On the skew kernel the change in \(Z\)
is \(\epsilon[Y,zH]\), which is invertible on the span of
\(X_+,X_-\). Thus the eight directions removed at \(c,g_1\)
have multiplicities
\[
\begin{array}{c|rrrrr}
 \text{weight}&-2&-1&0&1&2\\ \hline
 C&1&1&2&1&1\\
 Z&0&1&0&1&0\\ \hline
 \text{total}&1&2&2&2&1
\end{array}
\]
and the infinitesimal changes of frame remaining form the line
\(AH\). This is a statement about changes of frame. At a point
fixed by the torus the orbit itself has zero tangent space.


\subsubsection{Local equations and selection of the ordinary component}
Away from \(\ell\), require \(r(g)=1\) on every inertial element
with \(\bar r_0(g)=1\).  Denote the set of these elements by
\(\mathcal N\).  At \(\ell\) use the ordinary component through the
base point.  More precisely, in the unrestricted local lifting ring
put \(\psi_1=\Psi,\psi_2=1,\psi_3=\Psi^{-1}\), and write
\(H_i(s)=R(s)-\psi_i(s)I\) for inertial \(s\).  Impose the specified
characteristic polynomial \(\prod_i(X-\psi_i(s))\) and all entries of
\[
              H_1(s_1)H_2(s_2)H_3(s_3)=0
\]
for independently chosen inertial \(s_i\).  Here inertia lies in
\(\ker\eta\) since \(\ell\nmid D\).  For precision, choose an inertia
element \(s_0\) of infinite cyclotomic order and a Frobenius lift
\(\phi\) generating the unramified quotient of the local kernel of
\(\eta\).  Set
\[
 b_i=\prod_{j\ne i}(\psi_i(s_0)-\psi_j(s_0)),\qquad
 p_i=\operatorname{tr}\!\left(\prod_{j\ne i}H_j(s_0)\,R(\phi)\right).
\]
Saturate the ordinary ideal by
\(\ell\prod_{i=1}^2(b_{i+1}p_i-\chi_\ell(\phi)b_i p_{i+1})\),
take its radical and intersect the minimal primes through \(r_0\).
This is the ideal \texttt{It} of the local construction in
\cite{alpoge}.  These operations specify the component in the
deformation problem before passage to characteristic-zero points.

Write \(\mathcal R\) for the complete local ring representing these
normalized lifts, and \(x_0:\mathcal R\to O\) for the base point.
Use the same letters \(r,R\) for the universal lift and its matrix
part.  A local point is an \(O\)-algebra homomorphism
\(f:\mathcal R\to B\) sending the maximal ideal into the open unit
ball.  Its values on the entire ring are integral, since every
element differs from a representative in \(O\) by an element of
the maximal ideal.  In particular
\begin{equation}\label{eq:pw-reduction}
              f(R(g))\equiv\tau(\Psi(g))
            \pmod{\mathfrak m_{\overline{\Z}_\ell}}\qquad(g\in G_\Q).
\end{equation}
On \(G_E\) these matrices define a representation \(\rho_f\).
Call \(f\) two-sided if the matrices on \(G_E\) are neither all
upper triangular nor all lower triangular.

\subsection{The characteristic-zero points}

We first classify the possibilities for the matrices at a point.
\begin{lemma}\label{lem:marked-shape}
For a two-sided point
the restriction to \(G_E\) is either irreducible or has an irreducible
outer \(2\)-by-\(2\) block and a separate middle line.  Moreover
isomorphic restrictions of two such points differ as marked lifts by
conjugation with \(\tau(t)\), \(t\in B^\times\).
\end{lemma}
\begin{proof}
Let \(\mathcal B\) be the \(B\)-span of
\(\rho_f(G_E)\), a matrix algebra.  It contains \(Z(r_f)\), hence all
three coordinate projectors by interpolation at \(z,0,-z\).
Consequently every nonzero matrix entry occurring in the image puts
its matrix unit in \(\mathcal B\).  The involution
\(X\mapsto J\,{}^t XJ\) preserves the image as a set.  The presence
of either upper adjacent unit thus gives both, and their product gives
the upper corner.  Any lower unit now generates the remaining units
by multiplication and reflection.  The same argument applies with
the two directions exchanged.  In the absence of adjacent units,
two-sidedness gives both corners, proving the dichotomy.

An intertwiner on \(G_E\) also intertwines the two marked matrices
\(Z\).  Their first diagonal entries cannot be negatives, since both
reduce to the same nonzero element and \(\ell\ne2\).  The intertwiner
is therefore diagonal, say \(\operatorname{diag}(a,b,d)\).
In the full matrix case the relation with the antidiagonal transpose
forces \(a/b=b/d\), by applying it to the adjacent matrix units.
Thus the intertwiner is scalar times a torus element.  In the block
case only the ratio \(a/d\) matters, and we can take \(t^2=a/d\).
Since \(\theta(\tau(t))=\tau(t)\), the resulting conjugation also
intertwines the normalized values at \(c\), as required.
\end{proof}

We call the irreducible case Type~I and the case of the two outer
coordinates and the middle line Type~II. On Type~I the stabilizer
in the torus is trivial, as commuting with the full matrix algebra
forces \(\tau(t)\) to be scalar. On Type~II it is \(\mu_2\),
since on the outer block the ratio of the two diagonal entries
is \(t^2\). In particular both orbits have dimension one.
This distinction reappears in the passage from the zero-weight
character of the ring to an orbit over the algebraic closure.

\subsection{Which arithmetic inputs are needed}
\label{sec:arithmetic-interfaces}

There are two logically separate issues. One must bound the integral
length at the reducible point, and one must explain the arithmetic
of each characteristic-zero point that contributes to this bound.
Here is the part of the automorphy and finiteness theorem of
Alp\"oge and Claude \cite{alpoge} used in this specialization.
The mark in the following statement is chosen once, before the
element \(\sigma\) of Theorem~\ref{thm:pointwise} is specified.

\begin{quote}
For the data of the beginning of this section one can choose
\(g_1\in G_E\) satisfying \(\Psi(g_1)^2-1\in O^\times\) with the
following two properties for the normalized ordinary lifting problem.
\begin{enumerate}
\item The \(O\)-subalgebra of \(\mathcal R\) generated by products
\[
      \prod_{\nu=1}^b R(g_\nu')_{i_\nu j_\nu},
      \qquad \sum_{\nu=1}^b(j_\nu-i_\nu)=0,
\]
is finite as an \(O\)-module.
\item At a local point whose restriction to \(G_E\) is irreducible
on every open subgroup, the twist by \(\chi_\ell^{-1}\) is attached
to a regular algebraic conjugate self-dual cuspidal representation
of \(\mathrm{GL}_3(\mathbb A_E)\). It satisfies the local comparison
of Section~\ref{sec:lifting}, including at the places with the
specified unlinked flag.
\end{enumerate}
\end{quote}

Proposition~\ref{prop:fixed-finite} below proves the first clause
from the ordinary support and dimension results of \cite{alpoge}.
It concerns integral functions, including nilpotents.
Finiteness of a list of characteristic-zero eigensystems would be
insufficient. To see the difference in elementary terms, the
complete local ring \(O[[X]]/(\ell X)\) has only one point on its
generic fibre but has an infinite-dimensional special fibre.
The first clause rules out this behaviour for the indicated ring
of invariant functions. The second clause concerns only specializations.
The precise specialization and its descent are explained in
Section~\ref{sec:lifting}. We use no counting estimate for the
number of representations. For the reducible points the
rank-two argument of that section uses the theorem of Skinner
and Wiles instead.

Here is how these inputs fit into the proof. Over \(G_E\), the
mark separates the three coordinate lines. It makes the only
remaining continuous change of frame a one-dimensional torus.
The tangent calculation below shows that at a two-sided point this
torus accounts for the entire tangent space. At the base point
only its nonpositive-weight counterpart is required. In the integral
presentation the weight \(-1\) cotangent quotient then measures the
possible torsion Selmer classes. Finiteness of the weight-zero
algebra and the support calculation make it possible to measure
that quotient by the values of a single invariant function on
the two-sided orbits.


\subsection{The ordinary condition on an infinitesimal point}
\label{sec:ordinary-tangent}

We prove the local implication needed in the rigidity argument. A
characteristic-zero point with an ordinary flag and a first-order
deformation of that point are different pieces of data. It matters
here that the equations in the local lifting ring hold over the
dual numbers as well.

Write \(L\) for a finite extension of \(\Q_\ell\) and put
\(L_\epsilon=L[\epsilon]/(\epsilon^2)\). We can always make this
choice after extending coefficients. Indeed let \(\widetilde x\)
be an \(O\)-algebra map from a complete Noetherian local lifting
ring with residue field \(k\) to \(B[\epsilon]/(\epsilon^2)\)
whose reduction \(x\) is a local point. Take generators
\(t_i\) of the maximal ideal, and write
\(\widetilde x(t_i)=a_i+\epsilon b_i\).
The values of \(x\) are integral, since the residue field of the
source is the residue field of \(O\). Put
\(0<r<1\) with \(r\ge\max_i|a_i|_\ell\).
Any element of the \(n\)-th power of the maximal ideal is a
finite sum of monomials of degree \(n\) in the \(t_i\), with
coefficients in the ring. This gives the bound \(r^n\) on the
value of \(x\), hence continuity and the assertion about a finite
field for \(x\).

For the derivative we give the additional justification needed to
exclude a discontinuous algebra homomorphism. Present the source
as a quotient of \(O[[T_1,\ldots,T_b]]\). Enlarge \(L\) to contain
all \(a_i,b_i\) and extend scalars to \(\mathcal O_L\).
The extension of the homomorphism is defined on
\(\mathcal O_L[[T_1,\ldots,T_b]]\), since \(\mathcal O_L\) is
finite free over \(O\). Translation by the topologically nilpotent
\(a_i\) is an automorphism of this complete ring.
The square of the ideal generated by \(T_i-a_i\) is killed by the
extended map. Reduction modulo its square therefore gives, for a
power series \(H\),
\[
 \widetilde x(H)=H(a)+\epsilon\sum_i b_i
                      \frac{\partial H}{\partial T_i}(a).
\]
In particular both components are continuous and take values in
\(L\). This argument also applies when the local point is the
augmentation. It does not impose integrality on the \(b_i\).

\begin{lemma}\label{lem:dual-ordinary}
Let \(x\) be a local point of the prescribed deformation ring and
\(\widetilde x\) any first-order point over it. At every place of
\(E\) over \(\ell\), the restriction of the lifted matrices has a
flag by direct summands of ranks \(1,2,3\) over \(L_\epsilon\).
On inertia its successive quotients have characters
\(\Psi,1,\Psi^{-1}\), with no first-order variation. The underlying
six-dimensional \(L\)-representation is crystalline, as is its
three-dimensional reduction.
\end{lemma}

\begin{proof}
First work at the chosen place, with local field \(F=E_v\). The
extensions \(F/\Q_\ell\) here are unramified of degree one or two.
Use a subscript \(\epsilon\) for the lifted matrix part.
The characteristic polynomial at \(s_0\) splits with three roots
\(\alpha_i=\psi_i(s_0)\) in \(L\). They are distinct, so all their
differences are units of \(L_\epsilon\). The projectors
\[
 e_i=\prod_{j\ne i}
 \frac{R_\epsilon(s_0)-\alpha_j I}{\alpha_i-\alpha_j}
\]
are orthogonal idempotents summing to one, by Cayley--Hamilton.
Their images \(L_i\) are free of rank one since this holds on
reduction. The product equation at \((s,s_0,s_0)\) gives
\((R_\epsilon(s)-\psi_1(s))e_1=0\). Its specialization at
\((s_0,s_0,s)\) gives \(e_3(R_\epsilon(s)-\psi_3(s))=0\).
Thus inertia preserves \(L_1\) and \(L_1+L_2\). The middle
character follows from the trace. The first line is the entire
simultaneous \(\psi_1\)-eigenspace for inertia. The plane is the
kernel of the unique such quotient of character \(\psi_3\), with
uniqueness understood up to a unit on the quotient. These
descriptions follow already from the projectors at \(s_0\).
Both are preserved by \(G_F\), since the \(\psi_i\) are restrictions
of global characters. At a conjugate split place the relation
\(R_\epsilon(cgc^{-1})=J\,{}^tR_\epsilon(g)^{-1}J\)
gives the reversed dual flag with the same ordered exponents.

On forgetting \(\epsilon\), each graded piece is an unramified
two-dimensional representation twisted by \(\chi_\ell^{a_i}\),
where \((a_1,a_2,a_3)=(e,0,-e)\). The unramified representation
may be nonsplit. It is crystalline, as is its twist. To see that
the successive extensions are crystalline, let \(C\) be the next
graded piece, \(A\) the subrepresentation already constructed and
\(U=\operatorname{Hom}_L(C,A)\). Inductively \(U\) is crystalline.
Its graded exponents are \(a_i-a_j\) with \(i<j\), all at least two.
Consequently
\[
 H^0(F,U)=H^0(F,U^\vee(1))=0,\qquad
                  \mathrm{Fil}^0D_{\rm dR}(U)=0.
\]
The vanishing of invariants follows on the graded pieces by
restriction to inertia. We use the convention that
\(\chi_\ell\) has Hodge--Tate weight \(-1\).
The local Euler characteristic formula and Tate duality give
\(\dim_L H^1(F,U)=[F:\Q_\ell]\dim_L U\).
The Bloch--Kato dimension formula
\cite[Corollary 3.8.4]{bk90} gives the same number for \(H^1_f(F,U)\),
because it gives the dimension of
\(D_{\rm dR}(U)/\mathrm{Fil}^0\) plus that of the invariants.
For crystalline \(A,C\) this finite subspace classifies crystalline
extensions. Indeed the extension splits over \(B_{\rm cris}\)
exactly when its class maps to zero there, and such a splitting
supplies the full dimension of crystalline periods. Conversely a
crystalline middle term makes the sequence of crystalline periods
exact by the dimension formula. Let \(F_0\) be the maximal
unramified subfield of \(F\). The sequence splits over
\(F_0\otimes_{\Q_\ell}L\), a product of fields.
By crystalline comparison this splitting becomes a
\(G_F\)-equivariant splitting over \(B_{\rm cris}\). No
Frobenius-equivariant splitting of the periods is required.
This proves the induction.
The same argument with graded lines proves the assertion about the
reduction.
\end{proof}

The inequality \(e\ge2\) has a second role here besides distinguishing
the characters. An exponent gap of one could leave invariants in
\(U^\vee(1)\). Ordinary triangularity alone would then fail to give
the comparison used in the proof.

\subsection{The tangent cocycle and the local conditions}
\label{sec:tangent-cocycle}

Let \(V_x=\mathfrak{gl}_3(L)\), endowed with the following
\(G_\Q\)-action, denoted by \(\operatorname{Ad}_x\).
For \(g\in G_E\) it is conjugation by \(R_x(g)\). An element on the
other coset acts by \(X\mapsto-J\,{}^t XJ\) followed by conjugation
by \(R_x(g)\). In particular this is a representation of \(G_\Q\),
although the matrix part \(R_x\) alone need not be one there.
Define \(H^1_f(\Q,V_x)\) by the unramified condition at every
finite prime away from \(\ell\) and by
\[
 H^1_f(\Q_\ell,V_x)=
 \ker\bigl(H^1(\Q_\ell,V_x)\longrightarrow
             H^1(\Q_\ell,B_{\rm cris}\otimes_{\Q_\ell} V_x)\bigr).
\]
The coefficients in this definition are vector spaces. Section
\ref{sec:selmer} uses a different local condition with divisible
torsion coefficients.

\begin{lemma}\label{lem:tangent-finite}
For a lift \(\widetilde x\) as in Lemma~\ref{lem:dual-ordinary},
write
\[
           R_\epsilon(g)=(1+\epsilon b(g))R_x(g).
\]
Then \(b\) is a continuous \(1\)-cocycle with class in
\(H^1_f(\Q,V_x)\). Its class vanishes precisely when the lift
arises by infinitesimal conjugation of the underlying homomorphism
to \(\mathcal G\).
\end{lemma}
\begin{proof}
Expanding the semidirect product law to first order gives
\[
 b(gh)=b(g)+\operatorname{Ad}_x(g)b(h).
\]
The derivative of inverse transpose accounts for the minus sign.
For \(h=1+\epsilon X\), conjugating by \(h\) gives
\(b(g)=X-\operatorname{Ad}_x(g)X\), proving the last assertion.
Continuity follows from the calculation preceding
Lemma~\ref{lem:dual-ordinary}.

At \(q\ne\ell\), both the lift and its specialization kill the
kernel of the residual action on inertia by the imposed equations.
The restriction of \(b\) to inertia thus factors through a finite
group \(C\). With \(X=|C|^{-1}\sum_{h\in C} b(h)\) the cocycle
identity gives \(b(g)=X-gX\) on \(C\). This argument remains valid
at a ramified prime of \(E\), including the prime 2.

At \(\ell\), first restrict to \(G_{E_v}\). Multiplication by
\(\epsilon\) and reduction give an extension of \(\rho_x\) by itself
whose class corresponds to \(b|_{G_{E_v}}\) under the usual
\(\operatorname{Ext}^1\)--\(H^1\) identification. It is crystalline
by Lemma~\ref{lem:dual-ordinary}, so the image of that class in
cohomology with \(B_{\rm cris}\) coefficients vanishes. Restriction
in the latter cohomology is injective from \(\Q_\ell\) to \(E_v\),
since corestriction after restriction is multiplication by the
nonzero scalar \([E_v:\Q_\ell]\). This proves the rational local
condition, including the inert case.
\end{proof}


\subsection{Rigidity at the diagonal point}
\label{sec:rig-diagonal}

We next prove the rigidity statements used in the length calculation.
We will need the automorphy of the two-sided points, proved using
the inputs of Section~\ref{sec:lifting}. That construction is
independent of the length calculation. In particular it does not
assume Theorem~\ref{thm:pointwise}.

\begin{lemma}\label{lem:base-unique}
A local point for which all the matrices on \(G_E\) are diagonal is
the base point. For any \(j\le0\) the summand of weight \(j\) of the
adjoint representation at the base point has zero Bloch--Kato
Selmer group over \(\Q\).
\end{lemma}
\begin{proof}
The inertia characters on the three diagonal entries at the chosen
place above \(\ell\) are determined by the residual ordering. To
check this, restrict to the diagonal point and use the flag of
Lemma~\ref{lem:dual-ordinary}. The three characters are distinct
even after reduction, since inertia surjects onto
\(\F_\ell^\times\) under \(\omega\) and \(0<2e<\ell-1\).
At the second place, when present, the reversed duality gives the
same ordering. The ratios of the diagonal characters to
\(\Psi,1,\Psi^{-1}\), respectively, are unramified above \(\ell\).
Away from \(\ell\) the restriction to \(G_E\) kills inertia.
Class field theory and \(h_E=1\) force each ratio to be trivial.
Since the value at \(c\) is fixed, this determines the homomorphism
on all of \(G_\Q\).

On \(G_E\) the summand of weight \(j\) is a sum of copies of
\(L(ej)\). Restriction to \(E\) is injective in degree one by
restriction and corestriction, and preserves the finite local
conditions. It suffices to prove
\[
                  H^1_f(E,L(-a))=0\qquad (a\ge0).
\]
For \(a=0\), the local finite condition at \(\ell\) on the trivial
representation is the unramified one. Indeed unramified extensions
are crystalline and the two local subspaces have dimension one by
the Bloch--Kato dimension formula. Global unramified additive
characters vanish by finiteness of the class group.

For \(a>0\) the same dimension formula gives
\(H^1_f(E_v,L(-a))=0\) at \(v\mid\ell\), since there are neither
invariants nor a tangent space \(D_{\rm dR}/\mathrm{Fil}^0\).
Take \(\Sigma\) to consist of the places above \(\ell\) and infinity,
and write \(G_{E,\Sigma}\) for the Galois group unramified outside
\(\Sigma\). Away from \(\Sigma\) the action is unramified, so the
cocycle vanishes on every inertia group and factors through this
quotient. Poitou--Tate duality \cite{nsw} identifies the dual of
\[
 \ker\left(H^1(G_{E,\Sigma},L(-a))
                \longrightarrow \bigoplus_{v\in\Sigma}
                                  H^1(E_v,L(-a))\right)
\]
with the corresponding kernel in degree two for \(L(1+a)\).
Here and below archimedean terms in the duality sequence use Tate
cohomology. The whole degree-two group is zero. Indeed the
odd-primary comparison for the integers of \(E\) gives
\[
 H^2(G_{E,\Sigma},L(1+a))
        \simeq K_{2a}(\mathcal O_E)\otimes_{\Z}L=0
\]
by finite generation and rank zero
\cite[Ch.~VI, \S 8.1 and Theorem 8.2]{weibel}. In passing from
\(\mathcal O_E[1/\ell]\) to \(\mathcal O_E\) one uses the
localization sequence, in which the adjacent positive \(K\)-groups
of finite residue fields vanish after tensoring with \(L\).
Only the rational rank is used
here, so this argument imposes no condition on the
\(\ell\)-primary torsion of \(K_{2a}(\mathcal O_E)\).
\end{proof}

\subsection{Cyclotomic restriction and the adjoint theorem}
\label{sec:rig-nt}

In both ranks we use the CM case of Thorne's refinement
\cite[Theorem 6.1]{thorne-ad} of the Newton--Thorne adjoint
theorem \cite{newton-ad}. For a regular algebraic polarized
cuspidal representation over a CM field \(F\), let \(r\) be
its associated \(\ell\)-adic representation. If \(r\) is absolutely
irreducible on \(G_{F(\mu_{\ell^\infty})}\), the theorem gives
\[
                  H^1_f(F^+,\operatorname{ad} r)=0 .
\]
Here \(\operatorname{ad} r\) is the full endomorphism space with
conjugation action over \(F\) and with complex conjugation acting
by minus transpose relative to the polarization. The hypothesis
concerns \(r\) in characteristic zero, allowing the reducible
reductions that occur here. We will identify this action explicitly
in each application over \(F=E\).

\begin{lemma}\label{lem:cyclotomic-strong}
Let \(V\) have prime dimension \(n\) over an algebraically closed
field of characteristic zero. Suppose a continuous representation
of a profinite group \(\Gamma\) on \(V\), defined over a finite
extension of \(\Q_\ell\), is irreducible on every open subgroup.
If \(H\) is a closed normal subgroup with abelian quotient, then
the restriction to \(H\) is irreducible.
\end{lemma}
\begin{proof}
Choose an irreducible \(H\)-submodule of least positive dimension.
Its translates under \(\Gamma\) are irreducible \(H\)-submodules
because \(H\) is normal. They span \(V\), and we may choose a direct
sum of such translates by adjoining a translate whenever it is not
contained in the sum already obtained. If restriction is reducible,
the common dimension must thus be one. If two distinct characters
occur, \(\Gamma\) permutes the finitely many isotypic spaces.
Each stabilizer is closed of finite index and hence open,
contradicting the hypothesis. Otherwise \(H\) acts by scalars.

In the latter case commutators of any two matrices in the image
are scalar, since \(\Gamma/H\) is abelian. They lie in the finite
group of scalar \(n\)-th roots of unity by the determinant.
By continuity there is an open subgroup on which all commutators
are trivial. Commuting matrices have a common eigenline over the
algebraic closure, again a contradiction.
\end{proof}

\begin{proposition}\label{prop:rigid-irreducible}
For a two-sided point of Type~I, \(H^1_f(\Q,V_x)=0\).
\end{proposition}
\begin{proof}
Section~\ref{sec:lifting} gives a regular algebraic conjugate
self-dual cuspidal representation over \(E\) with associated
representation \(r=\rho_x\chi_\ell^{-1}\).
By Lemma~\ref{lem:lift-strong} the restriction of \(\rho_x\) to
every open subgroup of \(G_E\) is irreducible. Apply
Lemma~\ref{lem:cyclotomic-strong} with \(n=3\) and
\(H=G_{E(\mu_{\ell^\infty})}\). A character twist preserves
irreducibility. Take the polarizing Hecke character over \(\Q\)
to be \(\eta=\eta_{E/\Q}\). Its pullback by the norm from \(E\)
is trivial, and its value at \(-1\) at the real place is
\(-1=(-1)^3\). Its Galois character restricts trivially to
\(G_E\), so the multiplier there is \(\chi_\ell^{1-3}\).
Indeed the defining relation for the marked point gives
\[
             {}^t r(cgc^{-1})Jr(g)=\chi_\ell(g)^{-2}J
                         \qquad(g\in G_E).
\]
Thus \(J\) is a symmetric polarizing matrix. Any other
such matrix for this multiplier is proportional to it by absolute
irreducibility. On \(G_E\) the scalar twist cancels in the
conjugation action. The action of \(c\) in the adjoint theorem
is exactly \(X\mapsto-J\,{}^t XJ\) on our nine-dimensional space.
The CM case of the theorem with \(E^+=\Q\) now applies.
\end{proof}

\subsection{The reducible point and its two off-diagonal summands}
\label{sec:rig-block}

The adjoint of the outer plane accounts for four of the nine
dimensions. To identify the extensions between the plane and the
middle line we also need the action on the other coset of \(G_E\).
Let \(W\) be the particular extension of
Lemma~\ref{lem:lift-corner}. Write \(\operatorname{ad}^0 W\)
for the traceless endomorphisms with the conjugation action.

\begin{lemma}\label{lem:rigid-summands}
For a Type~II point there is a decomposition of \(G_\Q\)-modules
\[
 V_x\simeq \operatorname{ad}^0 W\oplus L(\eta)^{\oplus2}
                  \oplus W\oplus(W\otimes\eta).
\]
\end{lemma}
\begin{proof}
Order the coordinates as \(1,3,2\), so the polarization matrix
becomes \(\operatorname{diag}(J_2,1)\), where \(J_2\) interchanges
the two coordinates. Write
\[
 X=\begin{pmatrix} A&v\\ {}^tw&a\end{pmatrix},\quad
 H=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 D_0=\operatorname{diag}(-1,1).
\]
For \(g\in G_E\) the action is conjugation by
\(\operatorname{diag}(W(g),1)\). Both scalar blocks, the scalar
part of \(A\) and \(a\), are negated by \(c\). On trace-zero
matrices one checks
\(-J_2\,{}^tAJ_2=D_0 A D_0^{-1}\), which gives the asserted
adjoint since \(W(c)=D_0\).

On the remaining four entries use the coordinates \((v,Hw)\).
For \(C=W(g)\) with \(g\in G_E\) one has
\(H\,{}^t C^{-1}=CH\), because \(\det C=1\). Thus both coordinates
transform by \(C\). Under \(c\) the original pair \((v,w)\)
becomes \((-J_2w,-J_2v)\), so \((v,Hw)\) becomes
\((D_0Hw,D_0v)\). The sum and difference of the new coordinates
are respectively \(W\) and its quadratic twist. This also explains
why fixing only the adjoint representation of the newform would
not suffice.
\end{proof}

\begin{proposition}\label{prop:rigid-block}
For a two-sided point of Type~II, \(H^1_f(\Q,V_x)=0\).
\end{proposition}
\begin{proof}
Set \(C=W|_{G_E}\). Lemmas~\ref{lem:lift-strong}
and~\ref{lem:cyclotomic-strong} give absolute irreducibility of
\(C\) on \(G_{E(\mu_{\ell^\infty})}\). Let \(\pi_f\) denote the
unitarily normalized representation of the form \(f\) in
Proposition~\ref{prop:lift-newform}. It admits no self-twist by
\(\eta\). Such a twist would give an intertwiner of \(W\) and
\(W\otimes\eta\) by \eqref{eq:lift-dual}, Chebotarev density
and Brauer--Nesbitt. The intertwiner would commute with
\(C\), hence be scalar, which is impossible at \(c\).
The quadratic base change argument \cite{ac89lift} of Section~\ref{sec:lifting}
with \(K=E\) therefore gives a regular algebraic cuspidal
representation
\[
      \Pi_2=\mathrm{BC}_{E/\Q}(\pi_f)\otimes|\det|_E^{1/2}
\]
with associated representation \(C\). In this normalization
the half power cancels the factor \(Q_v^{1/2}\) in the attachment
at a place of residue cardinality \(Q_v\).

The central character \(\eta\) of \(\pi_f\) becomes trivial
over \(E\), so the untwisted base change is self-dual. It is
also invariant under \(c\). Hence
\(\Pi_2^c\simeq\Pi_2^\vee\otimes|\det|_E\).
To make the multiplier on the \emph{whole} group unambiguous we
use one more twist, only in this adjoint argument.

Choose an algebraic Hecke character \(\psi\) of \(E\) with
\(\psi\psi^c=|\cdot|_E^{-1}\). Here is a construction. Fix
\(E\hookrightarrow\mathbf C\). Since \(E\) has class number one,
it suffices to specify \(\psi\) on
\(\mathbf C^\times\times\widehat{\mathcal O}_E^\times\)
trivially on the diagonally embedded global units. On
\(\widehat{\mathcal O}_E^\times\) take a finite character \(\lambda\)
restricting to the chosen embedding on \(\mathcal O_E^\times\)
and to the finite part of \(\eta\) on \(\widehat{\Z}^\times\).
The prescriptions agree on the intersection \(\{\pm1\}\), since
\(\eta_{\rm fin}(-1)=-1\). The resulting continuous character
on the product of the two subgroups has open kernel there.
Choose an open subgroup of the ambient group meeting that
product inside the kernel, then extend the character on the
resulting finite abelian quotient, using divisibility of
\(\mathbf C^\times\). Put \(\psi(z,u)=z^{-1}\lambda(u)\).
This descends, and \(\lambda(u\bar u)=1\) since \(\eta\) kills
norms. The archimedean product is \(|z|^{-2}\), as required.

Now \(\Pi'_2=\Pi_2\otimes(\psi\circ\det)\) is regular algebraic,
cuspidal and conjugate self-dual, with trivial polarizing
character. Its representation is \(C'=C\otimes\psi_\ell\)
by comparison at good places, enlarging \(L\) if necessary.
The twist preserves the required irreducibility. With geometric
reciprocity, \(\psi_\ell\psi_\ell^c=\chi_\ell^{-1}|_{G_E}\).
Indeed \(C(cgc^{-1})=D_0 C(g)D_0^{-1}\), and \(D_0J_2=-H\)
is alternating. As \(\det C(g)=1\), we obtain
\[
 {}^t C'(cgc^{-1}) J_2 C'(g)=\chi_\ell(g)^{-1}J_2
                      \qquad(g\in G_E).
\]
The multiplier \(\chi_\ell^{-1}\) takes value \(-1\) at \(c\).
By absolute irreducibility the pairing is unique up to a scalar.
Twisting does not alter conjugation on endomorphisms.
The CM adjoint thus acts at \(c\) by
\(A\mapsto-J_2\,{}^t A J_2\), which is conjugation by \(D_0\)
on trace-zero matrices and negation on scalars. Theorem~6.1
of \cite{thorne-ad} gives
\[
          H^1_f(\Q,\operatorname{ad}^0 W\oplus L(\eta))=0 .
\]
Since the finite conditions respect direct sums, this also
handles the second copy of \(L(\eta)\) in
Lemma~\ref{lem:rigid-summands}.

For the two remaining summands use Kato's theorem
\cite[\S 14.1 and Theorem 14.2(1)]{kato04}. We recall the precise consequence
needed here. For the cohomological representation \(V(h)\) of a
normalized newform \(h\) of weight \(k_h\), and
\(1\le r\le k_h-1\), \(r\ne k_h/2\), the Bloch--Kato Selmer
group of \(V(h)(r)\) modulo a stable lattice is finite over
any finite abelian extension of \(\Q\). In particular
\[
                 H^1_f(\Q,V(h)(r))=0 .
\]
Indeed, by the definition of the torsion local conditions, the
image of this vector space lies in the finite Selmer group, so
its image is zero by divisibility. By the coefficient sequence
each rational class in this space lifts to an integral class.
Write \(T\) for the lattice. At any prime away from the level
and \(\ell\), inertia \(I\) acts trivially, so restriction of the
integral class to \(I\) lies in the kernel of
\[
 \operatorname{Hom}_{\rm cont}(I,T)\longrightarrow
 \operatorname{Hom}_{\rm cont}(I,T[1/\ell]).
\]
This map is injective. Thus the integral cocycle itself vanishes
on all these inertia groups and descends to the group unramified
outside the level, \(\ell\) and infinity. Its integral first
cohomology is finitely generated over the coefficient ring
by the finiteness theorem for restricted ramification \cite{nsw}.
The image is therefore bounded in rational cohomology and cannot
contain a nonzero vector subspace.

By \cite[(14.10.3)]{kato04}, \(V(h)\) has the Hecke polynomial
at geometric Frobenius and is \(D_{h,\ell}^{\vee}\) in the notation of
Section~\ref{sec:lifting}. Interchanging a newform with its
coefficient conjugate merely interchanges the pair below.
For the forms \(f,g\) in Proposition~\ref{prop:lift-newform},
\[
              D_{f,\ell}^{\vee}(e)=W,\qquad
              D_{g,\ell}^{\vee}(e)=W\otimes\eta .
\]
Here \(k_f=k_g=2e+1\). The integer \(r=e\) lies strictly below
\((2e+1)/2\) and lies in the critical interval. Thus the
noncentral part of Kato's theorem applies to both summands,
without a hypothesis on a central \(L\)-value. This exhausts
the nine dimensions in Lemma~\ref{lem:rigid-summands}.
\end{proof}

\subsection{The tangent line after imposing the mark}
\label{sec:rigid-tangent}
Combining Lemma~\ref{lem:tangent-finite} with the preceding
vanishings, every tangent vector at a two-sided point comes from
conjugation. At the base point this holds in every weight
\(j\le0\), since the cocycle attached to a pure weight vector
takes values in that summand. The assertion at the base point concerns rational tangent
vectors. The integral cotangent module can still have torsion,
which the argument below measures.


We explain the dimension consequence of rigidity.  A conjugation
by \(1+\varepsilon X\), \(\varepsilon^2=0\), preserving the value
at \(c\) has \(X=-J\,{}^t XJ\).  The first-order change in \(Z\)
is \([X,Z]\).  Its entries \(12,21\) must vanish.  Since \(z\ne0\),
the corresponding entries of \(X\) vanish, and the skew relation
leaves only \(X=\operatorname{diag}(u,0,-u)\).
Thus the tangent space at a two-sided point has dimension at most
one.  At the base even this direction acts trivially.  In particular
there are no nonzero tangent vectors of nonpositive weight there.

All of the vector-space vanishings just proved commute with finite
extension of the coefficient field, by expanding continuous cochains
in a basis. From now on \(L\) will denote an integral length, and
the coefficient ring in the presentation is again \(O=\Z_\ell\).

\subsection{The graded presentation and the Selmer injection}

We next give the presentation argument in our specialization.
There are two operations which have to be kept separate.  One
prescribes the local representation at \(\ell\) in a fixed frame.
One then imposes the equations at \(c,g_1\) on the global framed
representation.  We calculate the numbers of variables and
relations before and after the second operation.  All weights below
refer to conjugation by \(\tau\).  A function of weight \(j\)
takes the value \(t^j\) times its original value on conjugating
by \(\tau(t)\).

\subsubsection{The local chart in characteristic zero}

Put \(K_0=\Q_\ell\).  Write \(\mathcal U\) for the unrestricted
framed local lifting ring at \(\ell\), with prescribed second
component \(\eta\), and write \(\mathcal L\) for its quotient by
the component ideal specified above.  The point \(r_0\) gives the
local augmentation to \(O\).  For an augmented complete local
\(O\)-algebra \(C\) occurring here we write
\[
  \mathfrak p_C=\ker(C\to O),\qquad
  C^{\mathrm{rat}}=\widehat{C_{\mathfrak p_C}},
\]
where the completion on the right is at the maximal ideal of the
localization.  This ring has residue field \(K_0\).  We use framed
representability for the local and finitely ramified global groups.
In this setting it follows by taking the quotient by the kernel of
the maximal pro-\(\ell\) quotient of the residual kernel.  This
pro-\(\ell\) group is finitely generated by finiteness of \(H^1\)
of the residual kernel with coefficients \(k\), locally by local
class field theory and globally by finiteness for extensions of
bounded degree unramified outside a fixed finite set.  Every lift to
an Artin coefficient ring factors through this quotient since the
congruence kernel is an \(\ell\)-group.  Taking entries on finitely
many topological generators and imposing the profinite relations
therefore gives complete Noetherian representing rings.  In
particular the matrix entries topologically generate them.

\begin{lemma}\label{lem:pw-local-chart}
The ring \(\mathcal L\) embeds in \(\mathcal L^{\mathrm{rat}}\).
The latter is a power series ring over \(K_0\) whose coordinate
counts by weight are
\[
\begin{array}{c|rrrrr}
j&-2&-1&0&1&2\\ \hline
\text{number}&1&2&3&4&2 .
\end{array}
\]
The coordinates can be taken homogeneous, and the local condition
is stable under changes of frame congruent to the identity.
\end{lemma}

\begin{proof}
First impose only the characteristic polynomial and the three-factor
equations on inertia, calling their ideal \(J_{\mathrm{ord}}\).
We compute the rational completion at \(r_0\) of this quotient.
It represents continuous lifts of the local \(r_0\) to local
Artin \(K_0\)-algebras with residue field \(K_0\), subject to those
equations.  To justify this interpretation, give such an algebra
the topology of a finite-dimensional \(K_0\)-vector space.
The nilpotent corrections in a continuous lift lie in a bounded
subset by compactness.  In its maximal ideal take an \(O\)-lattice
containing these corrections and enlarge it by the sum of its
positive powers, a finite sum by nilpotence.  Together with \(O\)
this gives a finite local \(O\)-algebra with residue field \(k\).
Representability over \(O\) applies there. Conversely let a local
\(K_0\)-algebra map from the rational completion to the Artin
ring be given. In a power series presentation of the integral
ring, translate each variable by its augmentation value in
\(\ell O\). This is an integral change of variables, and the
translated variables map into the maximal ideal of the Artin
ring. If its \(b\)-th power is zero, evaluation factors through
Taylor polynomials of total degree \(<b\) in these variables.
The finitely many coefficient maps in this truncation are
continuous for the adic topology on the source and the
\(\ell\)-adic topology on \(O\). Thus the restriction to the
integral lifting ring is continuous. The two constructions are
inverse by localization and completion.

Over the Artin ring the three differences of the eigenvalues at
\(s_0\) are units.  The interpolation projectors therefore split
the module into free lines reducing to the three coordinate lines.
The three-factor equations with \(s\) in the first or last position
and \(s_0\) in the other two give the ordered invariant line and
plane for inertia.  The flag is unique with its specified ordered
characters, as is seen already at \(s_0\).  After a unique lower
unitriangular change of coordinates reducing to the identity the
flag becomes standard.  For an element of the local kernel of
\(\eta\), the matrix preserves the flag by uniqueness.  For an
element in the other coset, the inertia matrices first undergo
inverse transpose and reversal by \(J\).  This preserves upper
triangularity and takes the ordered characters to
\((\psi_3^{-1},\psi_2^{-1},\psi_1^{-1})=(\psi_1,\psi_2,\psi_3)\).
Conjugating inertia in the Galois group also preserves these
characters.  Uniqueness forces the matrix part of this element to
preserve the same standard flag.  Conversely every such triangular
lift satisfies the equations, since the three factors, acting from
right to left, lower the flag one step at a time.

In these coordinates the quotient of the diagonal part by its
base value is a cocycle of the unramified quotient with values
in the diagonal torus near the identity.  A rational Frobenius
acts by the identity in the split case and by
\[
                      (a,b,d)\longmapsto(d^{-1},b^{-1},a^{-1})
\]
in the inert case.  In both cases its cocycle value is arbitrary
near the identity.  Indeed on the subgroup of index two the
cocycle is determined by continuous powers of the product of
this value with its Frobenius translate.  The powers exist by
the finite logarithm on a nilpotent ideal and the projection
\(\widehat{\Z}\to\Z_\ell\).  This proves the assertion on the
full unramified group, including the descent condition in the
inert case.  It gives three parameters of weight zero.

For a small extension of Artin \(K_0\)-algebras first lift these
diagonal parameters.  Lifting the upper entries arbitrarily and
continuously gives a multiplicativity defect in the strictly upper
triangular Lie algebra tensored with the small kernel.  Associativity
makes it a two-cocycle, and a change of entries by a one-cochain
alters it by a coboundary.  For weight \(j=1,2\) the Lie module
\(V_j\) on inertia is a sum of copies of \(\chi_\ell^{ej}\).
Local duality gives \(H^2(\Q_\ell,V_j)=0\), since \(ej\ne1\).
Thus all the upper entries lift.  In a fixed frame their tangent
space uses \emph{cocycles}.  The local Euler characteristic gives
\[
 \dim Z^1(\Q_\ell,V_j)
   =h^1(\Q_\ell,V_j)+\dim V_j-h^0(\Q_\ell,V_j)
   =2\dim V_j.
\]
This gives four entries of weight one and two of weight two.
The lower unitriangular change of flag supplies two coordinates of
weight \(-1\) and one of weight \(-2\).  The lifting criterion for
formal smoothness gives the indicated power series ring.  One can
take as coordinates a selection of matrix entries minus their base
values whose differentials form a basis.  These functions have
the stated weights, so expansions of homogeneous functions in the
coordinates have only monomials of the same weight.

It remains to check the operations defining the component.
In this power series domain the factor used to saturate
\(J_{\mathrm{ord}}\) is nonzero.  Indeed vary the diagonal by the
unramified cocycle with rational Frobenius value \(\tau(1+T)\).
This torus is fixed by \(\theta\), so at \(\phi\) the variation is
\(\tau((1+T)^f)\) with \(f=1\) or \(2\), using compatible
Frobenius generators.  On this family \(p_i/b_i\) is the \(i\)-th diagonal
entry at \(\phi\).  The two successive ratios vary by
\((1+T)^f\), so neither difference used in the saturation vanishes
identically.  This argument also covers a difference vanishing
at the base point itself.

Faithful flatness of completion now shows that the localized
ordinary quotient is a domain and that saturation and taking the
radical do not change it.  There is just one minimal prime of
the resulting radical ideal contained in the base prime, by the
correspondence of primes under localization.  Its contraction
is exactly the kernel of the map to this power series domain.
This gives the asserted embedding for \(\mathcal L\).  Finally,
conjugate the universal local point by a matrix \(1+X\) of formal
variables.  In the rational chart with these variables adjoined,
the conjugate is still a local lift with the ordinary equations,
hence factors through the same rational completion.  The injection
of \(\mathcal L[[X]]\) into this enlarged chart shows that the
component equations already vanish integrally.  Specialization
proves stability under the asserted changes of frame.  The proof
uses smoothness only at the rational point.
\end{proof}

\subsubsection{The relative deformation count}

Let \(\Sigma\) consist of \(\ell\) and the primes dividing \(D\),
with the real place understood in the global Galois group
\(G_\Sigma\) of extensions of \(\Q\) unramified outside this set.
At \(q\in\Sigma\), \(q\ne\ell\), put
\(N_q=I_q\cap\ker\eta\).  The global condition away from \(\ell\)
says exactly that a lift factors through \(G_\Sigma\) and kills
these \(N_q\).  In particular the inertia quotient at \(q\) has
order at most two, including when \(q=2\).
Let \(\mathcal B\) represent this framed problem with the local
condition \(\mathcal L\) imposed and with the two normalizations
at \(c,g_1\) still omitted.  Restriction gives a map
\(\mathcal L\to\mathcal B\).

In the following sums over \(q\ne\ell\) only the finite places
in \(\Sigma\) are included.
Write \(M_j\) for the weight \(j\) subspace of
\(\mathfrak{gl}_3(k)\) with the adjoint action of \(\bar r_0\).
These subspaces are stable because the differential of \(\theta\)
is \(X\mapsto-J\,{}^t XJ\).  In the following calculation let
\(M=M_j\), \(d=\dim_k M\), and \(\delta_j=\dim_k M^{c=1}\).
Write \(Z^1_\Sigma,Z^1_v\) for the continuous cocycles with values
in \(M\) and use corresponding superscripts for cohomology.
At \(q\ne\ell\) in \(\Sigma\) put
\[
 U_q=\operatorname{inf} Z^1(G_{\Q_q}/N_q,M)\subset Z^1_q .
\]
Define the relative restriction map
\[
 \beta_j: Z^1_\Sigma\longrightarrow
 Z^1_\ell\oplus\bigoplus_{q\in\Sigma,\ q\ne\ell} Z^1_q/U_q,
 \qquad a_j=\dim_k\ker\beta_j .
\]
The relative tangent dimension is \(a_j\), since holding the framed
point at \(\ell\) fixed means that the local cocycle itself vanishes.

\begin{lemma}\label{lem:pw-relative}
There is a presentation of \(\mathcal B\) over \(\mathcal L\)
by \(a_j\) formal variables and at most \(a_j+\delta_j\) equations
of each weight \(j\).  Only \(-2\le j\le 2\) occur, and in this
order \((\delta_j)=(0,1,1,1,0)\).
\end{lemma}

\begin{proof}
We first describe obstruction spaces before counting generators.
For a small extension, that is, a surjection of complete coefficient
rings with kernel killed by the maximal ideal of the source, suppose
a global point of the target and a compatible local lift at \(\ell\)
have been fixed.  The small kernel is a \(k\)-vector space.  The
following calculation is per scalar component of it.  At \(q\ne\ell\)
one can choose a local lift killing \(N_q\), because the quotient
\(G_{\Q_q}/N_q\) is an extension of the unramified procyclic group
by a group of order prime to \(\ell\).  Its \(H^2\) with coefficients
in \(M\) vanishes by inflation and restriction.  Choices of such
a lift differ by \(U_q\).

Choose continuous matrix lifts globally, keeping the multiplier.
They can be chosen on sufficiently small clopen subsets since
the kernel is finite and the map of profinite coefficient rings
is open.  Write \(\widetilde r\) for these lifts, \(r_w\) for the
chosen local lifts, and identify a small congruence kernel with
its additive Lie algebra.  Define \(u,v_w\) by
\[
 \begin{aligned}
 \widetilde r(g)\widetilde r(h)&=(1+u(g,h))\widetilde r(gh),\\
 \widetilde r(g)|_w&=(1+v_w(g))r_w(g) \qquad (g\in G_{\Q_w}).
 \end{aligned}
\]
Here restriction in the second line uses the fixed map
\(G_{\Q_w}\to G_\Sigma\).  Conjugation on the small kernel uses
only the residual adjoint action.  Comparing the two associations
of a triple product shows \(du=0\), and substituting the second
line in the first gives \(dv_w=u|_w\).  Changing the global lifts
by left multiplication by \(1+z\) adds
\((dz,(z|_w)_w)\) to \((u,(v_w)_w)\), and changes of the local
choices add \(U_q\) in the corresponding slots.  Modulo these
changes the defect vanishes exactly when there is a global lift
with the required local properties.  Taking the weight \(j\)
component gives an obstruction space \(\mathcal O_j\) fitting
into the exact sequence
\[
 0\longrightarrow\operatorname{coker}\beta_j
 \longrightarrow\mathcal O_j
 \longrightarrow\ker\left(H^2_\Sigma\longrightarrow
                   \bigoplus_{w\in\Sigma}H^2_w\right)
 \longrightarrow0 .
\]
Indeed the last map records the class of \(u\).  Every class in
the kernel admits the cochains \(v_w\), and when \(u\) is exact
one may first make it zero, leaving precisely the cokernel shown.

The relevant segment of Poitou--Tate duality is
\[
 H^2_\Sigma\longrightarrow\bigoplus_{w\in\Sigma} H^2_w
 \longrightarrow H^0(G_\Sigma,M^\vee(1))^\vee
 \longrightarrow0 .
\]
To see surjectivity of the first arrow, take an element acting
trivially on \(E\) and as \(-1\) on \(\mu_\ell\), possible since
\(E\cap\Q(\mu_\ell)=\Q\).  Since \(e\) is even it acts trivially
on \(M\) and as \(-1\) on \(M^\vee(1)\).  Thus the latter has
no global invariants.  The real place contributes no higher
cohomology.  The local Euler characteristics, and the global
one with real contribution \(\delta_j\), give
\[
 \begin{aligned}
 \dim Z^1_\ell &=2d+h^2_\ell, &
 \dim Z^1_q &=d+h^2_q,\\
 \dim Z^1_\Sigma &=2d+h^2_\Sigma-\delta_j, &
 \dim U_q &=d .
 \end{aligned}
\]
For the last equality, \(H^1(G_{\Q_q}/N_q,M)\) has dimension
\(h^0_q\), by taking coinvariants of Frobenius on the inertia
invariants.  Adding the space of coboundaries gives \(d\).
Substitution in the exact sequence gives
\[
 \dim\mathcal O_j-a_j
 =\dim Z^1_\ell+\sum_{q\ne\ell}(\dim Z^1_q-\dim U_q)
  -\dim Z^1_\Sigma+h^2_\Sigma-\sum_{w\in\Sigma}h^2_w
 =\delta_j .
\]
On \(M_j\) the action of \(c\) is negative reflection in the
antidiagonal.  Counting the pairs interchanged by reflection gives
the asserted five values of \(\delta_j\).

We give details allowing these counts to be used weight by weight
over the finite residue field.  Choose local formal generators as
matrix entries minus their base values.  Relations on them decompose
into their integer weights.  Indeed the injection of
Lemma~\ref{lem:pw-local-chart} detects these components on formal
expansion at the base point.  Thus the local ring admits scaling by
\(\tau(t)\) even after a finite unramified extension of coefficients.
This scaling also respects the global relation ideal.  For an
explicit check, conjugate a universal point modulo any power of
the maximal ideal over such an extension.  Its reduction is the
same diagonal representation.  Its entries lie in the subring
generated by \(O\) and the extended maximal ideal of the original
Artin quotient.  That subring still has residue field \(k\), so
the original framed universal property applies.  Passage to all
powers gives the asserted invariance.  To extract integer weights
in any fixed truncation, take roots of unity of order prime to
\(\ell\) larger than the range of weights in that truncation,
in a sufficiently large unramified extension.  Averaging against
their characters projects to the individual weights.  Faithful
flatness descends the resulting relations, and closedness of
ideals gives the assertion for formal series.

Choose \(a_j\) global entries minus their base values of each
weight whose classes give a basis of the relative cotangent space.
This is possible by the tangent calculation and topological
generation by entries.  The complete local Nakayama argument gives
\[
    P=\mathcal L[[T_{j,b}:1\le b\le a_j]]
           \twoheadrightarrow\mathcal B,\qquad
    J'=\ker(P\longrightarrow\mathcal B)
       \subset\mathfrak m_{\mathcal L}P+\mathfrak m_P^2 .
\]
Here \(\mathfrak m_C\) denotes a maximal ideal, as distinguished
from the augmentation prime \(\mathfrak p_C\).  Apply the preceding
obstruction calculation to the identity point of \(\mathcal B\)
and the small extension \(P/\mathfrak m_P J'\to\mathcal B\),
with its given map from \(\mathcal L\).  The resulting obstruction
has coefficients in \(J'/\mathfrak m_P J'\).  Pairing it with
linear functionals on this space gives an injection into
\(\bigoplus_j\mathcal O_j\).  Indeed, if a nonzero functional
killed the obstruction, the corresponding one-dimensional
pushout extension would have a section over \(\mathcal L\), by
universality.  The map from \(P\) to this pushout and the map
through the section would then differ by a relative derivation
into \(k\).  It vanishes on
\(\mathfrak m_{\mathcal L}P+\mathfrak m_P^2\), whereas on \(J'\)
it would be the nonzero functional.

Finally the pairing on the dual of the weight \(j\) relation
space lands in \(\mathcal O_j\).  Indeed scaling the coefficient
variables by \(t\) and conjugating the lifted matrices back by
\(\tau(t)^{-1}\) gives other lifts of the same point.  A contribution
of coefficient weight \(i\) and matrix weight \(j\) to the defect
is multiplied by \(t^{i-j}\).  The defect class is independent of
the lifts, so only \(i=j\) can contribute, using unramified
extensions as above.  This argument takes place in finite-dimensional
spaces, and extension of the residue field commutes with the
cochain calculation by taking a basis.  Homogeneous generators
of \(J'\) now follow by Nakayama's lemma.  This proves the count.
\end{proof}


\subsubsection{Normalization and passage to a graded algebra}

Let \(C\) be the matrix at \(c\) in the universal object over
\(\mathcal B\).  As \(c^2=1\) and \(\eta(c)=-1\) we have
\(C=J\,{}^t C J\).  The six equations
\[
 C_{11}=C_{22}=1,\qquad C_{12}=C_{21}=C_{13}=C_{31}=0
\]
impose \(C=1\) even over the coefficient ring.  Two more equations
set the \(12,21\) entries of \(Z(r)\) equal to zero.  The numbers
of extra equations, in the order \(-2,-1,0,1,2\), are therefore
\((1,2,2,2,1)\).  All eight can be lifted homogeneously to \(P\).
Indeed an entry on any group element in a framed ring has a lift of
the same weight by the character projection in the preceding proof.

The composite \(P\to\mathcal R\) is now surjective.  Use the
augmentation induced by \(x_0\), so that the chosen variables in
\(P\) have augmentation zero.  Write \(A_j\) for the image in \(P\)
of the formal series all of whose monomials have weight \(j\), in
the chosen local variables and the relative variables.  Define
\[
 A=\bigoplus_{j\in\Z}A_j\subset P,\qquad
 q:A\to\mathcal R,\qquad I=\ker q,\qquad x=x_0q.
\]
The sum is direct by character projection in each truncation.
The ring \(A\) consists of finite sums of weight components.  The
series within each component may be infinite.

\begin{lemma}\label{lem:pw-graded}
The ring \(A_0\) is complete Noetherian local with residue field
\(k\).  The algebra \(A\) is generated over \(A_0\) by the finitely
many nonzero-weight variables, and each \(A_j\) is finite over
\(A_0\).  Its completion at the residual point is \(P\), and the
completion of \(A/I\) there is \(\mathcal R\).  The following table
gives the numbers of rational coordinates at \(x\) and of generators
of \(I\), allowing zero equations.
\begin{equation}\label{eq:pw-counts}
\begin{array}{c|ccccc}
 \text{weight}&-2&-1&0&1&2\\ \hline
 \text{coordinates}&s&r&m&r'+1&s'+1\\
 \text{equations}&s&r+1&m&r'&s'\\
 \text{names}&G&F&Z&E^+&G^+
\end{array}
\end{equation}
Here \(r=a_{-1}+2,\ s=a_{-2}+1,\ m=a_0+3,\ r'=a_1+3,\)
and \(s'=a_2+1\).  The letter \(Z\) in this table denotes a list
of equations, distinct from the marked matrix.
\end{lemma}
\begin{proof}
Work first in the formal power series ring in all the variables.
The monomials of weight zero are generated by the weight-zero
variables and the products corresponding to
\[
                (1,-1),\quad (2,-2),\quad
                (1,1,-2),\quad (-1,-1,2).
\]
This follows by removing opposite pairs and then triples.  Hence
the zero part is a quotient of the power series ring over \(O\)
on this finite list, since degrees of these generators are bounded.
For any fixed weight \(j\), after all possible removals, the
remaining monomial has bounded degree in terms of \(|j|\).
Indeed, if both signs remain the only possible weights are
\(1,-2\) or \(-1,2\) with just one factor of absolute weight one.
Grouping by the finitely many remainders proves finite generation
in each weight, also after passing to \(P\).  This proves the
first assertions.

Let \(\mathfrak m\) be generated in \(A\) by \(\ell\) and the chosen
variables.  Truncation gives \(A/\mathfrak m^n\simeq P/\mathfrak m_P^n\).
For injectivity, express an element of \(A\cap\mathfrak m_P^n\)
as a sum of the finitely many degree-\(n\) products of these
generators times coefficients in \(P\).  Project to each of the
finitely many weights of the element.  Only one weight of each
coefficient is needed for each such projection.  The same argument
with the finite list of homogeneous equations shows that their
ideal in \(P\) contracts to their ideal in \(A\).  Completion and
the description of \(I\) follow.

The rational completion at the augmentation in \(P\) is obtained
by adjoining the relative variables to the chart of
Lemma~\ref{lem:pw-local-chart}. Write \(\boldsymbol T_0\) for
its weight-zero coordinates and \(\boldsymbol X\) for the others.
Expansion in the relative variables and the local embedding give
an injection into the full power series ring
\[
       P\lhook\joinrel\longrightarrow
       P^{\mathrm{rat}}=K_0[[\boldsymbol X,\boldsymbol T_0]].
\]
It identifies the rational cotangent space of \(A\) with that of
the chart.  Explicitly, for \(\mathfrak a=\ker x\) we have
\[
 \mathfrak a/\mathfrak a^2
       \simeq \mathfrak p_P/\mathfrak p_P^2 .
\]
Indeed \(\mathfrak p_P=\mathfrak a P\), and completion preserves
this finite module, since it is finite over \(A/\mathfrak a=O\)
and the induced topology is \(\ell\)-adic.  Localization and
completion at \(\mathfrak p_P\) now give the rational identification.
The coordinate row of \eqref{eq:pw-counts} follows by adding the
\(a_j\) to the local dimensions.  Add the eight normalization
equations to the relative counts in Lemma~\ref{lem:pw-relative},
padding the relative lists with zeros as needed, to obtain the
second row.
\end{proof}

\subsubsection{Moving algebraic points into the open unit ball}

Put \(C=A/I\) with its induced grading.  There is an inclusion
\(C\subset\mathcal R\).  Every element of \(C_j\) is a limit in
\(\mathcal R\) of linear combinations of monomials of weight \(j\)
in entries.  In fact the variables used to construct it were
entries minus their base values, and only entries of weight zero
can have a nonzero base value.  Proposition~\ref{prop:fixed-finite}
below, using just the presentation so far and the ordinary
support theorem, shows that \(C_0\) is finite over \(O\).  The subalgebra
generated by the indicated weight-zero monomials is closed in
\(\mathcal R\), as a continuous image of a finite product of the
compact ring \(O\).  In particular \(C\otimes_O B\) is an algebra
of finite type over \(B\).

\begin{lemma}\label{lem:pw-points}
Every \(O\)-algebra map \(\xi:C\to B\) can be translated by the
grading action to the restriction of a local point of
\(\mathcal R\). At a local point \(f\), every \(O\)-derivation
\(D:C\to B\), with \(C\) acting on \(B\) via \(f|_C\), extends
uniquely to a continuous \(O\)-derivation of \(\mathcal R\)
at \(f\). The orbit of
the restriction is determined by the torus conjugacy class of the
specialized matrices.
\end{lemma}

\begin{proof}
The finite local \(O\)-algebra \(C_0\) maps into the valuation ring,
and its maximal ideal maps into the open unit ball, since a power
of this ideal lies in \(\ell C_0\).  Let \(z_i\) be the images of
the variables of nonzero weights \(w_i\).  To make all of them
small we need
\[
        v_\ell(\xi(z_i))+w_i b>0
           \qquad\text{whenever }\xi(z_i)\ne0.
\]
If \(w_i>0>w_j\) the element \(z_i^{-w_j}z_j^{w_i}\) belongs to
the maximal ideal of \(C_0\).  Its positive valuation says precisely
that the lower bound on \(b\) from \(i\) is strictly smaller than
the upper bound from \(j\).  A rational \(b\) satisfying all the
inequalities exists, also when one sign is missing.  Take \(t\in
B^\times\) of valuation \(b\) and act by \(t^j\) on weight \(j\).
The resulting map is bounded on \(C\) and strictly contracting on
the generators of its residual maximal ideal.  Its image lies in
a finite extension of \(K_0\) by finite generation.  It extends
by continuity to a local point on the completion, even though
\(B\) itself need not be complete.

For the derivation assertion choose finitely many \(O\)-algebra
generators \(z_i\) of \(C\), including a generating set for the
finite \(O\)-module \(C_0\). All \(f(z_i),D(z_i)\) lie in one
finite extension of \(K_0\). Put \(M=\max_i|D(z_i)|_\ell\).
Since \(D\) kills the coefficients in \(O\) and
\(|f(z_i)|_\ell\le1\), the product rule and the ultrametric
inequality give \(|D(y)|_\ell\le M\) for every \(y\in C\).
Let \(\mathfrak m_C\) be the residual maximal ideal and choose
\(0<\gamma<1\) bounding the absolute values under \(f\) of
its generators. Then
\[
       |D(y)|_\ell\le M\gamma^{n-1}
           \qquad(y\in\mathfrak m_C^n,\ n\ge1),
\]
by expanding products of \(n\) factors in \(\mathfrak m_C\).
Completeness of the chosen finite extension gives the continuous
extension to \(\mathcal R\), and density gives uniqueness. The
product rule passes to the limit.

A homogeneous element evaluated at a local point is the limit of
the entry expressions described above.  Thus a fixed torus
conjugation relating the entries at two local points relates the
values of every weight-\(j\) element by the factor \(t^j\).
The reverse implication follows by using entry lifts.  Moreover
all positive, respectively negative, weights vanish at a local
point precisely when all entries of that sign vanish.  It suffices
to test entries on \(G_E\) since \(R(gc)=R(g)\) there.
\end{proof}

Call a point of \(C\) two-sided when some elements of each sign
have nonzero value.  The following three consequences will be
used in the length calculation.
\begin{enumerate}
\item The only \(B\)-point killing both signs is the base point.
In fact the corresponding local point is diagonal, hence the base
point by rigidity, and scaling fixes this point.
\item At every two-sided geometric point the tangent space of
\(C\otimes_O B\) has dimension at most one.  Translate the point
first and use Lemma~\ref{lem:pw-points} and the marked infinitesimal
conjugation calculation.
\item Put
\[
 (\mathfrak a^2)^{\mathrm{sat}}
    =\{y\in A:\ell^h y\in\mathfrak a^2\text{ for some }h\ge0\},
 \qquad
 P_j=\operatorname{im}\big(A_j\cap\mathfrak a\to
                   \mathfrak a/(\mathfrak a^2)^{\mathrm{sat}}\big).
\]
These free \(O\)-modules have the ranks in the coordinate row
of \eqref{eq:pw-counts}.  In weights \(-2,-1,0\) the equations
span them over \(K_0\).  Otherwise a nonzero linear functional
annihilating the equations of that weight and extended by zero on
the other weights would define an \(O\)-derivation on \(C\) at the base.
Here an \(O\)-derivation on \(A\) kills the entire ideal \(I\) as soon
as it kills its generators, since \(x(I)=0\).  The extended
derivation on \(\mathcal R\) is supported on the entries of that
weight, contradicting nonpositive-weight rigidity.
\end{enumerate}
In particular, writing \([F]\) for the span of the weight \(-1\)
relations in \(P_{-1}\), we have a finite integer
\[
                L=\operatorname{length}_O(P_{-1}/[F]).
\]

\subsubsection{The integral Selmer classes}

\begin{lemma}\label{lem:pw-lower}
One has \(\operatorname{length}_O S_\ell(e)\le L\).
\end{lemma}
\begin{proof}
Take \(h\ge1\), and identify the \(\ell^h\)-torsion of the
coefficient module with \((O/\ell^h)(\Psi^{-1})\) by sending a
residue \(u\) to \(\ell^{-h}u\bmod O\).  For a class in
\(S_\ell(e)[\ell^h]\), first take any representative in the
divisible module, then subtract the unique coboundary making its
value at \(g_1\) zero.  This works because \(\Psi(g_1)^{-1}-1\)
is a unit.  The normalized representative \(b\) depends
\(O\)-linearly on the class.  Its multiple by \(\ell^h\) is a
normalized coboundary, necessarily zero.  Thus \(b\) takes values
in the indicated finite module.

The strict local conditions have the following consequences.
On inertia away from \(\ell\) the coefficient action is trivial,
so \(b\) vanishes there.  This also applies at \(2\), where we
only use the restriction to inertia of the specified local
coboundary.  At \(\ell\) we need a coboundary on the entire
decomposition group with its coefficient already in the finite
module.  Write \(b(g)=u-\Psi(g)^{-1}u\) there in the divisible
module.  Then \(\ell^hu\) is invariant, hence zero by the
nontrivial residual character on inertia.  Finally \(b(c)=0\)
because \(\Psi(c)=1\), \(c^2=1\) and \(\ell\) is odd.

In the adjoint of \(r_0\) the line of
\(Y=E_{21}-E_{32}\) transforms by \(\Psi^{-1}\), since negative
reflection fixes \(Y\).  The assignment
\[
 g\longmapsto
 \big((1+\varepsilon b(g)Y)\tau(\Psi(g)),\ \eta(g)\big)
\]
therefore defines a lift over the square-zero extension
\(O\oplus\varepsilon O/\ell^h\).  It kills the prescribed inertia
kernels and has the required normalization, since \(b\) vanishes at
\(c,g_1,cg_1^{-1}c\).  At \(\ell\) it is obtained by conjugation
by \(1+\varepsilon uY\).  Lift \(u\) arbitrarily to \(O\) and use
this same conjugation over \(O[\varepsilon]/(\varepsilon^2)\).
Lemma~\ref{lem:pw-local-chart} gives an integral local lift.

The resulting derivation \(D_b\) on \(\mathcal R\) pulls back to
one on \(A\) which is the reduction of an integral derivation.
To see this, first use the integral local lift for the coefficient
ring \(\mathcal L\) in \(P\).  The relative variables are free,
so lift their derivatives arbitrarily to \(O\), using zero outside
weight \(-1\).  These choices give a continuous integral derivation
on \(P\) at the augmentation.  After reduction it agrees with the
pullback on the coefficient ring and the relative variables, hence
on all of \(P\).  Only the reduced derivation is required to kill
the equations.  The integral derivation kills \(\mathfrak a^2\)
on \(A\) and takes values in a torsion-free module, so it kills
\((\mathfrak a^2)^{\mathrm{sat}}\) as well.  Consequently restriction
to weight \(-1\) defines an \(O\)-linear injection
\[
 S_\ell(e)[\ell^h]\ \lhook\joinrel\longrightarrow\
               \operatorname{Hom}_O(P_{-1}/[F],O/\ell^h).
\]
Indeed the derivative of the \(21\) entry at \(g\) is
\(b(g)\Psi(g)\), so these values recover the normalized cocycle.
Linearity follows already on entries, independently of the choices
of integral lifts.

If the elementary divisor exponents of the quotient are \(c_i\),
the length on the right is \(\sum_i\min(h,c_i)\le L\).  Every
continuous cocycle into the discrete coefficient module has finite
image by compactness.  The increasing union of the torsion groups
on the left therefore exhausts \(S_\ell(e)\) and stabilizes, since
their lengths are bounded.  This proves the lemma.
\end{proof}


\subsection{Two-sided orbits and the three gradings}

The rest of the estimate is commutative algebra.  We give the
argument in detail since the constant in the bound depends on
both sides of an intersection calculation.  In particular a count
of geometric points without the local multiplicities would not
suffice.

\begin{proposition}\label{prop:pw-upper}
Let \(a\in A_0\) satisfy \(x(a)=0\) and
\(\xi(a)\ne0\) at every two-sided \(B\)-point of \(C=A/I\).
There are finitely many two-sided orbits.  For a set \(T\) of
representatives one has
\[
                   L\le 2\sum_{\xi\in T}v_\ell(\xi(a)).
\]
\end{proposition}

We prove the proposition in several steps.  We use juxtaposition
of submodules to mean the span of their products.

\subsubsection{The zero-weight characters}

Put \(\mathfrak d=A_{-2}A_2\subset A_0\).
A point is two-sided exactly when it does not kill \(\mathfrak d\).
Indeed a generator of absolute weight one can be squared.
There are finitely many \(B\)-valued characters of \(C_0\), since
it is finite over \(O\).  Every such character has a point above
it.  The fibre ring obtained by tensoring \(C\) over \(C_0\)
with \(B\) is nonzero because its zero part is \(B\), and it is
of finite type.

Two points above a character nonzero on \(\mathfrak d\) lie in
one orbit.  Choose \(u\in A_{-2},v\in A_2\) with \(uv\) nonzero
at the character.  For \(b\in A_j\) the vanishing of its value is
detected in weight zero by \(b^2u^j\) for \(j\ge0\) and by
\(b^2v^{-j}\) for \(j<0\).  The weights with nonvanishing elements
form a subgroup of \(\Z\), since \(bu^j\) or \(bv^{-j}\) has
opposite weight.  Multiplying by a common nonvanishing element of
opposite weight shows that the ratio of the two values on any
nonvanishing homogeneous element depends only on the weight.
The ratios define a character of this subgroup and extend to
\(\Z\) by algebraic closedness.  This proves the assertion,
including the case where only even weights occur.  Thus the
characters nonzero on \(\mathfrak d\) are in bijection with \(T\).

\subsubsection{Separating the extra relation}

Smith reduction over \(O\) changes the list of weight \(-1\)
equations by an invertible matrix to \(F_1,\ldots,F_r,F_*\), with
\[
 F_i\equiv\ell^{c_i}y_i,\quad F_*\equiv0
 \pmod{(\mathfrak a^2)^{\mathrm{sat}}},\qquad
                    L=\sum_{i=1}^r c_i,
\]
where \(y_i\in A_{-1}\) lift a basis of \(P_{-1}\).  The list still
generates the same ideal together with the remaining equations.
In \(P^{\mathrm{rat}}\) eliminate the \(m\) zero-weight variables
\(\boldsymbol T_0\) by the \(Z\)'s. Their linear part on these
variables is invertible by the weight-zero tangent calculation.
Formal implicit substitution respects weights by uniqueness, and
the substituted series have no constant or linear terms in the
remaining variables.  Write
\[
  \varphi:A\lhook\joinrel\longrightarrow P^{\mathrm{rat}}
   \longrightarrow P^{\mathrm{rat}}/(Z_1,\ldots,Z_m)
   \simeq K_0[[\boldsymbol X]]
\]
for the resulting homomorphism, where \(\boldsymbol X\) consists
of the coordinates in the four nonzero columns of
\eqref{eq:pw-counts}. The composite kills each \(Z_i\) with its
nonzero linear part, so it is not injective. It still identifies
first-order terms in each nonzero weight. We may assume
\(\varphi(a)\ne0\). If it
vanishes, add \(F_1 b\) to \(a\), where \(b\in A_1\) has nonzero
linear term.  Such a choice is possible since \(r\ge1\) and
\(r'+1\ge1\).  The two factors have nonzero images in a domain,
and nothing has changed at \(x\) or on \(C\).

We use the three polynomial exponents as separate gradings on
\begin{equation}\label{eq:pw-rees}
 \mathcal D=A_0\big[A_{-2}U,\ A_2 V,\
                (A_0 F_*^2+A_{-2}^2 A_2)W\big]\subset A[U,V,W].
\end{equation}
This is a standard \(\mathbb N^3\)-graded algebra over \(A_0\),
meaning that it is generated by finitely many elements in the
three unit multidegrees.  Its image \(\mathcal M\) under
coefficientwise application of \(\varphi\) is a quotient ring
on which \(a\) is a non-zero-divisor.  In \(\mathcal D\) use the
list of sections
\begin{equation}\label{eq:pw-secs}
 \mathbf h=
 \big((F_i^2U)_{i=1}^r,\ (G_jU)_j,\
       ((E_j^+)^2 V)_j,\ (G_j^+V)_j,\ F_*^2W\big).
\end{equation}
Here the third multidegree distinguishes the exceptional equation
\(F_*\), whose linear term vanishes, from the \(r\) equations that
measure the lattice index.  We write \(d=(d_1,d_2,d_3)\) for a
multidegree.  An eventual assertion means one holding whenever all
three \(d_i\) exceed fixed bounds.

\subsubsection{The support of the multigraded quotient}

For a standard algebra of this type let \(\mathfrak b\) be the
product of the three ideals generated in the unit multidegrees.
A prime is called relevant if it does not contain \(\mathfrak b\).
If \(J_0\subset A_0\) is contained in the contraction of every
relevant prime of \(\mathcal D\) containing an ideal \(\mathcal J\),
then
\[
          (J_0\mathfrak b)^n\subset\mathcal J
                        \quad\text{for some }n.
\]
Indeed the product lies in the radical and is finitely generated.
When \(\mathcal J\) is homogeneous it follows that \(J_0^n\)
annihilates every sufficiently high piece of the quotient.
Every monomial with all three indices at least \(n\) already
belongs to \(\mathfrak b^n\).

\begin{lemma}\label{lem:pw-support}
Let \(N_d=(\mathcal M/(\mathbf h))_d\).
Eventually \(N_d\) is finite over \(O\), and every character in
the support of \(N_d\otimes_O B\) over \(A_0\otimes_O B\) is the
restriction of a member of \(T\).  Moreover for
\(\mathfrak m_0\) the maximal ideal of \(A_0\), a power of
\(\mathfrak m_0\mathfrak b\) annihilates
\(\mathcal M/(\mathbf h,a)\).
\end{lemma}

\begin{proof}
Let \(\mathfrak P\) be any relevant prime of \(\mathcal D\)
containing the sections and the kernel of the map to \(\mathcal M\).
Write \(\mathfrak p=\mathfrak P\cap A_0\).
In particular the \(Z\)'s lie in \(\mathfrak p\).  We show that
\[
 I\cap A_0\subset\mathfrak p,\qquad
 \mathfrak d\subset\mathfrak p\ \Longrightarrow\
                         \mathfrak p=\mathfrak m_0 .
\]

Suppose first that some \(uv\notin\mathfrak p\) with
\(u\in A_{-2},v\in A_2\).  Localize over \(A_0\) at \(\mathfrak p\)
and retain the grading.  Now \(u,v\) are homogeneous units in the
localized \(A\).  Hence the coefficient modules of the three
generators in \eqref{eq:pw-rees} are the full pieces of weights
\(-2,2,-2\), generated respectively by \(u,v,u\).
For the third piece use \(u^2v\), which is a unit multiple of
\(u\) over the localized weight-zero ring.  Thus the three unit
multidegrees are generated by \(uU,vV,uW\), none in the localized
prime by relevance.  Dividing the sections by these generators
shows that
\[
 F_i^2/u,\quad G_j/u,\quad (E_j^+)^2/v,\quad G_j^+/v,\quad
                     F_*^2/u
\]
all lie in the localized zero-weight prime.  Let \(I^{[2]}\)
denote the ideal obtained from the list of equations by squaring
exactly those of absolute weight one.  Its weight-zero piece
after localization is generated by the displayed coefficients
and the \(Z\)'s, since the opposite even weights are generated by
the inverse units.  As a power of \(I\) lies in \(I^{[2]}\), this
proves \(I\cap A_0\subset\mathfrak p\).

Suppose now that \(\mathfrak d\subset\mathfrak p\).  Every
nonconstant product of nonzero-weight generators of total weight
zero lies in \(\mathfrak p\).  Indeed it factors into the pairs
and triples above, and a pair of opposite weights of absolute
value one has square in \(\mathfrak d\).  Consequently the
homomorphism from \(A_0\) to the fraction field of
\(A_0/\mathfrak p\) extends to \(A\) by killing all nonzero
weights.  This map kills the equations, proving the first assertion
also in this case.  In either case \(A_0/\mathfrak p\) is now
finite over \(O\) because it is a quotient of \(C_0\).  Thus if
\(\ell\in\mathfrak p\) we already have \(\mathfrak p=\mathfrak m_0\).

It remains to exclude \(\mathfrak d\subset\mathfrak p\) with
\(\ell\notin\mathfrak p\).  The fraction field just used embeds in
\(B\), so killing all nonzero weights gives a geometric fixed point.
It is necessarily the base point.  In particular
\(\mathfrak p=\ker(x|_{A_0})\).  By relevance choose
\(u\in A_{-2}\) with \(uU\notin\mathfrak P\), and in the field of
fractions of \(\mathcal D/\mathfrak P\) form
\[
                   \lambda(b)=\frac{bU}{uU}\qquad(b\in A_{-2}).
\]
This is linear over \(A_0\) via \(x\), and \(\lambda(u)=1\).
It has the useful property that
\(\lambda(b)\lambda(b')=\lambda(t)\lambda(t')\) whenever
\(bb'=tt'\) in \(A\) and all four entries have weight \(-2\).

We claim that \(\lambda\) annihilates
\(A_{-2}\cap\mathfrak a^3\).  The augmentation ideal is generated
by \(\ker(x|_{A_0})\) and the nonzero-weight variables.  A monomial
of weight \(-2\) containing at least three of those variables
contains a nonempty balanced subproduct.  Indeed, after cancelling
all pairs and triples as above, the only possible monomials of
weight \(-2\) are a single factor of weight \(-2\) or two factors
of weight \(-1\).  Every balanced subproduct has augmentation
zero.  This proves the claim, which remains true after saturation
because \(\ell\notin\mathfrak p\).

The first sections give \(\lambda(F_i^2)=0\), so the Smith
congruences and the claim imply \(\lambda(y_i^2)=0\).
The product identity gives
\[
           \lambda(y_i y_j)^2
                      =\lambda(y_i^2)\lambda(y_j^2)=0 .
\]
It follows that \(\lambda\) kills \(A_{-2}\cap\mathfrak a^2\).
Indeed, modulo the saturated cube, products of two augmentation
elements are generated over \(K_0\) by products of their linear
terms.  A factor of weight zero is killed through \(x\), and the
only other possible pair of weights in the cotangent space is
\((-1,-1)\).  Finally \(\lambda(G_j)=0\) by the remaining first
sections.  The \(G_j\) span the rational cotangent space in
weight \(-2\), so \(\lambda=0\), a contradiction.

Apply the radical argument preceding the lemma with \(J_0=I\cap
A_0\).  The quotient of \(A_0\) by any power of this ideal is
finite over \(O\), by the filtration with successive quotients
finite over \(C_0\).  This proves eventual finiteness.  The prime
calculation also shows that
\(\ell\mathfrak b\) lies in the radical of the sum of the defining
ideal of \(\mathcal M/(\mathbf h)\) and \(\mathfrak d\mathcal D\).
Thus after inverting \(\ell\) a large piece modulo \(\mathfrak d\)
is zero.  Nakayama's lemma excludes support on \(\mathfrak d\).
The remaining geometric characters come from \(T\) by the orbit
calculation.

If \(\mathfrak P\) also contains \(a\), a contraction avoiding
\(\ell\) would give a character over \(K_0\) with values in \(B\)
nonzero on \(\mathfrak d\) but zero on \(a\), contrary to the
hypothesis.  Hence the only possible relevant contraction is
\(\mathfrak m_0\), which proves the last assertion.
\end{proof}


\subsection{The Euler characteristic comparison}

We record the needed rules for large multidegrees, including the
positivity that permits the use of a quotient for a lower bound.
Let \(M\) be a finite multigraded \(\mathcal D\)-module and
\(\mathbf b\) a list of homogeneous sections of multidegrees zero
or unit vectors.  Call the pair admissible for this calculation
if a power of \(\mathfrak m_0\mathfrak b\) kills \(M/(\mathbf b)M\).
Equivalently every prime in
\(\operatorname{Supp}(M)\cap V(\mathbf b)\) contains
\(\mathfrak m_0\) or \(\mathfrak b\), by localization and Nakayama.
The same containment holds for the supports of the Koszul homology
modules.  They are finite, so their components in sufficiently
large multidegrees have finite \(A_0\)-length.  Put
\[
 \chi(\mathbf b,M)_d=\sum_i(-1)^i
     \operatorname{length}_{A_0} H_i(\mathbf b,M)_d.
\]
The empty list gives the length of \(M_d\) when admissible.

\begin{lemma}\label{lem:pw-euler}
For admissible pairs and sufficiently large multidegrees the
following rules hold.
\begin{enumerate}
\item The Euler characteristic is additive in exact sequences,
unchanged by permutation of the sections, and nonnegative.
In particular passing to a quotient can only decrease it.
\item With \(b\) of degree \(\nu\),
\[
 \chi((b,\mathbf b),M)_d
 =\chi(\mathbf b,M/bM)_d
       -\chi(\mathbf b,(0:_M b))_{d-\nu}.
\]
\item If \(b=fg\) with homogeneous factors of nonnegative
multidegrees, then
\[
 \chi((fg,\mathbf b),M)_d
 =\chi((f,\mathbf b),M)_d+
           \chi((g,\mathbf b),M)_{d-\deg f}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The support criterion passes to subquotients with the same list.
It also applies to the two modules in the second assertion with
the shorter list, and to either factor in the third assertion.
The long exact sequence of Koszul homology gives additivity.
Permuting the sections gives isomorphic complexes.  For the
recursion take the homology of multiplication by \(b\) first
in the tensor product of the two Koszul complexes, then take
homology for the remaining sections.  From this second page on
all terms in degree \(d\) have finite length.  The Euler
characteristic is unchanged on passing to the abutment, proving
the formula.  For the product rule use the kernel and cokernel
sequence for the composite
\[
 M(-\deg f-\deg g)\xrightarrow{\ g\ } M(-\deg f)
                                  \xrightarrow{\ f\ } M ,
\]
where \(M(-\nu)_d=M_{d-\nu}\).  The kernels and cokernels are
supported on the vanishing locus of \(fg\) inside the support
of \(M\), so additivity for the remaining list and the recursion
apply to this sequence.

For nonnegativity use induction on the length of the list, with
the empty case immediate.  By a finite homogeneous prime filtration
we may take \(M\) to be a shift of \(\mathcal D/\mathfrak P\) for a
homogeneous prime.  Such a filtration is obtained by successively
choosing homogeneous elements with maximal homogeneous annihilator
in the successive quotients.  The annihilator is prime by testing
on homogeneous factors, and Noetherianity gives termination.
If any section is nonzero in this domain it acts injectively.
Move it to the front and apply the recursion and induction.

It remains to consider a factor on which all the sections vanish.
If \(\mathfrak P\) contains \(\mathfrak b\), all sufficiently
high pieces vanish.  Otherwise \(\mathfrak P\) contains
\(\mathfrak m_0\), and we are working over the field \(k\).
The differential is zero, so the answer is the Hilbert function
of this factor acted on by the backward differences in the
section degrees.  A zero degree gives zero immediately.  For
unit degrees, extend the field to an infinite one without changing
these dimensions.  At each step choose a linear form of the
required multidegree outside all associated primes of the current
module that do not contain \(\mathfrak b\).  Such a prime cannot
contain the whole space of forms of that degree, and a finite
union of proper subspaces does not fill it.  If there are no
such primes, all high components already vanish.  Multiplication
by this form has kernel supported on \(V(\mathfrak b)\), hence
is injective in sufficiently high degrees.  The backward difference
is therefore eventually the Hilbert function of the quotient by
the form.  Repeating realizes the required difference as a
nonnegative dimension.  This proves all the assertions.
\end{proof}

By Lemma~\ref{lem:pw-support} we can apply the rules to
\((\mathbf h,a)\) on \(\mathcal M\).  Put \(a\) first and use
its injectivity, then put it last and omit the nonnegative
subtracted terms for all the other sections.  This gives
\begin{equation}\label{eq:pw-chain}
 \chi(\mathbf h,\mathcal M/a\mathcal M)_d
 =\chi((\mathbf h,a),\mathcal M)_d
 \le \chi((a),\mathcal M/(\mathbf h))_d .
\end{equation}
No regular sequence assertion about the sections is used.

\subsubsection{The lower side of the comparison}

For a monomial in the chart \(\boldsymbol X\), call the sum of
absolute weights of its negative variables, with multiplicities,
its negative degree.  Define positive degree similarly.  Every
coefficient of a monomial \(U^{d_1}V^{d_2}W^{d_3}\) in \(\mathcal M\)
has negative and positive degrees bounded below term by term by
\[
                  2d_1+4d_3,\qquad 2d_2+2d_3
\]
respectively.  This holds for the first two generator spaces by
weight alone.  In the third space the products from \(A_{-2}^2A_2\)
satisfy the bounds.  Also \(\varphi(F_*)\) has weight \(-1\) and
zero linear term, so it has negative degree at least two and
positive degree at least one.  Squaring gives the required bounds.

Retaining the terms attaining both bounds gives a graded quotient
\(\mathcal H\) of \(\mathcal M\).  Indeed the bounds are additive,
so any discarded term stays discarded after multiplication.
In multidegree zero only the constant term survives. Thus
\(A_0\) acts on \(\mathcal H\) through the surjection
\(x:A_0\to O\), and \(\mathcal H\) is a quotient of
\(\mathcal M/a\mathcal M\). Each \(\mathcal D_d\) is finite
over \(A_0\) by standard multigrading. The surjections
\(\mathcal D_d\to\mathcal M_d\to\mathcal H_d\) and the action
through \(x\) now give finite generation of \(\mathcal H_d\)
over \(O\). Its realization in a polynomial space over \(K_0\)
gives torsion-freeness. Hence each piece is finite free over
the discrete valuation ring \(O\).

\begin{lemma}\label{lem:pw-initial}
The rank of \(\mathcal H_d\) is the integer
\[
 H(d)=H_-(d_1+2d_3)H_+(d_2+d_3),\qquad
 \begin{aligned}
 H_-(t)&=[X^{2t}](1-X)^{-r}(1-X^2)^{-s},\\
 H_+(t)&=[X^{2t}](1-X)^{-(r'+1)}(1-X^2)^{-(s'+1)}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Over \(K_0\), the retained terms in \(A_{-2}\) span all monomials
of negative degree two and positive degree zero.  Products from
\(A_{-1}\) span the quadratics in the \(r\) variables of weight
\(-1\) by the cotangent isomorphism.  The retained terms of lifts
of the \(s\) other negative coordinates may have such quadratics
in addition to their linear parts.  Subtracting the quadratics
gives all pure linear terms of weight \(-2\).  The argument on
the positive side is identical, using the \(r'+1,s'+1\) positive
coordinates.

Every monomial of even pure degree splits into degree-two blocks,
by pairing its variables of absolute weight one.  Thus every
monomial with the asserted two degrees can be formed by assigning
\(d_1\) negative blocks to \(U\), \(d_2\) positive blocks to \(V\)
and the remaining \(2d_3\) negative and \(d_3\) positive blocks
in triples to \(W\).  The latter products are available from
\(A_{-2}^2A_2 W\) alone.  This proves that all such monomials occur
in the rational span.  Counting them gives the formula.
\end{proof}

Although the spanning argument is rational, the Hilbert function
of \(\mathcal H/\ell\mathcal H\) is exactly \(H(d)\), since
the pieces are free over \(O\).  In \(\mathcal H\) the section
\(F_i^2U\) is \(\ell^{2c_i}y_i^2U\).  Indeed its retained term uses
only the weight \(-1\) linear term of each factor.  We claim that,
with \(\Delta_i H(d)=H(d)-H(d-\boldsymbol e_i)\) for the three
unit multidegrees \(\boldsymbol e_i\),
\begin{equation}\label{eq:pw-dif}
 \chi(\mathbf h,\mathcal M/a\mathcal M)_d
 \ \ge\ 2L\,\Delta_1^{r+s-1}\Delta_2^{r'+s'}\Delta_3 H(d).
\end{equation}
First pass to the quotient \(\mathcal H\).  Apply the product
rule in Lemma~\ref{lem:pw-euler} with the scalar first, replacing
one section \(\ell^{2c_i}y_i^2U\) by \(y_i^2U\) and adding \(2c_i\)
copies of the Euler characteristic with that section replaced
by \(\ell\).  These terms have no degree shift because the
scalar has degree zero.  In each copy the scalar acts injectively,
so its contribution is obtained by passing to
\(\mathcal H/\ell\mathcal H\) and deleting that section.  All
terms of the remaining Koszul complex in each multidegree now
have finite length.  Its Euler characteristic is the alternating
sum of their lengths, irrespective of the remaining differentials.
The multidegrees left are \(r+s-1\) of the first kind,
\(r'+s'\) of the second and one of the third.  This gives the
same displayed difference each time.  Repeating for all \(i\)
and discarding the final nonnegative Euler characteristic proves
\eqref{eq:pw-dif}.

By partial fractions at \(1,-1\), the functions \(H_-,H_+\) are
eventually polynomial in \(t\) of degrees \(r+s-1,r'+s'+1\),
with leading coefficients
\[
        \frac{2^{r-1}}{(r+s-1)!},\qquad
        \frac{2^{r'}}{(r'+s'+1)!}.
\]
For example the pole at \(1\) for the first function has order
\(r+s\) and leading coefficient \(2^{-s}\), and evaluating its
coefficients at \(2t\) gives the first expression.  The contribution
from \(-1\) has smaller degree since \(r\ge1\), and the positive
side uses \(r'+1\ge1\) in the same way.  The indicated difference
in \(d_1\) leaves the constant \(2^{r-1}\) from \(H_-\).  The
difference in \(d_2\) leaves an affine polynomial of slope
\(2^{r'}\) from \(H_+\).  The final difference in \(d_3\) takes
that slope, since the first factor is now constant.  Hence
\begin{equation}\label{eq:pw-lower-chi}
              \chi(\mathbf h,\mathcal M/a\mathcal M)_d
                    \ \ge\ 2^{r+r'}L .
\end{equation}


\subsubsection{The geometric multiplicities}

Fix \(d\) sufficiently large as in Lemma~\ref{lem:pw-support}.
The \(B\)-vector space \(N_d\otimes_O B\) decomposes over the
characters of the finite-dimensional algebra acting on it from
\(A_0\otimes_O B\).  For \(\xi\in T\) let \(m_\xi\) be the dimension
of the local summand for the restriction of \(\xi\), allowing zero.
This is a length at the character, including its possible nilpotent
thickening.

\begin{lemma}\label{lem:pw-multiplicities}
For every \(\xi\in T\) one has \(m_\xi\le 2^{r+1+r'}\).
\end{lemma}

\begin{proof}
Extend scalars to \(B\) and localize over the weight-zero algebra
at the maximal ideal of the character.  Denote these operations
by a subscript \(\xi\).  As before, a product \(uv\) of elements
of weights \(-2,2\) becomes a unit, so \(u,v\) are homogeneous
units in \(A_\xi\).  In particular for every \(d\) the coefficient
of multidegree \(d\) in \(\mathcal D_\xi\) is the full piece
\[
                  (A_\xi)_{w(d)},\qquad
                  w(d)=2(d_2-d_1-d_3).
\]
For \(d_i\ge1\) all products of a section and an arbitrary
coefficient in the preceding multidegree occur.  Each section
therefore contributes its full multiple of weight \(w(d)\).
The \(Z\)'s already vanish on \(\mathcal M\).  There is thus a
surjection
\[
                   ((A/I^{[2]})_\xi)_{w(d)}
                            \longrightarrow (N_d)_\xi .
\]

Consider first the unsquared ideal \(I\).  The algebra \(C_\xi\)
is of finite type over \(B\), since \((C_0)_\xi\) is a local
factor of a finite-dimensional \(B\)-algebra.  In fact the
localization here selects an open and closed component by an
idempotent in the zero part.  Its geometric closed points are
exactly one two-sided orbit.  This orbit has dimension one.
For example the map from the coordinate algebra to
\(B[t,t^{-1}]\) along the orbit has in its image nonzero scalar
multiples of \(t^2,t^{-2}\).  In particular the closure is a
curve, and every point of the orbit has local dimension at least
one.  The tangent bound of Lemma~\ref{lem:pw-points} and marked
rigidity makes every such local ring regular of dimension one.
The algebra is reduced since this holds at all maximal ideals.
A homogeneous function vanishing at one point vanishes on the
whole orbit, hence is zero by the Nullstellensatz.  Evaluation
at that point therefore embeds each weight space of \(C_\xi\)
in \(B\).  Some spaces can be zero, for instance if the stabilizer
contains the element of order two.

Now replace any one equation \(b\) of weight \(j\) by \(b^2\),
and let \(D'\) denote the localized algebra modulo all the other
equations at this step.  For every weight \(w\) the sequence
\[
 (D'/bD')_{w-j}\xrightarrow{\ \cdot b\ }
 (D'/b^2D')_w\longrightarrow(D'/bD')_w\longrightarrow0
\]
is exact.  Thus a uniform bound on the dimensions of the old
weight spaces at most doubles.  This uses no assertion that \(b\)
is a non-zero-divisor.  There are \(r+1+r'\) replacements,
including the square of \(F_*\).  Starting with the bound one
and applying the surjection proves the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:pw-upper}]
Multiplication by \(a\) on \(N_d\) is invertible after inverting
\(\ell\), by the support lemma and the hypothesis on its values.
It has finite length kernel and cokernel.  The lengths over
\(A_0\) and \(O\) agree since their residue fields agree.
On the finite torsion submodule the two lengths cancel.  On the
free quotient the kernel is zero and the cokernel has length the
valuation of the determinant.  The kernel and cokernel sequence
for this filtration therefore gives
\[
 \begin{aligned}
 \chi((a),\mathcal M/(\mathbf h))_d
  &=\operatorname{length}_O(N_d/aN_d)
       -\operatorname{length}_O N_d[a]\\
  &=\sum_{\xi\in T}m_\xi v_\ell(\xi(a))\\
  &\le 2^{r+1+r'}\sum_{\xi\in T}v_\ell(\xi(a)).
 \end{aligned}
\]
Indeed on each geometric local summand \(a\) acts by its value
plus a nilpotent.  The valuations are nonnegative by integrality
of \(C_0\) over \(O\).  If the generic fibre is zero the determinant
on the zero-dimensional space is one, and the Euler characteristic
is zero even if the torsion submodule is nonzero.
Comparing this inequality with \eqref{eq:pw-chain} and
\eqref{eq:pw-lower-chi} and dividing by \(2^{r+r'}\) proves the
bound.  The factor two is the ratio of the geometric multiplicity
bound to the coefficient of the lattice length on the other side.
\end{proof}

\subsubsection{Return to the Galois representations}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise}]
Lift the three diagonal entries of \(R(\sigma)\) to \(A_0\)
and subtract \(t(\sigma)\) from their sum to obtain \(a\).
Its value at \(x\) is zero.  Each two-sided orbit contains the
restriction of a local point \(f\) by Lemma~\ref{lem:pw-points}.
Since \(a\) has weight zero its value anywhere on this orbit is
\(\operatorname{tr}\rho_f(\sigma)-t(\sigma)\).  This is nonzero
by admissibility and the hypothesis.  Choose one such local point
per orbit.  If two restrictions to \(G_E\) were isomorphic, the
marked-intertwiner calculation would relate the two systems of
matrices by torus conjugation.  Lemma~\ref{lem:pw-points} would
then put them in the same orbit.  Thus the representations form a
set with the required nonisomorphism property.  Lemma~\ref{lem:pw-lower}
and Proposition~\ref{prop:pw-upper} give \eqref{eq:pw-bound}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:common}]
If there are no two-sided points,
Proposition~\ref{prop:pw-upper} applies with \(a=0\) and
\(T=\varnothing\).  Its nonvanishing hypothesis is then vacuous.
The replacement of \(a\) in the chart preserves all evaluations
under consideration even in this case.  We obtain \(L=0\), and
Lemma~\ref{lem:pw-lower} gives \(S_\ell(e)=0\).  Thus for nonzero
\(S_\ell(e)\) we may choose a local representative of a two-sided
orbit before specifying any Galois element.  Its restriction is
admissible and \eqref{eq:pw-reduction} gives the simultaneous
congruences in its given basis.
\end{proof}


\subsection{Keeping the point fixed as the prime varies}
\label{sec:marked-consequence}

We isolate a useful strengthening for the arithmetic tests. Fix
\(E,\ell,e,\iota\) as in Theorem~\ref{thm:pointwise}. In the
following statement the set of representations may depend on all
four choices.

\begin{corollary}\label{cor:finite-joint-points}
There is a single finite set \(\mathcal X\) of pairwise
nonisomorphic continuous representations of \(G_E\), all obtained
from normalized two-sided points, with the following properties.
\begin{enumerate}
\item The nonvanishing of \(S_\ell(e)\) implies
      \(\mathcal X\ne\varnothing\).
\item Each member of \(\mathcal X\) admits a lattice on which
      its reduction modulo the maximal ideal is the diagonal
      representation of Lemma~\ref{lem:common}.
\item Whenever \(\sigma\in G_E\) separates the base trace from
      the traces of the members of \(\mathcal X\), one has
\[
 \operatorname{length}_O S_\ell(e)
 \le 2\sum_{\rho\in\mathcal X}v_\ell(\tr\rho(\sigma)-t(\sigma)).
\]
\item Every member of \(\mathcal X\) of Type~II may be tested
      using a primitive newform of level exactly \(D\) and
      character \(\chi_{E/\Q}\). The level and the twist are
      independent of the test prime.
\end{enumerate}
\end{corollary}

\begin{proof}
There are finitely many two-sided orbits by the zero-weight
argument in Proposition~\ref{prop:pw-upper}, independently of
the section \(a\). Choose a local point in each of them. The
intertwiner argument proves that the resulting set
\(\mathcal X\) has the asserted nonisomorphism property. None
of these choices uses a trace. Equation \eqref{eq:pw-reduction}
and the proof of Lemma~\ref{lem:common} give the first two
assertions. The third follows by substituting the trace
difference for \(a\) in Proposition~\ref{prop:pw-upper} and
using Lemma~\ref{lem:pw-lower}. Nonvanishing on these orbits is
all that is needed there. The last assertion follows from
Proposition~\ref{prop:lift-newform} and
Corollary~\ref{cor:lift-level}.
\end{proof}

We keep this distinction between the marked points and the wider
admissible family in the applications below. The following examples
use only the marked points.

For the marked Type~II points over \(E_7\), at the
split prime \(2\) the condition on the corresponding level-seven
form is \(a_2(f)\equiv1+2^{2e}\). Over \(E_4\), at the inert prime
\(3\), a marked Type~II point gives
\[
             a_3(f)^2\equiv(3^{2e}-1)^2 .
\]
Indeed the determinant of the two-dimensional Hecke polynomial
at \(3\) is \(-3^{2e}\), so the trace of the square is
\(a_3(f)^2+2\cdot3^{2e}\). The target for that trace is
\(1+3^{4e}\). Thus, for these points, a test on the
\(\chi_{-4}\) space of level four suffices for the classical
branch. The wider spaces used in the recorded calculations
cover the entire admissible family. We keep their tests below
so the printed integers correspond to the original computations.

There is no selection of a common point across two different
quadratic fields. In the finite proof an obstruction first survives
a product of factors over \(E_3\). The condition over \(E_7\)
or \(E_4\) is then applied to the same strict Selmer group, with
a fresh deformation problem. In the estimate for the radical we
instead stay over \(E_3\), where a single member of \(\mathcal X\)
controls several operators simultaneously.

\subsection{A simultaneous bound for congruence depths}
\label{sec:several-traces}

The pointwise estimate also permits several traces to be used at
once. The issue for lengths is that the smallest valuation may
occur at different primes for different representations. We give
the deduction from the graded estimate, with the same constant
two. Adopt \(v_\ell(0)=+\infty\).

\begin{proposition}\label{prop:trace-ideal}
For a nonempty finite set \(\Sigma\subset G_E\) put
\[
  \delta_\rho(\sigma)=\tr\rho(\sigma)-t(\sigma),\qquad
  d_\rho(\Sigma)=\min_{\sigma\in\Sigma}v_\ell(\delta_\rho(\sigma)).
\]
Suppose that for each \(\rho\in\mathcal X\) there is at least one
\(\sigma\in\Sigma\) with \(\delta_\rho(\sigma)\ne0\). Then
\begin{equation}\label{eq:joint-depth}
   v_\ell\bigl(|K_{2e}(\Z)|\bigr)
              \le 2\sum_{\rho\in\mathcal X}d_\rho(\Sigma).
\end{equation}
There is a finite set of Frobenius elements at places of \(E\)
over distinct split rational primes for which the right side
takes its minimum over all such sets. These primes may be chosen
outside any prescribed finite set.
\end{proposition}

\begin{proof}
When \(\mathcal X\) is empty the assertion follows from
Corollary~\ref{cor:finite-joint-points} and
Proposition~\ref{prop:all-level-pairing}. In this case take a
single Frobenius at a place above a split rational prime avoiding
the prescribed set and the divisors of \(\ell D\). Such a prime
exists by Chebotarev.
Otherwise choose
\(\sigma(\rho)\) realizing each minimum. The ratios
\[
          u_{\rho,\sigma}=
     \frac{\delta_\rho(\sigma)}{\delta_\rho(\sigma(\rho))}
\]
are integral, and their reductions give a row with at least one
entry one for each \(\rho\). Choose a finite unramified extension
\(O'/O\) inside \(B\) whose residue field \(k'\) contains the
finitely many reduced entries and has cardinality larger than
\(|\mathcal X|\). The union of the hyperplanes
\[
           \sum_{\sigma\in\Sigma}
             \overline u_{\rho,\sigma}c_\sigma=0
                        \quad(\rho\in\mathcal X)
\]
has size at most \(|\mathcal X|\cdot |k'|^{|\Sigma|-1}\).
Lift a vector outside that union to \((c_\sigma)\) over \(O'\).
For the trace sections \(a_\sigma\) used in the proof of
Theorem~\ref{thm:pointwise}, put
\[
            a'=\sum_{\sigma\in\Sigma} c_\sigma a_\sigma
                             \in A_0\otimes_O O'.
\]
It vanishes at the augmentation. At the point corresponding to
\(\rho\), division by \(\delta_\rho(\sigma(\rho))\) gives a unit,
so the valuation of \(a'\) there is exactly \(d_\rho(\Sigma)\).

We apply the algebraic argument of Proposition~\ref{prop:pw-upper}
over \(O'\). Write \(K'=\operatorname{Frac}(O')\) and denote
scalar extension from \(O\) to \(O'\) by a prime. The ring
\(A'_0\) is finite free over \(A_0\). All its maximal ideals
lie over the maximal ideal of \(A_0\), and the quotient by the
extension of this ideal is \(k'\). Thus \(A'_0\) is local and
complete. Flatness preserves the homogeneous presentation.
In a finite \(O\)-basis of \(O'\), saturation by powers of
\(\ell\) is checked coordinate by coordinate, so
\[
     ((\mathfrak a')^2)^{\mathrm{sat}}
           =(\mathfrak a^2)^{\mathrm{sat}}\otimes_O O'.
\]
The Smith exponents of the weight \(-1\) equations remain
\(c_i\), since \(\ell\) is a uniformizer of \(O'\). The length
of the extended cotangent quotient over \(O'\) is therefore
\(L=\sum_i c_i\).

The same finite basis identifies the scalar extensions of the
two power series rings with the corresponding rings over \(K'\).
Before elimination we retain the embedding
\(P'\hookrightarrow K'[[\boldsymbol X,\boldsymbol T_0]]\).
After elimination we use the image of
\(\varphi':A'\to K'[[\boldsymbol X]]\). Its kernel and image
are the scalar extensions of those of \(\varphi\) by flatness.
If \(\varphi'(a')=0\), add \(F_1b\) as in the proof of
Proposition~\ref{prop:pw-upper}. Its image is nonzero and the
replacement preserves all evaluations on \(C'\).

Formation of \(\mathcal D\), its image \(\mathcal M\), and the
quotient by the sections \(\mathbf h\) commutes with this flat
extension. In particular \(N'_d=N_d\otimes_O O'\), independently
of the choice of \(a'\). For the chosen embedding of \(O'\) we
have
\[
     C'\otimes_{O'}B=C\otimes_O B,\qquad
     N'_d\otimes_{O'}B=N_d\otimes_O B .
\]
The first identification preserves the grading and the second
respects the action of the weight-zero algebra. Thus the geometric
orbits and their local multiplicities are unchanged. Applying
Proposition~\ref{prop:pw-upper} to the single section \(a'\) gives
\(L\le 2\sum_\rho d_\rho(\Sigma)\). Use
Lemma~\ref{lem:pw-lower} and \eqref{eq:integral-length}.

To prove the assertion on primes, no member of \(\mathcal X\)
has trace identically \(t\). Otherwise equality of characters
would identify its semisimplification with the sum of the three
characters of the diagonal point, impossible in either case of
Lemma~\ref{lem:marked-shape}. The traces for each fixed \(\rho\)
take values in a finite extension of \(\Q_\ell\) by
Lemma~\ref{lem:lift-local}. Their nonzero differences have discrete
nonnegative valuations, so each \(\rho\) has a finite minimum
over \(G_E\), attained on a nonempty open set. This set contains
a coset of an open subgroup normal in \(G_\Q\) and contained in
\(G_E\), obtained by taking the core. Apply Chebotarev to the
corresponding finite Galois extension of \(\Q\). The chosen class
maps to the identity on \(E\), hence the rational primes split in
\(E\). Choosing a place above each prime permits the specified
element of the conjugacy class, with the geometric Frobenius
convention. Choose one such prime per representation, avoiding
the prescribed set, the prime divisors of \(\ell D\) and all
previous choices. The resulting set of Frobenius elements
realizes all the minima.
\end{proof}

The proof makes no assertion about the size of primes realizing
the minima. For an explicit list one can use
\eqref{eq:joint-depth} without knowing whether the minima over
the full Galois group have been reached. A separate use of the
single-trace inequality for each prime would instead place the
minimum outside the sum, and would require a separating trace at
every prime used.



\section{Modularity lifting and admissible representations}\label{sec:lifting}

Keep the notation and hypotheses of Section~\ref{sec:pointwise}.
Write \(x:\mathcal R\to B\) for a local point, reserving \(f\) for a
modular form. Put \(R_x(g)=x(R(g))\) and
\(\rho_x=R_x|_{G_E}\). Our Frobenius convention is
\(\chi_\ell(\operatorname{Frob}^{\rm ar}_q)=q\).
The matrix part \(R_x\) is multiplicative on \(G_E\). On the other
coset the multiplication law involves the involution \(\theta\).
In particular
\begin{equation}\label{eq:lift-pairing}
 R_x(cgc^{-1})=J\,{}^t R_x(g)^{-1}J\qquad(g\in G_E).
\end{equation}
We explain the passage from a two-sided point to the automorphic
representations used in the Hecke tests. The mark \(g_1\) throughout
is the one chosen in the automorphy and finiteness argument.
We use two different modularity arguments. An ordinary theorem over
\(\Q\) suffices for the outer block. In rank three we pass to an
auxiliary CM field, vary the ordered characters at \(\ell\), and
propagate the support of the ordinary Hecke algebra. The rank-two
deformation space used in this propagation is required even for a
point with irreducible three-dimensional representation.

\subsection{Finite coefficients and the ordinary filtration}

\begin{lemma}\label{lem:lift-local}
The point \(x\) factors through the ring of integers of a finite
extension of \(\Q_\ell\). The representation \(\rho_x\) is continuous,
is unramified away from \(\ell\), and has an ordinary flag at each
place over \(\ell\), in the order
\(\chi_\ell^e,1,\chi_\ell^{-e}\) on inertia. Moreover
\(\det\rho_x=1\).
\end{lemma}

\begin{proof}
Choose generators \(t_1,\ldots,t_s\) of the maximal ideal of the
complete Noetherian local ring \(\mathcal R\). As \(O\) maps onto
its residue field, polynomials in the \(t_i\) over \(O\) are dense.
All values of \(x\) are integral, and on the \(j\)-th power of the
maximal ideal their absolute values are at most
\(\max_i|x(t_i)|_\ell^j\). Thus \(x\) is continuous and has image
in the integers of the complete field \(\Q_\ell(x(t_1),\ldots,x(t_s))\),
which is finite over \(\Q_\ell\). The universal representation is
continuous for the maximal ideal topology. Away from \(\ell\) the
inertia subgroup in \(G_E\) lies in \(\mathcal N\).

At the chosen place over \(\ell\), diagonalize \(R_x(s_0)\) with the
eigenlines \(L_i\) indexed by the three distinct values
\(\psi_i(s_0)\). Specialize the product relation of
Section~\ref{sec:pointwise} at \((s,s_0,s_0)\) and \((s_0,s_0,s)\).
The first gives \(R_x(s)|_{L_1}=\psi_1(s)\), since
\(H_2(s_0)H_3(s_0)\) has image \(L_1\). The second gives the action
\(\psi_3(s)\) on the quotient by \(L_1+L_2\), since this plane is the
kernel of \(H_1(s_0)H_2(s_0)\). The characteristic polynomial gives
the middle character. The line and plane are characterized by these
inertial subspace and quotient conditions. Hence the decomposition
group in \(G_E\) preserves them, as the \(\psi_i\) extend to
\(G_\Q\). If \(\ell\) splits, \eqref{eq:lift-pairing} gives the reversed
dual flag at the conjugate place, with the same ordered characters.
The determinant is therefore unramified everywhere over \(E\), and
is trivial by class field theory since \(h_E=1\).

We record an integral refinement. Enlarge the coefficient DVR
\(\mathcal O_x\) if necessary. Choose \(s_1\) in the given inertia
group whose image modulo \(\ell\) under \(\chi_\ell\) generates
\(\F_\ell^\times\). This is possible since \(\ell\nmid D\).
The projectors
\[
        \prod_{j\ne i}
        \frac{R_x(s_1)-\psi_j(s_1)I}{\psi_i(s_1)-\psi_j(s_1)}
\]
are integral, as \(2e<\ell-1\). By \eqref{eq:pw-reduction} they
reduce to the coordinate projectors. Applying the \(i\)-th projector
to the \(i\)-th basis vector gives an eigenbasis congruent to the
standard basis. Repeating the preceding flag argument with \(s_1\)
in place of \(s_0\) puts the entire decomposition group over \(E\)
in upper triangular form by this one integral change of basis.
The diagonal characters on the decomposition group are continuous
and integral. On inertia they are the specified powers without any
finite-order factor. This gives the integral ordinary condition on
the kernel of the sign at the chosen place.
\end{proof}

The ordered characters remain distinct on every open subgroup of
inertia at \(\ell\). Moreover none of their pairwise quotients can
agree there with \(\chi_\ell\), even after taking the same positive
power on both sides. Indeed their exponents differ by
\(0,\pm e,\pm2e\), and \(e\ge2\). This verifies the stronger
noncoincidence condition used with the ordinary filtration.

\subsection{The two cases and extension to the rational Galois group}

We recall the dichotomy for two-sided points. In Type~I, \(\rho_x\)
is irreducible. In Type~II, the middle coordinate and the plane of
the two outer coordinates are invariant and the action on the latter
is irreducible.

\begin{lemma}\label{lem:lift-corner}
In Type~II the middle character is trivial. There is a continuous
absolutely irreducible representation \(W:G_\Q\to\GL_2(B)\),
defined over a finite extension of \(\Q_\ell\), such that
\begin{equation}\label{eq:lift-corner}
 \rho_x\simeq {\bf1}\oplus W|_{G_E},\qquad
 \det W=\eta,\qquad
 \overline W^{\,\rm ss}\simeq
       \overline\eta\,\omega^e\oplus\omega^{-e},
\end{equation}
where \(\omega=\overline\chi_\ell\).
It has a decomposition-group flag at \(\ell\) with ordered inertia
characters \(\chi_\ell^e,\chi_\ell^{-e}\). At every prime \(q\ne\ell\)
its inertia representation is \({\bf1}\oplus\eta|_{I_q}\).
\end{lemma}

\begin{proof}
On inertia over \(\ell\) the middle character must be one of the
three constituents in Lemma~\ref{lem:lift-local}. Its reduction is
trivial by \eqref{eq:pw-reduction}, and the three reductions on
inertia are distinct since \(0<2e<\ell-1\). It is thus unramified,
and as before \(h_E=1\) makes it trivial. The outer block \(C(g)\)
of \(R_x(g)\), for \(g\in G_E\), consequently has determinant one.

Put \(D_0=\operatorname{diag}(-1,1)\) and let \(J_2\) interchange
the two coordinates. For \(C\in\mathrm{SL}_2\),
\(J_2\,{}^t C^{-1}J_2=D_0CD_0^{-1}\).
Since \(G_\Q=G_E\rtimes\langle c\rangle\), \eqref{eq:lift-pairing}
now gives the extension
\[
              W(g)=C(g),\qquad W(gc)=C(g)D_0\quad(g\in G_E).
\]
Here \(R_x(gc)=R_x(g)\) by the normalization at \(c\).
This extension preserves the lattice in the outer coordinates.
Its reduction on \(G_E\) is diagonal in these coordinates, and
\(\omega^e(c)=1\) since \(e\) is even. Multiplying by \(D_0\)
therefore gives the indicated reduction also on the other coset,
already before semisimplification. The formula gives continuity,
finite coefficients and determinant \(\eta\). Absolute
irreducibility already holds on \(G_E\).

The first line of the ordinary flag lies in the outer plane, since
its character is nontrivial on inertia. In that plane it is the
unique line on which inertia acts by \(\chi_\ell^e\). It is therefore
stable under the full rational decomposition group, even when
\(\ell\) is inert. The determinant gives the second character on
inertia. Finally \(W\) kills \(I_q\cap G_E\) for \(q\ne\ell\).
The remaining quotient has order at most two and the determinant
determines the asserted inertia representation.
\end{proof}

Any other extension of the same irreducible outer block differs by
a character of \(G_\Q/G_E\), by Schur's lemma. The reduction in
\eqref{eq:lift-corner} fixes the choice for the next argument.

\subsection{An ordinary modularity theorem in rank two}

Let \(D_{f,\ell}\) denote Deligne's representation in the convention
in which arithmetic Frobenius at a good prime \(q\ne\ell\) has
polynomial
\[
 X^2-a_q(f)X+\varepsilon_f(q)q^{k_f-1}.
\]
Here \(k_f\) is the weight, \(\varepsilon_f\) the nebentypus, and we
read algebraic coefficients in \(B\) using \(\iota^{-1}\).

\begin{proposition}\label{prop:lift-newform}
For the extension of Lemma~\ref{lem:lift-corner} there is a normalized
primitive holomorphic cusp form \(f\) of weight \(2e+1\) and
nebentypus \(\eta\) such that
\begin{equation}\label{eq:lift-dual}
 D_{f,\ell}\simeq W^\vee\otimes\chi_\ell^e,\qquad
 D_{f,\ell}^{\vee}\simeq W\otimes\chi_\ell^{-e}.
\end{equation}
\end{proposition}

\begin{proof}
We use the theorem over \(\Q\) of Skinner and Wiles
\cite[p.~6, unnumbered theorem]{sw99}. Let \(\ell\) be odd,
and let \(P\) be a continuous irreducible
two-dimensional representation of \(G_\Q\) over a finite extension
of \(\Q_\ell\), ramified at only finitely many primes. Suppose
its determinant is odd and of the form \(\delta\chi_\ell^{k-1}\)
for \(\delta\) of finite order and \(k\ge2\). Suppose further
that the residual semisimplification is \(1\oplus\alpha\) with
\(\alpha\) nontrivial on \(G_{\Q_\ell}\), and that \(P|_{I_\ell}\)
is upper triangular with trivial lower diagonal character.
Then \(P\) is modular.

Take \(P=W\otimes\chi_\ell^e\). The preceding lemma gives
\[
 \overline P^{\,\rm ss}=1\oplus\alpha,\qquad
 \alpha=\overline\eta\,\omega^{2e},\qquad
 P|_{I_\ell}\sim
 \begin{pmatrix}\chi_\ell^{2e}&*\\0&1\end{pmatrix},\qquad
 \det P=\eta\chi_\ell^{2e}.
\]
Ramification can occur only at primes dividing \(\ell D\).
We have \(\eta(c)=-1\), and
\(\alpha|_{I_\ell}=\omega^{2e}|_{I_\ell}\ne1\) since
\(0<2e<\ell-1\). This verifies all the hypotheses.
To check the quotient on the full decomposition group, intersect
the first line of the flag with the stable lattice. This is a
saturated rank-one summand, so reduction preserves the exact
sequence of the flag. The line must reduce to the
\(\alpha\)-eigenspace by the distinct inertial characters.
Consequently the quotient reduces to \(1\) on \(G_{\Q_\ell}\).
In the notation of \cite[p.~74, Theorem~A]{sw99},
the splitting field of the residual ratio \(\alpha\) is abelian
over \(\Q\), and division of the two local characters by the
Teichm\"uller lifts of their reductions gives characters valued
in the pro-\(\ell\) group of principal units, the second unramified.

The theorem gives a holomorphic eigenform over \(\Q\). Its
system is cuspidal, since an Eisenstein system would give the sum
of two characters, contradicting irreducibility by Chebotarev and
Brauer--Nesbitt. Take its normalized primitive representative \(g\).
The same comparison of traces gives \(D_{g,\ell}\simeq P\).
Comparing determinants on an open subgroup of inertia at \(\ell\)
on which the finite characters vanish gives \(k_g-1=2e\), since
the cyclotomic character has infinite image there. Cancellation of
this power on \(G_\Q\) then gives \(\varepsilon_g=\eta\).
Take the normalized newform \(f\) in the system of the Dirichlet twist
\(g\otimes\eta\). At almost all primes its Hecke eigenvalues are
\(\eta(q)a_q(g)\), so Chebotarev and semisimplicity identify
\(D_{f,\ell}\) with \(P\otimes\eta\). Since
\(W^\vee\simeq W\otimes(\det W)^{-1}\), this proves
\eqref{eq:lift-dual}. Twisting preserves the nebentypus in this case.
\end{proof}

In particular at a prime \(q\ne\ell\) away from the level of
\(f\), the eigenvalues of \(D_{f,\ell}^{\vee}\) on geometric
Frobenius are those of \(D_{f,\ell}\) on arithmetic Frobenius.
Thus \(W\chi_\ell^{-e}\) has precisely the geometric normalization
of the attachment used in Section~\ref{sec:pointwise}. The same assertion for the other extension follows by
interchanging \(f\) and \(g\). The argument established modularity
from conditions on the marked point, without using the newform
clause of \(\mathrm{Adm2A}\).

\subsection{Irreducibility over auxiliary fields}

There is a further issue in applying the automorphy theorem for
three-dimensional points. It requires irreducibility after restriction
to certain open subgroups. In our specialization one can check this
directly for both ranks.

\begin{lemma}\label{lem:lift-strong}
Let \(V\) be \(\rho_x\) in Type~I or \(W|_{G_E}\) in Type~II.
Its restriction to every open subgroup of \(G_E\) is absolutely
irreducible.
\end{lemma}
\begin{proof}
Work over \(B\). By passing to the normal core it suffices to consider
an open normal subgroup \(H\). The translates of an irreducible
\(H\)-submodule span \(V\) by irreducibility over \(G_E\).
A maximal direct sum of these translates is all of \(V\), since an
irreducible translate meeting the sum nontrivially is contained in it.
As the dimension is prime, reducibility over \(H\) would give a
decomposition into lines. An element of \(H\) in inertia over \(\ell\)
with cyclotomic value of infinite order has distinct eigenvalues.
Consequently there are precisely \(\dim V\) invariant lines for
\(H\), permuted transitively by \(G_E\).

The permutation action is continuous since the stabilizers
of these lines are closed of finite index. The kernel of reduction
in the image of \(G_E\) is pro-\(\ell\), by the integral model
of Lemma~\ref{lem:lift-local}. It has trivial
image in this permutation group since \(\ell>3\). But inertia at
\(\ell\) maps onto the whole residual image, by
\eqref{eq:pw-reduction} and the unramifiedness of \(E\) at \(\ell\).
This inertia group fixes each of the lines. Indeed their characters
on the intersection with \(H\) are distinct powers of the cyclotomic
character by the ordinary flag, and are invariant under conjugation
by inertia. This contradicts transitivity.
\end{proof}

\subsection{Local comparison and the level in rank two}

We make explicit the additional compatibility in the admissibility
predicates. For a representation \(r\) over a CM field, the condition
\(\mathrm{WitA}\) in \cite{alpoge} includes the following
implication at each place over \(\ell\). If an unlinked flag
exists, a flag can be chosen whose characters \(\gamma_i\) satisfy
\[
   \gamma_i^m\ne(\gamma_j\chi_\ell)^m
      \qquad\text{for all } i,j \text{ and all integers } m\ge1.
\]
This holds for every extension of the place to the algebraic
closure, by conjugation. For each regular algebraic cuspidal representation
attached to \(r\), there must also be a real number \(t\) such that,
at every finite place away from \(\ell\) and at each place over
\(\ell\) with this strengthened flag, the local cuspidal support
consists of characters \(\xi\) satisfying
\[
                 Q_v^{\,t-1/2}<|\xi(\varpi_v)|<Q_v^{\,t+1/2}.
\]
Here \(Q_v\) is the residue cardinality, \(\varpi_v\) a uniformizer,
and the induction defining cuspidal support is normalized.
For \(W\), the condition \(\mathrm{WitAQ}\) asks for
\(\mathrm{WitA}\) on each irreducible restriction to an imaginary
quadratic field.

For the present \(W\) we will also exhibit an attached regular
algebraic cusp form for each such restriction, although the
comparison clause itself quantifies over those already attached.
For rank \(n\) our convention for attachment to a cuspidal
representation \(\Pi\) over a CM field \(K\) is equality, via
\(\iota\), of the eigenvalues of geometric Frobenius with
\[
            Q_v^{(n-1)/2}\operatorname{Sat}(\Pi_v)
\]
at almost all finite \(v\), with multiplicities and with unramified
representations on both sides there. The Satake multiset is in the
normalization of local Langlands for normalized induction. The
algebraic local parameter is that of
\(\Pi_v\otimes|\det|_v^{(1-n)/2}\). The flag assertion
persists over finite extensions by the inertial exponents.

Let \(\pi_f\) be the unitary normalization of the representation of
\(f\). We show that each of its finite parameters is a sum of
unitary characters. In particular we must control primes at which
the level of the newform is still unknown. We use classical
local--global compatibility away from \(\ell\)
\cite[Th\'eor\`eme~A]{carayol} and at \(\ell\) \cite{saito}.
With local reciprocity sending a uniformizer to geometric
Frobenius, for \(q\ne\ell\) we use
\[
 \iota\,\mathrm{WD}_q(D_{f,\ell}^\vee)^{\mathrm{F\text{-}ss}}
  \ \simeq\ \operatorname{rec}_q
      \bigl(\pi_{f,q}\otimes|\det|_q^{-(k_f-1)/2}\bigr).
\]
Here \(\operatorname{rec}_q\) denotes the parameter in the
normalized local Langlands correspondence. At \(q=\ell\) we
use that \(D_{f,\ell}^\vee\) is de Rham and that the same formula
holds on the semisimple Weil representations, with
\(\mathrm{WD}_\ell\) the potentially semistable functor.
The following computation excludes monodromy on both sides.
We use also compatibility of the correspondence with conductors
and the local newvector theorem \cite{sp-casselman}.

At \(\ell\), \eqref{eq:lift-dual} gives this dual representation
for the same \(f\) with a flag whose graded pieces
are unramified twists of \(1,\chi_\ell^{-2e}\).
The Weil--Deligne functor on potentially semistable representations
is exact. Its inertia action factors through a finite group, and is
trivial on the graded pieces, hence trivial. The Frobenius slopes
with \(v_\ell(\ell)=1\) differ by \(2e\), as the two continuous
unramified twists take unit values. Indeed the image of each
such character is compact. A nonzero monodromy operator would
require a ratio of Frobenius eigenvalues equal to \(\ell\) in
one order, hence a slope gap of one. This also excludes
monodromy in the automorphic parameter by the Weil comparison.
Thus the local parameter of \(f\) is unramified at \(\ell\).
For \(q\nmid D\ell\) the same conclusion follows from
\eqref{eq:lift-dual}, the unramifiedness of \(W\), and full
compatibility at \(q\). At all these unramified places the
unitarity of the two characters is Deligne's bound \cite{deligne74}.
At a prime dividing \(D\), the two distinct inertia types
\(1,\eta\) from Lemma~\ref{lem:lift-corner} are individually invariant
under Frobenius. Monodromy commutes with inertia and is nilpotent,
so it vanishes on both lines. The parameter is a sum of
two characters. Its dual is isomorphic to its complex conjugate
by unitarity. The two inertia types distinguish the summands and
are real, so each character has absolute value one.

Let \(K/\Q\) be imaginary quadratic with \(W|_{G_K}\) irreducible.
A self-twist of \(\pi_f\) by the quadratic character of \(K\)
would give the same self-twist of \(W\) by comparison at almost
all primes. Its intertwiner would be nonscalar and would commute
with \(G_K\), contradicting Schur's lemma.
Quadratic base change \cite[Ch.~III, Thms.~4.2 and~5.1]{ac89lift}
therefore gives a cuspidal
representation over \(K\). At unramified places the Satake parameters
of \(\pi_f\) are the eigenvalues of \(W\) at geometric Frobenius.
Indeed the factor \(q^e\) from \(\chi_\ell^{-e}\) in
\eqref{eq:lift-dual} cancels the factor \(q^{(k_f-1)/2}\)
in the parameter comparison. In the attachment convention of
\cite{alpoge}, rank-two Satake parameters are multiplied by
\(Q_v^{1/2}\). Thus any cuspidal representation attached to
\(W|_{G_K}\) equals
\(\mathrm{BC}_{K/\Q}(\pi_f)\otimes|\det|^{1/2}\)
by strong multiplicity one. This representation is itself regular
algebraic. Indeed the two infinitesimal parameters for the unitary
form are \(e,-e\) at the complex place after restriction, and the
half-integral shift gives the required rank-two lattice, with
difference \(2e\). Local base change restricts the two unitary
characters. After the twist their values at a uniformizer have
absolute value \(Q_v^{-1/2}\), so the required inequalities hold with
\(t=-1/2\). This proves the additional comparison for \(W\).
Its determinant and inertia also satisfy the modulus \(2D\)
condition since \(\eta\) has conductor \(D\). In particular the
modulus is \(8\) when \(E=\Q(i)\), although the quadratic character
itself has conductor \(4\).
Consequently Type~II gives the second admissibility predicate.

\begin{corollary}\label{cor:lift-level}
The particular primitive form \(f\) of Proposition~\ref{prop:lift-newform}
has level exactly \(D\).
\end{corollary}
\begin{proof}
At \(\ell\) the preceding local calculation gives conductor exponent
zero. At every \(q\ne\ell\), the parameter has zero monodromy and
its inertia characters are \(1,\eta\). By compatibility of conductors
the exponent is therefore the Artin conductor exponent of \(\eta\),
including its Swan term at \(2\) when \(D=4\). The product is \(D\)
by the conductor--discriminant formula.
\end{proof}

This also identifies the comparison at a \emph{prescribed} good
prime. Let \(q\nmid D\ell\), and let \(\alpha,\beta\) be the roots
of \(X^2-a_q(f)X+\eta(q)q^{2e}\). For \(v\mid q\) in \(E\) of
residue degree \(b\) we have
\begin{equation}\label{eq:lift-prescribed}
     \iota\bigl(\tr\rho_x(\operatorname{Frob}^{\rm geom}_v)\bigr)
        =1+q^{-be}(\alpha^b+\beta^b).
\end{equation}
Indeed \eqref{eq:lift-dual} is an isomorphism of representations,
the conductor calculation gives good reduction of the system at
\(q\), and the geometric Frobenius for \(v\) maps to the \(b\)-th
power of the rational geometric Frobenius modulo inertia. The roots
are taken from one fixed form. The trace test for the larger
predicate of Section~\ref{sec:pointwise} still has to allow a
general finite cyclotomic determinant and inertia of modulus \(2D\).

\subsection{The ordinary spaces over an auxiliary field}
\label{subsec:lift-space}

We turn to Type~I. The point to be lifted has reducible residual
representation. Moreover, even when the chosen point has rank
three and is irreducible, there are reducible loci in the
\emph{varying} ordinary deformation problem. We explain the
component argument of Alp\"oge and Claude \cite{alpoge} in this
specialization. We separate their arithmetic and geometric inputs
from the deductions on the ordinary spaces. All the existence
assertions below concern the same choice of auxiliary field and
mark. For \(D=4\) the change of hypotheses is the one in
Section~\ref{sec:pointwise} \cite{gaussian}. The use of a Gaussian
auxiliary field in another lifting problem would by itself give
no such change of hypotheses.

\paragraph{How the auxiliary choices are made.}
The field used to reach the automorphic locus must also support
the deformation argument in both ranks. We spell out the order
of choices, since choosing a new field for the second local
comparison could change the representation being compared.

Fix the original extension \(\mathfrak l\) of the \(\ell\)-adic
place to \(\overline{\Q}\), the complex conjugation \(c\), and
\(M=2\ell D\). We use the auxiliary field and initial automorphy
results of Alp\"oge and Claude \cite{alpoge} in the following
specialization.
\begin{enumerate}
\item Take the full absolute Galois group of \(\Q\) as the
initial open subgroup. It contains the commutator and every
inertia group at \(\ell\), and its index is \(\ell^0\).
The quadratic generator is \(\delta=\sqrt{-D}\), with
\(g\delta=\eta(g)\delta\). Every prime dividing \(D\) divides
\(M\). Both \(\eta\) and \(\overline\Psi=\omega^e\) are trivial
on the subgroup fixing \(\mu_M\). Here \(\eta\) is unramified at
\(\ell\), \(\overline\Psi(c)=1\), and \(\Psi\) itself is
unramified on inertia away from \(\ell\).
\item The joint kernel of \(\omega,\overline\Psi\) is
\(\ker\omega\), which is not contained in \(\ker\eta\).
Otherwise \(E\subset\Q(\mu_\ell)\), contrary to ramification.
Take \(s\in I_{\mathfrak l}\) with \(\omega(s)\) a generator
of \(k^\times\). Then \(\eta(s)=1\) and
\(\overline\Psi(s)^2\ne1\), since \(0<2e<\ell-1\).
\item For the subsequent comparison of deformation problems one
needs \(e\ge1\), \(M\ne0\), \(\ell N\mid M\), and every prime
where \(\eta\) ramifies to divide \(M\). Here \(N=2\), so all
these conditions hold. In particular for \(D=4\) we take
\(\delta=2i\) and \(M=8\ell\). This checks the hypotheses
directly at the field construction step without using
\((D,N)=1\).
\end{enumerate}

In the character construction, take \(j=e\) and the power \(M^1\)
in the cyclotomic condition above. The prime-to-\(\ell\) part
of \(M\ell=\ell^2(2D)\) is \(Q_0=2D\). The Teichm\"uller lift
of \(\overline\Psi\omega^{-j}\) is the trivial character,
distinct from \(\eta\). Both characters have conductor dividing
\(Q_0\). The field theorem chooses an auxiliary prime \(w\)
away from \(M\), with \(w\equiv1\bmod \ell Q_0\), and supplies
the field below with \(L^+\) containing the degree-\(\ell\)
subfield of \(\Q(\mu_w)\). Thus both characters are trivial at
Frobenius at \(w\), and a character of order \(\ell\) of the latter
subfield becomes trivial on \(G_L\). The congruence of the
initial character with \(\overline\Psi\) is just
\(\overline{\chi_\ell^j}=\omega^e\). The auxiliary prime
and field are supplied together with the other requirements of
the construction. The output includes a mark
\(g_1\) with \(\overline\Psi(g_1)^2\ne1\) and an abelian CM
extension \(L/\Q\) with maximal real subfield \(L^+\), such that
\[
 L=EL^+,\qquad g_1\in G_L,\qquad
 L/L^+\ \text{is unramified at every finite place}.
\]
Every prime of \(L^+\) over \(M\) splits in \(L\). The construction
gives the additional properties
specified below, which need not hold for an arbitrary field with
these splitting conditions. Write \(d=[L^+:\Q]\) and
\(d_v=[L_v^+:\Q_\ell]\) for \(v\mid\ell\). Thus
\(\sum_{v\mid\ell}d_v=d\). In this construction \(d_v>5\) at
every such \(v\), \(\mu_\ell\not\subset L\), and the restriction
of \(\overline\Psi^{\,2}\) to the chosen decomposition group over
each \(v\) is nontrivial. The construction also provides the
cohomological bounds used in the dimension and connectedness
theorems below. In their notation the bound \(C_0\) is chosen
before the final increase in degree, with \(d>3C_0+7\).
In particular \(C_0\) bounds the dimensions of the locally
trivial first cohomology groups for
\(\overline\Psi^{-2}\eta\) over \(L^+\) and
\(\overline\Psi^{-1}\) over \(L\), with ramification allowed
only above \(\ell\) and the archimedean places and trivial
restriction at every place over \(\ell\). We use the field
construction together with its cohomology estimates. The splitting
conditions alone would not justify the dimension theorems.

\paragraph{Why the field can be large with small cohomology.}
We give the arithmetic argument for the bounds and nonvanishing
conditions in this construction. Let \(\Q^{(r)}\) be the
degree-\(\ell^r\) layer of the cyclotomic \(\Z_\ell\)-extension
of \(\Q\). Choose a real quadratic field \(F_0\) whose character
agrees with \(\eta\) on decomposition groups at primes of \(M\)
and which ramifies at some prime outside \(M\). For example take
\(F_0=\Q(\sqrt{Dq_0})\) for a prime \(q_0\equiv-1\bmod 8M\).
Then \(-q_0\) is locally a square at every prime of \(M\),
including 2. Write \(F_w\) for the degree-\(\ell\) subfield
chosen above. The auxiliary fields have the form
\[
 L_r^+=F_0 F_w\Q^{(r)},\quad L_r=E L_r^+,\quad
 H_r=L_r(\mu_\ell)=EF_0F_w(\mu_{\ell^{r+1}}).
\]
Here \(F_w\) is real as its degree is odd. The choice of
\(F_0\) makes \(L_r/L_r^+\) split over \(M\), and away from
\(M\) the extension is unramified. Both the global degree of
\(L_r^+\) and each local degree over \(\ell\) are at least
\(\ell^r\). Since \(EF_0F_w\) is unramified at \(\ell\),
\(\omega\) still has full image on inertia over \(\ell\) in
\(L_r\). Thus \(\overline\Psi^2\) is nontrivial there and
\(\omega\) is not a power of \(\overline\Psi\), since \(e\)
is even.

First fix \(F_0,F_w\), and vary \(r\). The inverse limit
\(X=\varprojlim_r\Cl(H_r)\{\ell\}\) under norm, where braces
denote the primary part, is finitely generated over \(\Z_\ell\).
Indeed \(H_0\) is abelian over \(\Q\), so the Ferrero--Washington
theorem \cite{FW} gives \(\mu=0\), and the cyclotomic Iwasawa
structure theorem \cite[Ch.~13]{wash} gives finite generation.
Each step is totally ramified above \(\ell\), so \(H_{r+1}\)
is disjoint over \(H_r\) from the Hilbert \(\ell\)-class field
of \(H_r\). Its compositum with \(H_{r+1}\) is unramified
abelian over \(H_{r+1}\), hence restriction, equivalently the
norm on primary class groups, is onto. Thus we may take
\[
 C_0=\dim_{\F_\ell}X/\ell X,\qquad
 \dim_{\F_\ell}\Cl(H_r)/\ell\le C_0
                  \quad\text{for every } r .
\]
Only the ranks are bounded in this argument.

For \(B=L_r^+\) or \(L_r\), call a class strict if unramified
away from \(\ell\) and zero over \(\ell\). The coefficients
\(\overline\Psi^{-2}\eta\) over \(L_r^+\) and
\(\overline\Psi^{-1}\) over \(L_r\) become trivial on
\(G_{H_r}\), and \([H_r:B]\) is prime to \(\ell\).
Restriction injects each strict group into unramified additive
characters of \(H_r\), giving the bound \(C_0\) by class field
theory. A local trivialization of either cocycle over \(\ell\)
is unique since there are no local invariants.

We also need the bound \(1+C_0\) for additive characters of
\(L_r^+\) unramified outside \(\ell\). On passing to \(H_r\)
and identifying \(\F_\ell\) with \(\mu_\ell\), these give
Kummer classes in the \(\omega\)-space for
\(\Gal(H_r/L_r^+)\). The twist is \(\omega\) because the
original character was invariant before changing coefficients.
Their valuations outside \(\ell\) are divisible by \(\ell\).
The Kummer sequence with the primes above \(\ell\) inverted
bounds their dimension by the contributions from units and
the \(\ell\)-torsion of the localized class group. The latter
is at most \(C_0\), since localization gives a quotient on
class groups. For the units let \(B_\ell\) be the image of
the valuation map at the inverted primes. As \(H_r/\Q\)
is abelian, the relative inertia group at one such prime
fixes every such prime. It acts trivially on \(B_\ell/\ell B_\ell\),
but \(\omega\) is nontrivial on this inertia group. Taking
\(\omega\)-parts is exact, so only ordinary units contribute.
Their minus part modulo \(\ell\) is generated by roots of unity,
since \(u/\bar u\) is a root of unity in a CM field. This
gives at most one further dimension.

\paragraph{Nonvanishing in the same auxiliary field.}
For \(a=1,2\) put \(\vartheta_a=\overline\Psi^{-a}\eta\).
We show that the strict group for \(\vartheta_a\) over
\(L_r^+\) is nonzero. Start over \(\Q\), with the full local
condition at \(w\), zero at \(\ell\), and the unramified
condition elsewhere at finite primes. Both \(\vartheta_a\)
and its Tate dual have zero global invariants. Indeed
\(\vartheta_a\) is odd and differs from \(\omega\) by
ramification at a prime dividing \(D\). The Greenberg--Wiles
formula \cite[Theorem~2.19]{DDT} gives
\[
 \dim\Sel(\vartheta_a)-\dim\Sel^\perp(\omega\vartheta_a^{-1})
                       =2-1=1 .
\]
The only nonzero local contribution is at \(w\), where
both characters are trivial, so \(H^1\) has dimension two and
\(H^0\) dimension one. The term at \(\ell\) vanishes by the
inertial exponents, and the real term by oddness.

A nonzero class stays nonzero over \(L_r^+\). Indeed the
coefficient has no \(G_{L_r^+}\)-invariants by oddness, so
restriction is injective by inflation--restriction. The class
becomes unramified even at \(w\). Locally there the cocycle
is additive, kills wild inertia, and on tame inertia kills
the subgroup of index \(\ell\). This subgroup contains the
image of inertia after passage to \(F_w\), totally ramified
of degree \(\ell\) at \(w\). The other local conditions
persist under restriction. This explains the role of \(w\).

We may now take \(r=3C_0+7\), \(L^+=L_r^+\) and \(L=L_r\).
Then \(\ell^r>3C_0+7\). This verifies the size and strict
cohomology conditions. We still use the simultaneous initial
automorphy and ordinary support results for the auxiliary
data of \cite{alpoge}.


Let \(\Gamma\) be the quotient of \(G_{L^+}\) by the closed normal
subgroup generated by inertia at finite places away from \(\ell\).
The sign \(\eta\) factors through \(\Gamma\), and
\(\Gamma_0=\ker(\eta|_\Gamma)\) is the image of \(G_L\). This
description of the quotient uses both the unramifiedness of
\(L/L^+\) and the triviality of our finite auxiliary Dirichlet
character. Denote the image of \(c\) again by \(c\), put
\(g^*=cg^{-1}c^{-1}\) for \(g\in\Gamma_0\).
For every \(v\mid\ell\) of \(L^+\), use the extension
\(\mathfrak l_v=\gamma_v\mathfrak l\) supplied by the field
construction, with \(\gamma_v\in G_E\), and put
\(w(v)=\mathfrak l_v|_L\). Such a choice is possible since
\(E\cap L^+=\Q\), so \(G_E\) acts transitively on the
places of \(L^+\) over \(\ell\). When \(\ell\) splits in \(E\)
only one of the two places of \(L\) above \(v\) restricts to
\(\mathfrak l|_E\). In particular the availability of a dual flag
at the other place does not permit us to change this choice.
Use the same \(\mathfrak l_v\), the same \(g_1\) and the same
ordering in each rank for every realization below.
Write \(D_v,I_v\) for the decomposition and inertia groups of
\(L\) at \(\mathfrak l_v\), with natural map
\(D_v\to\Gamma_0\). We use \(D_v\) for the actual local group,
so that the characters on it are part of the deformation data.

The twists in the two ranks will be denoted by \(\kappa_n\).
In rank three take \(\kappa_3=\chi_\ell^{-1}|_{G_L}\).
In rank two the auxiliary character construction of \cite{alpoge}
for an imaginary quadratic field unramified at the odd prime
\(\ell\) gives an algebraic Hecke character of \(E\) whose
\(\ell\)-adic character, restricted to \(G_L\), gives \(\kappa_2\).
The properties used by the construction are
\begin{equation}\label{eq:lift-twists}
 \kappa_n\kappa_n^c=\chi_\ell^{1-n},\qquad
 \kappa_n\text{ unramified outside }M,\qquad
 \#\kappa_n(I_w)\text{ prime to }\ell\quad(w\nmid\ell).
\end{equation}
The two twists are fixed before the places used for the ordinary
realizations are chosen.
Enlarge \(O\) to a finite coefficient DVR \(O'\) containing the
values of both characters and the images of the integers of \(L\)
under the relevant embeddings, using the common coefficient-field
construction for the two twists. Use the induced embedding of
residue fields. The residue field in the following matrix
problem is that of \(O'\).

The two prime choices have different purposes.
The choice made in constructing \(L\) supplies the data for
initial automorphy. Later we vary an additional finite place \(u\)
in order to obtain local information at every place of \(L\).
This may change the determinant ring and its automorphic ideal.
It leaves the matrix rings \(A_n,B_n\) defined below unchanged.

\paragraph{The matrix problem.}
Write \(w_2=(1,-1)\), \(w_3=(1,0,-1)\), and let \(J_n\) be
the exchange matrix. For \(n=2,3\) consider continuous
representations \(U:\Gamma_0\to\GL_n(A)\), with continuous
characters \(\xi_{v,i}:D_v\to A^\times\), over complete Noetherian
local \(O'\)-algebras \(A\) with the given residue field. The
reductions of \(U\) and the ordered local characters are
\(\operatorname{diag}(\overline\Psi^{\,w_{n,i}})\) and
\(\overline\Psi^{\,w_{n,i}}|_{D_v}\), respectively. Impose
\begin{align}
 U(g^*)&=J_n\,{}^t U(g)J_n,\qquad
 U(g_1)-U(g_1^*)\ \text{diagonal}, \label{eq:lift-normal}\\
 \prod_{i=1}^n\bigl(U(s_i)-\xi_{v,i}(s_i)I\bigr)&=0
                   \qquad(s_1,\ldots,s_n\in D_v).
                   \label{eq:lift-ord}
\end{align}
The product is in the displayed order. In particular it uses
independent group elements. A triangular flag with the indicated
characters gives this identity since the rightmost factor maps
the entire space to its penultimate step, and the successive
factors continue down the flag.

Let \(R_n\) be the universal ring with its universal matrices and
characters. We use two subrings
\[
 B_n=\overline{O'[\xi_{v,i}(s),\ \text{monomials of weight zero}]},
 \qquad A_n=B_n[U(g)_{ij}:g\in\Gamma_0,\ i,j\le n],
\]
where the bar denotes adic closure in \(R_n\) and an entry
\(U(g)_{ij}\) has weight \(w_{n,i}-w_{n,j}\).
The matrix entries in \(A_n\) are adjoined algebraically.
The ordinary spaces in \cite{alpoge} have \(B_n\) complete local
Noetherian and \(A_n\) Noetherian. Write
\(X_n=\operatorname{Spec}A_n\) and \(\pi_n:X_n\to\operatorname{Spec}B_n\).
For a prime we use the matrices modulo that prime. We say that
a prime is two-sided when the matrices are neither all upper
triangular nor all lower triangular. In rank three let \(H\)
be the ideal of the four entries between the middle and the two
outer coordinates, for all group elements. Write \(T_n\) for
the two-sided locus and define
\[
 \mathcal I_2=T_2,\qquad
 \mathcal I_3=T_3\setminus V(H),\qquad
 \mathcal E_3=T_3\cap V(H).
\]
Put \(\mathcal E_2=\varnothing\). The sets \(\mathcal I_n\)
are open. In particular the kernel on \(A_n\) of a specialization
with absolutely irreducible matrix representation belongs to
\(\mathcal I_n\). We shall use the same sets on a local spectrum
by inverse image.

\begin{lemma}\label{lem:lift-linked}
A point \(x\) of Type~I gives an integral point of the rank-three
matrix problem with
\(\xi_{v,i}|_{I_v}=\chi_\ell^{e w_{3,i}}|_{I_v}\).
Its generic representation on \(G_L\) is absolutely irreducible.
\end{lemma}
\begin{proof}
The defining relation on \(\mathcal N\) kills inertia in \(G_L\)
away from \(\ell\), hence also its conjugates in \(G_{L^+}\).
Use \(U=\rho_x|_{G_L}\). Equations \eqref{eq:lift-normal} follow
from \eqref{eq:lift-pairing} and the normalization at \(g_1\).
At the chosen \(w(v)\) restrict the integral flag of
Lemma~\ref{lem:lift-local}, transporting the flag to the relevant
place of \(E\) first. The reversed dual flag is used over the
conjugate place. The diagonal characters have the required
reductions on the full local group by the integral change of basis
in that lemma and \eqref{eq:pw-reduction}. They give
\eqref{eq:lift-ord}. Absolute irreducibility follows from
Lemma~\ref{lem:lift-strong}.

There is a minor point concerning coefficients. Let \(T\) be the
integer ring of the compositum of the field of definition of
\(x\) and the fraction field of \(O'\), and put
\[
 T^\circ=\{b\in T:\overline b\in k'\},\qquad k'=O'/\mathfrak m_{O'} .
\]
This is an \(O'\)-submodule of the finite module \(T\), contains
\(\mathfrak m_T\), and has quotient \(k'\) by that ideal.
An element outside the ideal has inverse in \(T^\circ\), since
its residue is in \(k'^\times\). Thus \(T^\circ\) is a complete
local \(O'\)-algebra with the prescribed residue field.
All entries and all local character values land in it by the
residual calculation. We first evaluate the universal problem
in \(T^\circ\) and then include it in the DVR \(T\).
No assertion that \(T^\circ\) itself is a DVR is needed.
\end{proof}

\subsection{The automorphic ideal and the local propagation rules}

We describe the inputs about these particular spaces that will be
used in the proof. For an ideal \(M_n\subset B_n\) call a prime
of \(A_n\) \emph{supported} if it contains \(M_n A_n\).
For \(B_n\) let \(\mathfrak b_n\) be its maximal ideal and put
\[
 \mathfrak a_n=\mathfrak m_{O'}B_n+
 \bigl(\xi_{v,i}(s)-1:\ v\mid\ell,\ i\le n,\
                   s\in I_v,\ \overline\Psi(s)=1\bigr).
\]
The finiteness condition on \(M_n\) that is used below is
\begin{equation}\label{eq:lift-finite}
             \mathfrak b_n\subset\sqrt{M_n+\mathfrak a_n}.
\end{equation}
It controls specialization at residual weights. It does not
assert that the entire matrix algebra \(A_n\) is finite over
weight space.

\paragraph{An arithmetic input with a variable exceptional place.}
We specify the form of the ordinary automorphy results of
Alp\"oge and Claude \cite{alpoge} used here. Quantifiers over
the auxiliary place are important. For either rank \(n=2,3\),
keep all choices of the preceding subsection. Given a nonzero
integer \(m_0\), there is an ordinary realization with an
auxiliary finite place \(u\) of \(L^+\) whose rational prime
does not divide \(M m_0\). The places of tame level in \(L^+\) are those dividing \(M\)
away from \(\ell\). They split in \(L\), as does \(u\), and
the rational prime below \(u\) can also be taken unramified in
\(L\). At the selected place above \(u\)
the twisted residual characters are unramified and coincide on
the decomposition group, whereas the residual cyclotomic
character is nontrivial there. We use the realizations furnished
by this construction.

Put \(S_t=\{v\mid M:v\nmid\ell\}\) on \(L^+\) and
\(S=S_t\cup\{v:v\mid\ell\}\cup\{u\}\).
Let \(G\) be the kernel of the sign character of \(L/L^+\)
on \(G_{L^+,S}\), where ramification is restricted only at
finite places. We distinguish \(G\) from the smaller quotient
\(\Gamma_0\) in the matrix problem.
The \emph{ordered determinant problem} records a continuous
degree-\(n\) determinant \(D\) on the group algebra of \(G\)
and ordered characters \(\psi_{v,i}\) of the actual local
absolute groups \(D_v\) at \(v\mid\ell\). We use the fixed
residual characters
\(\bar\chi_i=\bar\kappa_n\overline\Psi^{\,w_{n,i}}\)
and polarization under
\([g]\mapsto\chi_\ell(g)^{1-n}[g^*]\).
Here are the local relations needed in the proof, with local
group elements mapped to \(G\) in the square brackets. For
\emph{every} \(h\in G\) they include
\[
\begin{aligned}
  \tr D\Bigl([h]\prod_{i=1}^n
       ([s_i]-\psi_{v,i}(s_i)[1])\Bigr)&=0
       &&(v\mid\ell,\ s_i\in D_v),\\
  \tr D\bigl([h]([g]-[1])\bigr)&=0
       &&(v\in S_t,\ g\in I'_v),
\end{aligned}
\]
where \(I'_v=I_v\cap\bigcap_i\ker\bar\chi_i\).
The additional prescription on the preimage of the
\(\ell\)-power torsion of the local abelianization at \(\ell\)
is automatic. Indeed \(\overline\Psi^2\) is nontrivial locally,
so the local field does not contain \(\mu_\ell\). By local class
field theory this torsion is zero, and continuous characters
are trivial on the closed commutator subgroup. Trivial inertia
at \(u\) will be a property of the automorphic quotient.

Denote the universal ring by \(\mathcal D_n\), suppressing \(u\).
Comparison with the matrices gives a map
\(\Phi:\mathcal D_n\to B_n\) described below.
For this realization we use the following three arithmetic inputs.
\begin{enumerate}
\item \emph{The ordinary quotient.} There is an automorphic ideal
\(J=J_n^{\rm aut}\subset\mathcal D_n\). Its quotient is finite
and torsion-free over the integral ring of inertial weights.
Every minimal prime over \(J\) has quotient of dimension \(1+nd\).
At the auxiliary place the determinant modulo \(J\) kills
\([g]-1\) for \(g\) in the indicated inertia group. Here killing
an element means membership in the kernel of the determinant as
a polynomial law. In particular all its translates have trace zero.
\item \emph{Initial automorphy in this realization.}
For each realization the auxiliary construction supplies a
arithmetic point \(\phi:\mathcal D_n/J\to\overline{\Q}_\ell\).
Its determinant is that of a continuous, absolutely irreducible
representation after twisting by \(\kappa_n\). Before twisting,
the representation satisfies \eqref{eq:lift-normal} and
\eqref{eq:lift-ord} over an algebraically closed field. These
are algebraic identities there, with no choice of a residual
basis over that field. Only the determinant has to agree with
the one at \(\phi\), not a separately chosen system of ordered
characters. The input used to place this point on the support
includes regular algebraic conjugate self-dual cuspidal
automorphy, the prescribed ordered unlinked flags, trivial
auxiliary inertia and the full comparison condition of
Section~4.5 \emph{without} an exceptional place. These properties
come with the initial representations in both ranks. We do not
infer them from a match at almost all primes.
\item \emph{Classicality with local comparison.}
At an arithmetic point of \(\mathcal D_n\) annihilating this same
\(J\), an absolutely irreducible representation inducing the
determinant is attached to a regular algebraic conjugate
self-dual cuspidal representation. For a continuous Galois
representation so obtained, at every place above \(\ell\)
the unlinked flag condition implies its potential counterpart.
For every regular algebraic cuspidal representation attached to
it, there is a single real center for the comparison inequalities
at all places away from \(u\) where comparison is required.
These are the places away from \(\ell\) and those over \(\ell\)
satisfying the potential flag condition. Only the places lying
over \(u\) are excepted. The center may initially depend on
the attached representation and the realization. Comparison here
requires character support and the strict bounds for every
character with this common center.
\end{enumerate}

The ordinary patching results also supply the two support rules
stated below. All the assertions concern the same ideal within
one realization. The proof uses both directions at arithmetic
points. Initial automorphy puts a point on the support, whereas
classicality takes a point already on that support back to an
automorphic representation.

\paragraph{Consequences on the matrix side.}
Write \(M_n=M_n(u)=\Phi(J)B_n\). We will use
\eqref{eq:lift-finite} and the following two assertions.

\begin{enumerate}
\item There are primes \(\xi\in\mathcal I_n\) and
\(Z\in\operatorname{Spec}B_n\) such that
\begin{equation}\label{eq:lift-seed}
       M_n\subseteq Z\subseteq\pi_n(\xi),\qquad
       \dim B_n/Z=1+nd .
\end{equation}
\item Suppose an integral point of the matrix problem over a finite
coefficient DVR has absolutely irreducible generic representation
on \(G_L\), the kernel on \(B_n\) contains \(M_n\), and the local
characters \(\xi_{v,i}\kappa_n\) are locally algebraic with strictly
increasing weights in the order \(i=1,\ldots,n\) at every
embedding. The convention assigns weight \(-1\) to the cyclotomic
character. Then \(U\kappa_n\) is attached to a regular algebraic
conjugate self-dual cuspidal representation of \(\GL_n(\mathbb A_L)\).
For each regular algebraic cuspidal representation attached to
\(U\kappa_n\), the comparison inequalities above hold with a single
real center at all required places of \(L\) except possibly those
above \(u\). The flag implication in the comparison condition holds
at all primes above \(\ell\).
\end{enumerate}
If the coefficient DVR has a larger residue field, use the
subring constructed in Lemma~\ref{lem:lift-linked} before
including it in the DVR.

We recall the comparison map. A determinant here is a multiplicative
homogeneous polynomial law, recording in particular the characteristic polynomial
of every group algebra element. At the matrix point its value on
\(\sum a_g[g]\) is
\[
         \det\Bigl(\sum a_g\kappa_n(g)U(g)\Bigr),
\]
where \(g\) now ranges over \(G_L\) and \(U\) is inflated from
\(\Gamma_0\). The local characters are \(\kappa_n\xi_{v,i}\).
The polarization involution on the group algebra sends
\([g]\) to \(\chi_\ell(g)^{1-n}[g^*]\). Its compatibility with
the determinant follows from \eqref{eq:lift-normal} and
\eqref{eq:lift-twists}. In each term of the determinant expansion
the sum of the row weights equals the sum of the column weights.
Thus the coefficients belong to \(B_n\). At \(v\in S_t\),
\(\overline\Psi\) is unramified. On \(I'_v\) this gives
\(\bar\kappa_n=1\), hence \(\kappa_n=1\) since its inertial
image has order prime to \(\ell\). This verifies the tame
relation. At \(\ell\), \eqref{eq:lift-ord} gives all the
translated trace identities at once.

\subsubsection{From determinants to invariant entries}

The comparison in \cite{alpoge} uses a determinant on the group
algebra and ordered characters with specified local conditions.
We use the existence of the continuous map
\(\mathcal D_n\to B_n\) for these conditions. We explain its
surjectivity and a second comparison of entry rings used on the
reducible locus. These steps involve the integral rings, even
when the point to which classicality will eventually be applied
has characteristic zero.

\begin{lemma}\label{lem:lift-det-onto}
The closed subalgebra of \(B_n\) generated over \(O'\) by the
coefficients of the twisted determinant and the twisted ordered
local characters is \(B_n\). In particular the comparison map is
surjective.
\end{lemma}
\begin{proof}
Call the closed subalgebra \(B_n^{\rm tr}\). The twist is fixed
and unit-valued. Evaluating at \(1+X[g]\), with \(g\) lifting an
element of \(\Gamma_0\), we recover \(\tr U(g)\) from the
coefficient of \(X\) by division by \(\kappa_n(g)\). Likewise
we recover all \(\xi_{v,i}\). The matrix
\[
 Z_n=U(g_1)-U(g_1^*)
\]
is diagonal by \eqref{eq:lift-normal} and is carried to its negative
by reflection across the antidiagonal. Its diagonal is
\((z,-z)\) or \((z,0,-z)\). The element \(z\) is a unit with
prescribed residue in both cases, and
\[
  2z^2=\tr U(g_1^2)-2\tr U(g_1g_1^*)+\tr U((g_1^*)^2)
                              \in B_n^{\rm tr}.
\]
It follows that \(z,z^{-1}\) belong to \(B_n^{\rm tr}\).
Indeed start with a scalar lifting the prescribed residue and
iterate \(h\mapsto(h+z^2/h)/2\). The inverse of an element with
nonzero residue in the closed algebra is obtained by a geometric
series after scalar normalization. The identity
\(h_{\rm new}-z=(h-z)^2/(2h)\) proves convergence in \(R_n\)
to the specified root. This use of the residue fixes the sign.

The coordinate projectors are now polynomials in \(Z_n\) with
coefficients in \(B_n^{\rm tr}\). Thus the trace of a product
alternating coordinate projectors and matrices \(U(g)\) belongs
to \(B_n^{\rm tr}\), by expansion. It is the product of the
matrix entries along the resulting closed walk. In rank two
opposite weights pair into closed walks of length two. In rank
three the weight-zero products decompose into the same blocks
as in Lemma~\ref{lem:pw-graded}. Reflection of an individual
entry is allowed by replacing \(g\) by \(g^*\). It interchanges
the positions \(12,23\) and the positions \(21,32\).
The blocks of length three therefore give the walks
\(12,23,31\) and \(32,21,13\), and opposite pairs give return
walks. Thus every generator of \(B_n\) belongs to
\(B_n^{\rm tr}\). The determinant ring is profinite, so its image
is closed and the final assertion follows.
\end{proof}

\begin{lemma}\label{lem:lift-entry-contraction}
The natural map \(A_3/H\longrightarrow R_3/HR_3\) is injective.
The image of \(B_3/(H\cap B_3)\) in the latter ring is closed.
\end{lemma}
\begin{proof}
Conjugation by the diagonal torus with exponents \(1,0,-1\)
preserves all the defining identities, leaving the \(\xi_{v,i}\)
unchanged. Write \(R_3[j]\) for the series of weight \(j\).
More precisely, take the weight-\(j\) part at each finite
truncation, using the character projections of
Section~\ref{sec:pointwise}, and pass to the limit. These projections
can be computed on a power series presentation by matrix entries
and local character values minus their residual lifts. A finite
selection suffices, by choosing generators of the relative
cotangent space from these entries. The linear span on the
cotangent space is the whole space because agreement on all
entries and characters determines a deformation over the dual
numbers.

Here is why this calculation respects the relations, even when
the roots of unity for the projection require a larger residue
field. Let \(S=R_3/\mathfrak m_{R_3}^a\), take a finite unramified
extension \(O''/O'\) with residue field \(k''\), and put
\(S''=S\otimes_{O'}O''\). For a root of unity \(u\) in \(O''\)
conjugate the matrices over \(S''\) by
\(\operatorname{diag}(u,1,u^{-1})\). This preserves the pairing,
the mark and the ordered local conditions. The residual matrices
are diagonal, so all the new entries and the unchanged local
characters belong to the inverse image of \(k'\) in
\(S''\twoheadrightarrow k''\), where \(k'\) is the residue field
of \(O'\). This inverse image is an Artinian local \(O'\)-algebra
with residue field \(k'\). The universal property in the original
category therefore kills every defining relation on the scaled
entries. The map also kills \(\mathfrak m_{R_3}^a\), since the
radical of \(S''\) is \(\mathfrak m_S S''\).

For a fixed weight \(j\), take \(O''\) containing the roots of
unity of order \(m\) prime to \(\ell\), with \(m\) larger than
every nonzero difference in absolute value between \(j\) and the
weights of the monomials of degree less than \(a\). The average
of these substitutions with coefficients \(u^{-j}/m\) extracts
exactly the weight-\(j\) terms. The resulting expression already
has coefficients in \(O'\), and faithful flatness gives its
independence of the presentation of the element in \(S\).
Termwise extraction is compatible with further truncation.

In particular \(R_3[0]=B_3\). As in Lemma~\ref{lem:pw-graded},
removing weight-zero monomials leaves only finitely many possible
remainders for any fixed weight. It follows that \(R_3[j]\)
is spanned over \(B_3\) by finitely many entry monomials.
Therefore
\[
                        A_3=\bigoplus_{j\in\Z} R_3[j].
\]
The sum here is algebraic, although a coefficient in any one
weight space can be an infinite series.

Suppose \(a\in A_3\cap HR_3\). Write \(a=\sum_i h_i r_i\)
with a finite list of defining off-block entries \(h_i\) of
weights \(w_i\), and \(r_i\in R_3\). Its projection to weight
\(j\) is \(\sum_i h_i (r_i)_{j-w_i}\in H\). Only finitely many
projections of \(a\) are nonzero, so \(a\in H\). This proves
injectivity. The last assertion follows from compactness of
\(B_3\) and closedness of the ideal \(HR_3\) in the complete
Noetherian local ring \(R_3\).
\end{proof}


\paragraph{Residual weights and classicality.}
Here are the deductions from the arithmetic inputs. Start with
the surjection \(\Phi:\mathcal D_n\to B_n\) of
Lemma~\ref{lem:lift-det-onto}. Let \(\mathfrak q\) contain
\(M_n+\mathfrak a_n\) and be prime. In \(B_n/\mathfrak q\),
every \(\xi_{v,i}\) on inertia factors through the image of
\(\overline\Psi\), so its \((|k'|-1)\)-st power is trivial.
The same holds for the inertial values of the fixed twist
after reduction modulo \(\mathfrak m_{O'}\). Thus the twisted
characters on inertia have their residual values. Indeed the
distinct roots of \(X^{|k'|-1}-1\) in \(k'\) remain distinct
in this local domain and exhaust the roots. These values fix the
closed point of the inertial weight ring, which is topologically
generated over \(O'\) by the universal inertial values. The
quotient of \(\mathcal D_n/J\) at this weight is finite over
\(k'\). Consequently \(B_n/\mathfrak q\), a domain quotient of it,
is a field. This gives \eqref{eq:lift-finite}.

For the second assertion a matrix point killing \(M_n\) kills
\(J\) after composition with \(\Phi\). The arithmetic characters
are in the specified order and the determinant is induced by
\(U\kappa_n\). Thus the strong classicality assertion applies to
this very representation. For instance, if the untwisted
inertial powers are \(e w_{n,i}\), the labeled weights at
\(\tau\) become \(a_\tau(\kappa_n)-e w_{n,i}\), strictly
increasing since \(e>0\). At this stage one exceptional place
remains.

\paragraph{Why the initial prime has dimension \(1+nd\).}
We give the specialization argument of Alp\"oge and Claude
\cite{alpoge}. A quotient of a ring finite over the weight ring
can lose dimension. We must keep one whole irreducible component
of the determinant quotient in passing to \(B_n\).

Choose a prime \(\mathfrak p\) minimal over \(J\) inside the
kernel of the initial point \(\phi\). Put
\[
 C_*=\mathcal D_n/\mathfrak p,\qquad
 K_*=\overline{\operatorname{Frac}(C_*)},\qquad
 q_*:\mathcal D_n\twoheadrightarrow C_* .
\]
The ordinary quotient theorem gives \(\dim C_*=1+nd\).
Denote its determinant by \(D_*\). Over \(K_*\) take the
semisimple representation \(r_*\) realizing \(D_*\), by the
field-valued determinant theorem
\cite[Theorem~2.12]{chenevier}. We detail
why it can be used here.

\emph{Irreducibility.}
At the initial point choose \(n^2\) group elements \(\sigma_i\) whose
matrices form a basis of the full matrix algebra. They exist by
absolute irreducibility and Burnside's theorem. Twisting preserves
this spanning property. Since the trace pairing of matrices is
perfect, the element
\[
              \det\big(\tr D_*(\sigma_i \sigma_j)\big)_{1\le i,j\le n^2}
                    \quad\text{of } C_*
\]
has nonzero image at \(\phi\), where \(\tr D_*\) denotes the
linear coefficient at the identity. Hence it is nonzero in
\(K_*\). The \(r_*(\sigma_i)\) span the matrix algebra there. In
particular a relation \(a\) in the group algebra vanishes on
\(r_*\) as soon as \(\tr D_*([g]a)=0\) for every \(g\).

\emph{Untwisting and descent.}
Set \(r^\circ=\kappa_n^{-1}r_*\). We recall explicitly which
local relations in the ordinary determinant problem enter this
step. At the auxiliary place the kernel relation above kills
inertia and the twist is unramified. At a tame level place away
from \(\ell\), the determinant relations kill all translates
under the trace of \([h]-1\) for \(h\) in the common inertial
kernel of the residual characters. For \(g\) in inertia here,
\(\overline\Psi(g)=1\). Take \(m\) prime to \(\ell\) killing
the finite inertial image of \(\kappa_n\). Then \(h=g^m\)
belongs to this kernel, so \(r^\circ(g)^m=1\).
Its characteristic polynomial is integral over the local
ring \(C_*\) in the precise sense that all its coefficients
belong to \(C_*\), and its reduction is \((X-1)^n\). Thus
\[
       \det\big(1+r^\circ(g)+\cdots+r^\circ(g)^{m-1}\big)
                       \equiv m^n\pmod{\mathfrak m_{C_*}} .
\]
Indeed the determinant on the left is the resultant of the
characteristic polynomial and \(1+X+\cdots+X^{m-1}\).
It is a unit, whence \(r^\circ(g)=1\). Away from the level,
the auxiliary place and \(\ell\), unramifiedness is imposed
from the outset.

To pass to the closed normal subgroup in the definition of
\(\Gamma\), write \(t_*(g)=\tr r^\circ(g)\). The criterion just
proved identifies the kernel with the intersection, over \(h\),
of \(t_*(hg)=t_*(h)\). These are closed conditions because
\(t_*\) is a continuous \(C_*\)-valued trace. Since
\(t_*(g^*)=t_*(g)\), this kernel is also stable under conjugation
by \(c\). Thus \(r^\circ\) descends to \(\Gamma_0\).
At \(v\mid\ell\), the ordinary determinant condition says that the
trace of every left translate of the ordered product in the group
algebra is zero. The trace criterion gives the matrix identity.
Removing the scalar factor \(\prod_i\kappa_n(s_i)\) gives
\eqref{eq:lift-ord} with the untwisted characters in the same order.

In particular the untwisted ordered characters are continuous
and take values in \(C_*^\times\). Indeed they are obtained
from the universal ordered characters by removing the fixed
unit-valued twist and identifying the marked local groups.
The trace \(t_*\) is continuous on \(\Gamma_0\) by the quotient
topology. Its residual values and the residual characters are
those of the original diagonal problem.

\emph{Recovering the marked matrices from the trace.}
We give a direct argument for the integral realization step of
\cite{alpoge}. It is the invariant entries which must take values
in \(C_*\). There is no need to choose all the entries of
\(r^\circ\) over \(C_*\).

Write \(R=C_*\), with maximal ideal \(\mathfrak m\), and \(K=K_*\)
for the duration of this argument. Let \(h_i\) be the images of the
elements \(\sigma_i\) in \(\Gamma_0\). The Gram determinant
\[
        b=\det\big(t_*(h_i h_j)\big)_{i,j}
\]
is still nonzero at the initial point, since untwisting rescales
each row and column by a unit. Over \(R[1/b]\) the span of the
\(r^\circ(h_i)\) contains every \(r^\circ(g)\). Indeed, solve
for its coordinates by pairing with all the \(r^\circ(h_j)\).
All right-hand sides belong to \(R\). Thus this span is an algebra
free of rank \(n^2\) as an \(R[1/b]\)-module. At the initial specialization it becomes
the full matrix algebra of the initial untwisted representation.
To see compatibility of multiplication, observe that the
structure constants are recovered by the same Gram system with
right-hand sides \(t_*(h_i h_j h_k)\).

The operation \(r^\circ(g)\mapsto r^\circ(g^*)\) induces a
linear anti-involution of this algebra. Indeed if a linear
combination of matrices vanishes, pair the proposed image with
\(r^\circ(h)\). Invariance of \(t_*\) under the star operation
and cyclicity of trace turn this into the original pairing
against \(r^\circ(h^*)\), which is zero. The same Gram
calculation shows that the involution specializes to the one
defined by \(J_n\) at the initial point. Since 2 is invertible,
the projector onto its fixed space has locally constant rank.
The base \(R[1/b]\) is a domain, so this rank is \(n(n+1)/2\)
also over \(K\). Over an algebraically closed field an
anti-involution of a full matrix algebra is adjunction for
a symmetric or alternating form. Indeed its composite with
transpose is inner, and squaring the involution shows that the
form is proportional to its transpose. The alternating case
has fixed dimension \(n(n-1)/2\), so the form is symmetric.
This argument matters in rank two.

Put \(Z_*=r^\circ(g_1)-r^\circ(g_1^*)\). This matrix is
skew-adjoint. Its characteristic polynomial belongs to \(R[X]\)
since, for lifts \(a,a'\in G_L\) of \(g_1,g_1^*\), we may use
the characteristic polynomial under \(D_*\) of
\(\kappa_n(a)^{-1}[a]-\kappa_n(a')^{-1}[a']\). Its reduction has the distinct diagonal
roots
\[
    \overline\Psi(g_1)^{w_{n,i}}-
           \overline\Psi(g_1)^{-w_{n,i}}\qquad(1\le i\le n).
\]
Hensel's lemma orders the roots in \(R\), and the differences are
units. A line with eigenvalue \(a\) pairs only with the line
with eigenvalue \(-a\). Choose generators of these lines over
\(K\), rescaling opposite lines and, in rank three, the middle
line so that the pairing matrix is \(J_n\). In this basis write
\(U_*\) for \(r^\circ\). Its coordinate projectors are polynomials
in \(Z_*\) over \(R\).

As in Lemma~\ref{lem:lift-det-onto}, every weight-zero product
is a product of closed walks after reflecting individual entries.
Their expressions as traces with the coordinate projectors have
values in \(R\). Reducing these expressions computes exactly the
same products for the residual diagonal representation. In
particular all diagonal entries have the prescribed residues,
and every balanced monomial containing an off-diagonal entry
belongs to \(\mathfrak m\).

\emph{Passage to the complete local problem.}
There is still an issue with invoking the universal property,
since \(K\) is a field of characteristic zero with no specified
local integral model for the matrices. Introduce an indeterminate
\(T\) and form the subalgebra
\[
  \mathscr B=R\big[T^{w_{n,i}-w_{n,j}}U_*(g)_{ij}
                     :g\in\Gamma_0,\ 1\le i,j\le n\big]
                 \subset K[T,T^{-1}].
\]
This is ordinary conjugation by the diagonal matrix of the
\(T^{w_{n,i}}\), so it preserves the pairing, the mark and
the ordered product relations. The grading by powers of \(T\)
is a direct sum, even if the numerical entries satisfy relations
of mixed weight. By the preceding paragraph \(\mathscr B_0=R\).

For the finiteness and continuity assertions, let \(H_*\)
be the \(R\)-span of the \(U_*(g)\) inside \(\operatorname{Mat}_n(K)\).
Trace coordinates against the \(n^2\) basis matrices embed
\(H_*\) in \(R^{n^2}\). Hence \(H_*\) is finitely generated
since \(R\) is Noetherian. A finite subset of the original
matrices generates this module, so \(\mathscr B\) is a
finitely generated \(R\)-algebra. With its \(\mathfrak m\)-adic
topology \(H_*\) is compact, since \(R\) is complete with
finite residue field. The continuous trace-coordinate
injection is a homeomorphism onto its image. As the coordinate
functions \(t_*(gh_i)\) are continuous, so is \(g\mapsto U_*(g)\)
into \(H_*\).

Let \(\mathfrak n\) be the ideal generated by \(\mathfrak m\)
and all off-diagonal generators of \(\mathscr B\).
Taking degree zero shows that \(\mathfrak n\cap R=\mathfrak m\)
by the balanced product calculation. Thus
\(\mathscr B/\mathfrak n=R/\mathfrak m=k'\).
In fact for \(a\ge1\),
\[
      \mathfrak n^a\cap R\ \subseteq\
            \mathfrak m^{\lceil a/3\rceil}.
\]
Indeed a degree-zero term with \(i\) factors from \(\mathfrak m\)
and at least \(a-i\) off-diagonal factors breaks up into those
\(i\) factors and blocks of at most three off-diagonal factors
of total weight zero. Each block contributes another factor
of \(\mathfrak m\). Here the possible nonzero weights are
among \(\pm1,\pm2\).

Use the \(\mathfrak n\)-adic completion of
\(\mathscr B_{\mathfrak n}\). The domain \(\mathscr B\) embeds
in it by the Krull intersection theorem. Its subring \(R\)
is closed by compactness. The new matrix entries are continuous
there, since each coordinate of the conjugated matrix is an
\(R\)-linear map from \(H_*\), and
\(\mathfrak m\subset\mathfrak n\). All reduction, polarization
and local conditions are now satisfied in a complete Noetherian
local \(O'\)-algebra with residue field \(k'\). We may therefore
apply the universal property of \(R_n\).

The image of \(B_n\) lies in \(R\) by closedness, since its
generators are the balanced products and local character values.
The image of \(A_n\) lies in \(\mathscr B\) since the extra entries
are adjoined algebraically. Evaluate \(T=1\) on this subalgebra
of the Laurent polynomial ring. We obtain maps
\[
       \xi_*:A_n\longrightarrow K_*,\qquad
       \beta:B_n\longrightarrow C_*,\qquad
       \xi_*|_{B_n}=\iota_*\beta ,
\]
where \(\iota_*:C_*\hookrightarrow K_*\) is the inclusion.
The continuous injection of the compact ring \(R\) into the
Hausdorff completion is a homeomorphism onto its image.
Thus \(\beta\) is continuous and induces the given residue map.
The representation at \(\xi_*\) is \(U_*\), hence conjugate to \(r^\circ\).
Retwisting recovers both \(D_*\) and its ordered characters over
\(K_*\). Equality descends to \(C_*\) by injectivity of
\(\iota_*\), applied to the coefficients of the polynomial laws.
The universal property now gives
\[
              \beta\Phi=q_* .
\]
In particular \(\beta\) is onto. With \(Z=\ker\beta\) and
\(\xi=\ker\xi_*\) we obtain
\[
       M_n\subseteq Z=\xi\cap B_n,\qquad
       B_n/Z\simeq C_*,\qquad \xi\in\mathcal I_n.
\]
The last assertion follows from absolute irreducibility. This
proves \eqref{eq:lift-seed} including the dimension claim.

\paragraph{The local rules.}
Let
\[
       Y_n=\{x\in X_n:\pi_n(x)=\mathfrak b_n,\
                      U\bmod x\text{ is not upper triangular}\}.
\]
At a closed point \(x\) of \(X_n\) in \(Y_n\), work in
\(C=\widehat{(A_n)_x}\) with its compatible unramified lift
of the residue field. The completion here is taken at \(x\),
which need not be the original diagonal residual point.
All the following conditions concern primes of \(C\), and supported
means containing the image of \(M_n\). Call a prime \(\mathfrak p\)
a \emph{separated curve} if
\[
 \ell\in\mathfrak p,\quad \dim C/\mathfrak p=1,\quad
 \mathfrak p\text{ is two-sided},\quad
 \xi_{v,i}|_{I_v\cap\ker\chi_\ell}\not\equiv
 \xi_{v,j}|_{I_v\cap\ker\chi_\ell}\pmod{\mathfrak p}
 \quad(i\ne j,\ v\mid\ell).
\]
These are curves in characteristic \(\ell\) in the varying
ordinary problem. At the fixed arithmetic point all the
restrictions in the last condition would be trivial.

In rank three a prime \(P\in\mathcal E_3\) will serve as an
intermediate prime if over \(C/P\) there is a continuous extension
of the middle character by the outer block. It must have the
given diagonal blocks, satisfy the ordered identities
\eqref{eq:lift-ord} and their analogues for \(s_i^*\) with the
reversed list of local characters, and remain nonsplit over an
algebraic closure of the fraction field. In particular a direct
sum on this locus is insufficient. We use the following two local
results of ordinary patching \cite{alpoge}.
\begin{enumerate}
\item If \(\mathfrak p\) is a supported separated curve in
\(\mathcal I_n\), every prime \(P\subset\mathfrak p\) is supported.
\item Let \(\mathfrak p_0,\ldots,\mathfrak p_m\) be separated
curves in \(\mathcal E_3\), each consecutive pair containing
a common intermediate prime. If some supported prime of
\(\mathcal I_3\) is contained in \(\mathfrak p_0\), every prime
of \(\mathcal I_3\) contained in \(\mathfrak p_m\) is supported.
This includes \(m=0\).
\end{enumerate}
The distinction between the two rules is essential. The first
one propagates from a point which itself has irreducible type.
In the second one the starting datum is a supported
\emph{generization} of a reducible point.

For the passage from patching to these rules, normalize the
one-dimensional complete local domain of a separated curve. One
obtains a power series DVR over a finite field. On this DVR the
ordered characters are distinct, and none is another times the
cyclotomic character, as one sees on \(I_v\cap\ker\chi_\ell\).
At \(u\) the possible cyclotomic intertwiner vanishes. Indeed
one can choose an element of the decomposition group for which
the residual cyclotomic value is different from one. The two
residual eigenvalue multisets before and after this twist are
disjoint, so the Sylvester operator comparing the matrices is
invertible. The remaining comparison of the curve with the
patched determinant problem, including the requisite density of
elements with separable characteristic polynomial and the
nonsemisimplicity test for the constrained Cayley--Hamilton
algebra at intermediate primes, is part of the cited patching
input. This comparison carries the two rules to the matrix
spaces just defined.

\paragraph{Location of the external results.}
For precise reference to \cite{alpoge}, we give the file names in
the version specified in the bibliography. The mathematical inputs
are the assertions stated above. In particular the two local rules
include the passage from ordinary determinants to matrices.
\begin{itemize}
\item The field and mark use \texttt{FrobeniusSplitPrimeDatum}
(the character hypotheses), \texttt{SeedCl}, \texttt{FrameEx}
and the argument in \texttt{GdEx}, in this order. For \(D=4\)
we compose the character and field constructions using the
hypotheses checked above, without applying the packaged theorem
that assumes the original coprimality. The construction takes the
auxiliary prime congruent to one modulo the integer chosen in
\texttt{SeedCl}. The extra size and cohomology conditions are in
\texttt{ContinuousCoboundaries2}. See \texttt{HostFrameEx}
for the simultaneous choice of places.
\item For existence with prescribed exclusions see \texttt{CRealAv}.
For the initial points in the two ranks see
\texttt{LinkedEndE} and \texttt{PrSeedPtOf}. The ordinary
quotient with both directions at arithmetic points is specified
in \texttt{PointTheoremBaseObject} and specialized in
\texttt{PrLinkedEnd}. The local comparison with the exception
over \(u\) is the assertion in \texttt{IrrArithPointsAutomorphicAway}.
The use of identical data in the two realizations is detailed in
\texttt{EndPtOf} and \texttt{TwoRuns}.
\item For the residual-weight fiber and the initial prime see
\texttt{FinLamOf} and \texttt{SeedOf}, respectively. The two
integral realization results proved directly above correspond to
\texttt{OfTrace} and \texttt{PointField}. The two local rules are
the assertions \texttt{P1'} and \texttt{P23'} of
\texttt{PropagationTheoremGL2}, applied to the image ideals as
in \texttt{AbsMain}.
\item For the dimension and connectedness inputs used below see
\texttt{ComponentsGoodRankTwo}, \texttt{PropagationTheoremGL3}
and \texttt{ExistsNicePrimeAboveOfLargeDim}. The global and
local component arguments occur in \texttt{GlobProp} and
\texttt{LocProp}.
\end{itemize}

\subsection{Propagation across the reducible locus}
\label{subsec:lift-propagation}

We state explicitly the deformation-theoretic facts about the
spaces above used in the component argument. Write \(b_n=1+nd\).
The dimension and connectedness results of \cite{alpoge} for the
auxiliary field construction give the following properties.

\begin{enumerate}
\item The subspace \(Y_n\) is connected and meets every irreducible
component of \(X_n\) meeting \(\mathcal I_n\). Every closed subset
of \(X_n\) meeting \(Y_n\) contains a closed point in \(Y_n\).
The closed points of \(X_n\) in \(Y_n\), excluding \(V(H)\) in
rank three, are dense in \(Y_n\).
\item In the local ring \(C\) described above, the minimal primes
map to generic points of the components through the chosen point
and every such component occurs. There is an ideal \(I^\sharp\)
of \(C\), zero in rank two and also zero off \(V(H)\) in rank
three, contained in every prime of \(\mathcal I_n\).
Each prime minimal over \(I^\sharp\) belongs to \(\mathcal I_n\)
or is an intermediate prime as above. Their dimensions are at least
\(b_n+1\), and they are joined by chains of such primes in which
successive members \(P,Q\) satisfy
\(\dim C/(P+Q)\ge b_n\).
\item If \(I\subset B_n\) satisfies \eqref{eq:lift-finite} in
place of \(M_n\), then every prime \(P\) of \(C\) containing
\(IC\) with \(\dim C/P\ge b_n\) is contained in a separated
curve. For the pair \((\xi,Z)\) in \eqref{eq:lift-seed}, some
closed point in \(Y_n\) has a local prime \(P\in\mathcal I_n\)
containing \(ZC\) with \(\dim C/P\ge b_n\).
\end{enumerate}
These dimension statements concern the auxiliary spaces
with varying weights and with the mark. They are not consequences
of connectedness of a fixed-weight deformation ring.

\begin{lemma}\label{lem:lift-even}
Suppose every prime of \(\mathcal I_2\) is supported for \(M_2\).
There is an ideal \(M'_3\subset B_3\) satisfying
\eqref{eq:lift-finite} and contained in \(\pi_3(P)\) for every
\(P\in\mathcal E_3\).
\end{lemma}
\begin{proof}
Work in \(A_3/H\) and put \(B'=B_3/(H\cap B_3)\), using the
natural inclusion of \(B_3\) in \(A_3\). Denote the middle entry
by \(\nu\), the outer block by \(V\), and the three local
characters at \(v\) by \(\xi_1,\xi_2,\xi_3\).
Choose \(s\in D_v\) with \(\overline\Psi(s)^2\ne1\). The
differences \(\nu(s)-\xi_i(s)\) for \(i=1,3\) and the determinant
\(\det(V(s)-\xi_2(s)I)\) are units. In fact they are images of
weight-zero quantities with nonzero residue. Taking \(s\) in the
first and last positions of the middle entry of
\eqref{eq:lift-ord} proves \(\nu|_{D_v}=\xi_2\).

For the outer block set \(B_s=V(s)\), \(z=\xi_2(s)\), and let
\(A_1=V(s_1)-\xi_1(s_1)I\), \(A_3'=V(s_3)-\xi_3(s_3)I\).
Apply \eqref{eq:lift-ord} with middle argument \(s^2\) and
subtract \(\tr(B_s)\) times the identity with middle argument \(s\).
Cayley--Hamilton gives
\[
  0=A_1\bigl(B_s^2-z^2I-\tr(B_s)(B_s-zI)\bigr)A_3'
     =-\det(B_s-zI) A_1 A_3'.
\]
It follows that \(V\) satisfies the rank-two ordered identities.
The polarization and marking restrict to the two outer coordinates.

In the complete local ring \(R_3/HR_3\) the outer block and its
characters consequently give a homomorphism from \(R_2\) by the
universal property. It sends the local characters and weight-zero
products into \(B'\), since the outer weights remain \(1,-1\).
Lemma~\ref{lem:lift-entry-contraction} gives closedness for the
passage to limits, and injectivity on the algebra of entries
allows us to restrict the homomorphism to compatible maps
\[
         A_2\longrightarrow A_3/H,\qquad
         \beta:B_2\longrightarrow B'
\]
on the entries, weight-zero products and outer local characters.
This avoids evaluating the universal property directly on the
possibly noncomplete ring \(A_3/H\). Let
\(M'_3\) be the inverse image of \(\beta(M_2)B'\) in \(B_3\).
At \(P\in\mathcal E_3\) the two-sided condition is precisely the
two-sided condition on \(V\). The inverse image on \(A_2\) thus
belongs to \(\mathcal I_2\), which proves the asserted inclusion.

Take any prime \(\mathfrak q\) of \(B_3\) containing
\(M'_3+\mathfrak a_3\). Its image in \(B'\) pulls back under
\(\beta\) to a prime containing \(M_2+\mathfrak a_2\), hence
to \(\mathfrak b_2\). Over the complete local domain
\(B_3/\mathfrak q\) the middle character is congruent to \(1\).
It is trivial on \(I_v\cap\ker\overline\Psi\), and therefore on
\(I_v\), since the quotient has order prime to \(\ell\) whereas
the principal units form a pro-\(\ell\) group. By the polarization
it is trivial on conjugate inertia also. Away from \(\ell\) it
was already unramified. Class field theory makes its image finite.
The principal units of a domain of characteristic \(\ell\) have
no nontrivial \(\ell\)-power torsion, so \(\nu=1\). All weight-zero
products now reduce to zero or to products from the outer block,
and all local characters reduce to the outer characters or to \(1\).
These generators therefore have values in the residue field of
\(O'\). By completeness and topological generation the whole
quotient is that residue field, proving \eqref{eq:lift-finite}.
\end{proof}

\begin{proposition}\label{prop:lift-support}
For each of the auxiliary choices just described every point of
\(\mathcal I_n\) is supported for \(M_n\), in both ranks.
\end{proposition}
\begin{proof}
We prove the assertion first in rank two. For rank three use
Lemma~\ref{lem:lift-even} after completing the rank-two argument.
In a local ring \(C\), suppose a supported prime \(P\in\mathcal I_n\)
has \(\dim C/P\ge b_n\). It lies in a separated curve by the
dimension result with \(I=M_n\). If this curve belongs to
\(\mathcal I_n\), the first local rule supports every prime
contained in it. If it belongs to \(\mathcal E_3\), use the
second rule with \(m=0\) and starting prime \(P\).
In either case a minimal prime contained in \(P\) is supported
and lies in \(\mathcal I_n\). It is minimal over \(I^\sharp\).

We propagate from this minimal prime along the chains over
\(I^\sharp\). For two adjacent members \(P_1,P_2\) of type
\(\mathcal I_n\), with \(P_1\) supported, take a prime of
dimension at least \(b_n\) containing \(P_1+P_2\), then a separated
curve containing this prime. The same two rules support \(P_2\).
This completes the local argument in rank two.

In rank three consider a portion of the chain between two successive
members of type \(\mathcal I_3\) with intermediate primes between
them. On each adjacent intersection choose a prime of dimension
at least \(b_3\). Its contraction contains \(M'_3\), since the
intersection lies on an intermediate component. Applying the
dimension result with \(I=M'_3\) gives a separated curve there.
It belongs to \(\mathcal E_3\) since it contains \(H\).
Consecutive curves contain the intervening intermediate prime.
The second rule now propagates support from the first member of
type \(\mathcal I_3\) to the last. Thus in either rank every local
minimal prime of type \(\mathcal I_n\) is supported.

Call a component of \(X_n\) relevant if it meets \(\mathcal I_n\).
Its generic point then belongs to \(\mathcal I_n\).
By \eqref{eq:lift-seed} and the last geometric input there is a
local prime from which the argument starts. Hence there is at
least one supported relevant component, since support is closed.
If two relevant components meet at a closed point in \(Y_n\)
and one is supported, lift their generic points to minimal primes
of the local ring there. They belong to \(\mathcal I_n\) and
are minimal over \(I^\sharp\), so the first has dimension at least
\(b_n+1\). The local argument supports the other as well.

Finally take the two finite unions of relevant components, supported
and unsupported. Together they contain \(Y_n\), since they contain
its dense set of closed points off the exceptional locus by the
assertion \(I^\sharp=0\) there. Their intersection cannot meet
\(Y_n\), since otherwise it would contain a closed point there,
contrary to the preceding paragraph. Connectedness of \(Y_n\)
and the fact that every relevant component meets it now exclude
the unsupported union. This proves the assertion first for \(n=2\)
and then for \(n=3\).
\end{proof}

The proof uses two different ideals in rank three.
Lemma~\ref{lem:lift-even} bounds the locus of direct sums and
makes it possible to choose separated curves along it. The
second local rule then propagates the support of \(M_3\).
No equality of \(M_3\) and \(M'_3\) on that locus was used.
Indeed \(M_3\cap M'_3\) lies in the contraction of every
two-sided prime by the two support assertions. It also satisfies
\eqref{eq:lift-finite}, since every prime containing this
intersection contains one of the two ideals. We next explain how
these conclusions give finiteness at fixed weight.


\subsection{Returning from varying weights to the integral trace algebra}
\label{sec:lift-fixed-finite}

We can now deduce the first assertion of
Section~\ref{sec:arithmetic-interfaces}. In particular the
passage to a fixed weight does not require a density argument
about characteristic-zero points. We use the support theorem on
the auxiliary field in characteristic \(\ell\), then finite index to descend the
traces to \(E\). The mark recovers the balanced products, and
the grading lets us control the nilpotents.
In this subsection \(A_3,B_3\) denote the rings over \(O'\) from
Section~\ref{subsec:lift-space}. The fixed-weight ring
\(\mathcal R\) and its graded subring \(C\) are over \(O\).

\begin{lemma}\label{lem:fixed-special}
Let \(\mathfrak q\) be any prime of \(\mathcal R\) containing
\(\ell\). On \(G_L\) the matrices modulo \(\mathfrak q\) are
simultaneously upper triangular or simultaneously lower triangular,
in the marked coordinates. Their diagonal equals the residual
diagonal. On \(G_E\) every trace modulo \(\mathfrak q\) is equal to
its residual value.
\end{lemma}

\begin{proof}
Write \(D_0=\mathcal R/\mathfrak q\) and \(k'\) for the residue
field of \(O'\). To apply the varying-weight theorem one may
embed \(D_0\) in a complete local domain \(D'\) with residue
field \(k'\). Indeed \(D_0\otimes_k k'\) is finite free over
\(D_0\), and local since its reduction modulo the extended maximal
ideal is \(k'\). Quotient it by a prime lying over zero. The
resulting ring is complete and is an \(O'\)-algebra via \(k'\).
We shall check simultaneous triangularity there.

\emph{Restriction gives a point of the matrix problem.}
The ordinary equations are inherited by every prime quotient.
Choose \(s\) on inertia over \(\ell\) with
\(\overline\chi_\ell(s)\) a generator of \(k^\times\), at the
original place of \(E\). All differences of the three
\(\bar\psi_i(s)\) are units. Thus the projectors
\[
        \prod_{j\ne i}
        \frac{R(s)-\bar\psi_j(s)I}{\bar\psi_i(s)-\bar\psi_j(s)}
\]
split off free lines over \(D'\), since they split off the three
coordinate lines after reduction to \(k'\). As in
Lemma~\ref{lem:lift-local}, use the ordered product on inertia with
\(s\) in the last two or the first two positions. The first line
and the quotient by the first two lines carry the prescribed
characters. The corresponding submodules are stable under the
local decomposition group, by the characterization of the line
and quotient by inertia. The middle character on inertia follows
from the determinant. Each of the specified places above
\(\ell\) comes with an extension conjugate to the original one
under \(G_E\). We transport the same flag by these conjugacies.
The transporting matrices reduce to diagonal matrices, so the
local characters reduce on the full decomposition group to the
ordered residual characters. At the other member of each split
pair we also have a flag, by reversed duality, which inverts the
characters and reverses their order simultaneously.

Now restrict to \(G_L\). The construction of the flag took place
\emph{before} restriction, so no distinctness on the smaller
inertia subgroups is required here. Away from \(\ell\) the
defining equations kill the relevant inertia in \(G_L\), as in
Lemma~\ref{lem:lift-linked}. The mark belongs to \(G_L\) and the
polarization is preserved. Consequently we have a map \(A_3\to D'\)
from the matrix problem. The characters on the specified inertia
kernels are exactly one, so the kernel \(P\) contracts on \(B_3\)
to a prime containing \(\mathfrak a_3\).

\emph{Exclusion of two-sided primes.}
If \(P\) were two-sided, its contraction would contain \(M_3\)
by Proposition~\ref{prop:lift-support} or \(M'_3\) by
Lemma~\ref{lem:lift-even}. In either case
\eqref{eq:lift-finite} makes the contraction the maximal ideal
\(\mathfrak b_3\). Choose nonzero matrix entries in \(D'\) of
weights \(a>0\) and \(-b<0\), say \(u,v\), possibly on different
group elements. Their product \(u^bv^a\) comes from a weight-zero
monomial in \(B_3\) of residual value zero. It must therefore
vanish, contradicting the domain property. This proves simultaneous
triangularity in the given coordinates.

The diagonal entries are now characters. Divide each by its
residual character. The quotients take values in \(1+\mathfrak m_{D'}\)
and are unramified away from \(\ell\). At every place over \(\ell\)
the characteristic polynomial of each inertia element splits with
all its roots in \(k\), by the transported flag. Each diagonal
entry belongs to \(k\) there, hence equals its own residue. The
quotients are therefore everywhere unramified. They factor through
the finite class group of \(L\). A principal unit of finite order
in a local domain of characteristic \(\ell\) is one: its
prime-to-\(\ell\) part is one by simple-root lifting, and
\(u^{\ell^a}=1\) implies \((u-1)^{\ell^a}=0\). This proves the
diagonal assertion, which descends along the injection \(D_0\to D'\).

\emph{Descent of traces.}
For \(g\in G_E\), choose \(m=[L:E]\), so \(g^m\in G_L\).
In an algebraic closure of the fraction field of \(D_0\) every
eigenvalue of \(R(g)\) has \(m\)-th power in \(k\). The trace
is therefore algebraic over \(k\). Any such element \(a\) of
\(D_0\) satisfies \(a^{\ell^r}=a\) for some \(r\), as does its
residue in \(k\). Their difference is in the maximal ideal, where
the only solution of this equation is zero. This argument permits
\(\ell\mid m\).
\end{proof}

\begin{proposition}\label{prop:fixed-finite}
The degree-zero ring \(C_0\) of Section~\ref{sec:pointwise} is a
finite \(O\)-module. In particular the \(O\)-algebra generated by
the weight-zero products of matrix entries in \(\mathcal R\)
is finite over \(O\).
\end{proposition}
\begin{proof}
We first work modulo one \(\mathfrak q\) as in
Lemma~\ref{lem:fixed-special}. The marking operator
\(Z=R(g_1)-R(cg_1^{-1}c^{-1})=\operatorname{diag}(z,0,-z)\) satisfies
\(2z^2=\tr(Z^2)\). The right side is a linear combination of
traces on \(G_E\), so \(z^2\in k^\times\). Thus \(z\) lies in
\(k^\times\) by the last argument of the lemma. All three coordinate
projectors \(E_{ii}\) are polynomials in \(Z\) over \(k\). For
example \(E_{11}=(Z^2+zZ)/(2z^2)\).

For \(i_{r+1}=i_1\), the closed product
\[
 \prod_{\nu=1}^r R(h_\nu)_{i_\nu i_{\nu+1}}
     =\tr\big(E_{i_1i_1}R(h_1')\cdots E_{i_ri_r}R(h_r')\big)
\]
uses \(h_\nu'=h_\nu\) for \(h_\nu\in G_E\) and
\(h_\nu'=h_\nu c\) otherwise, since \(R(c)=1\).
On expanding the projectors the trace belongs to \(k\) by the
lemma. We claim that this accounts for every monomial of weight
zero. A multiset of weights summing to zero partitions into blocks
of types
\[
       (0),\quad (1,-1),\quad(2,-2),\quad
       (1,1,-2),\quad(-1,-1,2).
\]
First remove zeros and all opposite pairs. If any weights remain,
one sign occurs only at absolute value one and the other only at
absolute value two. The adjacent positions of a given sign can be
interchanged separately in each factor since
\[
          R(g)_{ij}=R(cg^{-1}c)_{4-j,4-i}
                     \qquad(g\in G_E).
\]
Thus each two-term block is a return along an edge, and the third
type of nonconstant block can be written \(12,23,31\), with
\(32,21,13\) for the reverse sign. These are closed products.
In particular all weight-zero monomials have their residual values
in every prime quotient of the special fibre.

\emph{Recovery of the integral ring.}
By Lemma~\ref{lem:pw-graded}, \(C_0\) is the image of the complete
degree-zero coefficient ring of the presentation. It is topologically
generated over \(O\) by finitely many balanced products
\(b_1,\ldots,b_N\) of the chosen variables, all with zero residue.
These variables are matrix entries with base values subtracted.
Expansion therefore gives
\[
         b_i\in\bigcap_{\mathfrak q\supset(\ell)}\mathfrak q
                         =\sqrt{\ell\mathcal R}.
\]
Here the intersection runs over primes of \(\mathcal R\), which
need not be homogeneous. Take \(n_i\) with \(b_i^{n_i}=\ell r_i\)
in \(\mathcal R\). Projecting to weight zero gives
\(b_i^{n_i}\in\ell C_0\). To see this projection directly, on
each finite truncation project using the roots of unity of sufficiently
large prime-to-\(\ell\) order after unramified scalar extension, as
in the graded presentation. This sends a series to the sum of
its terms of weight zero, is independent of the lift of the series,
and commutes with multiplication by \(\ell\). Passing to the limit
gives the required identity in \(C_0\).

Since \(\ell C_0\) is compact and closed, the quotient is Hausdorff.
The finite span over \(k\) of the surviving monomials is dense and
closed. Thus \(C_0/\ell C_0\) is spanned by the images of the
monomials \(\prod b_i^{d_i}\), \(0\le d_i<n_i\). Their \(O\)-span
is compact and hence closed in \(C_0\). Successive approximation
modulo \(\ell^j C_0\) shows that it is dense, proving the assertion.
Each balanced product of arbitrary entries is in \(C_0\) by the
same weight projection. Its generated subalgebra is an \(O\)-submodule
of a finite module over a Noetherian ring.
\end{proof}

The proof used the varying-weight support statement even on
components with a separate middle character. Omitting \(M'_3\)
would leave exactly those two-sided primes untreated. Conversely
no tangent-space rigidity or length estimate from
Section~\ref{sec:pointwise} enters the proof of
Proposition~\ref{prop:fixed-finite}.

\subsubsection{Which ideal do the traces measure?}

We give an integral refinement of the closed-product calculation.
Write \(\mathfrak m_0\) for the maximal ideal of \(C_0\) and
let \(x_0\) denote the diagonal augmentation of \(\mathcal R\).
Set
\[
  \mathfrak j=\ker(x_0|_{C_0}:C_0\longrightarrow O),\qquad
  \Delta_g=\tr R(g)-t(g)\in C_0\quad(g\in G_E).
\]
In particular \(t(g)=x_0(\tr R(g))\) in \(O\).

\begin{corollary}\label{cor:trace-generators}
The ideal \(\mathfrak j\) is generated by the \(\Delta_g\).
More precisely, let
\[
       b=\dim_k\mathfrak j/\mathfrak m_0\mathfrak j.
\]
One can generate \(\mathfrak j\) by \(b\) trace differences at
places over distinct split rational primes outside any given
finite set. No smaller number of elements of \(C_0\) generates
this ideal. In particular,
\[
                 b\le \dim_k(C_0/\ell C_0)-1 .
\]
\end{corollary}

\begin{proof}
Let \(J_{\rm tr}\) be the ideal generated by all trace differences.
It is contained in \(\mathfrak j\), so we must prove the reverse
inclusion. This time work in \(C_0\) itself. Write \(g_1^*=cg_1^{-1}c^{-1}\).
Subtracting the value at the diagonal augmentation from
\(2z^2=\tr(Z^2)\) gives
\[
  2\bigl(z^2-x_0(z)^2\bigr)
     =\Delta_{g_1^2}-2\Delta_{g_1g_1^*}+\Delta_{(g_1^*)^2}.
\]
The factor \(z+x_0(z)\) is a unit by the marking condition and
\(\ell\ne2\). Hence \(z\equiv x_0(z)\pmod{J_{\rm tr}}\), and the
same holds for its inverse.

The closed-product identity in the proof of
Proposition~\ref{prop:fixed-finite} expresses a balanced monomial
as a polynomial in traces and \(z^{\pm1}\) with coefficients in
\(O\). Indeed one first expands the projectors in the full matrix
ring and then takes each trace. All resulting terms lie in \(C_0\),
so the congruence can be taken in \(C_0\) without extending
\(J_{\rm tr}\) to \(\mathcal R\) and contracting it back. The
monomial therefore equals its augmentation modulo \(J_{\rm tr}\).
Since \(C_0\) is finite over \(O\), every ideal in it is closed.
Passing to limits proves \(\mathfrak j=J_{\rm tr}\).

Select \(b\) of the differences giving a basis modulo
\(\mathfrak m_0\mathfrak j\). The function
\(g\mapsto\Delta_g\bmod\mathfrak m_0\mathfrak j\) is locally
constant. In fact the embedding \(C_0\to\mathcal R\)
is a homeomorphism onto its image by compactness, and the target
of the reduction is finite and discrete. Choose an open normal
subgroup of \(G_E\) on whose cosets this function is constant,
and take its normal core in \(G_\Q\).
For each selected element Chebotarev supplies infinitely many
rational primes with the prescribed geometric Frobenius conjugacy
class in this finite rational quotient. They split in \(E\)
because the representative belongs to \(G_E\). Choosing a place
above each prime realizes the representative itself, and we can
avoid the prescribed set and all primes previously chosen.
Nakayama's lemma gives both generation and minimality.
Finally \(C_0=O\oplus\mathfrak j\) as an \(O\)-module, and
\(\ell\mathfrak j\subset\mathfrak m_0\mathfrak j\), proving the
numerical bound.
\end{proof}

For a point \(x\) giving a member \(\rho\) of \(\mathcal X\),
let \(\mathcal O_x\) be a coefficient DVR as in
Lemma~\ref{lem:lift-local}. The minimum depth over the full
Galois group in Proposition~\ref{prop:trace-ideal} is precisely
the normalized valuation of \(x(\mathfrak j)\mathcal O_x\).
Thus a set of generators as in the corollary realizes all these
depths even if several different orbits give the same minimum.
The minimality assertion concerns the ideal in \(C_0\). Fewer
tests may suffice after evaluation, especially when one seeks
only the prime support.\par


\subsection{Two auxiliary choices and the local comparison}

For the Type~I point put \(r=\rho_x\chi_\ell^{-1}\).
By Lemma~\ref{lem:lift-linked} its restriction to \(G_L\) comes
from the rank-three problem with the twist \(\kappa_3\).
The local characters after twisting are unramified twists of
the powers with exponents \(e-1,-1,-e-1\). The corresponding
algebraic weights are
\[
                         1-e,\quad 1,\quad 1+e.
\]
They are strictly increasing. More generally in either rank the
weights at an embedding \(\tau\) have the form
\(a_\tau(\kappa_n)-e w_{n,i}\). This checks the order required
by classicality. A common scalar twist does not change any of the
ratios used for the unlinked flag.

\begin{lemma}\label{lem:lift-twice}
There is a regular algebraic conjugate self-dual cuspidal
representation \(\Pi_L\) of \(\GL_3(\mathbb A_L)\) attached to
\(r|_{G_L}\). At every finite \(w\) its normalized cuspidal
support consists of characters \(\xi\) satisfying
\[
                         Q_w^{-1/2}<|\xi(\varpi_w)|<Q_w^{1/2}.
\]
\end{lemma}
\begin{proof}
For \(i=1,2\) choose a pair of auxiliary places
\((u_{2,i},u_{3,i})\) as in the arithmetic-point theorem, avoiding
in the second pair the rational primes below the first pair.
Apply Proposition~\ref{prop:lift-support} separately to the two
pairs. The ideals can vary, but the field, the mark, the places
over \(\ell\), the order of the local characters and the twists
are fixed. In particular the same point of
Lemma~\ref{lem:lift-linked} is supported for both rank-three
ideals. Its local weights above are strictly increasing, so both
applications of classicality give regular algebraic conjugate
self-dual cuspidal representations attached to \(r|_{G_L}\).
Their Satake multisets agree at almost all places. Strong
multiplicity one identifies them with a single \(\Pi_L\).

For each \(i\) the local comparison in the arithmetic-point
theorem gives a real number \(t_i\) valid at every finite \(w\)
away from \(u_{3,i}\). This includes \(w\mid\ell\), since
the original flag has the required noncoincidence even after
taking powers. Thus, for every \(w\), the support of
\(\Pi_{L,w}\) consists of characters, and for at least one \(i\)
all of them satisfy
\[
   t_i-\tfrac12 < \log_{Q_w}|\xi(\varpi_w)| < t_i+\tfrac12 .
\]

Here we can choose the common center explicitly. Conjugate
self-duality implies that the central character is unitary,
since its modulus is a power of the idelic norm and conjugation
fixes that norm. Cuspidality then gives a unitary representation.
At a finite place contragredience is complex conjugation, so
uniqueness of cuspidal support makes the multiset of real numbers
\(\log_{Q_w}|\xi(\varpi_w)|\) stable under negation. It lies
in an open interval of length one. For each member \(a\), both
\(a\) and \(-a\) lie in this interval, giving \(2|a|<1\).
This proves the assertion, even if the two original centers
differ.
\end{proof}

We specify the local and global results used in descending this
system. We use cyclic base change for general linear groups
\cite[Ch.~III, Thms.~4.2(d) and 5.1]{ac89lift}.
For a cyclic extension of prime degree, a
Galois-invariant cuspidal representation upstairs has a cuspidal
descent, and any two such descents differ by a character of the
cyclic quotient. At complex places the infinitesimal characters
are pulled back. At almost all finite places base change raises
the Satake parameters to the power given by the residue degree.
The algebraic normalization commutes with this operation since
\(Q_w=Q_v^b\) in residue degree \(b\).

For clarity we record the two Galois inputs in the normalization
of this proof.
\begin{enumerate}
\item Let \(K\) be CM, and let \(\pi\) be regular algebraic and
cuspidal on \(\GL_3(\mathbb A_K)\), with
\(\pi^c\simeq\pi^\vee\otimes(\theta\circ N_{K/K^+})\) for a
finite-order Hecke character \(\theta\) of \(K^+\) trivial at
the real places. In \cite[Thm.~2.1.1]{sp-blggt} use the polarizing
character \(\theta\eta_{K/K^+}\), where \(\eta_{K/K^+}\) is the
quadratic character of the CM extension. The latter is trivial
on norms and equals \(-1\) at \(-1\) at each real place. Thus
the pullback is unchanged and the sign is \((-1)^3\).
The theorem supplies a continuous semisimple representation
attached to \(\pi\), with geometric eigenvalues
\(Q_v\operatorname{Sat}(\pi_v)\) at almost all \(v\).
\item For a conjugate self-dual \(\pi\) as above, take
\(\theta=1\). At each finite \(v\) we use
\[
 \iota\,\mathrm{WD}_v(r_{\pi,\ell})^{\mathrm{F\text{-}ss}}
    \simeq\operatorname{rec}_v(\pi_v\otimes|\det|_v^{-1}).
\]
For \(v\nmid\ell\) this is \cite[Thm.~2.1.1(2)]{sp-blggt}.
At \(v\mid\ell\) the representation is de Rham with the labeled
weights of \cite[Thm.~2.1.1(3)]{sp-blggt}, and the displayed
comparison follows from \cite[Thm.~A]{sp-lp}. Odd rank gives
Shin-regularity. In particular the comparison does not require
an Iwahori-fixed vector at \(v\). With cyclotomic weight \(-1\),
the labeled weights are \(1-z_i\) for the infinitesimal
parameters \(z_i\) at the corresponding embedding. Indeed,
in the weight convention of \cite[\S2.1]{sp-blggt}, the
infinitesimal character is that of the dual of the algebraic
representation of highest weight \(a\). Its multiset is
\(\{-a_i-(2-i):1\le i\le3\}\), while the labeled weights
are \(\{a_i+3-i:1\le i\le3\}\).
\end{enumerate}
The use of any specified continuous
semisimple representation attached to \(\pi\) follows by
Chebotarev and Brauer--Nesbitt from the comparison at almost
all places in the first assertion.

\begin{lemma}\label{lem:lift-window}
At every finite place of \(L\), the local Langlands parameter of
\(\Pi_L\) is a sum of characters with zero monodromy.
\end{lemma}
\begin{proof}
For \(\GL_n\) the semisimple Weil representation is read from
the normalized supercuspidal support by local Langlands. In our
case all the constituents have rank one. Nonzero monodromy would
link two of these characters by a norm twist, which would make
the quotient of their absolute values at a uniformizer equal to
\(Q_w\) in some order. Lemma~\ref{lem:lift-twice} precludes this.
The same argument applies after a common twist.
\end{proof}

\subsection{Descent with a specified Galois representation}

\begin{proposition}\label{prop:lift-descent}
There is a regular algebraic conjugate self-dual cuspidal
representation \(\Pi\) of \(\GL_3(\mathbb A_E)\) attached to
\(r\), whose base change to \(L\) is \(\Pi_L\).
\end{proposition}
\begin{proof}
Use a tower from \(E\) to \(L\) with cyclic steps of prime degree.
All intermediate fields are CM since they are subfields of an
abelian CM field and contain \(E\). At all stages the restricted
Galois representation is absolutely irreducible by
Lemma~\ref{lem:lift-strong}. We have the pairing
\begin{equation}\label{eq:lift-pol}
        {}^t r(cgc^{-1}) J r(g)=\chi_\ell(g)^{-2}J
                                  \qquad(g\in G_E)
\end{equation}
by \eqref{eq:lift-pairing}, and it restricts at every stage.

Consider a step \(K'/K\) with \(\Pi'\) already constructed over
\(K'\). The conjugates of \(\Pi'\) under \(\Gal(K'/K)\) are
attached to isomorphic representations since \(r|_{G_{K'}}\)
extends to \(G_K\). Strong multiplicity one therefore gives
invariance. Take a cuspidal descent \(\pi_0\) to \(K\).
Regular algebraicity follows at the complex places. The two
representations \(\pi_0^c,\pi_0^\vee\) have the same cuspidal
base change. Thus
\[
                  \pi_0^c\simeq\pi_0^\vee\otimes\delta
\]
for a character \(\delta\) of \(\Gal(K'/K)\), viewed by class
field theory as a Hecke character of \(K\). Since
\(K'=K(K')^+\) and \(K\cap(K')^+=K^+\), restriction identifies
this cyclic quotient with \(\Gal((K')^+/K^+)\). The character
therefore corresponds to a Hecke character \(\theta\) of \(K^+\)
with \(\delta=\theta\circ N_{K/K^+}\) by functoriality of
reciprocity. The real places split completely in \((K')^+\), so
the real components of \(\theta\) are trivial. Hence
\((\pi_0,\theta\eta_{K/K^+})\) satisfies the first Galois input
before we know which descent gives the prescribed representation.

Let \(r_0'\) be the representation attached to \(\pi_0\). Its
restriction to \(G_{K'}\) is semisimple, by restriction to a
normal subgroup of finite index, and is attached to \(\Pi'\)
by the unramified base change identity. Hence it is isomorphic
to \(r|_{G_{K'}}\). Identify the two restrictions. For \(g\in G_K\)
the matrix \(r(g)r_0'(g)^{-1}\) commutes with the common image of
\(G_{K'}\), so is scalar. The scalars give a character of
\(\Gal(K'/K)\). Twisting \(\pi_0\) by the corresponding finite
Hecke character, with the geometric reciprocity convention, now
gives a descent \(\pi\) attached to \(r|_{G_K}\).

Finally \eqref{eq:lift-pol} identifies \(r^c\) with
\(r^\vee\chi_\ell^{-2}\) on \(G_K\). At an unramified place of
norm \(Q\), if the geometric eigenvalues of \(r\) are \(Q\alpha_i\),
those of \(r^c\) are \(Q\alpha_i^{-1}\). Thus
\(\pi^c\simeq\pi^\vee\) by strong multiplicity one. This completes
the descent step and the induction.
\end{proof}

\begin{proposition}\label{prop:lift-compare}
The representation \(\Pi\) is unramified at every finite place
and has infinitesimal character \((e,0,-e)\). At each specified
finite \(v\nmid\ell\) of \(E\), its Satake multiset is the multiset
of eigenvalues of \(\rho_x(\operatorname{Frob}^{\rm geom}_v)\)
under \(\iota\). In particular \(\rho_x\) satisfies the first
admissibility predicate.
\end{proposition}
\begin{proof}
We can now compare the two ends of the tower directly.
The descent just proved gives the same representation \(r\)
over \(E\) and its restriction over \(L\). Both automorphic
representations are regular algebraic, conjugate self-dual and
cuspidal. Thus the second Galois input applies at \emph{both}
ends, including at the places over \(\ell\). We need no assertion
about strong local base change at a ramified place in the tower.

Fix \(w\mid v\) in \(L/E\) and put \(b=f(w/v)\).
At \(v\nmid\ell\) the representation \(r\) is unramified. At
\(v\mid\ell\) it is de Rham and hence potentially semistable.
Its original flag over \(E_v\) has graded characters which are
unramified twists of
\(\chi_\ell^{e-1},\chi_\ell^{-1},\chi_\ell^{-e-1}\).
These are crystalline. Exactness of the potentially semistable
functor therefore identifies the semisimplified Weil representation
with a sum of unramified characters. Inertia acts through a finite
group on the Weil representation, so this also gives trivial
inertia before semisimplification. One must still check monodromy.
The Weil--Deligne parameter of \(r|_{G_{L_w}}\) has zero monodromy
by Lemma~\ref{lem:lift-window} and local comparison upstairs.
Restriction to a finite extension cannot turn a nonzero monodromy
operator into zero. Hence the downstairs monodromy is zero as well.
The local correspondence over \(E\) now gives character support
and sphericity at every finite place, as the normalizing twist
is unramified.

The Frobenius eigenvalues upstairs are the \(b\)-th powers of
those downstairs. The same is true after removing the algebraic
normalization, since \(Q_w=Q_v^b\). Taking positive \(b\)-th
roots in the absolute value bounds of Lemma~\ref{lem:lift-twice}
therefore gives the strict inequalities with center zero over
\(E\). Strong multiplicity one gives this comparison for every
attached regular algebraic cuspidal representation. The original
inertial exponents, with successive gaps \(e>1\), give the
strengthened flag condition.
At \(\ell\) the original flag gives labeled Hodge--Tate
weights \(1-e,1,1+e\) at every embedding. Subtracting these from
\(1\) gives the indicated infinitesimal character.
Finally at \(v\nmid\ell\) the factor \(Q_v\) from
\(\chi_\ell^{-1}\) cancels the factor \(Q_v\) in the algebraic
Satake normalization. This proves the assertion at the specified
place. The remaining level and irreducibility assertions follow
from Lemma~\ref{lem:lift-local} and the Type~I hypothesis.
\end{proof}



\section{Spectral coverage at a prescribed prime}\label{sec:spectral}

Let \(E=E_d\) with \(d=|\disc E|\in\{3,4,7\}\). We also write
\(F_d=E_d\) in the description of the computations. Write \(c\) for
the nontrivial automorphism of \(E/\Q\) and \(\eta_E\) for its
quadratic character. Fix an even \(e\ge2\), a prime \(\ell>2e+1\)
with \(\ell\nmid d\), and \(\iota\) as in Section~\ref{sec:pointwise}.
The coefficient place for every comparison in this section is the
one induced by \(\iota^{-1}\). A congruence of algebraic numbers is
understood in the residue field at that place. In comparisons
with Galois eigenvalues we transport classical complex eigenvalues
via \(\iota^{-1}\).

For a rational prime \(q\nmid d\ell\), choose \(w\mid q\) in \(E\),
and write \(Q_w=q^{f_w}\). Our Frobenius \(\sigma_w\) is geometric.
In the inert case we may take the square of a rational geometric
Frobenius. Since \(\chi_\ell(\sigma_w)=Q_w^{-1}\), the congruence
which will be tested is
\begin{equation}\label{eq:sp-target}
 Q_w^e\tr\rho(\sigma_w)\equiv 1+Q_w^e+Q_w^{2e}.
\end{equation}
For a given \(w\), if \(S_\ell(e)\ne0\), some admissible \(\rho\)
satisfies \eqref{eq:sp-target}. Indeed, an exact equality of traces
suffices. Otherwise Theorem~\ref{thm:pointwise} applies, and if all
the differences were units the right side of \eqref{eq:pw-bound}
would be zero. All the traces are integral at \(\ell\) by compactness
of the image. When we require a simultaneous match we instead use
Lemma~\ref{lem:common}.

There are two distinct issues in passing to matrices. A comparison
at almost all places identifies a semisimple Galois representation.
A local theorem for that representation is needed to compute a
trace at a place prescribed in advance, including a place over \(2\)
when \(d\) is odd. In rank three we must in addition exhibit an
automorphic representation on the definite group with the
\emph{particular compact level} of the matrices. We treat these
issues before passing to determinants.

\subsection{The classical conductor and split tests}\label{sec:classical}

Suppose the second predicate of Section~\ref{sec:pointwise} holds.
Thus
\[
 \rho={\bf1}\oplus W|_{G_E},\qquad V_f=W\chi_\ell^{-e}.
\]
The normalized primitive cusp form \(f\) attached to \(V_f\) has
weight \(2e+1\). Write \(\eta_f\) for its nebentypus. Our convention
for the two-dimensional representation of a primitive form of
weight \(k\) gives the polynomial
\[
   X^2-a_q(f)X+\eta_f(q)q^{k-1}
\]
at an unramified geometric Frobenius. This is the dual of the
convention using this polynomial at arithmetic Frobenius. By
Chebotarev and Brauer--Nesbitt the comparison outside a finite set
identifies \(V_f\) with the representation of this same \(f\).
Here \(W\) is irreducible. Even a comparison with a
semisimplification suffices, since a representation with
irreducible semisimplification is itself irreducible.

We use the local--global comparison for primitive forms
\cite[Th\'eor\`eme A]{carayol}, \cite{saito}. Write \(\pi_f^u\)
for the unitary normalization. At each rational prime \(v\) the
Frobenius-semisimplified Weil--Deligne parameter, including
monodromy, is
\[
  \iota\,\mathrm{WD}(V_f|_{G_{\Q_v}})^{\mathrm{F\text{-}ss}}
   \simeq\operatorname{rec}_v
     \big(\pi^u_{f,v}\otimes|\det|_v^{-(k-1)/2}\big).
\]
Here local reciprocity sends a uniformizer to geometric
Frobenius, and \(\operatorname{rec}_v\) uses normalized induction.
Thus the twist multiplies the unitary roots at a good prime \(q\)
by \(q^{(k-1)/2}\). At \(v=\ell\) the left side uses the potentially
semistable parameter. The newvector theorem \cite{sp-casselman}
and conductor compatibility in local Langlands identify the exponent
of \(v\) in the primitive level with the Artin conductor of this
parameter, including the monodromy term. The absolute-value twist
is unramified and leaves the conductor unchanged.

\begin{lemma}\label{lem:sp-flag}
In the second predicate \(V_f\) has unramified Weil--Deligne
parameter at \(\ell\), with zero monodromy. At \(r\ne\ell\) its
inertia action is the sum of two characters factoring through the
action on \(\mu_{2d}\), and its monodromy is zero.
\end{lemma}
\begin{proof}
At \(r\ne\ell\) the cyclotomic twist is unramified. The level
condition specifies the entire inertia action, so its image is
finite. This kills the unipotent part in the construction of
the Weil--Deligne representation. At \(\ell\), since
\(\ell\nmid 2d\), the two flag quotients of \(V_f\) are
unramified characters times \(1,\chi_\ell^{-2e}\), in the
indicated order or its reverse. The representation is de Rham
by the theorem for \(f\). The potentially semistable functor is
exact on these representations, and inertia in the resulting
parameter has finite image. It acts trivially on both quotients,
hence on the whole parameter.

For the monodromy assertion, let \(F/\Q_\ell\) be the local field
whose Galois group acts, put \(b=[k_F:\F_\ell]\), and take a geometric
Weil Frobenius \(\Phi\) of \(F\). Thus \(F=\Q_\ell\) here and
\(F=E_w\) in the rank-three application below. Use \(v_\ell(\ell)=1\),
independently of the coefficient field. An unramified Galois
character has unit values by compactness, whereas the parameter of
\(\chi_\ell^j\) takes the value \(\ell^{-bj}\) on \(\Phi\).
The two Frobenius eigenvalues therefore have valuations differing
by \(2eb\). The identity
\[
 \Phi N\Phi^{-1}=|\Phi|N=\ell^{-b}N
\]
implies that \(N\) maps the generalized eigenspace for \(\alpha\)
into that for \(\ell^{-b}\alpha\). A nonzero image requires a gap
of \(b\), so \(N=0\).
\end{proof}

For a newform obtained from a marked point,
Corollary~\ref{cor:lift-level} already gives level exactly \(d\).
We now allow \emph{all} forms in the second predicate. At a
prime away from \(d\ell\), inertia is trivial, including at \(2\)
for odd \(d\), because \(\Q(\mu_{2d})=\Q(\mu_d)\) in that case.
At a split test prime the formula is therefore
\begin{equation}\label{eq:classic-normalization}
 q^e\big(\tr\rho(\sigma_w)-1\big)=a_q(f).
\end{equation}
In particular we need a test for \(a_q(f)\equiv 1+q^{2e}\).
We describe the permissible twists and record the changes they
make to this test.

\paragraph{Reduction at the discriminant prime.}
Let \(r\) be the unique prime dividing \(d\). By the lemma the
two inertia characters at \(r\) factor through
\((\Z/m\Z)^\times\), where \(m=d\) for odd \(d\) and \(m=8\)
for \(d=4\). Any one can be cancelled by a Dirichlet twist of
conductor dividing \(m\). Indeed local reciprocity identifies
the given character on units, and reduction modulo \(m\) realizes
its inverse by a character of the rational ray group, with the
corresponding sign at infinity. We choose the inverse according
to our Frobenius convention. Call the resulting primitive form
\(g=f\otimes\xi\) and write \(\eta\) for its nebentypus, so that
at the good primes
\[
   a_q(g)=\xi(q)a_q(f),\qquad \eta=\eta_f\xi^2.
\]
Changing to the primitive form is implicit in this notation.
At \(r\) the two characters are now \(1\) and their ratio.
Since \(N=0\), additivity of the Artin conductor on inertia gives
the conductor exponent of the ratio, including its Swan term.
At the other primes twisting by this character
does not change the conductor. The nebentypus is odd by the
weight. These facts give the following list.
\begin{enumerate}
\item For \(d=3\) no twist is necessary. The only choices at
\(3\) are the trivial and quadratic characters, and their
product must be odd. Exactly one is nontrivial. Thus \(f\) has
level \(3\) and character \(\chi_{-3}\).
\item For \(d=7\) the resulting form has level \(7\) and any
one of the three odd characters modulo \(7\). At \(q=2\) we
have \(\xi(2)^3=1\), since \(2\) has order three modulo \(7\).
At \(q=3\) we have \(\xi(3)^6=1\).
\item For \(d=4\) the group of units modulo \(8\) has exponent
two. The resulting form has level dividing \(8\) and character
\(\chi_{-4}\) or \(\chi_{-8}\). Both possibilities occur in
the list of spaces at level \(8\), with oldforms included.
For every odd \(q\) we have \(\xi(q)^2=1\).
\end{enumerate}
An assertion that a space is included in this list makes no
claim that a given Galois deformation problem realizes its
eigenforms.

\paragraph{Directed split tests.}
For \(d=3\) the necessary factor at a split prime is
\[
 C_q=\det\big((1+q^{2e})I-T_q\mid
 S_{2e+1}(\Gamma_0(3),\chi_{-3})\big).
\]
For \(d=7\) at the split prime \(2\), a necessary factor is
\[
 C_2=\prod_{\eta(-1)=-1}
    \operatorname{Norm}_{\Q(\eta)/\Q}
    \det\big((1+2^{2e})^3 I-T_2^3\mid
                     S_{2e+1}(\Gamma_0(7),\eta)\big).
\]
Here and below a necessary factor means that a match in this
branch implies divisibility by \(\ell\) of the indicated integer.
One may include one representative per Galois orbit when taking
norms. Raising the congruence to the third power only gives a
necessary condition, which is enough. We take the full spaces. At \(q\) prime to the displayed level the usual inclusion of a
form of lower level commutes with \(T_q\). The Hecke roots are
algebraic integers, so no other eigenvalue can cancel a positive
valuation in a determinant. The inert versions of these tests
will be given in Section~\ref{sec:sp-inert-classical}.

\subsection{The cuspidal rank-three alternative}\label{sec:unitary}

Let \(\rho\) satisfy the first predicate and fix a regular
algebraic conjugate self-dual cuspidal \(\Pi\) on
\(\GL_3(\mathbf A_E)\) attached to \(r=\rho\chi_\ell^{-1}\).
Write \(\operatorname{rec}\) for local Langlands with the
unramified parameter evaluated on geometric Frobenius, using
normalized parabolic induction. The absolute value of a
uniformizer is \(Q_w^{-1}\).

\begin{proposition}\label{prop:sp-all-places}
The representation \(\Pi\) is spherical and tempered at every
finite place and has trivial central character. Its complex
parameter has characters \((z/\bar z)^e,1,(z/\bar z)^{-e}\).
For every \(w\nmid\ell\), if \(B_w\) is its multiset of three
normalized Satake parameters, then
\begin{equation}\label{eq:sp-local-frob}
     \iota\,\operatorname{Eig}\rho(\sigma_w)=B_w .
\end{equation}
The same \(\Pi\) works for all these \(w\).
\end{proposition}

\begin{proof}
We give the local argument to make precise the level comparison
used here. The regular algebraic polarized cuspidal theorem
\cite[Theorem 2.1.1(2),(3)]{sp-blggt} gives a continuous
semisimple \(r_{\ell,\iota}(\Pi)\), de Rham at the places above
\(\ell\), with its labelled Hodge--Tate weights and with the
following comparison at every \(w\nmid\ell\)
\[
 \iota\,\mathrm{WD}\big(r_{\ell,\iota}(\Pi)|_{G_{E_w}}\big)^{\mathrm{F\text{-}ss}}
       \simeq \operatorname{rec}\big(\Pi_w\otimes|\det|_w^{-1}\big).
\]
Here \(E\) is CM and the polarization may be taken with character
\(\eta_E\) on \(\Q\). It is odd and pulls back trivially by the
norm, as required for the conjugate self-duality in odd rank.
On the unramified set this formula gives \(Q_w B_w\), precisely
the algebraic normalization of the attachment of \(r\).
Chebotarev and Brauer--Nesbitt identify
\(r_{\ell,\iota}(\Pi)\simeq r\), since \(r\) is irreducible.
Thus the displayed local theorem applies to \(r\) even at an
exceptional place of the original attachment.

Every inertia character allowed away from \(\ell\) by modulus
\(2\) is trivial, as \(\mu_2\subset E\). The twist is unramified
there too. Consequently the displayed parameter is unramified
with zero monodromy, and \(\Pi_w\) is spherical by local
Langlands for the general linear group. Its three Frobenius
eigenvalues in the displayed normalization are \(Q_w B_w\).
On the other hand \(r(\sigma_w)=Q_w\rho(\sigma_w)\).
Cancelling this common factor proves \eqref{eq:sp-local-frob}.

For \(w\mid\ell\) we use the comparison at the residue
characteristic \cite[Theorem A]{sp-lp}. Its
Frobenius-semisimplified conclusion applies because the field is
CM, \(\Pi\) is regular algebraic and polarized cuspidal, and odd
rank is automatically Shin-regular. In particular we need no
prior assumption of Iwahori invariants at \(w\). The same
Weil--Deligne formula now holds there. The flag for \(r\) has
cyclotomic exponents
\[
                        e-1,\quad -1,\quad -e-1
\]
up to unramified twists. Exactness and the slope argument of
Lemma~\ref{lem:sp-flag} give trivial Weil--Deligne inertia and
zero monodromy, since the smallest gap is \(eb>b\) with
\(b=[k_{E_w}:\F_\ell]\).
It follows that \(\Pi_w\) is spherical also at these places.

Take the Hodge--Tate weight of \(\chi_\ell\) to be \(-1\).
In decreasing order the weights of \(r\) at each embedding are
\((e+1,1,1-e)\). The weight formula in
\cite[Theorem 2.1.1(3)]{sp-blggt} subtracts \((2,1,0)\) to give
the algebraic highest weight \(a=(e-1,0,1-e)\). The convention
of \cite[Section 2.1]{sp-blggt} uses the infinitesimal character
of the dual coefficient representation \(\Xi_a^\vee\). Since
\((-a_3,-a_2,-a_1)=a\), adding the half-sum of positive roots
to \(a\) gives infinitesimal character
\((e,0,-e)\). At the complex place purity
\cite[p.~144]{clozel} pairs the exponents \(p_i,q_i\) of the
characters \(z^{p_i}\bar z^{q_i}\) with \(p_i+q_i\) constant.
The sums of both sets of exponents are zero, so this constant
is zero. This gives the asserted three characters and trivial
central character at infinity. The finite central character is
unramified everywhere and hence factors through the class group
of \(E\), which is trivial. Finally the conjugate self-dual
cohomological cuspidal temperedness theorem
\cite[Theorem 1.2]{caraiani} applies over this CM field. The
regular algebraic weights just computed give the required
cohomological type.
\end{proof}

The level comparison on \(\GL_3\) corresponds to the modulus-one
case in \cite{alpoge}. The source statement is
\nolinkurl{UpperTheory.V.Keep.levelKA_alt}, with hypotheses
\nolinkurl{UpperTheory.V.Af.Hypotheses'}.
The subgroups fixing \(\mu_1\) and \(\mu_2\) coincide, and the
twist shifts the flag exponents by the same integer, preserving
their gaps. The passage to the specified compact level on the
unitary group requires a further argument.

\subsection{The definite packet and the lattice stabilizers}\label{sec:sp-definite}

Let \(G=U(E^3,h)\) for the positive definite Hermitian form with
matrix \(I_3\). At a finite rational prime \(v\) let \(K_v\) be
the full stabilizer of the standard self-dual lattice, and put
\(K=\prod_{v<\infty} K_v\). Let \(W_{e-1}\) be the representation
of \(G(\R)\) of highest weight \((e-1,0,1-e)\). We will obtain
a vector in the algebraic modular forms of weight \(W_{e-1}\)
and level \(K\), with all the split and inert eigenvalues of
\(\Pi\) away from the discriminant.

\paragraph{The global parameter.}
It is useful to choose the pure inner twist as well as the
abstract local groups. Take the quasi-split Hermitian form
\(h^*=\operatorname{diag}(1,-1,-1)\). It has an isotropic line
over \(E\) and the same determinant as \(h\). The torsor of
isometries between the two forms defines a global pure inner
twist \cite[Section 0.4]{kmsw}. More explicitly, if \(u\)
is an isometry from \(h^*\) to \(h\) over \(\overline\Q\),
then \(u^{-1}\sigma(u)\) takes values in \(U(h^*)\) itself
and gives the cocycle for the inner isomorphism by \(u\).

At split places the two forms are isometric and the group is
\(\GL_3\). At a nonsplit finite place a Hermitian space of
dimension three over the quadratic extension is isotropic.
Indeed the underlying quadratic form has dimension six, greater
than the local anisotropic bound four. Splitting a hyperbolic
plane in each space leaves lines whose coefficients agree
modulo norms, because the original determinants agree. The
two spaces are therefore isometric at every finite place,
including a ramified dyadic place. Thus the pure twist is locally
trivial there. At unramified nonsplit places one may even choose
an integral isometry by taking units of norm \(-1\) in the two
negative coordinates. This identifies the level with the standard
hyperspecial level at almost every place. At ramified places we
will check the integral statement separately for the actual
lattice of \(h\).

We use the standard base change for odd rank, with trivial
auxiliary character in the \(L\)-embedding. In the notation of
\cite[(2.5.12) and Corollary 2.5.9]{mok}, the criterion at
\(\R\subset\C\) is a sum of distinct characters
\((z/|z|)^{m_i}\) with \(m_i\equiv n-1\pmod2\) in dimension
\(n\). Here \(n=3\) and \(m_i=2e,0,-2e\), and the cuspidal
\(\Pi\) is unitary by its trivial central character. The
criterion gives the pole of the Asai \(+\) function at one
and descent by standard base change. In particular the sign
is conjugate-orthogonal, and \(\Pi\) supplies a simple generic
global parameter \(\psi\) for this group. Simplicity uses cuspidality,
and the auxiliary Arthur \(\mathrm{SL}_2\) is trivial.
Localization is compatible with the same base change
\cite[Proposition 1.3.3]{kmsw}. In particular at a nonsplit
finite place the restriction of the parameter to the Weil
group of the quadratic field is the parameter of \(\Pi\)
there. At infinity the regular discrete parameter has a
member on the compact group. The compact highest weight is
\((e,0,-e)-(1,0,-1)=(e-1,0,1-e)\) by the real discrete-series
correspondence. It is self-contragredient, so the dual convention
in passing from a real type to algebraic modular forms gives
the same coefficient representation.

\paragraph{The local induction used below.}
Write \(F=\Q_v\), \(L=E\otimes F\) when this is a field, and let
\(B\) be the stabilizer of an isotropic line. In a Witt basis
its diagonal Levi is
\[
 T(F)=\{\operatorname{diag}(u,b,\bar u^{-1}):
       u\in L^\times,\ b\bar b=1\}.
\]
We shall realize each required bounded parameter through this
Levi with a unitary character \(\theta\) of \(L^\times\) trivial
on units and the trivial character of \(U(1)(F)\). We use
normalized induction, in which a function satisfies
\begin{equation}\label{eq:sp-induction}
      h_0(tng)=\delta_B(t)^{1/2}\theta(u)h_0(g)
                   \quad(t\in T(F),\ n\in\operatorname{rad}_u B(F)).
\end{equation}
The right translation action will give our convention for
Hecke operators. The short root group modulo the long root
group is one copy of \(L\), with multiplier \(u/b\), and the
long root group is the trace-zero line, with multiplier
\(u\bar u\). The corresponding absolute determinants over \(F\)
are both \(|N_{L/F}u|_F\). Hence
\[
                   \delta_B(t)^{1/2}=|N_{L/F}u|_F .
\]
The calculation takes place over the local field and applies
also when the residue characteristic is two.

Here is the precise packet property we use. For a bounded
parameter factoring through this proper Levi, the constituents
of normalized induction of the corresponding tempered Levi
member belong to the localized packet on the quasi-split group
\cite[Sections 2.6 and 4.7, in particular Proposition 4.7.1]{kmsw}.
In this application the Levi is a torus and its packet consists
of one character. The parameter is nondiscrete since it factors
through the Levi, and boundedness follows from the unitary
characters. If \(G(F)=B(F)K_v\) and the inducing character is
trivial on \(B(F)\cap K_v\), \eqref{eq:sp-induction} defines
a unique right \(K_v\)-invariant function of value one at the
identity. The modulus is trivial on the compact intersection.
Since compact invariants in characteristic zero are exact by
averaging, at least one irreducible constituent has a nonzero
fixed vector. We do not assume irreducibility of the induction,
even for parameters with repeated eigenvalues.

\begin{lemma}\label{lem:sp-witt}
At each nonsplit finite place \(G(F)=B(F)K_v\).
\end{lemma}
\begin{proof}
Let \(\mathcal L=\mathcal O_L^3\) and choose a primitive
isotropic vector \(x\) on a given line. Unimodularity gives a
partner \(y\in\mathcal L\) of pairing one. We need to arrange
that \(y\) is isotropic. For a scalar \(a\in\mathcal O_L\)
the norm of \(y-ax\) is \(h(y,y)-\operatorname{Tr}_{L/F}a\).

In the unramified case the integral trace is onto, also at
\(2\), by surjectivity in the residue fields. In the odd
ramified case one can use \(a=h(y,y)/2\).
For the ramified dyadic case \(L=\Q_2(i)\), reduce \(x\)
modulo \(1+i\). Exactly two coordinates are nonzero since the
norm is zero, the residue field is \(\F_2\), and \(x\) is
primitive. Choose a vector with entries one at one position
in this support and at the position outside it, and zero at
the remaining position. It has unit pairing with \(x\) and
norm two. Scaling it to have pairing one preserves the
evenness of the norm. We can now use \(a=h(y,y)/2\) also
in this case.

The resulting integral hyperbolic pair splits off unimodularly.
For two choices of \(x\), the rank-one complements have unit
norms differing by the norm of a unit, by taking determinants
of the two integral basis changes. They are therefore isometric.
It follows that \(K_v\) is transitive on the isotropic lines,
which gives the stated decomposition.
\end{proof}

\paragraph{Odd and dyadic ramification.}
Suppose \(v\mid d\), so \(L/F\) is ramified and its residue
degree is one. Write \(W_F,W_L\) for the local Weil groups and
\(I_F,I_L\) for their inertia groups. On the dual group the
nontrivial automorphism acts by
\(\gamma(A)=JA^{-t}J^{-1}\), with \(J\) symmetric and
antidiagonal. By Proposition~\ref{prop:sp-all-places} the
restricted parameter has trivial inertia and zero monodromy.
For its matrix and Galois coordinates it suffices to consider
\[
             W_F/I_L\simeq C_2\times\Z .
\]
Indeed \(I_F/I_L=C_2\), and a geometric Frobenius \(\Phi_L\)
in \(W_L\) splits the quotient by inertia. Its action on
\(C_2\) is trivial. This argument applies unchanged to wild
quadratic ramification.

Write \((S,\gamma)\) for the image of the nonidentity inertia
element. The equality \(S\gamma(S)=I\) says that \(SJ\) is
symmetric. Conjugation by \(g\) replaces \(SJ\) by \(gSJg^t\),
so we may take \(S=I\). The image \(A\) of \(\Phi_L\) then
satisfies \(AJA^t=J\). In addition \(\det A=1\), since the
restriction to \(W_L\) has the central character of \(\Pi\) at the place over \(v\)
in the standard base change. Consequently an orthogonal change
of basis gives
\[
                 A=\operatorname{diag}(a,1,a^{-1}),
                 \qquad |a|=1 .
\]
Indeed the eigenspaces for eigenvalues different from \(1,-1\)
occur in dual pairs, and on the remaining space an even number of
eigenvalues are \(-1\). If \(a=\pm1\) one chooses a hyperbolic
basis in the relevant two-dimensional eigenspace over \(\C\).
Boundedness gives the absolute value.

On the dual diagonal torus the involution is
\((x,y,z)\mapsto(z^{-1},y^{-1},x^{-1})\). The cocycle just
obtained, trivial in the matrix factor on the inertia generator
and equal to \((a,1,a^{-1})\) on \(\Phi_L\), is the parameter
of \(\theta\boxtimes{\bf1}\) with \(\theta(\varpi_L)=a\).
Under the coordinates \((x,z^{-1})\) the outer
action exchanges the two entries, as for the induced torus
\(\operatorname{Res}_{L/F}\mathbf G_m\). Restriction to \(W_L\)
and projection to \(x\) recovers the character of \(L^\times\)
under local reciprocity. The middle coordinate is identically
one. This verifies the factorization using the natural Levi
embedding. In particular no residue sign character on the
middle \(U(1)\) is needed at \(3\) or \(7\).

An element of \(B(F)\cap K_v\) acts by a unit on the primitive
line lattice. The character \(\theta\) is trivial there. Applying
Lemma~\ref{lem:sp-witt} and \eqref{eq:sp-induction} gives a member
with invariants under the \emph{full} lattice stabilizer, for
each of \(v=3,7\) in the respective odd cases and for \(v=2\)
over the Gaussian field.

\paragraph{Inert and split places.}
At an inert unramified place \(v=q\), \(I_F=I_L\), so the
unitary parameter is unramified. Write its Frobenius as
\((A,\gamma)\). The restriction has Frobenius matrix
\(A\gamma(A)\). This is conjugate to its image under \(\gamma\)
and has determinant one, hence its semisimple eigenvalues are
\(z,1,z^{-1}\). The square suffices to identify the actual torus parameter.
We include the verification since a choice of square root in
the wrong group would change the Satake formula.

Put \(C=AJ\) and \(D=A\gamma(A)=CC^{-t}\). Conjugating the
parameter by \(g\) replaces \(C\) by \(gCg^t\) and \(D\)
by \(gDg^{-1}\). Suppose \(D=\operatorname{diag}(z,1,z^{-1})\)
and write its diagonal entries as \(d_i\). From \(C=DC^t\)
we obtain
\[
         C_{ij}=d_i C_{ji},\qquad
         (1-d_i d_j)C_{ij}=0 .
\]
If \(z\ne\pm1\), the only possible entries are
\(C_{13},C_{22},C_{31}\), all nonzero. Rescaling the two
outer basis vectors and the middle vector puts \(C\) in the
form \(\operatorname{diag}(z,1,1)J\). If \(z=1\), \(C\) is
symmetric and congruent to \(J\). If \(z=-1\), the restriction
to the outer two coordinates is alternating and nondegenerate
and the middle line is symmetric and nondegenerate. These
forms too can be put in the indicated model over \(\C\).
In every case the Frobenius is therefore conjugate to
\((\operatorname{diag}(z,1,1),\gamma)\). Its square in the
dual group has the prescribed diagonal entries. The inducing
character in \eqref{eq:sp-induction} satisfies
\(\theta(q)=z\), since \(q\) is a uniformizer of \(L\) and
\(\Phi_F^2\) represents \(\Phi_L\). We get the hyperspecial
fixed line. At a split place choosing one factor identifies the
group with \(\GL_3(F)\) and \(K_v\) with \(\GL_3(\mathcal O_F)\).
We take the spherical member attached to the chosen factor.
The other choice is related by inverse transpose.

\begin{proposition}\label{prop:sp-occurrence}
The selected local representations occur together in the
discrete spectrum of \(G\). In particular there is a nonzero
algebraic modular form \(v_\Pi\) of weight \(W_{e-1}\) at level
\(K\) with the joint spherical eigenvalues of the localized
parameter at every place away from \(d\).
\end{proposition}
\begin{proof}
At almost every place our selection is the distinguished
unramified member for the standard hyperspecial subgroup.
Thus we have a restricted tensor product in the global packet.
We use the generic multiplicity formula for a pure inner form
\cite[Section 1.7 and Theorem 5.0.5]{kmsw}. To specify the
scope of this invocation, the two local inputs listed immediately
before that theorem are the local classification at each
\(\psi_v\) and the local intertwining relation. They are
established there for generic global parameters and pure inner
twists, with split local groups at all split places. These are
exactly the hypotheses verified above. Furthermore \(\psi\)
is discrete since its single simple summand has multiplicity
one. The multiplicity condition in this case is equality of
the product of local packet characters
with the global sign character on the global component group
modulo the invariant dual center. The product descends to this
quotient since its restrictions to the center are the local
inner-form characters of one global pure twist and have product
one. For a simple parameter there is a single orthogonal
multiplicity space of dimension one. Its sign group
\(\{1,-1\}\) is already the image of the invariant center.
The quotient is therefore trivial, and the multiplicity
formula gives multiplicity one. The generic case of that
formula refers to the parameter. It imposes no Whittaker-model
requirement on the compact real representation.

Take finite fixed vectors and the indicated real type. For
clarity, the usual identification with algebraic modular forms
sends an intertwining map from \(W_{e-1}^\vee\) into automorphic
functions to the \(W_{e-1}\)-valued function on \(G(\mathbf A_f)\)
obtained by evaluating at real component \(1\). Left rational
invariance gives the transformation \(f(\gamma g)=\gamma f(g)\)
and right \(K\)-invariance gives \(f(gk)=f(g)\). Evaluation on
the finite double cosets then has exactly the convention in
Section~\ref{sec:lattices}. Right translation at a finite place
acts on the finite factor of the tensor product. We have one
form with all the required eigenvalues.
\end{proof}

\paragraph{The Gaussian global class.}
For later use, a positive definite unimodular Hermitian lattice
of rank \(n\le3\) over \(\Z[i]\) has covolume one as a real
Euclidean lattice, with squared length given by the Hermitian
norm. Indeed the real covolume is the Hermitian determinant in
a Gaussian basis. Blichfeldt's Hermite bound \cite{CS} gives
least nonzero norm at most
\((2/\pi)\Gamma(n+2)^{1/n}<2\) for \(1\le n\le3\).
The norm is a positive integer, so a vector of norm one splits
off an orthogonal unimodular summand. Induction gives the standard
lattice. Its norm-one vectors are the unit multiples of the basis
vectors, giving stabilizer \(\mu_4^3\rtimes S_3\). This global
class computation is separate from the local fixed-vector
assertion at \(2\).

\subsection{Directed split operators}\label{sec:sp-split}

Give the local compact subgroup volume one. At a split \(q\)
let \(T_w\) be the characteristic function of the double coset
of \(\operatorname{diag}(q,1,1)\), with the group identified
through \(w\). We also write \(T_q\) if the place is understood.
For normalized induction from the upper triangular Borel of
\(\GL_3\), let \(\alpha_i\) be the three inducing character
values at \(q\). The right cosets in this double coset have
upper triangular representatives with \(q\) in a single
diagonal position, ones in the other two, and entries modulo
\(q\) to the right of the \(q\) in its row. This follows by
taking the column lattices of index \(q\) and their triangular
bases. The three contributions to the spherical eigenvalue
are therefore
\[
 \begin{array}{c|ccc}
  \text{position}&1&2&3\\ \hline
  \text{number of cosets}&q^2&q&1\\
  \delta_B^{1/2}&q^{-1}&1&q\\
  \text{character value}&\alpha_1&\alpha_2&\alpha_3 .
 \end{array}
\]
Evaluating at the identity gives \(q\sum_i\alpha_i\).
Thus on the line of Proposition~\ref{prop:sp-occurrence},
\begin{equation}\label{eq:unitary-normalization}
  q^e\iota\big(\tr\rho(\sigma_w)\big)\,v_\Pi
                      =q^{e-1}T_w v_\Pi .
\end{equation}
The factor \(q\) in this calculation comes from the unnormalized
double coset. The factor \(Q_w\) in the Galois attachment has
already cancelled in \eqref{eq:sp-local-frob}.

The other place \(\bar w\) gives the reciprocal parameters.
We write \(T_{\bar w}\) for that operator, which is the inverse
double coset in the first identification. A version with two
entries \(q\) on the diagonal differs by a central translate.
Such a translate acts trivially here. Indeed the central
\(U(1)\)-idele determines a fractional ideal of \(E\) of norm
one. A generator exists by class number one, and its field
norm is the positive rational number one. Dividing by this
rational point of \(U(1)\) leaves finite units, and the real
central weight is zero. The product of the three Satake parameters is also one by
Proposition~\ref{prop:sp-all-places}. On the
full space the shifted directed operator is
\[
  (1+q^e+q^{2e})I-q^{e-1}T_w .
\]
When using just one direction and one reduction of the coefficient
field, we choose \(w\) and \(\iota\) consistently with that matrix.
The pointwise input permits these choices in advance.

\subsection{Inert primes}\label{sec:inert}

Let \(q\nmid d\ell\) be inert. In the local notation above write
\(\mathcal L\) for the standard self-dual lattice over
\(\mathcal O_L\), and set \(k_L=\F_{q^2}\). Denote by \(A_q\)
the sum over the hyperspecial vertices at distance two, with
no contribution of a return to the original vertex. We give
a lattice calculation of its Satake transform to fix both the
scalar term and the direction of Frobenius. The distance-two
coset is taken with coefficient one, or equivalently with
volume one on the vertex stabilizer.

\begin{lemma}\label{lem:sp-inert}
The operator \(A_q\) has \(q^4+q\) terms. If the Frobenius
of the unramified base change has eigenvalues \(z,1,z^{-1}\),
the eigenvalue on the fixed line is
\begin{equation}\label{eq:sp-inert}
        q^2(z+z^{-1})+q-1
        =q^2\iota\big(\tr\rho(\sigma_w)\big)+q-1-q^2 .
\end{equation}
\end{lemma}
\begin{proof}
A two-step neighbour \(\mathcal L'\) has intersection
\(\mathcal D\) with \(\mathcal L\) of colength one over
\(\mathcal O_L\) in both lattices. Here is the description by
the two successive incidences. For each isotropic line
\(C\subset\mathcal L/q\mathcal L\), let \(\mathcal D\) be
the inverse image of \(C^\perp\). Then
\(\mathcal D^\#=\mathcal L+q^{-1}\mathcal O_L x_C\), for a
lift \(x_C\) of a generator of \(C\), where \(\#\) denotes
the Hermitian dual. The inclusion follows by pairing, and
the two lattices have the same colength over \(\mathcal L\).
Isotropy gives \(q\mathcal D^\#\subset\mathcal D\).
The two-dimensional space \(\mathcal D^\#/\mathcal D\)
with the pairing \(qh\bmod q\) is nonsingular and contains
the isotropic line \(\mathcal L/\mathcal D\). Its isotropic
lines are exactly the self-dual lattices between \(\mathcal D\)
and \(\mathcal D^\#\). There are \(q+1\) such lines by the
trace equation in a hyperbolic basis. One returns to
\(\mathcal L\), and the other \(q\) give the desired neighbours.
The intersection recovers \(\mathcal D\) and hence \(C\), so
these neighbours have multiplicity one. Their relative
elementary divisors are \((-1,0,1)\). Conversely, for such a
pair the intersection has the above colengths and
\(\mathcal D^\#=\mathcal L+\mathcal L'\). Reduction of
\(q\mathcal D^\#\) recovers the isotropic line.

To see concretely that this gives one double coset, lift a
generator of \(C\) to a primitive isotropic vector \(x_C\).
Such a lift exists by successive correction of the norm, since
the linearized equation modulo \(q\) is a trace pairing against
a nonzero vector. Complete it to an integral Witt basis
\(x_C,y_C,z_C\) with \(h(x_C,z_C)=1\). In the quotient
\(\mathcal D^\#/\mathcal D\), the lines other than
\(\mathcal L/\mathcal D\) are represented by
\(q^{-1}x_C+bz_C\) with \(\operatorname{Tr} b=0\) in the
residue field. Lift \(b\) to an integral trace-zero element
using surjectivity of the integral trace. The isometry
\(x_C\mapsto x_C+qb z_C\) fixing \(y_C,z_C\) preserves
\(\mathcal L\) and acts transitively as \(b\) varies.
Transitivity on the first lines follows from
Lemma~\ref{lem:sp-witt}. This identifies the sum with the
double coset of \(\operatorname{diag}(q,1,q^{-1})\) in a
Witt basis, up to interchanging the two outer vectors.

There are \(q^3+1\) choices of \(C\). In a Witt basis one
of them is the first coordinate line. For the others normalize
the last coordinate to one, choose the middle coordinate freely,
and solve a trace equation with \(q\) solutions for the first.
This proves the degree. All the trace equations used here are
over a separable quadratic extension of finite fields, so the
counts include \(q=2\).

Fix the integral Witt basis with first vector \(x\) as in
Lemma~\ref{lem:sp-witt}. Write
\[
 \mathcal L'\cap Lx=q^j\mathcal O_L x .
\]
If \(C\ne k_L\bar x\), the two distinct isotropic lines in
dimension three cannot be perpendicular, since the Witt index
is one. Thus \(x\notin\mathcal D\), and \(j=1\) because
\(q\mathcal L\subset\mathcal L'\). This gives \(q^4\) choices.
If \(C=k_L\bar x\), precisely one of the \(q\) neighbours
contains \(q^{-1}x\), the one defined by that line in
\(\mathcal D^\#/\mathcal D\). It gives \(j=-1\). The remaining
\(q-1\) have \(j=0\).

For \(g\mathcal L=\mathcal L'\) the decomposition \(g\in BK_v\)
shows that \(j\) is the valuation of the first torus coordinate
in \eqref{eq:sp-induction}. The value of the normalized fixed
function is \(q^{-2j}z^j\), by the modulus calculation and
\(\theta(q)=z\). Summing gives
\[
          q^2 z^{-1}+(q-1)+q^4q^{-2}z ,
\]
which proves the first equality in \eqref{eq:sp-inert}.
The second follows from \eqref{eq:sp-local-frob}. In particular
the rational Frobenius has already been squared in forming the
base-change parameter.
\end{proof}

Put
\[
  u_q^-=q^{4e}+(q-1)q^{2e-2}+1,\qquad
  H_q=u_q^- I-q^{2e-2}A_q .
\]
Substitution in \eqref{eq:sp-inert} gives the exact identity
\begin{equation}\label{eq:sp-shift}
 H_qv_\Pi
 =\big(1+q^{2e}+q^{4e}-q^{2e}\iota(\tr\rho(\sigma_w))\big)v_\Pi .
\end{equation}
The superscript on the target anticipates restriction to the
negative space. The shift is the same on the full space.

\subsection{The negative space and simultaneous eigenvalues}\label{sec:sp-negative}

Realize \(W_{e-1}\) by polynomials of bidegree \((e-1,e-1)\)
modulo multiples of \(x\cdot y=x^t y\). The arguments \(x,y\)
are columns in the standard space and its dual, respectively.
Write \(R\) for the action on functions by pullback, so that
\begin{equation}\label{eq:sp-pullback}
           (R(g^{-1})P)(x,y)=P(gx,\bar g y).
\end{equation}
Indeed \(\bar g=g^{-t}\), so the pairing is preserved. The matrices
of \(R(g)\) on the two bases of linear coordinate functions
\((x_i)\) and \((y_i)\) are \(g^{-t}\) and \(g\), respectively.
The \emph{linear} swap \(S_0P(x,y)=P(y,x)\) preserves the relation
and satisfies \(S_0 R(g) S_0=R(c(g))\). On modular forms define
\[
                   (Sf)(g)=S_0 f(c(g)).
\]
This is an involution preserving the transformation law and
level, because the form and the standard lattice are fixed by
conjugation. In an enumeration by several lattice classes the
induced permutation, with the isometries identifying the
representatives, is part of \(S\). It is distinct from applying
complex conjugation to the coefficients. Directly on double
cosets we have
\[
             SA_q=A_qS,\qquad ST_wS=T_{\bar w}
\]
at inert and split primes respectively. Let the negative space
be the \((-1)\)-eigenspace of \(S\).

\begin{lemma}\label{lem:sp-negative}
Suppose \(\Pi\not\simeq\Pi^\vee\). Then
\(v_\Pi^-:=v_\Pi-Sv_\Pi\ne0\). It is a simultaneous eigenvector for
all inert \(A_q\) and for all symmetric polynomials in
\(T_w,T_{\bar w}\) at split primes. Its eigenvalues for these
operators are the same as those of \(v_\Pi\).
\end{lemma}
\begin{proof}
If \(Sv_\Pi\) were proportional to \(v_\Pi\), the two directed
eigenvalues would coincide at every split prime away from
\(d\ell\). The traces of the parameter and of its inverse
would then coincide. In rank three with determinant one these
two traces are the first and second elementary symmetric
functions. Hence the full Satake polynomials of \(\Pi\) and
\(\Pi^c\) coincide at both places over every such prime. At
inert places they already coincide because the conjugate
action preserves the unramified character data. Strong
multiplicity one for cuspidal representations of \(\GL_3\)
\cite{sp-js} gives \(\Pi\simeq\Pi^c\simeq\Pi^\vee\), a
contradiction. Finally the stated operators commute with \(S\)
and act by scalars on \(v_\Pi\), which proves the assertion.
\end{proof}

In particular the determinant \(U_q^-=\det(H_q\mid S=-1)\)
detects an inert match on this branch. At a split prime,
writing \(u=1+q^e+q^{2e}\), the product
\[
          (uI-q^{e-1}T_w)(uI-q^{e-1}T_{\bar w})
\]
detects a match at just one of the two places. If both
congruences hold for the same representation, then
\(2uI-q^{e-1}(T_w+T_{\bar w})\) has a nonunit eigenvalue on
this very same vector. These implications use commutativity
of the spherical algebra and distinguish the product used in
Section~\ref{sec:extension} from the sum used in the mixed
estimate. More explicitly, if \(\lambda_w,\lambda_{\bar w}\)
are the eigenvalues of \(q^{e-1}T_w,q^{e-1}T_{\bar w}\)
on \(v_\Pi\) in the full space, their order is reversed on
\(Sv_\Pi\). The product and the sum of the shifted operators
therefore have respective eigenvalues on \(v_\Pi^-\) given by
\[
        (u-\lambda_w)(u-\lambda_{\bar w}),\qquad
        (u-\lambda_w)+(u-\lambda_{\bar w}).
\]
A single congruence \(\lambda_w\equiv u\) only controls
the first expression. A duality between the two complex
eigenvalues need not preserve the chosen prime above \(\ell\).

There is also a distinction between matching eigenvalues on
two unrelated lines and on a common line. Let \(M,N\) be the
shifted inert operator and the shifted split sum acting on
the negative space, with a match at all three places for the
same \(\rho\). The preceding lemma exhibits a common invariant
line with eigenvalues \(m,n\) of positive valuation. In
characteristic zero \(Xm+Yn\) divides \(\det(XM+YN)\) if
this linear polynomial is nonzero, by choosing the line as
the first coordinate. If \(m=n=0\), the determinant is
identically zero. For integral reduction it is convenient
to use a primitive vector on a common eigenspace as follows.

At a coefficient prime above \(\ell\), right translation at \(q\ne\ell\)
acts on the integral polynomial model of forms as in
Section~\ref{sec:lattices}. The lattice is also preserved by
\(S\), and \((1-S)/2\) is an integral idempotent, since
\(\ell>2\). Every eigenvalue of an integral endomorphism is
integral by its monic characteristic polynomial. This applies
to the two individual directed operators on the full space,
even though separately they need not preserve the negative
space. Hence a positive valuation of one factor in the product
cannot be cancelled by the other. For several commuting
operators one can equally work over a finite extension of the
local coefficient field containing their chosen eigenvalues.
A common eigenspace of matrices over that field is the kernel
of a single stacked linear system. Its nonvanishing in
characteristic zero persists after extension of scalars in
either direction by invariance of rank. Choose a nonzero
vector in the kernel and scale it to be primitive in the
lattice. Its reduction is then a common eigenvector for the
reduced eigenvalues. In particular the argument makes no
assumption that a chosen reduction of \(v_\Pi-Sv_\Pi\) before
scaling is nonzero. In the situation of the pencil
the reduced vector is in both kernels, so every coefficient
of the determinant vanishes in the residue field. This last
argument avoids any divisibility assertion for the quotient
by \(Xm+Yn\) over the valuation ring.

\subsection{Classical tests at an inert prime}\label{sec:sp-inert-classical}

In the second predicate, write \(\alpha,\beta\) for the Hecke
roots of \(f\) at \(q\). Then
\[
 q^{2e}\big(\tr\rho(\sigma_w)-1\big)
  =\alpha^2+\beta^2=a_q(f)^2-2\eta_f(q)q^{2e}.
\]
The right side must be congruent to \(1+q^{4e}\). Twisting
as in Section~\ref{sec:classical} multiplies the entire
right side by \(\xi(q)^2\), since the determinant also twists.
The required tests on \(g\) are consequently as follows.
\begin{enumerate}
\item For \(d=3\) we use \(f=g\) at level three.
Since \(\chi_{-3}(q)=-1\), we require
\[
                       a_q(g)^2\equiv (q^{2e}-1)^2 .
\]
\item For \(d=7,\ q=3\), \(\xi(3)^2\) has order dividing
three. We require
\[
         \big(a_3(g)^2-2\eta(3)3^{2e}\big)^3
                      \equiv (1+3^{4e})^3 .
\]
All three odd nebentypus characters at level seven are allowed.
\item For \(d=4,\ q=3\), \(\xi(3)^2=1\) and
\(\eta(3)=\pm1\). We require
\[
                 a_3(g)^2\equiv(3^{2e}+\eta(3))^2 .
\]
Both characters at level eight in Section~\ref{sec:classical}
must be included for this general test.
\end{enumerate}
Replacing \(a_q(g)\) by the classical arithmetic Hecke operator
on the indicated full spaces of weight \(2e+1\), taking the
determinants of the differences and multiplying their norms
gives the inert factor \(C_q\). We can also use the smaller
list given by Corollary~\ref{cor:lift-level} if restricting
the argument to the marked lifts.

\subsection{Self-dual cuspidal base change}

There remains the case \(\Pi\simeq\Pi^\vee\). The proof that
\(v_\Pi-Sv_\Pi\ne0\) does not apply to this case. We give a
separate test by forms of weight \(e+1\).

\begin{lemma}\label{lem:sp-adjoint}
There is a primitive classical cusp form \(h\) of weight
\(e+1\) for which
\begin{equation}\label{eq:sp-adjoint}
                  \rho\simeq\operatorname{Ad}^0(V_h)|_{G_E}.
\end{equation}
Here \(V_h\) denotes the two-dimensional representation in
the convention of Section~\ref{sec:classical}, and
\(\operatorname{Ad}^0\) denotes conjugation on trace-zero
endomorphisms. In particular \eqref{eq:sp-adjoint} is
unchanged by any Dirichlet twist of \(h\).
\end{lemma}
\begin{proof}
Conjugate self-duality gives \(\Pi^c\simeq\Pi\), so cyclic
descent \cite[Chapter III, Theorem 4.2(d)]{ac89lift} yields a cuspidal
\(\Sigma\) on \(\GL_3/\Q\). Its central character pulls
back along the norm to the trivial character, hence is either
\(1\) or \(\eta_E\). The two descents differ by twisting by
\(\eta_E\), which interchanges the two possible central
characters since the rank is odd. The descent of trivial
central character is unique and therefore self-dual, by
applying duality to its base change.

By \cite[Theorem A]{ramakrishnan} this \(\Sigma\) is the
adjoint lift of a non-dihedral cuspidal \(\pi\) on
\(\GL_2/\Q\) with finite-order central character. The possible
extra quadratic twist in that theorem is the central character
of \(\Sigma\), here trivial. To compute the weight, restrict
the real parameter to \(\C^\times\). The two characters for
\(\pi\) are \(\mu,\mu^{-1}\) by the finite central character,
and the three for \(\Sigma\) are \(\mu^2,1,\mu^{-2}\)
\cite[(6b)]{ramakrishnan}. By real-to-complex base change
\cite[Chapter III, Theorem 5.1]{ac89lift},
\(\mu^2=(z/\bar z)^e\), up to inversion. The
connectedness of \(\C^\times\) gives
\(\mu=(z/|z|)^e\), up to inversion. These two distinct
characters are exchanged by the nontrivial coset in
\(W_\R/W_\C\), so the real representation is the discrete
series of weight \(e+1\). Its central character at \(-1\)
is \((-1)^{e+1}=-1\). Taking the holomorphic vector and
the finite newvector gives the primitive form \(h\).

At any place outside a finite set the adjoint lift has
parameters \(\alpha/\beta,1,\beta/\alpha\) for the two
Hecke roots of \(h\), with any common normalization cancelling.
Unramified base change raises these to the residue degree.
By \eqref{eq:sp-local-frob} the resulting polynomial is that
of \(\rho\). Chebotarev and Brauer--Nesbitt prove
\eqref{eq:sp-adjoint} after semisimplification and then
without it, since \(\rho\) is irreducible. This last comparison
is useful at the bad primes. We can use the local parameters
of \(V_h\) there without inferring a ramified local identity
from an unramified lift. Twisting \(V_h\) by a character does
not change conjugation on its endomorphisms.
\end{proof}

\begin{proposition}\label{prop:sp-ad-level}
After a Dirichlet twist the form \(h\) in
Lemma~\ref{lem:sp-adjoint} has character \(\eta_E\) and level
\(d\) for \(d=3,7\), or character \(\chi_{-4}\) and level
dividing \(16\) for \(d=4\).
\end{proposition}
\begin{proof}
Let \(r\) denote the discriminant prime. For a rational
finite place \(v\), let \((D_v,N_v)\) be the
Frobenius-semisimplified Weil--Deligne parameter of \(V_h\),
and write \(\overline D_v\) for its image in
\(\operatorname{PGL}_2(\C)\). For a place \(w\mid v\) of
\(E\), \eqref{eq:sp-adjoint} and the local level of \(\rho\)
give
\begin{equation}\label{eq:sp-projective}
   \overline D_v(I_{E_w})=1,\qquad N_v=0 .
\end{equation}
Indeed the inertia of the parameter of \(\rho\) is trivial, and the monodromy on trace-zero endomorphisms is
\(X\mapsto[N_v,X]\). A matrix commuting with every such \(X\)
is scalar and a scalar nilpotent is zero. Restriction to a
finite extension preserves vanishing of monodromy in both
directions. The comparison uses compatibility of the
Weil--Deligne construction with restriction and tensor
operations. At \(v=\ell\) the statement is about potentially
semistable parameters, where the rank-three flag argument of
Proposition~\ref{prop:sp-all-places} gives trivial inertia and
zero monodromy. The equality concerns Weil--Deligne inertia
there, even though the cyclotomic character on Galois inertia
is nontrivial.

\paragraph{Removing scalar inertia.}
For \(v\ne r\) the extension \(E_w/\Q_v\) is unramified or
trivial, so \(D_v(I_{\Q_v})\) consists of scalars. Its scalar
character is invariant under Frobenius. It extends to the
Weil group by assigning a value of one to a chosen lift of
Frobenius, since the quotient by inertia is infinite cyclic.
Via local reciprocity its unit character has finite conductor.
As in Section~\ref{sec:classical}, a global Dirichlet twist
of prime-power conductor cancels the character on units.
Only finitely many primes need this operation. The product
of these twists gives a primitive form unramified outside \(r\).
This uses \eqref{eq:sp-projective} and compatibility of the
local conductor with the primitive level. Every subsequent
twist is supported at \(r\). The determinant on
\(\Z_r^\times\) must now be odd, since all other finite unit
characters are trivial and the weight is odd. The sign at
\(-1\) is unaffected by a square twist.

\paragraph{The two inertia lines.}
Put \(F=\Q_r\), \(L=E_w\). The projective action factors
through \(W_F/I_L=C_2\times\Z\), as in the ramified packet
calculation. Trivial projective inertia would make the
determinant on units a square by the preceding scalar
extension argument, contradicting odd parity. A lift of the
nontrivial projective inertia element has two distinct
eigenlines with eigenvalue ratio \(-1\). All inertia preserves
these lines, with ratio character \(\eta_E|_{I_F}\), and
Frobenius either preserves both or exchanges them. Indeed
commutation in the projective group forces preservation of
the unordered pair of eigenspaces.

If Frobenius preserves both, the Weil representation is a
sum of two characters. Cancel one of their unit characters
by a Dirichlet twist. The other is then the restriction of
\(\eta_E\), so the conductor is \(3,7\) or \(4\), respectively,
with exactly the indicated nebentypus. This is the
principal-series case.

\paragraph{Exchange of the two lines.}
Let \(F'/F\) be the unramified quadratic extension and
\(\tau\) its nontrivial automorphism. The stabilizer of one
line is \(W_{F'}\), so \(D_r\) is induced from a character
\(\vartheta\) of \(F'^\times\). Local reciprocity gives on
\(\mathcal O_{F'}^\times\)
\begin{equation}\label{eq:sp-ratio}
       \vartheta/\vartheta^\tau=\eta_E\circ N_{F'/F}.
\end{equation}
The determinant of this induction is \(\vartheta|_{F^\times}\)
times the unramified quadratic character. This follows by
taking the determinant in the two cosets and using transfer,
which corresponds to \(F^\times\hookrightarrow F'^\times\).
In particular its value at \(-1\) is \(\vartheta(-1)\).

When \(r=3,7\), choose a generator of the Teichm\"uller group
of order \(r^2-1\) and let \(a\) be the exponent of
\(\vartheta\) on that group. The right side of
\eqref{eq:sp-ratio} is the nontrivial quadratic character
on it, since the residue norm is onto. The left side has
exponent \((1-r)a\). Thus
\[
 (1-r)a\equiv (r^2-1)/2\pmod{r^2-1},\qquad
 a\equiv (r+1)/2\pmod{r+1}.
\]
For both primes \(a\) is even, giving \(\vartheta(-1)=1\).
This rules out exchange of the lines at the odd discriminants.

When \(r=2\), the character \(\eta_E=\chi_{-4}\) is trivial
on \(1+4\Z_2\). Equation~\eqref{eq:sp-ratio} makes
\(\vartheta\) invariant under \(\tau\) on
\(U'=1+4\mathcal O_{F'}\). On this group one has
\[
 N_{F'/F}U'=1+4\Z_2,\qquad
 \ker(N_{F'/F}|_{U'})=\{u/u^\tau:u\in U'\}.
\]
To verify both assertions use the logarithm isomorphism on
\(1+4\mathcal O_{F'}\). The trace on \(\mathcal O_{F'}\)
is onto by reduction modulo \(2\). Its kernel is
\((1-\tau)\mathcal O_{F'}\), since this holds in \(\F_4\)
and successive approximation lifts the identity. Explicitly,
subtract a lift of a residue difference from a trace-zero
element and divide by \(2\). The quotient is again trace-zero.
Multiplying by \(4\) gives the assertions in logarithmic
coordinates. Thus \(\vartheta|_{U'}\) descends through the
norm. The resulting finite character of \(1+4\Z_2\) extends
to \(\Z_2^\times=\{\pm1\}\times(1+4\Z_2)\). Twist by a
Dirichlet character cancelling it. Restriction of that twist
to \(F'\) is its composition with the norm, so after twisting
\(\vartheta\) has conductor exponent at most two. The Artin
conductor of its induction has exponent at most four, since
the extension is unramified of residue degree two and the
inertia characters are \(\vartheta,\vartheta^\tau\).
The determinant is trivial on \(1+4\Z_2\) and odd, hence
\(\chi_{-4}\). This proves the stated bound also in the
exchange case.
\end{proof}

\paragraph{Trace polynomials of the adjoint.}
Use the form after the twist in Proposition~\ref{prop:sp-ad-level},
and write \(\eta=\eta_E\). If \(\alpha,\beta\) are its Hecke
roots, then \(\alpha+\beta=a_q(h)\) and
\(\alpha\beta=\eta(q)q^e\). Their quotient is independent of
all the twists made in the proof. Set
\[
              X_q=\frac{a_q(h)^2}{\eta(q)q^e}-2
                 =\alpha/\beta+\beta/\alpha .
\]
At a split prime the adjoint trace is \(X_q+1\), so a match
requires
\[
                        a_q(h)^2\equiv(q^e+1)^2 .
\]
At an inert prime the trace is \(X_q^2-1\). The match gives
\(X_q^2\equiv(q^e+q^{-e})^2\), hence
\begin{equation}\label{eq:sp-ad-signs}
      a_q(h)^2\equiv\eta(q)(q^e+1)^2
          \quad\text{or}\quad
      a_q(h)^2\equiv-\eta(q)(q^e-1)^2 .
\end{equation}
All denominators are units at the coefficient place. The
determinant of the product of the two polynomial differences
in \eqref{eq:sp-ad-signs}, evaluated at \(T_q\) on the full
weight-\(e+1\) space of Proposition~\ref{prop:sp-ad-level},
gives the inert factor \(J_q\). For \(d=4\) take level \(16\),
including the forms of level \(4\). In a split test using the
negative space we include the split adjoint factor separately.
When the full directed definite space is used, the occurrence
result already covers the self-dual case.

\subsection{The spectral test used in all weights}\label{sec:sp-test}

The arguments give the following accounting of the alternatives.
At an inert probe in the above list, nonvanishing of \(S_\ell(e)\)
implies \(\ell\mid C_qJ_qU_q^-\), taking norms of determinants
where necessary. At a split probe using the full definite
space the corresponding product is \(C_qU_q\), with \(U_q\)
as in Section~\ref{sec:lattices}. The alternatives may vary
between different applications of the pointwise estimate. We
record a version in which the representation is specified, for
use when a later argument needs several operators on one vector.

\begin{proposition}\label{input:packet}
Suppose \(E=E_3\), \(e\ge2\) is even and \(\ell>2e+1\).
If \(K_{2e}(\Z)[\ell]\ne0\), some admissible representation
matches the trace at the square of Frobenius at \(2\).
For any such representation its branch gives one of the
following congruences at the chosen place over \(\ell\).
\begin{enumerate}
\item A classical eigenform of weight \(2e+1\), level \(3\) and
character \(\chi_{-3}\) satisfies \(a_2^2\equiv(4^e-1)^2\).
\item A form of weight \(e+1\) with the same level and character
satisfies \(a_2^2\equiv-(2^e+1)^2\) or \(a_2^2\equiv(2^e-1)^2\).
\item The negative space contains a characteristic-zero eigenvector
of \(A_2\) whose eigenvalue is congruent to
\(4(1+4^e+4^{-e})-3\).
\end{enumerate}
In the third case, if the same admissible representation matches
the traces at both primes over \(7\ne\ell\), the vector can be
taken to be an eigenvector of the sum of the two split operators
with eigenvalue congruent to \(14(1+7^e+7^{-e})\).
\end{proposition}
\begin{proof}
Existence follows from Proposition~\ref{prop:selmer} and
Theorem~\ref{thm:pointwise} as at the beginning of the section.
For the classical alternative apply the inert test with
\(\eta(2)=-1\). For a self-dual cuspidal base change use
\eqref{eq:sp-ad-signs} with this same sign. In the remaining
case fix \(\Pi\) attached to \(\rho\chi_\ell^{-1}\) and take
\(v_\Pi\) from Proposition~\ref{prop:sp-occurrence}. By
\eqref{eq:sp-inert} the \(A_2\)-eigenvalue on this vector is
\(4\iota(\tr\rho(\sigma_2))-3\), with \(\sigma_2\) the square
of rational geometric Frobenius. If \(7\ne\ell\), the two
directed eigenvalues on this same vector are
\[
  7\iota(\tr\rho(\sigma_w)),\qquad
  7\iota(\tr\rho(\sigma_{\bar w}))\qquad(w\mid 7)
\]
by \eqref{eq:unitary-normalization}. Lemma~\ref{lem:sp-negative}
now gives the nonzero vector \(v_\Pi^-\) with the same inert
eigenvalue and the same \emph{sum} of split eigenvalues.
Applying \eqref{eq:sp-target} at the matched places proves the
congruences. Lemma~\ref{lem:common} allows us to choose \(\rho\)
matching all three places before making these constructions.
\end{proof}


\section{Integral models and Hecke matrices}\label{sec:lattices}
\subsection{Polynomial coefficients and evaluation}

Let \(L_i\) represent the classes of self-dual Hermitian lattices in
the genus of the standard lattice, with stabilizers \(\Gamma_i\).
Evaluation on adelic representatives identifies the space of algebraic
modular forms with \(\bigoplus_i W^{\Gamma_i}\), where \(W\) is the
representation of highest weight \((e-1,0,1-e)\). For adelic
representatives \(g_i\), put
\(\Gamma_i=G(\Q)\cap g_i K g_i^{-1}\). If \(KhK=\coprod_j h_jK\),
write \(g_i h_j=\gamma_{ij}g_{a(i,j)}k_{ij}\) with
\(\gamma_{ij}\in G(\Q)\) and \(k_{ij}\in K\). Then
\[
       (T_h f)(g_i)=\sum_j R(\gamma_{ij}) f(g_{a(i,j)}),
\]
where \(R\) is the pullback action of \eqref{eq:sp-pullback}.
Changing the factorization multiplies \(\gamma_{ij}\) on the
right by an element of \(\Gamma_{a(i,j)}\), which fixes the
corresponding value of \(f\). The sum is fixed by \(\Gamma_i\)
since this stabilizer permutes the neighbours of \(L_i\).

Put \(u_q=1+q^e+q^{2e}\). On the definite lattice space of
Section~\ref{sec:sp-definite}, let \(U_q\) be the determinant of
\(u_q I-q^{e-1}T_q\), with a coefficient-field norm when needed.
Equation~\eqref{eq:unitary-normalization} gives its required
divisibility property. The Hecke operators at \(q\ne\ell\) preserve
the \(\ell\)-integral polynomial lattices of forms. Indeed we
choose \(g_i\) with trivial \(\ell\)-component and \(h_j\)
supported at \(q\). To make the former choice one needs
only weak approximation at \(\ell\). The Cayley transform of
skew-Hermitian matrices parametrizes a dense open subset of the
unitary group. Each prescribed open local coset meets this subset,
where rational approximation reduces to a vector space.
A rational left translation followed by a right level translation
thus gives the required representative. Then \(\gamma_{ij,\ell}\in K_\ell\), so
both the change of variables and its inverse are integral there.
In particular the other factors of the unitary
determinant are integral at the chosen place. Reduction of this
integral operator suffices for a compatible choice of \(\iota\) and
split place. The classical determinants of Section~\ref{sec:classical}
give the other divisibility property. Both determinants use the full
spaces of forms.

\subsection{The field of Eisenstein integers}

Every positive definite unimodular Eisenstein Hermitian lattice
of rank at most three has an orthonormal basis. In rank \(n\) its
underlying real lattice has covolume \((\sqrt3/2)^n\).
Blichfeldt's Hermite bound in dimension \(2n\) bounds its least norm by
\(\tfrac{\sqrt3}{\pi}\Gamma(n+2)^{1/n}<2\) for \(1\le n\le3\).
The norm is a positive integer, so a norm-one vector splits off.
Induction gives a single class, with stabilizer
\(\mu_6^3\rtimes S_3\).

Put \(k=e-1\). The bidegree-\((k,k)\) quotient by multiples of
\(x\cdot y\) has the asserted highest weight. Indeed, on linear
functions the \(x_i\) form a dual basis and the \(y_i\) a standard
basis for the action \eqref{eq:sp-pullback}. For the upper triangular
Borel the class of \(y_1^k x_3^k\) is a highest weight vector of
weight \((k,0,-k)\), nonzero by evaluation at \(y=e_1,x=e_3\).
The quotient has dimension
\(\binom{k+2}{2}^2-\binom{k+1}{2}^2=(k+1)^3\), exactly the Weyl
dimension for this weight. A monomial passes the diagonal stabilizer
test when its two exponent vectors coincide coordinatewise
modulo 6. Symmetrizing over the permutations and subtracting the
orbit count in bidegree \((e-2,e-2)\) gives the invariant dimension.

For \(q=7,13,19\) there are \(q^2+q+1\) neighbors in a single
split direction. We enumerate integral Eisenstein matrices
\(A\) satisfying \(A^*A=qI\) and
\((\det A)=(q\overline\pi)\), where \(q=\pi\overline\pi\).
At \(\pi\) the row lattice is the inverse image of a plane
modulo \(\pi\). Its row lattice at \(\overline\pi\) is determined by
Hermitian duality. Thus coincident planes give matrices differing
by a left integral unitary automorphism. The \(q^2+q+1\)
distinct representatives \(g=A/\overline\pi\) exhaust the left
cosets for the split double coset of type \((0,0,1)\) at \(\pi\).
Inverting them gives right cosets for that type at \(\overline\pi\):
the two split component matrices are inverse transposes.
The rational isometries in the evaluation formula are therefore
\(g^{-1}\). By \eqref{eq:sp-pullback},
\[
 q^k R(g^{-1})P(x,y)=q^k P(Ax/\bar\pi,\overline A y/\pi)
                    =P(Ax,\overline A y).
\]
Summing gives \(q^k T_{(\bar\pi)}\) in these coordinates.
The swap \(S_0\) conjugates this action to \(q^k T_{(\pi)}\).
We use geometric Frobenius at the place of the operator in
\eqref{eq:unitary-normalization}.

Let \(E\) be the evaluation matrix of the invariant basis and \(B_q\)
its evaluation after the scaled Hecke action. In degrees 12 and 16
the evaluations are at incidence pairs \(x\cdot y=0\). For the
higher degrees in this calculation we use invariant polynomials in the kernel of
\(\sum_i\partial_{x_i}\partial_{y_i}\). In characteristic zero this
harmonic subspace is a direct complement to the multiples of \(x\cdot y\)
of the same bidegree, so one can evaluate at arbitrary pairs.
The rank check for \(E\) verifies that the selected evaluations
determine the matrix. Then
\[
 U_q = \det(u_q E-B_q)/\det E
\]
up to the norm described above. We evaluate the determinant over
\(\Q(\omega)\), with \(\omega^2+\omega+1=0\), and check that
\(E\) is nonsingular and the final certificate is a nonzero integer.
For degree 12 the single row \(q=7\) suffices, and both split
directions give the same unitary evaluation. The classical matrices
are computed with PARI/GP.

\subsection{The field of discriminant minus seven}

For the low degrees the second test uses
\(E_7=\Q(\sqrt{-7})\) and \(q=2\). The complete lattice space
has the two classes of Loeffler \cite[Section 3]{loeffler}, with
stabilizers of orders 48 and 336. In their order with the standard
lattice first, the directed neighbor counts by source class are
\(\left(\begin{smallmatrix}6&1\\7&0\end{smallmatrix}\right)\).
Write \(\alpha=(1+\sqrt{-7})/2\) and choose the split place
\((\alpha)\). For the standard-to-standard blocks we enumerate
integral norm-two matrices of determinant ideal \((2\alpha)\).
The associated left representatives \(A/\bar\alpha\) have local
Smith type \((0,1,1)\) at \((\alpha)\). Their inverses give the
desired right cosets after multiplication by the rational norm-one
scalar \(\alpha/\bar\alpha\). Indeed the type changes first to
\((-1,-1,0)\) and then to \((0,0,1)\). The scalar acts trivially
because the two degrees are equal. The seventh neighbor corresponds to the plane
\(x_1+x_2+x_3=0\) modulo \(\alpha\), as in Loeffler's representative.
Conjugating its reverse changes the split direction back to
\((\alpha)\). The isometry between the conjugate second lattice
and the second lattice transports that neighbor, whose stabilizer
orbit gives all seven neighbors from the second class.

\subsection{The negative lattice and reduction}\label{sec:negative}
The variable interchange is an involution on the coefficient
quotient, since it preserves \(x\cdot y\). Together with conjugation
on lattice classes it induces the linear involution of
Section~\ref{sec:sp-negative}. Take the intersection with its negative
eigenspace before reduction. At every coefficient prime used in
the finite tests \(2\) is invertible, so this is equivalently
the image of the idempotent \((1-S)/2\). At the candidate primes
\(\ell>2^{31}\) the orders of all the displayed stabilizers are
units, so averaging over \(\Gamma_i\) is integral as well. For the negative
space over \(E_3\) a direct dimension count is given in
Section~\ref{sec:quartic}. It will be important there that one
can clear denominators on a lattice over \(\Z\) even when a prime
divides the order of a stabilizer.

For the harmonic model let \(D=\sum_i\partial_{x_i}\partial_{y_i}\)
and \(Q=x\cdot y\). For harmonic \(h\) of bidegree \((a,a)\),
differentiating gives
\[
       D(Q^j h)=j(2a+j+2)Q^{j-1}h .
\]
Induction on the bidegree gives the direct sum decomposition into
these summands over characteristic zero. In bidegree \((k,k)\),
\(k=e-1\), the displayed integers have factors at most \(2k+1\)
for \(1\le j\le k\). Thus the identification with the quotient
also works over the local rings used in the calculation. One can
instead evaluate representatives on \(Q=0\) to eliminate the
multiples of \(Q\) without a projector.

For inert \(q\) the distance-two operator enumerates the lattices
obtained by going through one adjacent non-hyperspecial vertex and
returning along a different edge. Hence
\(qL\subseteq L'\subseteq q^{-1}L\). For the standard lattice in
the single-class cases the corresponding matrices and their
conjugates have denominators dividing \(q\). Multiplication by
\(q^{2e-2}\) clears them in the two sets of variables. This gives
the integral scaled operator used in the tests.


\section{Exact certificates}\label{sec:certificates}

\subsection{From one element to a list of integers}
For a fixed auxiliary field and a specified Frobenius, let
\(D_{e,q}\) be the product of the necessary factors for its
alternatives. Thus a full split test uses \(C_qU_q\) and a
negative-space inert test uses \(C_qJ_qU_q^-\). At a split prime
one can also use a product of the two directed operators on the
negative space, as in Section~\ref{sec:extension}.
After taking norms when required, a prime contributing to
\(K_{2e}(\Z)\) outside the excluded range must satisfy
\begin{equation}\label{eq:gcd}
       \ell\mid \gcd_{q\in\mathcal Q} |D_{e,q}|.
\end{equation}
Indeed Proposition~\ref{prop:selmer} and Theorem~\ref{thm:pointwise}
give the divisibility separately for each \(q\), even if different
representations are used. Cofinite compatibility would be inadequate
for this deduction at our prescribed small primes. The local
arguments of Section~\ref{sec:spectral} give compatibility at those
primes.

\subsection{Exact arithmetic and composite moduli}
Let \(E\) be the matrix of evaluations on a chosen basis, and let
\(B\) be the evaluations of its images under the scaled Hecke
operator. In the column convention the matrix is \(E^{-1}B\).
Thus the shifted determinant at \(u\) is
\[
        \frac{\det(uE-B)}{\det E}.
\]
When only a congruence is needed, take a modulus \(M\) divisible
by all the remaining candidate primes. Working modulo \(M\)
requires \(\det E\) to be a unit. Then the ratio is a unit precisely
when the numerator is a unit, as seen either by reduction at every
prime divisor or by the adjugate identity. Over a split coefficient
ring one must use a reduction compatible with the chosen place
and direction, or check the norm. A nonzero residue at a composite
modulus alone would not suffice.

When an integer determinant is reconstructed by the Chinese remainder
theorem, a modulus larger than twice an absolute upper bound determines
its signed value. For example, for an integral matrix \(H\) one may
use \(\prod_i\lceil(\sum_j|H_{ij}|^2)^{1/2}\rceil\) by Hadamard's
inequality. For an integral endomorphism one may instead bound its
eigenvalues and use the product bound. A modulus for the determinant
of the operator need not suffice for an unnormalized interpolation
numerator. The two quantities must be kept separate.

\subsection{Low-degree calculations over the first field}
\begin{table}[htbp]
\centering
\begin{tabular}{rrrl}
\toprule
Degree & Unitary dimension & Largest prime factor & Auxiliary primes \\
\midrule
12 & 1 & \(271\) & \(7\) \\
16 & 3 & \(13687\) & \(7,13,19\) \\
20 & 6 & \(9496386083\) & \(7,13,19\) \\
24 & 8 & \(300455201\) & \(7,13,19\) \\
28 & 14 & \(42800473\) & \(7,13,19\) \\
32 & 21 & \(25078104767246023\) & \(7,13,19\) \\
\bottomrule
\end{tabular}
\caption{Largest prime factors of the product gcd in the first field.
In degrees 20 and 32 the displayed prime is the only factor above
\(2^{31}\).}\label{tab:first}
\end{table}

For example, in degree 12 the absolute evaluations are
\[
 U_7=13841246952,\qquad
 |C_7|=2651744832098840875904898134016.
\]
Their product is
\(2^{15}3^{19}\cdot 7\cdot 13^5\cdot37\cdot43^3\cdot47^3\cdot61\cdot271^3\).
In degree 16 the gcd is
\(2^{29}3^{31}\cdot23^3\cdot401^3\cdot809\cdot13687^3\).
The exact determinant inputs, including the interpolation matrices
in degrees 20 through 44, are recorded in the computation data.

\subsection{The second-field residues}
We evaluate \(u_2 I-2^{e-1}T_2\) over the appropriate residue
field using invariant polynomial evaluation in each class.
The harmonic decomposition reduces in these characteristics,
since the integers in its contraction formulas are smaller than
\(\ell\). Reynolds projection then gives the reduced invariant
spaces, since the stabilizer orders are units. The interpolation
script checks full rank of both basis matrices.
For the degree-20 coefficient prime the embedding sends \(\alpha\)
to \(5933519184\). In degree 32 the coefficient prime is inert and
the computation uses the quadratic residue extension defined by
\(X^2-X+2\).
PARI/GP verifies primality and these splitting conditions.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
 & Degree 20 & Degree 32 \\
\midrule
Coefficient prime & \(9496386083\) & \(25078104767246023\) \\
Unitary dimension & \(42+6\) & \(171+25\) \\
Unitary determinant residue & \(2342810344\) & \(6640293546618052\) \\
Classical norm residue, label 3 & \(6984862563\) & \(10722217279758814\) \\
Classical norm residue, label 5 & \(6984862563\) & \(10722217279758814\) \\
Classical norm residue, label 6 & \(4335977407\) & \(2808906210861363\) \\
\bottomrule
\end{tabular}
\caption{Second-field tests at \(q=2\). The labels are the three
odd Conrey characters modulo 7.}\label{tab:second}
\end{table}

\subsection*{Degrees 36, 40 and 44}

The first-field product gcd at \(q=7,13,19\) leaves exactly the
five degree--prime pairs in Table~\ref{tab:higher} above \(2^{31}\).
The table also records the full second-field unitary determinant
\(\det(u_2 I-2^{e-1}T_2)=\det(u_2 E-B)/\det E\) modulo each
coefficient prime. Here \(E\) is the interpolation matrix and
\(B\) gives the scaled Hecke images at the same interpolation points.
In row 44a the coefficient prime is inert in \(E_7\), and we work
in the quadratic residue extension as in degree 32. The ratio is
in the prime field. The other four rows use a split embedding.
Both determinants in the ratio are nonzero in every row.

\begin{table}[htbp]
\centering\footnotesize
\setlength{\tabcolsep}{3.7pt}
\begin{tabular}{@{}rlll@{}}
\toprule
Case & Coefficient prime & Dimension & Unitary determinant residue \\
\midrule
36 & \(8361790201\) & \(243+35\) & \(3467204692\) \\
40a & \(9496386083\) & \(333+47\) & \(908674711\) \\
40b & \(552972895573825165951583191\) & \(333+47\) & \(85428122235038989490417844\) \\
44a & \(80348736972167\) & \(444+64\) & \(56828095791580\) \\
44b & \(2789260013036301774436972122687974510453\) & \(444+64\) & \(357678363191676053912554641391631049234\) \\
\bottomrule
\end{tabular}
\caption{Remaining first-field primes and second-field unitary residues.}
\label{tab:higher}
\end{table}

For the classical branch, Table~\ref{tab:higher-classical} records
the norms for the three odd Conrey characters at the same place.
All three are units for each of the five pairs.

\begin{table}[htbp]
\centering\footnotesize
\begin{tabular}{@{}rll@{}}
\toprule
Case & Classical norm residue, labels 3 and 5 & Classical norm residue, label 6 \\
\midrule
36 & \(8181193617\) & \(3335911324\) \\
40a & \(2244264181\) & \(4059375594\) \\
40b & \(503022199228338636276645181\) & \(318255366397901930444512081\) \\
44a & \(75028249770260\) & \(22087277861651\) \\
44b & \(2364521795302586297694936185670312568075\) & \(2332500817079050231561332627243374487900\) \\
\bottomrule
\end{tabular}
\caption{Second-field classical norms at \(q=2\), in the order of
Table~\ref{tab:higher}. The two labels in the middle column have
the same residue in every row.}
\label{tab:higher-classical}
\end{table}

A second implementation in PARI/GP reconstructs the two lattice
classes, their stabilizers and their directed neighbors from the
standard lattice. It constructs the representation by Reynolds
averaging on incidence pairs \(x\cdot y=0\) and reproduces the
unitary determinant residues in Tables~\ref{tab:second}
and~\ref{tab:higher}. The determinant calculations from the
exported matrices give the same residues in PARI/GP and FLINT.

\subsection*{The degrees from 12 through 44}

\begin{proof}[Proof for \(3\le m\le11\)]
Write \(e=2m\). The 2-primary part and the odd primes below \(2^{31}\)
are handled in Section~\ref{sec:selmer}. For any remaining prime
\(\ell>2^{31}\), the bound \(2e<\ell-1\) holds. If the \(\ell\)-primary
part is nonzero, Proposition~\ref{prop:selmer} gives \(S_\ell(e)\ne0\).
The spectral comparisons in Sections~\ref{sec:classical}
through~\ref{sec:sp-split} then make \(\ell\) divide the first-field product
gcd in~\eqref{eq:gcd}. Table~\ref{tab:first} rules this out in degrees
12, 16, 24 and 28. Tables~\ref{tab:second} and~\ref{tab:higher}
list all surviving degree--prime pairs.
For each pair, Tables~\ref{tab:second}, \ref{tab:higher}
and~\ref{tab:higher-classical} give unit determinants in both
branches at the same auxiliary prime \(q=2\) over \(E_7\).
The pointwise estimate now gives \(S_\ell(e)=0\), a
contradiction. This exhausts the prime divisors of the finite group.
\end{proof}


\section{Assembly of the finite certificates}\label{sec:remaining}

Table~\ref{tab:assembly} specifies the fields and primes. In the
first field we work with the full compact space in the lower rows,
then separate the self-dual factors and use the negative space.
A prime in the first-field gcd is removed either by a previously
proved small-prime result or by an invertibility test in a second
field. The pointwise theorem is applied anew in that field.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{ccll}
\toprule
\(m\)&degrees& probes in \(F_3\) & final probe\\
\midrule
\(3\)--\(11\)&\(12\)--\(44\)& split \(7,13,19\) as needed & \(F_7\), directed split \(2\)\\
\(12\)--\(18\)&\(48\)--\(72\)& inert \(2\), split \(7\) & \(F_7\), directed split \(2\)\\
\(19\)--\(25\)&\(76\)--\(100\)& inert \(2\), split \(7\) & \(F_7\), inert \(3\)\\
\(26\)&\(104\)& inert \(2,5\) & \(F_7\), inert \(3\)\\
\(27\)--\(30\)&\(108\)--\(120\)& inert \(2,5\) & \(F_4\), inert \(3\)\\
\(31\)--\(50\)&\(124\)--\(200\)& inert \(2\), split \(7\) & \(F_4\), inert \(3\)\\
\(51\)--\(60\)&\(204\)--\(240\)& common witness at \(2,7\) & \(F_4\), inert \(3\)\\
\bottomrule
\end{tabular}
\caption{Every interval is taken in steps of four in the degree column.
The second-field test is used only if a large candidate remains.}
\label{tab:assembly}
\end{table}

\paragraph{Degrees \(48\) through \(72\).}
Both first-field probes use the full compact spectrum. Their
product gcd covers all candidates as in the lower degrees.
For the directed split probe in \(F_7\), let the scaled matrix
on the two lattice classes be
\(\left(\begin{smallmatrix} A&B\\D&0\end{smallmatrix}\right)\)
and put \(u=1+2^e+2^{2e}\). The archived moduli satisfy
\(\gcd(u,M_e)=1\). Elimination of the second class reduces the
shifted determinant test to \(u^2 I-uA-BD\).
The standard-class ranks for these seven degrees are
\(576,732,915,1125,1365,1638,1944\).
Pintar's archived single-direction matrices and logs supply the
unit tests at each modulus \cite{pintararchive}.
At rank \(1944\) over a composite modulus the recorded
right inverses certify both the evaluation matrix and the
shifted numerator. Right invertibility of a square matrix
over a commutative ring implies unit determinant.
The three classical character calculations use the same
directed Frobenius. All the large first-field factors are
covered by these moduli, as verified by the integer
reconciliation in the data of \cite{MZ,pintararchive}.

\paragraph{Degrees \(76\) through \(104\).}
For \(e=38,40,\ldots,50\) use the two first-field probes above.
For \(e=52\) use the first-field product gcd at the inert probes
\(2,5\), with each product \(C_qJ_qU_q^-\) as in
Section~\ref{sec:sp-test}. In \(F_7\) use only the inert probe \(3\).
The compact enumeration has \(84\) neighbors per vertex; if the
standard class comes first, the counts are
\(\left(\begin{smallmatrix}76&8\\56&28\end{smallmatrix}\right)\).
Evaluate the negative-space operator at
\(u_3^-=3^{4e}+2\cdot3^{2e-2}+1\).
The computation verifies invertibility of the evaluation
matrix and of the shifted operator at the candidate modulus.
The Type II cubic test and both adjoint tests at the same
Frobenius are units as well.
The degree-\(104\) row uses the modulus with the four candidate
primes in the archive, and the rank-\(3339\) compact negative
space. All eight degrees use the odd-discriminant
Selmer input and require no simultaneous trace hypothesis.

\paragraph{Degrees \(108\) through \(120\).}
The first field uses \(2,5\) and the same three-factor products.
The Gaussian test at \(3\) uses the two weight-\(2e+1\)
level-eight determinants, the weight-\(e+1\) level-sixteen
adjoint tests, and the compact negative-space determinant.
Use \(e=54,56,58,60\), respectively, so that the four negative
ranks are \(819,910,1015,1120\).
The certificates in \cite{gaussian} give the full first-field determinants,
their candidate supports and the second-field residues; their
unit checks are modulo the entire \(M_e\).
In both fields the scaling realizes the inert Satake target
of Section~\ref{sec:inert}. The integral accumulation and CRT
reconstruction of the evaluated matrices use bounds on the
absolute integer entries. For each candidate modulus, both
the interpolation determinant and the shifted determinant
are checked to be units. Hence the Gaussian specialization of
the pointwise bound excludes every remaining odd primary part.

\subsection{Degrees 124 through 200}\label{sec:extension}

Here \(e=62,64,\ldots,100\). We give the two calculations over
\(F_3\) and the final one over \(F_4\) for the twenty degrees after
the range of \cite{MZ}. The products at different primes are formed
before taking a gcd. At the split prime we use a product of two
commuting operators. This choice allows us to use
Theorem~\ref{thm:pointwise} separately at each probe.

\paragraph{The split test on the negative space.}
Write \(V_e^-\) for the negative space of
Section~\ref{sec:sp-negative}. Over \(F_3\) we use the rational
structure described in Section~\ref{sec:quartic}. Individual
directed operators act on the full space after scalar extension.
Set \(u=1+7^e+7^{2e}\) and let \(B=7^{e-1}T_{\mathfrak q}\) for one
prime of \(F_3\) above \(7\). The opposite operator
\(B'=7^{e-1}T_{\overline{\mathfrak q}}\) is its adjoint. Indeed,
inversion of the double coset gives the other direction up to a
central translate, trivial here by the class number and the central
weight. These operators commute in the spherical Hecke algebra
and \(SBS=B'\). Define the integer
\[
 Q_7^-=\det\big((uI-B)(uI-B')\mid V_e^-\big).
\]
Only the product needs to preserve \(V_e^-\). For a non-self-dual
cuspidal base change as in Section~\ref{sec:sp-negative}, take the
full-space vector \(v=v_\Pi\) of Proposition~\ref{prop:sp-occurrence}
with eigenvalues \(\lambda,\lambda'\) for \(B,B'\).
The product acts on \(v-Sv\ne0\) by
\((u-\lambda)(u-\lambda')\). A match at the first prime makes
\(u-\lambda\) a nonunit. The other eigenvalue is integral at the
coefficient prime, by the integral lattice. Thus the match implies
\(\ell\mid Q_7^-\), with no congruence required of \(\lambda'\).

For clarity, write \(D(P,t)=|P(t)P(-t)|\) and
\(I(P,t)=|\operatorname{Res}_X(P(X),X^2+t^2)|\).
Let \(P_q,R_q\) be the characteristic polynomials of \(T_q\) on
the full cusp spaces of level three and character \(\chi_{-3}\)
in weights \(2e+1,e+1\), respectively. In this subsection the
recorded integers are
\[
\begin{aligned}
 C_2&=D(P_2,2^{2e}-1),&
 J_2&=I(R_2,2^e+1)D(R_2,2^e-1),\\
 C_7&=D(P_7,7^{2e}+1),&
 J_7&=D(R_7,7^e+1)D(R_7,7^e-1)I(R_7,7^e+1).
\end{aligned}
\]
The inert factors are those of Proposition~\ref{input:packet}.
For \(C_7\) the split trace condition already gives
\(a_7=7^{2e}+1\) modulo the chosen prime. For the adjoint case
the split trace is \(a_7^2/7^e-1\), so equality to the target
gives \(a_7^2\equiv(7^e+1)^2\). The extra factors in the records
only enlarge the candidate support. Write \(U_2^-\) for the
inert determinant of Section~\ref{sec:sp-negative}. For \(\ell>2^{31}\)
the required divisibility is consequently
\begin{equation}\label{eq:extension-gcd}
 K_{2e}(\Z)[\ell]\ne0\quad\Longrightarrow\quad
 \ell\mid G:=\gcd(C_2J_2U_2^-,C_7J_7Q_7^-).
\end{equation}

\paragraph{Integral evaluation and reconstruction.}
In bidegree \((k,k)\), \(k=e-1\), form orbit sums of monomials
\(x^\alpha y^\beta\) with \(\alpha\equiv\beta\) coordinatewise
modulo \(6\) or \(4\), according to the field. Take sums and
differences under interchange of the variables. Evaluate on
integer pairs \(x\cdot y=0\). For a dimension check let \(W_k\)
be the permutation space on these matched monomials before taking
the incidence quotient. The two dimensions are
\[
 \frac1{12}\sum_{\pi\in S_3}
  \left(\tr(\pi)\ \pm\ \tr(S\pi)\right)_{W_k-W_{k-1}},
\]
where the traces count fixed monomials. Indeed multiplication by
\(x\cdot y\) is injective and equivariant. Full evaluation rank
at these dimensions proves the basis assertion. Inert neighbors
are obtained from \(A^*A=q^2 I\) modulo left lattice automorphisms,
omitting matrices divisible by \(q\). At the inert prime the
elementary divisor exponents then have minimum zero and are
symmetric about one by duality, hence are \(0,1,2\).
The counts are \(18\) for \(F_3\) at \(2\), and \(84\) for \(F_4\)
at \(3\). For the split operator there are \(57\) matrices
\(A^*A=7I\) in one direction as in Section~\ref{sec:lattices}.
In each case the scaled action uses the substitutions
\((Ax,\overline A y)\).

Let \(E_\pm\) denote the evaluation matrices. On \(F_3\) recover
the action matrices by solving \(E_\pm X=Y\) with \(Y\) the
corresponding evaluations of the Hecke images. In addition to
the inert action on the negative space the necessary blocks are
\[
 L=(B+B')_{--},\qquad
 N_{+-}=\left(\frac{B-B'}{\sqrt{-3}}\right)_{+-},\qquad
 N_{-+}=\left(\frac{B-B'}{\sqrt{-3}}\right)_{-+},
\]
with the output sign first. The second embedding conjugates the
entries of the first, so the sum and the divided difference have
integer evaluations. Commutativity gives
\[
 4(uI-B)(uI-B')\big|_{V_e^-}=(2uI-L)^2+3N_{-+}N_{+-}.
\]
The computation solves at sixteen nonsingular primes and checks
the reconstructed integral solutions by exact multiplication.
Entrywise divisibility by four is checked before the determinant
is taken.

Here are bounds for repeating the integer reconstruction.
Let \(H=\max\|x\|\|y\|\) over the evaluation pairs in use.
The unscaled evaluation entries have absolute value at most
\(12H^k\), since the signed orbit sums have at most twelve terms.
For the two inert actions use \(12\cdot18(4H)^k\) and
\(12\cdot84(9H)^k\), and for the split sum or divided difference
\(144\cdot57(7H)^k\) suffices. These follow by applying the
similitude identity to both vectors. The entry computations use
split primes below \(2^{23}\), with product greater than twice
the respective bound. A dot product of centered residues has sum
of absolute products at most \(84\cdot 2^{44}<2^{53}\).
Thus ordinary binary64 inner products are exact here, including
partial sums. The supplied code also offers integer inner products.

The unscaled operators have norm bounded by their neighbor counts,
by the triangle inequality for the unitary translates. Thus the
two positive determinants have upper bounds
\[
 (2^{4e}+19\cdot2^{2e-2}+1)^{d_3},
 \qquad (u+57\cdot7^{e-1})^{2d_3},
 \qquad d_3=\dim V_e^-(F_3).
\]
Positivity follows from strict domination of each operator norm
by its shift. The first \(n_2,n_7\) determinant primes in the
respective computations have product greater than twice these
bounds. All residues and two additional check primes for each
integer are retained.

\paragraph{Reduction to one Gaussian modulus.}
For positive integers \(x,y\) let \(s(x,y)\) be the result of
repeatedly dividing \(x\) by \(\gcd(x,y)\) until coprime to \(y\).
For odd \(r>1\) put
\[
 b_r=\left|\operatorname{num}\left(
 \frac{2\cdot3^{r-1}}{r}B_r(1/3)\right)\right|,\qquad
 H_e=b_{e+1}b_{2e+1}.
\]
Take \(W=\gcd(G,H_e)s(G,H_e)\). Remove the recorded powers of
primes at most \(5\,000\,000\) from \(W\), leaving \(M\).
Writing \(R\) for their product, the checks are
\(MR=W\) and \(s(G,MR)=1\). This procedure preserves all prime
divisors of \(G\) above the cutoff in \(M\), without using any
conjecture about Bernoulli support.

At the inert prime \(3\) over \(F_4\) let \(P_4',P_8'\) be the
characteristic polynomials of \(T_3\) on the full weight-\(2e+1\)
cusp spaces of level eight and characters \(\chi_{-4},\chi_{-8}\).
Let \(R'\) be the corresponding polynomial in weight \(e+1\),
level sixteen and character \(\chi_{-4}\). The three residues
in order are those of
\[
 D(P_4',3^{2e}-1),\qquad D(P_8',3^{2e}+1),\qquad
 I(R',3^e+1)D(R',3^e-1).
\]
The signs use \(\chi_{-4}(3)=-1\) and \(\chi_{-8}(3)=1\).
Write \(E\) for the Gaussian negative evaluation matrix, \(Y\)
for the evaluation of \(3^{2e-2}A_3\), and
\[
 d=\det E,\qquad n=\det((3^{4e}+2\cdot3^{2e-2}+1)E-Y),
 \qquad V=n d^{-1}\pmod M.
\]
In every row the three classical residues and \(d,n,V\) are
units modulo \(M\). This computation uses determinants over
\(\Z/M\Z\), optionally by recombination from coprime factors.
In particular no primality assumption on \(M\) enters the
division. At every prime above the cutoff dividing \(G\), both
Gaussian alternatives and the adjoint case are excluded at
the same probe, as required.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rrrrrrrrr}
\toprule
\(2e\)&\(d_3\)&\(d_4\)&\(n_2\)&\(n_7\)&\(\#G\)&\(\#M\)&\(s\)&\(V\bmod 10^8\)\\
\midrule
124 & 550 & 1240 & 2312 & 6491 & 2287 & 231 & 30 & 86551815 \\
128 & 605 & 1360 & 2626 & 7370 & 2383 & 239 & 33 & 83359895 \\
132 & 660 & 1496 & 2954 & 8291 & 2884 & 233 & 35 & 54963900 \\
136 & 726 & 1632 & 3348 & 9397 & 2741 & 261 & 34 & 99040208 \\
140 & 792 & 1785 & 3759 & 10552 & 3165 & 270 & 35 & 06449974 \\
144 & 858 & 1938 & 4189 & 11758 & 3197 & 266 & 35 & 98658404 \\
148 & 936 & 2109 & 4696 & 13183 & 3722 & 290 & 35 & 02359187 \\
152 & 1014 & 2280 & 5225 & 14668 & 3522 & 281 & 42 & 11789849 \\
156 & 1092 & 2470 & 5775 & 16212 & 4371 & 300 & 39 & 56354182 \\
160 & 1183 & 2660 & 6417 & 18013 & 3906 & 308 & 42 & 16198134 \\
164 & 1274 & 2870 & 7083 & 19884 & 4682 & 331 & 38 & 09513963 \\
168 & 1365 & 3080 & 7774 & 21824 & 4844 & 318 & 44 & 62757968 \\
172 & 1470 & 3311 & 8571 & 24062 & 5299 & 345 & 42 & 26506129 \\
176 & 1575 & 3542 & 9397 & 26380 & 5448 & 363 & 42 & 96906111 \\
180 & 1680 & 3795 & 10251 & 28778 & 6028 & 354 & 44 & 74788845 \\
184 & 1800 & 4048 & 11228 & 31519 & 6058 & 380 & 44 & 75457209 \\
188 & 1920 & 4324 & 12236 & 34351 & 6662 & 396 & 44 & 50825351 \\
192 & 2040 & 4600 & 13278 & 37275 & 6907 & 398 & 44 & 10264492 \\
196 & 2176 & 4900 & 14458 & 40588 & 7461 & 413 & 46 & 09212194 \\
200 & 2312 & 5200 & 15675 & 44005 & 7050 & 416 & 51 & 24675583 \\
\bottomrule
\end{tabular}
\caption{Negative dimensions over the two fields, numbers of
determinant primes, decimal lengths of \(G,M\), and number \(s\)
of small odd primes checked. The last column identifies the least
nonnegative representative of \(V\) by its last eight digits.
The full residues in the version-1 supplement \cite{MZ200}, at
\texttt{anc/extension/data}, are used in all unit tests.}\label{tab:extension}
\end{table}

\paragraph{Additional checks at small primes.}
The proof uses \cite{hart} for odd primes below \(2^{31}\).
Independently, the records cover all odd primes \(p\le2e+1\)
and all odd primes removed in \(R\). For \(a=(-e\bmod p-1)\)
use the norm for \(a=0\). For \(2\le a\le p-3\), reflection and
Herbrand suffice unless
\(\sum_{x=1}^{p-1}x^a\equiv pB_a\equiv0\bmod p^2\).
The power sum identity follows from Faulhaber's formula, since
the denominators through index \(a\) are prime to \(p\).
There are exactly five exceptions. The entries below are
\((q,z,T)\) for the circular-unit criterion of
Section~\ref{sec:fixed-components} at index \(a\).
\[
\begin{array}{rrr|rrr|rrr}
 2e&p&a&q&z&T&q'&z'&T'\\ \hline
144&59&44&709&551&662&827&671&440\\
148&67&58&269&16&249&1609&173&25\\
152&37&32&149&16&142&223&64&98\\
156&103&24&619&64&592&1031&1024&107\\
188&157&62&1571&1024&559&3769&1397&580
\end{array}
\]
In each case \(z\) has order \(p\) and
\[
 T=\left(\prod_{x=1}^{(p-1)/2}
 (z^x-z^{-x})^{[x^{-a}]_p}\right)^{(q-1)/p}\ne1\pmod q,
\]
where brackets denote the least positive residue. The same test
holds at \(q'\). This uses only the unit criterion, independently
of any conclusion about the finite \(K\)-groups.

\paragraph{Extent of the computation.}
The two batches overlap at degree \(160\), where the retained
scalars coincide. The cluster records include exact multiplication
checks of the solved operators, a further split-prime evaluation,
and a second evaluation of both Gaussian determinants over the
whole composite modulus from the saved matrices. The compressed
supplement contains the scalar data, the determinant residue lists
and code to regenerate the matrices. It omits the large matrices.
In the source supplement to version~1 \cite{MZ200},
\texttt{anc/extension/check.py} verifies the scalar deductions and Table~\ref{tab:extension} from those data.
The checks include the size bounds, every stored determinant
residue, prime support, small-prime calculations and the Gaussian
unit identities. The full integers \(U_2^-\) also agree in all
twenty degrees with \((-1)^{d_3}\) times the inert determinants
in \cite{pintar200data}. The split test in \cite{pintar200}
uses a different operator. To recompute the input determinants
themselves, use \texttt{classical.py --hecke} and
\texttt{rebuild.py} as described in the supplement. The scalar
checks alone do not reconstruct the input matrices.


\subsection{Degrees 204 through 240}\label{sec:k240}

For \(e=102,104,\ldots,120\), we use two operators on the same
negative space over \(F_3\), followed by an inert test over \(F_4\).
The degree-\(204\) calculation is also a control against the archived
degree-\(204\) data; the other nine degrees are the new targets.
Unlike Section~\ref{sec:extension}, this calculation uses the sum of
the two split directions and retains the branch of a single admissible
representation when combining the probes.

\paragraph{A branchwise candidate product.}
Retain \(C_2,C_7,J_2,J_7\) from Section~\ref{sec:extension}, with
their definitions by the full classical cusp spaces. On the integral
negative lattice \(\Lambda_e\) of Section~\ref{sec:quartic}, set
\[
\begin{aligned}
 u_e&=16^e+4^{e-1}+1,&
 M_2&=u_eI-4^{e-1}A_2,\\
 v_e&=2(49^e+7^e+1),&
 M_7&=v_eI-7^{e-1}(T+\bar T).
\end{aligned}
\]
Here \(T,\bar T\) are the two directed split operators at \(7\).
Both scaled operators preserve \(\Lambda_e\), by the integral
lattice arguments in Sections~\ref{sec:quartic} and
\ref{sec:quartic-mixed}.
Choose the two recorded pairs of positive integers \((a_i,b_i)\) and put
\[
\begin{aligned}
 \delta_i&=\det(a_iM_2-b_iM_7\mid\Lambda_e),\\
 g_C&=\gcd(C_2,C_7),\qquad g_J=\gcd(J_2,J_7),\\
 g_D&=\gcd(|\delta_1|,|\delta_2|),\qquad G_e^*=g_Cg_Jg_D.
\end{aligned}
\]
The pairs are the last two consecutive continued-fraction approximants
to \(v_e/u_e\) satisfying the strict spectral inequalities below;
in particular \(|a_1b_2-a_2b_1|=1\). Their exact values are included
with the determinant certificates.

For every prime \(\ell>2^{31}\),
\begin{equation}\label{eq:k240-branch-support}
 K_{2e}(\Z)[\ell]\ne0\quad\Longrightarrow\quad\ell\mid G_e^*.
\end{equation}
Indeed Proposition~\ref{prop:selmer} and Lemma~\ref{lem:common}
give one admissible \(\rho\) matching all the residual traces for
\(F_3\) at a single coefficient prime. Classify this fixed
representation as in Proposition~\ref{input:packet}. In the classical
branch the same eigenform supplies the tests at \(2\) and \(7\),
so \(\ell\mid C_2,C_7\). In the adjoint branch the same lower-weight
form gives \(\ell\mid J_2,J_7\); the additional factors in \(J_7\)
only enlarge its support. In the remaining branch,
Proposition~\ref{prop:sp-occurrence} and Lemma~\ref{lem:sp-negative}
give one nonzero common eigenline in the negative space. The matches
at \(2\) and at \emph{both} places above \(7\) make the eigenvalues
of \(M_2,M_7\) on this line nonunits at that coefficient prime.
Scale a vector on the common line to be primitive in the integral
lattice over the valuation ring, as in Section~\ref{sec:sp-negative}.
Its reduction is a nonzero vector killed by both operators.
Consequently \(\ell\mid\delta_i\) for each \(i\), proving
\eqref{eq:k240-branch-support}.

Two separate applications of the pointwise inequality would not suffice
to keep the branch or the eigenline fixed. The branchwise gcds exclude
cross-branch matches such as a classical factor at \(2\) paired with an
adjoint factor at \(7\). The integer \(G_e^*\) is a sufficient candidate
product; no minimality assertion is intended. In particular it is not
the integer \(\gcd(C_2J_2U_2^-,C_7J_7Q_7^-)\) of
\eqref{eq:extension-gcd}: the new compact test uses mixed determinants
of the split \emph{sum}, rather than the former split product.

\paragraph{Exact reconstruction of the mixed determinants.}
The first-field computation constructs only the negative-space matrices.
Integer incidence evaluations give an evaluation matrix \(E_-\)
and evaluated images \(Y_2,Y_7\). The latter is the image under
\(7^{e-1}(T+\bar T)\), not under one directed operator.
The recovered integral matrices \(X_2,X_7\) satisfy
\[
                E_-[X_2\mid X_7]=[Y_2\mid Y_7]
\]
by exact multiplication over \(\Z\). Entrywise reconstruction uses
the polynomial height bounds from Section~\ref{sec:extension}, split
primes below \(2^{23}\), and a held-out prime. A second reconstruction
and a full-space evaluation at a further prime verify the same identity.
The two shifted matrices used for \(\delta_i\) are therefore
\[
                (a_iu_e-b_iv_e)I-a_iX_2+b_iX_7.
\]

Write
\[
 r_i=a_iu_e-b_iv_e,\qquad
 h_i=18a_i4^{e-1}+114b_i7^{e-1},\qquad d_3=\dim V_e^-(F_3).
\]
The neighbor-count norm bounds give
\(\|(a_iM_2-b_iM_7)-r_iI\|\le h_i\).
Each recorded pair satisfies \(|r_i|>h_i\), so
\begin{equation}\label{eq:k240-det-bound}
 0<(|r_i|-h_i)^{d_3}\le |\delta_i|
       \le (|r_i|+h_i)^{d_3},\qquad
 \operatorname{sgn}(\delta_i)=\operatorname{sgn}(r_i)^{d_3}.
\end{equation}
The integer bounds are used before reconstruction. For each row, the
product of its \(n_i\) distinct 59-bit determinant primes exceeds
\(2(|r_i|+h_i)^{d_3}\). Signed CRT consequently determines
\(\delta_i\) uniquely. The records contain all modular residues,
the CRT product size, the sign, the integers \(a_i,b_i,r_i,h_i\),
and two further unused prime-residue checks per determinant. The
extra checks are recomputed with both operators reduced before the
linear combination is assembled. The small linear combinations
reduce the determinant height; the support argument remains the
common-eigenline argument above.

\paragraph{A scheduled Gaussian modulus and actual support coverage.}
For odd \(r>1\), use
\[
 b_r=\left|\operatorname{num}\left(
       \frac{2\cdot3^{r-1}}rB_r(1/3)\right)\right|.
\]
Let \(M_e^*\) be \(b_{e+1}b_{2e+1}\) with \emph{all} powers of
every prime at most \(5\,000\,000\) removed. This is a provisional
choice used to schedule the Gaussian computation; its support is
not assumed to contain the actual candidates. It differs from the
construction of \(M\) from the old \(G\) in Section~\ref{sec:extension}.

After computing \(G_e^*\), the certificate removes from it all
powers of primes supported on \(M_e^*\), then trial-divides the
remainder through \(5\,000\,000\). Writing \(\mathcal S_e\) for
the resulting list of odd primes, augmented by all odd primes
at most \(2e+1\), it verifies
\begin{equation}\label{eq:k240-cover}
             s\left(G_e^*,\,2M_e^*\prod_{p\in\mathcal S_e}p\right)=1,
\end{equation}
where \(s\) is repeated gcd stripping as in Section~\ref{sec:extension}.
Thus every actual candidate above the cutoff divides \(M_e^*\);
any prime factor of \(G_e^*\) absent from the two Bernoulli numerators
is instead accounted for among the checked small primes.
No conjectural Bernoulli-support assertion enters
\eqref{eq:k240-cover}.

\paragraph{The Gaussian numerator certificate.}
At the inert probe \(3\) over \(F_4=\Q(i)\), retain the three
classical integers of Section~\ref{sec:extension}, denoting them
by \(C_{4,3},C_{8,3},J_{4,3}\) in the order displayed there.
They use the full level-eight spaces in weight \(2e+1\) and
the full level-sixteen space in weight \(e+1\).
The classical matrices in this batch are computed from modular
forms of fixed low weight: products of their exact integral
\(q\)-expansions give a triangular basis of the target space,
whose dimension is independently checked. The Hecke matrices
are then formed from the coefficients. Independent modular
calculations at \(1000003\) and \(1000033\), including three
additional Hecke coefficients, check the determinant values.

Let \(E_{\mathrm G}\) be the Gaussian negative-space evaluation matrix and
\(Y_3\) the evaluations after the action of \(3^{2e-2}A_3\).
Set
\[
 u_3=3^{4e}+2\cdot3^{2e-2}+1,\qquad
 N_{3,e}=\det(u_3E_{\mathrm G}-Y_3)\pmod{M_e^*}.
\]
The fourth residue in this batch is this \emph{unnormalized numerator},
not the earlier residue \(V=\det(u_3E_{\mathrm G}-Y_3)/\det E_{\mathrm G}\).
The four unit tests are exactly
\begin{equation}\label{eq:k240-four-units}
 \gcd(C_{4,3},M_e^*)=\gcd(C_{8,3},M_e^*)=
 \gcd(J_{4,3},M_e^*)=\gcd(N_{3,e},M_e^*)=1.
\end{equation}

For clarity, no separate computation of \(\det E_{\mathrm G}\) is needed
in this batch. Its being a unit follows from the fourth test.
Fix a prime \(\ell\mid M_e^*\), so that
\(\ell>5\,000\,000>2e+1\). The polynomial integral model
over \(\Z_\ell\) supplies a full negative lattice preserved by
\(3^{2e-2}A_3\), since the 84 distance-two neighbors have
denominators cleared by \(3\) in both variables. Let \(A\) be
its integral matrix in a lattice basis. The integral orbit-sum
polynomials used for the computation have a coordinate matrix
\(C\) in that basis, and evaluation at the integral incidence
pairs has a matrix \(F\). Both are integral at \(\ell\), and
\[
 E_{\mathrm G}=FC,\qquad Y_3=FAC,\qquad
 N_{3,e}=\det F\,\det(u_3I-A)\,\det C .
\]
If \(N_{3,e}\) is a unit, all three factors are units. Thus both
\(\det E_{\mathrm G}\) and the genuine shifted-operator determinant are
units. This proves the needed spectral exclusion while allowing
the evaluation polynomials initially to span a nonsaturated
sublattice. It also explains why the stored numerator must not
be labeled as the old normalized \(V\).

The entries of \(E_{\mathrm G},Y_3\) are recovered with strict integer
height bounds and a held-out prime before reduction modulo
\(M_e^*\). A second pass reverses the neighbor order, conjugates
the embedding and changes the monomial indexing and CRT assembly;
it agrees on every stored shifted-matrix block. The modulus is
split into two coprime parts without a primality assumption.
Each numerator determinant is computed twice, with rows and
columns simultaneously reversed in the replica, and the two
results agree on each part. CRT gives the residue in
\eqref{eq:k240-four-units} over the whole modulus.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrrr}
\toprule
\(2e\)&\(d_3\)&\(d_4\)&\(n_1\)&\(n_2\)&
\(\#G_e^*\)&\(\#M_e^*\)&\(\#\mathcal S_e\)&
\(N_{3,e}\bmod10^8\)\\\midrule
204&2448&5525&16211&16193&8849&421&51&37397260\\
208&2601&5850&17637&17527&7707&451&46&85607530\\
212&2754&6201&19002&18932&9774&466&47&06612795\\
216&2907&6552&20474&20339&9342&449&52&43247700\\
220&3078&6930&21987&21937&10428&491&47&44914850\\
224&3249&7308&23845&23590&9670&496&49&29653717\\
228&3420&7714&25377&25229&12198&497&54&58707032\\
232&3610&8120&27427&27208&10250&530&51&17960524\\
236&3800&8555&29091&29072&12973&529&52&66470264\\
240&3990&8990&31030&31056&12328&525&54&41028358\\
\bottomrule
\end{tabular}
\caption{The new normalization for degrees 204--240.
Here \(d_3,d_4\) are negative dimensions, \(n_i\) counts the
main determinant primes for \(\delta_i\), and \(\#G_e^*,\#M_e^*\)
denote decimal lengths. The last column gives the last eight
digits of the least nonnegative \emph{numerator} residue modulo
\(M_e^*\). All four gcds in \eqref{eq:k240-four-units} and every
support check \eqref{eq:k240-cover} equal one in each row.
Full integers and residues, not their identifying suffixes,
are used in the tests.}\label{tab:extension240}
\end{table}

\paragraph{Small primes and conclusion.}
The 2-primary part vanishes as in Section~\ref{sec:selmer}, and
\cite{hart} handles every odd prime below \(2^{31}\).
The records additionally verify every prime in \(\mathcal S_e\)
by the reflection and circular-unit procedure of
Section~\ref{sec:extension}. The only zero power-sum rows are
\((2e,p,a)=(216,131,22)\) and \((224,37,32)\).
Their two circular-unit triples \((q,z,T)\) are, respectively,
\[
 \begin{array}{c|rrr|rrr}
 216&787&64&373&1049&256&787\\
 224&149&16&142&223&64&98.
 \end{array}
\]
All four values of \(T\) are nontrivial, as required.
For any remaining prime \(\ell>2^{31}\),
\eqref{eq:k240-branch-support} and \eqref{eq:k240-cover} give
\(\ell\mid M_e^*\). Apply the Gaussian specialization of
Theorem~\ref{thm:pointwise} at the inert probe \(3\).
The three classical unit tests and the compact numerator unit
test exclude every branch at that same probe, a contradiction.
Hence \(K_{2e}(\Z)=0\) for all ten values of \(e\) above.

\paragraph{Record and verification.}
The batch is identified by attempt
\texttt{20261230-012700-68fb6e5a} and report job \texttt{39153508}.
The archive \texttt{K4M\_to240\_report.tar.gz} has SHA-256
\begin{quote}\small\ttfamily
b054113a7632677df12ebdb02a91cdfb232c2ab40c8eaaa72bd9044cfb374327.
\end{quote}
The degree-\(204\) control agrees exactly with the archived
classical rows, mixed determinant hashes and Gaussian numerator.
There are 54 successful stage receipts per degree, 540 in total.
The report includes source, plans, scalar data, determinant
residue blocks, held-out checks and chained receipts. The
large operator files and streamed Gaussian matrix blocks are
not included in this compact return package; the latter were
hashed before retirement and can be regenerated from the source
and selected points. A local audit checked the included hashes
and all receipts, and repeated the scalar gcds, normalization
identities, size inequalities, extra stored residues and support
coverage. It did not regenerate the large matrices or recompute
their determinants. These are ordinary exact computational
certificates, separate from the published degree-\(200\) range.


\subsection{Conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:vanishing}]
The cases \(m=1,2\) are \cite{rognes,dekm}. Suppose \(3\le m\le60\).
By finiteness and Section~\ref{sec:selmer}, any nonzero group in
the range gives a prime \(\ell>2^{31}\) and \(S_\ell(2m)\ne0\).
All the probes in Table~\ref{tab:assembly} are distinct from
\(\ell\), and \(2e\le240<\ell-1\). For \(m\le50\), equation~\eqref{eq:gcd} forces
\(\ell\) to survive the first field. For \(m\le11\) this is
excluded by the second-field tests of Section~\ref{sec:certificates}
whenever there is a survivor. For \(12\le m\le50\) the computations
in this section give a unit at the second-field probe modulo every
surviving prime. For \(51\le m\le60\), the common-representation
argument in Section~\ref{sec:k240} places every remaining prime in
the support of \(G_e^\ast\), and the Gaussian numerator unit tests
exclude that support. Each case contradicts the corresponding
Selmer and spectral comparison. The class-group assertion follows from
Proposition~\ref{input:comparison}.
\end{proof}

\paragraph{A second deduction using the odd discriminants only.}
Pintar's Theorem~1 \cite{pintar200} assumes the pointwise statement
for \(E_3,E_7\), level parameter \(2\), trivial character, coefficient
ring \(\Z_\ell\), even \(2\le e\le100\) and prime \(\ell\ge 2^{31}\).
These parameters satisfy every inequality of
Theorem~\ref{thm:pointwise}. Thus that theorem together with
\cite[Thm.~1]{pintar200} gives another deduction of the subrange through degree \(200\),
without the Gaussian specialization. Pintar obtains a
common residual witness in this range by interpolation and uses a
different second-field space. The two deductions share the
odd-discriminant Selmer theorem and some of the earlier arithmetic.

\paragraph{Scope of verification.}

Lean checks the degree-12 product and the degree-16 gcd from
recorded characteristic polynomials. In degrees 20, 24, 28, 32,
36, 40 and 44, it checks the gcd identities from recorded determinant
evaluations. In the second field, Lean~4.33.1 checks invertibility
of the assembled \(u_2 E-B\) in degrees 32 and 36 and at both
degree-40 coefficient primes. It also checks the two blocks of \(E\)
in degrees 32 and 36. This verifies parts of the finite arithmetic.
The full theorem has not been formalized in Lean. The source results used in Sections~\ref{sec:pointwise}
and~\ref{sec:lifting} and the finite determinant calculations have
different verification procedures.


\section{An explicit bound for the radical in every weight}
\label{sec:quartic}

We refine the one-prime estimate of \cite[Thm.~1.2]{note} by
pairing opposite Hecke roots. In this section subscripts on the
determinants denote the varying weight rather than the probe.

For even \(e\ge2\) put \(R_e=\operatorname{rad}|K_{2e}(\Z)|\), the
product of the distinct prime divisors, with empty product one.  We use
the field \(E=\Q(\sqrt{-3})\) throughout this section.  The only
spectral input is Proposition~\ref{input:packet} at the inert prime \(2\), with
\(N=2\) and trivial character in the Selmer problem.  The finite
calculation Theorem~\ref{thm:vanishing} will enter only in the last step.

\begin{theorem}\label{thm:quartic}
Let \(a=\lfloor(e-1)/6\rfloor\) and
\(d_e=a(a+1)(e-4a-2)/4\).  For every even \(e\ge2\),
\begin{equation}\label{eq:quartic-explicit}
\begin{split}
 \log R_e &\le (2e+1)\log 4+(e-2)\log(4^e+1)\\
 &\hspace{17mm}{}+d_e\log(16^e+19\cdot4^{e-1}+1).
\end{split}
\end{equation}
In particular \(\log R_e<e^4/152\) for all such \(e\).
\end{theorem}

\subsection{The three factors at the inert prime}

Write \(S_j=S_j(\Gamma_0(3),\chi_{-3})\), with the usual arithmetic
normalization of \(T_2\).  Define
\[
\begin{aligned}
 C_e&=\det\bigl(T_2^2-(4^e-1)^2I\mid S_{2e+1}\bigr),\\
 J_e&=\det\bigl((T_2^2+(2^e+1)^2I)(T_2^2-(2^e-1)^2I)\mid S_{e+1}\bigr).
\end{aligned}
\]
Put \(k=e-1\), \(\mathcal O=\Z[\zeta_3]\) and
\[
 \mathcal P_k=\mathcal O[x_1,x_2,x_3,y_1,y_2,y_3]_{(k,k)}
       /(x\cdot y)\mathcal O[x,y]_{(k-1,k-1)} .
\]
The subscripts specify the two degrees. Use the pullback action
\eqref{eq:sp-pullback}, the stabilizer
\(\Gamma=\mu_6^3\rtimes S_3\) and the linear swap \(S(x,y)=(y,x)\).
Let \(V_e^-\) be the rational space of \(\Gamma\)-invariants with
\(S=-1\) in the same quotient over \(E\), taking the fixed part for
coefficient conjugation.  Let \(A_2\) be the unnormalized distance-two
operator on hyperspecial vertices.  Set
\[
 c_e=4^{e-1},\qquad u_e=16^e+c_e+1,\qquad
 M_2=u_e I-c_e A_2,\qquad U_e=\det(M_2\mid V_e^-).
\]

For \(\ell>2e+1\), a prime dividing \(R_e\), the comparison in
Proposition~\ref{prop:selmer} and
the pointwise input apply without a fixed lower cutoff for \(\ell\).
Indeed \(\ell\ge7\), \(\ell-1\nmid 2e\), the class number of \(E\) is one,
\(2\) is prime to its discriminant, and ramification at \(3\) excludes
\(E\subset\Q(\zeta_\ell)\).  The chosen element is the square of a
rational geometric Frobenius at \(2\).  Its target is
\(t=1+4^e+4^{-e}\).  The two classical alternatives of
Proposition~\ref{input:packet} give a zero modulo a prime above \(\ell\) of one
of the polynomials defining \(C_e,J_e\). In the third alternative
we already have a nonzero vector in \(V_e^-\otimes_\Q\C\)
with \(A_2\)-eigenvalue \(\alpha_2\equiv 4t-3\). On this line the
\(M_2\)-eigenvalue satisfies
\[
       u_e-c_e\alpha_2\equiv u_e-4^{e-1}(4t-3)=0.
\]
Once integrality is established this proves
\begin{equation}\label{eq:quartic-support}
     \ell>2e+1,\quad \ell\mid R_e\quad\Longrightarrow\quad
                  \ell\mid C_eJ_eU_e .
\end{equation}
Only a single Galois element was used here.

\subsection{The integral lattice and its dimension}

The lattice \(\Lambda_e=V_e^-\cap\mathcal P_k\) has full rank.
Indeed the relation has a monic leading monomial, and the invariant
conditions are stable under coefficient conjugation, which permutes
the elements of \(\Gamma\).  Every distance-two neighbour \(L'\) of
\(L=\mathcal O^3\) satisfies \(2L\subseteq L'\subseteq 2^{-1}L\).
In the single lattice class model of Section~\ref{sec:lattices}, a unitary
matrix carrying \(L\) to \(L'\) thus has denominators cleared by \(2\),
as does its conjugate.  Consequently \(2^{2k}A_2\) preserves the integral
module of invariants.  Conjugating neighbours permutes them, so the
sum commutes both with \(S\) and with coefficient conjugation.
Thus \(c_e A_2\) preserves \(\Lambda_e\), with no averaging denominator.
The distance-two double coset is self-inverse and has
\((2^3+1)2=18\) right cosets.  The invariant inner product makes the
individual unitary translations isometries, so \(A_2\) is self-adjoint
of norm at most \(18\).  In particular
\[
 0<16^e-17c_e+1\le\lambda(M_2)\le 16^e+19c_e+1 .
\]

For completeness we compute the dimension before estimating the
determinant.  A diagonal-invariant monomial \(x^\alpha y^\beta\) is
specified by \(\delta=(\alpha-\beta)/6\in\Z^3\) with sum zero and by
\(b_i=\min(\alpha_i,\beta_i)\).  If the positive entries of \(\delta\)
sum to \(j\), the \(b_i\) sum to \(k-6j\).  Swapping variables negates
\(\delta\) and fixes \(b\).  In degree \((k,k)\) take the trace of
\[
 \frac1{12}\sum_{\pi\in S_3}(\pi-S\pi)
\]
on these monomials, then subtract the same trace in degree
\((k-1,k-1)\), since multiplication by \(x\cdot y\) is equivariant
and injective.  The terms with \(\delta=0\) cancel.  A three-cycle
fixes no other \(\delta\) even after composition with \(S\).
For a transposition, whether or not followed by \(S\), each eligible
\(\delta\) leaves \(\lfloor(k-6j)/2\rfloor+1\) choices of \(b\) when
\(k\ge6j\).  This count is unchanged on replacing the odd \(k\)
by \(k-1\).  For the identity there are \(6j\) vectors of positive
sum \(j>0\), by separating the cases of one or two positive entries.
The difference in the numbers of \(b\)'s is \(k-6j+1\).  Hence
\[
 \dim V_e^-=\frac12\sum_{j=1}^a j(e-6j)
     =d_e=\frac{e^3}{432}+O(e),\qquad d_e<\frac{e^3}{432}.
\]
The inequality follows by substituting \(e=6a+2,6a+4,6a+6\).
In particular \(U_e\) is a positive integer bounded above by
\((16^e+19c_e+1)^{d_e}\).

\subsection{A square saving in the classical factors}

For odd \(j\ge3\) one has
\(\dim S_j\le\lfloor j/3\rfloor-1\).  In fact if a nonzero form \(f\)
vanishes to order at least \(h=\lfloor j/3\rfloor\) at infinity,
take the product of the four translates of \(f^2\) over
\(\Gamma_0(3)\backslash\mathrm{SL}_2(\Z)\).  This is a nonzero
level-one form of weight \(8j\).  The three translates at the other
cusp contribute order at least \(2\) in total, since that cusp has
width three and its stabilizing translation has trivial character.
The order is at least \(2h+2>8j/12\), contrary to the valence
formula.  Applying the dimension bound twice gives
\(\dim S_{2e+1}+\dim S_{e+1}\le e-2\).

The characteristic polynomial of \(T_2\) on each of these spaces
is integral by the algebraic integrality of Hecke eigenvalues and
Galois stability of the space with rational character.  Its roots
are purely imaginary because \(T_2^*=\chi_{-3}(2)T_2=-T_2\).
Thus it has the form \(X^s H(X^2)\) with \(H\in\Z[X]\) and \(H(0)\ne0\).
For either even polynomial defining the determinants above, the
nonzero roots contribute the square of an integer, by taking the
resultant with \(H\) in the squared variable.  At zero the factor
in either determinant is \(-(4^e-1)^2\).  It follows that
\(\lvert C_e\rvert\) and \(\lvert J_e\rvert\) are integer squares.

By the Ramanujan bound for classical forms \cite{deligne74},
in weight \(2e+1\) one has \(a_2^2=-b\) with \(0\le b\le4\cdot4^e\).
The absolute factor is at most \((4^e+1)^2\) and is nonzero.
In weight \(e+1\) put \(t_0=2^e\), so \(0\le b\le4t_0\).
The absolute factor is
\[
  ((t_0+1)^2-b)((t_0-1)^2+b)
     =(t_0^2+1)^2-(b-2t_0)^2\in(0,(4^e+1)^2].
\]
Combining the square property with the two dimensions yields
\[
 \operatorname{rad}|C_eJ_e|\le\sqrt{|C_eJ_e|}
                 \le(4^e+1)^{e-2}.
\]

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quartic}]
Use \eqref{eq:quartic-support} and the elementary bound
\(\prod_{\ell\le n,\ \ell\ {\rm prime}}\ell\le4^n\).
For the latter, induction at \(n=2h+1\) uses that the primes in
\((h+1,2h+1]\) divide \(\binom{2h+1}{h}\le 4^h\), and the even step
is immediate for \(n>2\).  This proves \eqref{eq:quartic-explicit}.
For \(e\ge102\) the logarithmic errors are bounded by
\((e-2+5d_e)4^{-e}<1\), by \(\log(1+x)\le x\).  Therefore
\[
 \frac{\log R_e}{e^4}
  <(\log 2)\left(\frac1{108}+\frac2{e^2}\right)
         +\frac{\log4+1}{e^4}
  <\frac{694}{1000}\left(\frac1{108}+\frac2{102^2}\right)
         +\frac3{102^4}<\frac1{152}.
\]
Here \(\log 2<0.694\) follows by truncating the series for
\(2\operatorname{arctanh}(1/3)\) and bounding the tail geometrically.
For the remaining even \(e\le100\), Theorem~\ref{thm:vanishing} gives \(R_e=1\).
\end{proof}


\subsection{Two operators on the same negative space}
\label{sec:quartic-mixed}

We give a successive-minima proof of the mixed estimate of
\cite[Prop.~1.3]{note}. It does not use the finite calculation.
At the split prime \(7\)
write \(T,\bar T\) for the two opposite unnormalized Hecke operators
and set
\[
 v_e=2(49^e+7^e+1),\qquad M_7=v_e I-7^{e-1}(T+\bar T).
\]
Let \(D_e\) be the positive greatest common divisor of the coefficients
of \(\det(XM_2+YM_7\mid\Lambda_e)\).

\begin{proposition}\label{prop:quartic-mix}
For even \(e\ge4\), if \(\ell>2e+1\) and \(\ell\mid R_e\), then
\(\ell\mid C_eJ_eD_e\).  Moreover
\[
 \limsup_{\substack{e\to\infty\\2\mid e}}\frac{\log R_e}{e^4}
 \ \le\ \frac{\log14}{432}.
\]
\end{proposition}

\begin{proof}
We use Lemma~\ref{lem:common} to fix one admissible representation
\(\rho\) matching the residual traces at all elements of \(G_E\).
This additional step is essential. Two applications of the
pointwise inequality alone need not select the same representation.

The sum \(T+\bar T\) commutes with \(S\) and coefficient conjugation.
Writing \(7=\pi\bar\pi\) in \(\mathcal O\), the two local lattice
inclusions for a split neighbour clear the entries of \(g\) and
\(\bar g\) by \(\pi\) and \(\bar\pi\), in one order or the other.
Indeed the relative elementary divisors at one place have a single
step of index \(7\), and at the conjugate place the dual inclusions
are reversed.  Thus \(7^{e-1}\) clears the action in bidegree
\((e-1,e-1)\) and \(M_7\) preserves \(\Lambda_e\).
Each split direction has \(7^2+7+1\) neighbours.  As for \(A_2\),
\[
 \|M_2-u_e I\|\le18\cdot4^{e-1},\qquad
 \|M_7-v_e I\|\le114\cdot7^{e-1}.
\]
The coefficient of \(X^{d_e}\) is \(U_e>0\), so \(D_e\) is defined.

Suppose \(\ell\nmid C_eJ_e\), excluding the two classical
alternatives of Proposition~\ref{input:packet}. Since \(\ell>2e+1\ge9\),
the fixed \(\rho\) matches the square of rational geometric Frobenius
at \(2\) and both geometric Frobenius elements over \(7\).
The last assertion of that proposition gives a nonzero common
eigenvector in \(V_e^-\otimes_\Q\C\) for \(A_2\) and \(T+\bar T\).
Writing \(\alpha_2,\alpha_7\) for these two eigenvalues, we have
\[
\begin{aligned}
  4^{e-1}\alpha_2&\equiv 4^{e-1}\big(4(1+4^e+4^{-e})-3\big)=u_e,\\
  7^{e-1}\alpha_7&\equiv 7^{e-1}\cdot14(1+7^e+7^{-e})=v_e.
\end{aligned}
\]
Both congruences hold at the same coefficient place. Thus the
eigenvalues of \(M_2,M_7\) on this line both reduce to zero.
Over a finite extension of \(\Q_\ell\) containing the eigenvalues,
the common eigenspace is nonzero by invariance of the rank of the
two stacked systems of linear equations. Choose a vector in it
primitive in the scalar extension of \(\Lambda_e\) to the valuation
ring. Its reduction supplies a nonzero constant kernel vector for
\(XM_2+YM_7\) over \(\overline{\F}_\ell[X,Y]\), so every
coefficient vanishes modulo \(\ell\).  This proves the divisibility
in Proposition~\ref{prop:quartic-mix}.

\smallskip\noindent\emph{Two independent integer combinations.}

We use Ridout's theorem \cite{Ridout1957} in the following form.
For \(S_0=\{2,7\}\), let \(n_{S_0}\) be the largest divisor of \(n\)
supported on \(S_0\).  For coprime positive integers \(P,Q\) with
\(P\ne Q\) and \(1/2<P/Q<2\), and any \(\delta>0\),
\[
 \left|1-\frac P Q\right|\gg_\delta
           \frac{P_{S_0}Q_{S_0}}{Q^{2+\delta}} .
\]
In particular, for positive integers \(a,b\) with
\(a16^e/(2b49^e)\) in this interval and different from one, we have
\begin{equation}\label{eq:mixed-ridout}
  |a16^e-2b49^e|\gg_\delta
       \frac{16^e}{b^{1+\delta}49^{\delta e}} .
\end{equation}
Indeed take \(P=a16^e/g,\ Q=2b49^e/g\) with \(g\) the common divisor
removed.  Then \(P_{S_0}Q_{S_0}\ge16^e49^e/g^2\), and the remaining
factor \(g^\delta\) in the lower bound is at least one.

Put \(H=(8/7)^e\).  Consider the centrally symmetric parallelogram
\[
       |b|\le H,\qquad |a-bv_e/u_e|\le H^{-1}
\]
in the real \((a,b)\)-plane.  Its area is four.  Its successive minima
\(\lambda_1\le\lambda_2\) for \(\Z^2\) satisfy
\(\lambda_1\lambda_2\le1\) by Minkowski's second theorem.
For each fixed \(0<\varepsilon<1\) one has
\(\lambda_1>H^{-\varepsilon}\) for all sufficiently large \(e\).
Otherwise a nonzero integral pair in that dilate has, up to sign,
\(1\le b\le H^{1-\varepsilon}\), \(a>0\) and
\(a\ll b(49/16)^e\).  It satisfies
\[
 |a16^e-2b49^e|
 \ll 16^e H^{-1-\varepsilon}+a4^e+b7^e\ll14^e .
\]
The ratio tends to one and cannot equal one, as equality would imply
\(2^{4e-1}\mid b\).  But \eqref{eq:mixed-ridout} bounds this difference
below by a constant times \(14^e H^\varepsilon 56^{-\delta e}\),
a contradiction on taking \(0<\delta<\varepsilon\log(8/7)/\log56\).

Thus two independent integer pairs \((a_i,b_i)\) lie in the
\(H^\varepsilon\)-dilate.  Each operator \(B_i=a_iM_2-b_iM_7\)
has norm \(O(14^eH^\varepsilon)\), by the scalar approximation and
the two norm bounds.  The polynomial \(\det(XB_1+YB_2)\) is nonzero
because the substitution is invertible over \(\Q\).  Its coefficients
are all divisible by \(D_e\), and each has absolute value at most
\((\|B_1\|+\|B_2\|)^{d_e}\) by the Cauchy estimate on the unit torus.
Since \(d_e/e^3\to1/432\), letting \(\varepsilon\) decrease to zero gives
\[
      \limsup_{2\mid e,\ e\to\infty}e^{-4}\log D_e
                    \le\frac{\log14}{432}.
\]
The classical factors and primes up to \(2e+1\) contribute only
\(O(e^2)\) to the logarithm by Section~\ref{sec:quartic}.
\end{proof}

\begin{remark}[Scope of the base 14]
For the coefficientwise estimate there is a converse.  Fix finitely
many distinct unramified rational primes, using the sum of the two
directions at each split prime.  Give a split prime \(q\) radius
\(\rho_q=q\) and scalar \(2(q^{2e}+q^e+1)\), and an inert prime
radius \(\rho_q=q^2\) and scalar \(q^{4e}+(q-1)q^{2e-2}+1\).
Write these scalars as \(u(q)\).  For any nonzero integral polynomial
\(P_e=\sum c_\alpha X^\alpha\) without constant term, put
\[
 L_e=\max\left\{|P_e((u(q))_q)|,\
           \max_{\alpha:c_\alpha\ne0}|c_\alpha|
                         \Big(\prod_q\rho_q^{\alpha_q}\Big)^e\right\}.
\]
Then \(\liminf L_e^{1/e}\ge14\).  Indeed, if \(L_e\le R^e\) along a
subsequence with \(R<14\), integrality leaves only linear terms at
\(2,7,13\).  A nonzero term at \(13\) contributes at least \(169^e\)
in absolute value, whereas the other two contribute
\(O((4R)^e+(7R)^e)\).  Therefore only \(2,7\) can remain, and both
are needed, with opposite signs.  Write their coefficient magnitudes
as \(a,b>0\).  Then \(a\le(R/4)^e\) and
\(2b\le(1+o(1))(4R/49)^e\).  This forces \(4R>49\).
Also \(|a16^e-2b49^e|\ll R^e\), and equality of the two main terms
is impossible since \(a<49^e\).  Formula~\eqref{eq:mixed-ridout}
gives a lower bound \(\gg_\delta ((196/R)(4R)^{-\delta})^e\),
a contradiction for small \(\delta>0\).  The two combinations above
attain the base in the limiting sense.  This argument only concerns
the displayed coefficientwise majorant and places no lower bound on
the norm after spectral cancellation.
\end{remark}


\subsection{An effective transition from degree 240 to arbitrary weight}
\label{sec:transition}

Only the divisibility assertion in Proposition~\ref{prop:quartic-mix}
enters the numerical constant below. We do not require an effective
version of Ridout's theorem.

\begin{theorem}\label{thm:transition}
For every positive even \(e\),
\[
  \log\operatorname{rad}|K_{2e}(\Z)| < e^4/155.
\]
In the range \(102\le e\le238\) the denominator can be replaced by \(159\).
\end{theorem}

\begin{proof}
For \(e\le120\) use Theorem~\ref{thm:vanishing}. For \(e\ge240\) the estimate
in Section~\ref{sec:quartic} for \(\log R_e/e^4\) is bounded above by
\(0.694(1/108+2/240^2)+3/240^4<1/155\).
The recorded 69-weight check for even \(102\le e\le238\)
includes all remaining 59 weights. We need only approximate the two
\emph{scalars} \(u_e,v_e\). For positive integers \(a,b\) put
\[
 R=|a u_e-bv_e|,\qquad H=18a\,4^{e-1}+114b\,7^{e-1}.
\]
In each case we find \(a,b\) with
\begin{equation}\label{eq:scalar-test}
             H<R,\qquad 25^e(R+H)<357^e .
\end{equation}
The first test makes \(aM_2-bM_7\) invertible, since its distance
from the scalar \((au_e-bv_e)I\) is at most \(H\).
The second gives
\[
  D_e\le|\det(aM_2-bM_7)| < (357/25)^{ed_e}.
\]
Since \(\log(357/25)<2.659\) by the degree-ten Taylor lower bound for
\(\exp(2.659)\), the classical square bound and the small primes give
\[
 \frac{\log R_e}{e^4}
 <\frac{2.659}{432}+\frac{1.388}{102^2}+\frac{3}{102^4}<\frac1{159}.
\]
The following exact loop reproduces the finite assertion. Take the last
convergent \(a/b\) of \(v_e/u_e\) before the first failure of \(H<R\).
Starting at index zero, the largest index used is 29 and the sum
of the 69 indices is 1187.
\begin{center}
\begin{minipage}{.88\linewidth}\small
\begin{verbatim}
for e = 102,104,...,238:
    x,y = v_e,u_e
    A,a,B,b = 0,1,1,0
    good = false
    while y > 0:
        h = floor(x/y)
        x,y = y,x-h*y
        A,a,B,b = a,A+h*a,b,B+h*b
        R = abs(a*u_e-b*v_e)
        H = 18*a*4^(e-1)+114*b*7^(e-1)
        if H >= R: break
        good = (25^e*(R+H) < 357^e)
    assert good
\end{verbatim}
\end{minipage}
\end{center}
Assignments on the same line are simultaneous. The file
\texttt{anc/pencil.csv} in the version-1 supplement \cite{MZ200}
allows direct verification of
\eqref{eq:scalar-test} without continued fractions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-bound}]
Combine Proposition~\ref{prop:quartic-mix} and
Theorem~\ref{thm:transition}.
\end{proof}

\begin{corollary}\label{cor:window}
For each odd prime \(p\), \(A_{p-n}(p)=0\) for every odd \(3\le n\le121\),
and also for odd \(n\ge123\) whenever \((n-1)^4\le155\log p\).
For \(X>4\) and an integer \(N\ge123\), the number of pairs consisting
of a prime \(X/2<p\le X\) and an odd \(3\le n\le N\) with
\(A_{p-n}(p)\ne0\) is less than
\[
  \frac{\sum_{m=61}^{\lfloor(N-1)/2\rfloor}(2m)^4}{155\log(X/2)}
  < \frac{N^5}{1550\log(X/2)} .
\]
\end{corollary}
\begin{proof}
The character \(p-n\) equals \(-(n-1)\) modulo \(p-1\).
By Proposition~\ref{input:comparison} a nonzero component contributes \(\log p\)
to \(\log R_{n-1}\). Sum Theorem~\ref{thm:transition} over these
even weights and integrate \(x^4\) over the intervals
\([2m-1,2m+1]\), using strict convexity for the last inequality.
\end{proof}


\section{Fixed positive characters and the cyclotomic tower}
\label{sec:fixed-components}

Qin's reflection argument proves $A_2(p)=A_4(p)=\cdots=A_{32}(p)=0$
for every odd prime and gives finite prime support for each fixed
nonnegative even index \cite[Theorems 3.1--3.2, p.~344]{Qin2024}.
We combine this reduction with standard comparison and class-field
results to obtain a rank bound and consequences throughout the cyclotomic
$p$-power tower. The additional rank and tower assertions are not quoted
from Qin.
Write
\[
 r_j(p)=\dim_{\F_p}A_j(p)/p,\qquad
 N_j=\left|\operatorname{num}(B_j/j)\right|\quad(j>0\text{ even}),
\]
where fractions are in lowest terms and Bernoulli numbers have the
conventional numbering $B_2=1/6$, $B_4=-1/30$.

\begin{proposition}\label{prop:fixed-components}
Let $M=67568238839737$. For every odd prime $p$:
\begin{enumerate}
\item $A_j(p)=0$ for every even $-120\le j\le34$, and for $j=40,44,52$.
\item If $p<M$, then $A_j(p)=0$ for every even $-120\le j\le70$.
At $p=M$ the same conclusion holds with the sole possible exception $j=46$.
\item $\displaystyle\sum_{\substack{2\le j\le120\\j\ {\rm even}}}r_j(p)\le1$.
\item For $p\le M$ and even $2\le j\le120$, the component $A_j(p)$
vanishes unless $(j,p)$ is one of the following pairs:
\[
\begin{array}{c|r@{\qquad}c|r}
j&p&j&p\\\hline
46&67568238839737&72&3112655297839\\
90&1758317910439&96&4155593423131\\
108&656884664663&116&6795944986967.
\end{array}
\]
These are possible exceptions; nonvanishing is not asserted.
\end{enumerate}
\end{proposition}

\subsection{A rank refinement of reflection}
\begin{lemma}\label{lem:fc-rank}
For every positive even $j$ and every odd prime $p$,
\[
 r_j(p)\le r_{1-j}(p)
 =\dim_{\F_p}K_{2j-2}(\Z)/p\le v_p(N_j).
\]
\end{lemma}
\begin{proof}
Norm and extension for $\Q(\zeta_p)/\Q$ show that $A_0(p)=0$,
since $p-1$ is invertible on the $p$-primary class group.
The first inequality is reflection for nontrivial even characters
\cite[Theorem 10.9]{wash}; it holds directly for the trivial character.

The equality follows from Proposition~\ref{input:comparison} with
$e=j-1$. In particular, it imposes no restriction $j<p-1$.

Put $k=j/2$ in the proof of \cite[VI, Theorem 10.1]{weibel}.
For every odd $p$ it gives
\[
 v_p|K_{2j-2}(\Z)|
 =v_p\left|\operatorname{num}(B_j/(2j))\right|=v_p(N_j).
\]
Weibel's $B_k$ denotes $|B_{2k}|$ in the conventional numbering;
the factor two does not change odd-prime valuations.
The dimension modulo $p$ of a finite group is at most its $p$-adic length.
\end{proof}

\subsection{Circular-unit witnesses and the finite sieve}
The all-prime vanishing of $A_{34}(p)$ is due to Guo--Tao
\cite[Theorem 1.3 and Appendix A]{GT}; Qin's Notes 1--2 at weights
$34$ and $36$ are conditional and are not used as all-prime vanishing
inputs. For $A_{40}(p)$ and $A_{52}(p)$
we use the circular-unit products of \cite[Section 2]{note}.
The factorizations
\[
\begin{aligned}
N_{40}&=137616929\cdot1897170067619,\\
N_{44}&=59\cdot8089\cdot2947939\cdot1798482437,\\
N_{52}&=577\cdot58741\cdot401029177\cdot4534045619429
\end{aligned}
\]
reduce the first and third cases to the respective large prime in each
line; all other factors are below $2^{31}$. In the notation
\[
 T(z)=\left(\prod_{a\in\mathcal R}(z^a-z^{-a})^{[a^{-j}]_p}\right)^r,
 \qquad q=rp+1,
\]
where $z$ has order $p$ modulo $q$ and $\mathcal R$ represents
$\F_p^\times/\{\pm1\}$, the cited full products give
\[
\begin{array}{c|r|r|r|r|r}
j&p&r&q&z&T(z)\\\hline
40&1897170067619&12&22766040811429&4096&16872211744393\\
52&4534045619429&72&326451284598889&221719136074167&222398953603485.
\end{array}
\]
Both residues differ from $1$. The case $j=44$ uses only
Hart--Harvey--Ong's verification of Vandiver's conjecture for
$p<2^{31}$ \cite{hart}.

For four further pairs we use a normalization invariant under sign.
Suppose $0<j<p-1$ is even, $q=rp+1$ is prime, and
$z\in\F_q^\times$ has order $p$. Put $b_a=[a^{-j}]_p\in\{1,\ldots,p-1\}$
and
\begin{equation}\label{eq:fc-W}
 W=\prod_{a\in\mathcal R}(2-z^a-z^{-a})^{b_a}\pmod q.
\end{equation}
Then $W^r\ne1$ implies $A_j(p)=0$.
Indeed, put $D_a=2-\zeta_p^a-\zeta_p^{-a}$, $u_a=D_a/D_1$,
$S=\sum_{a\in\mathcal R}b_a$, and $U=\prod_{a\in\mathcal R}u_a^{b_a}$.
The $u_a$ are real circular units. Since $j$ is even and nonzero modulo
$p-1$, $S\equiv0\pmod p$. For $c\in\F_p^\times$,
\[
 \sigma_cu_a=u_{ca}/u_c,\qquad
 \sigma_cU=u_c^{-S}\prod_{t\in\mathcal R}u_t^{b_{c^{-1}t}}
              \equiv U^{[c^j]_p}\pmod{E^p},
\]
where $E$ is the real unit group. Here
$b_{c^{-1}t}\equiv c^jb_t\pmod p$, and $u_{-t}=u_t$ makes
reindexing modulo sign legitimate. Reduction at $\zeta_p\mapsto z$
gives $U(z)^r=W^r$, since $p\mid S$ and $rp=q-1$.
Thus $W^r\ne1$ gives a nonzero class in the one-dimensional
nontrivial even $j$-part of $E/E^p$. The same-character circular-unit
index theorem and Nakayama's lemma give $A_j(p)=0$
\cite[Theorem 15.16]{wash}.

Choose $\xi$ of order $p$ with $\xi^2=z$. Since $r$ is even and
$(\xi^a-\xi^{-a})^2=-(2-z^a-z^{-a})$, the two normalizations satisfy
\begin{equation}\label{eq:fc-normalization}
                         W^r=T(\xi)^2.
\end{equation}
The following table records $W^r$, rather than $T(z)$.
\begin{center}
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrr}
\toprule
$j$&$p$&$r$&$z=2^r\bmod q$&$W$&$W^r\bmod q$\\\midrule
58&6235242049&4&16&24287621343&23246600277\\
96&7823741903&6&64&31344168794&16041316097\\
120&6495690221&18&262144&97125783413&64006869753\\
120&8070196213&46&206458301653&175681197304&296092545168\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Here $q=rp+1$ in each row. The accompanying arithmetic certificates
check primality and orders and evaluate every factor of
\eqref{eq:fc-W}, both by doubling orbits modulo sign and by consecutive
representatives with batch inversion.

\begin{proof}[Proof of Proposition~\ref{prop:fixed-components}]
Theorem~\ref{thm:vanishing} and its degree-$240$ certificates
\cite{K240update}, followed by Proposition~\ref{input:comparison}, give
$A_{-e}(p)/p=0$ for even $2\le e\le120$. Finiteness gives
$A_{-e}(p)=0$. Also $A_0(p)=0$, as above.
Qin's result, Guo--Tao's $A_{34}$ result, and the circular-unit inputs
just given prove (1).

Let $P_{120}=\prod_{j=2,4,\ldots,120}N_j$.
Complete exact factorization gives $69$ prime divisors of $P_{120}$
above $2^{31}$, each of valuation one in the whole product.
The certificates include the sixty reduced Bernoulli numerators,
primality certificates for the large factors, and an independent
reconstruction of the numerators. Thus both repeated factors and
collisions between distinct indices are excluded above $2^{31}$.
For $p<2^{31}$, \cite{hart} gives $r_j(p)=0$ for every even $j$.
For all other $p$, Lemma~\ref{lem:fc-rank} gives
\[
 \sum_{\substack{2\le j\le120\\j\ {\rm even}}}r_j(p)
       \le v_p(P_{120})\le1,
\]
proving (3).

Among the factors $2^{31}<p\le M$, the cited results settle the
candidates of weights $34,40,52$, and the four rows of the preceding
table settle four further pairs. The factorization leaves precisely the six
pairs in (4). Lemma~\ref{lem:fc-rank} proves vanishing at every other
pair. Of these six, only $(46,M)$ has $j\le70$, which proves (2).
\end{proof}

The $j=58$ witness settles one candidate prime rather than every prime:
\[
 N_{58}=67\cdot186707\cdot6235242049\cdot37349583369104129,
\]
and the last factor is not treated by these tests.

\subsection{Uniform generation in the cyclotomic tower}
For $n\ge0$ put $L_n=\Q(\zeta_{p^{n+1}})$,
$\Gamma_n=\Gal(L_n/L_0)$ and $R_n=\Z_p[\Gamma_n]$.
Identify $\Delta=\Gal(L_0/\Q)$ with the canonical subgroup of order
$p-1$ in $\Gal(L_n/\Q)$, and set
\[
 A_j^{(n)}(p)=e_j\Cl(L_n)[p^\infty],\qquad
 e_j=\frac1{p-1}\sum_{\delta\in\Delta}\omega(\delta)^{-j}\delta.
\]
Thus $A_j^{(0)}(p)=A_j(p)$. For a finite $R_n$-module $X$, write
$d_{R_n}(X)$ for its least number of generators, with $d_{R_n}(0)=0$.

\begin{lemma}\label{lem:fc-norm}
Norm induces a $\Delta$-equivariant isomorphism
\[
 \Cl(L_n)[p^\infty]_{\Gamma_n}\simeq\Cl(L_0)[p^\infty].
\]
\end{lemma}
\begin{proof}
Let $H_n$ be the Hilbert $p$-class field of $L_n$,
$A=\Gal(H_n/L_n)$, $G=\Gal(H_n/L_0)$, and $C=[G,A]$.
The extension $H_n/L_0$ is Galois. Since $G/A=\Gamma_n$ is cyclic,
$G/C$ is abelian: $A/C$ is central, and together with a lift of a
generator of $\Gamma_n$ it generates $G/C$.

The unique prime above $p$ is principal in $L_n$, so it splits completely
in $H_n/L_n$. Since $L_n/L_0$ is totally ramified there, an inertia
subgroup $I\subset G$ maps isomorphically onto $\Gamma_n$.
Its image in $G/C$ is therefore a complement to $A/C$.
The fixed field of that image is abelian and unramified over $L_0$:
quotienting by inertia removes ramification at $p$, and every other prime
was already unramified. It lies in $H_0$ and, together with $L_n$,
generates $H_n^C$. Hence $H_n^C\subset H_0L_n$.
Conversely, $H_0L_n/L_n$ is unramified abelian of $p$-power degree,
and $H_0L_n/L_0$ is abelian, giving the reverse inclusion.
Also $H_0\cap L_n=L_0$ by total ramification. Thus
\[
 A_{\Gamma_n}=A/C\simeq\Gal(H_0L_n/L_n)\simeq\Gal(H_0/L_0).
\]
Under Artin reciprocity restriction is norm: for
$\mathfrak Q\mid\mathfrak q$ away from ramification, restriction sends
$\operatorname{Frob}_{\mathfrak Q}$ to
$\operatorname{Frob}_{\mathfrak q}^{f(\mathfrak Q/\mathfrak q)}$,
corresponding to $N\mathfrak Q=\mathfrak q^{f(\mathfrak Q/\mathfrak q)}$.
Norm commutes with $\Delta$.
\end{proof}

\begin{proposition}\label{prop:fc-uniform}
For every finite set $J$ of positive even integers, every odd prime $p$,
and every $n\ge0$,
\begin{equation}\label{eq:fc-uniform}
 d_{R_n}\left(\bigoplus_{j\in J}A_j^{(n)}(p)\right)
 =\sum_{j\in J}r_j(p)
 \le v_p\left(\prod_{j\in J}N_j\right).
\end{equation}
The direct sum is external and indexed by $J$, even when distinct labels
have the same residue modulo $p-1$.
Every vanishing assertion of Proposition~\ref{prop:fixed-components}
holds with $A_j(p)$ replaced by $A_j^{(n)}(p)$ for every $n\ge0$.
Moreover,
\[
 \bigoplus_{\substack{2\le j\le120\\j\ {\rm even}}}A_j^{(n)}(p)
\]
is cyclic over $R_n$.
\end{proposition}
\begin{proof}
The ring $R_n$ is local with maximal ideal $(p,\gamma-1)$, where
$\gamma$ generates $\Gamma_n$. Nakayama's lemma gives
\[
 d_{R_n}(X)=\dim_{\F_p}X/(p,\gamma-1)X.
\]
Lemma~\ref{lem:fc-norm}, applied character by character, proves the
equality in \eqref{eq:fc-uniform}; Lemma~\ref{lem:fc-rank} proves the
inequality. The same equality propagates zero components at level zero
to every level. The rank bound in
Proposition~\ref{prop:fixed-components}(3) gives the cyclicity assertion.
\end{proof}
Cyclicity here is over $\Z_p[\Gamma_n]$; for $n>0$ it does not imply
cyclicity of the underlying abelian group or an order bound of $p$.

\subsection{A larger support interval}
\begin{corollary}\label{cor:fc-support-4096}
For every odd prime $p$ there is a set
$J_p\subset\{2,4,\ldots,4096\}$ of cardinality at most one such that
\[
 A_j^{(n)}(p)=0\qquad
 (j\in\{2,4,\ldots,4096\}\setminus J_p,\ n\ge0).
\]
If $J_p=\{j_p\}$, then
\[
 d_{R_n}\left(\bigoplus_{\substack{2\le j\le4096\\j\ {\rm even}}}
                    A_j^{(n)}(p)\right)\le v_p(N_{j_p}).
\]
In particular, valuation at most one at that candidate index suffices
for cyclicity over $R_n$.
\end{corollary}
\begin{proof}
Let $\widetilde N_j$ be obtained from $N_j$ by removing every prime
factor at most $129023$, with its full multiplicity.
The exact coprimality certificate gives
\[
 \gcd(\widetilde N_j,\widetilde N_{j'})=1
 \quad(2\le j<j'\le4096,\quad j,j'\text{ even}).
\]
It computes all $2048$ Bernoulli numbers, verifies their defining
recurrence after clearing a common denominator, forms the reduced
numerators, removes the indicated small factors, and checks cross-gcds
in an interleaved product tree. All $2047$ merges give gcd one.
The boundary prime $129023$ divides both $N_{450}$ and $N_{3312}$.

For $p\ge2^{31}$, at most one $N_j$ in the interval is divisible by $p$;
let $J_p$ consist of that index if it exists. For $p<2^{31}$ take
$J_p=\varnothing$, using \cite{hart}.
Lemma~\ref{lem:fc-rank} and Proposition~\ref{prop:fc-uniform} give the
assertions.
\end{proof}
This coprimality certificate controls support across distinct indices.
It does not bound multiplicity within the remaining numerator, and hence
gives no unconditional rank-one conclusion for the interval through $4096$.


\section{An effective estimate for rational slices}\label{sec:erh-slice}

We use the extended Riemann hypothesis for Dedekind zeta functions of
number fields in the form proved in OpenAI's family 384 \cite{erh}.
Its cyclotomic case implies the required Dirichlet GRH by factorization.
The two applications below concern a family of varying weights. They
are independent of the finite vanishing calculation and of the
pointwise Selmer estimate.

We use the reduction of Guo and Tao \cite{GT}. We weight the Fourier
estimate before summing over the integer values of the normalized
Bernoulli norm.

\begin{theorem}\label{thm:erh-slice}
Fix an even integer \(d\ge4\), put \(U=(\mathbb Z/d\mathbb Z)^\times\), \(n=\varphi(d)\),
and take primes \(p\equiv d+1\bmod 2d\). Write \(N=(p-1)/d\),
\(\psi=\omega^N\) with \(\omega\) the Teichm\"uller character,
\(K=\mathbb Q(\zeta_d)\), and \(G_p=|N_{K/\mathbb Q}B_{1,\psi^{-1}}|\).
For \(X\ge3\), effectively,
\[
 \#\{d+1<p\le X:\ p\equiv d+1\bmod 2d,\ v_p(G_p)\ge n/2\}\ll_d X/(\log X)^2 .
\]
The same bound holds for primes with
\(\operatorname{rank}_p\bigoplus_{a\in U}A_{p-aN}(p)\ge n/2\),
where \(A_j(p)\) is the \(\omega^j\)-part of the cyclotomic \(p\)-class group.
\end{theorem}
\begin{proof}
For \(p>d+1\), \(B_{1,\psi^{-1}}\) is integral. Its numerator
\(\sum_{b=1}^{p-1} b\psi^{-1}(b)\) vanishes at every prime over \(p\)
by the power sum formula, as \(N>1\).
Reflection bounds the rank by the sum of the lengths of the odd
components of exact order \(d\), which equals \(v_p(G_p)\)
as in \cite{GT}. Indeed, for every \(t\mid d\) take the
degree-\(t\) subfield of \(\mathbb Q(\zeta_p)\). Norm and extension
identify its minus part at \(p\) with the odd characters of orders
dividing \(t\). Apply the relative class number formula if this field
is CM and take zero length if it is real. The unit index and roots
of unity contribute no \(p\)-factor since \(t<p-1\). M\"obius
inversion isolates the exact order \(d\) terms.
All \(\psi^a\) are odd, so the functional equations give,
in the event counted,
\[
 W_p=\prod_{a\in U}|L(1,\psi^a)|=\pi^n p^{-n/2}G_p=\pi^n m,\qquad m\in\mathbb Z_{\ge1}.
\]
Put \(L=\log X,\ Y=L^8\), and assume \(X\) large, ignoring \(p\le\sqrt X\).
By Dedekind ERH \cite{erh} and effective Chebotarev
\cite[Thm.~1.1]{LO}, a nontrivial character of a cyclic
extension of absolute degree \(O_d(1)\) and absolute discriminant \(D\)
has sum over unramified prime ideals of norm \(\le x\) bounded by
\(O_d(\sqrt x\log^2(2Dx))\). Applied to the degree-\(d\) field of
\(\psi\), with \(D\le p^d\), partial summation gives
\[
 \log W_p=\sum_{q\le Y}A_q(\psi(q))+O_d(L^{-2}),\qquad
 A_q(z)=-\sum_{a\in U}\log|1-z^a/q|
\]
over primes \(q\), since the tail is \(O_d(Y^{-1/2}\log^2(pY))\).

Average over \emph{all} degree-one primes \(\mathfrak p\) of \(K\) of
norm in \((\sqrt X,X]\). Put \(Z_q=(q/\mathfrak p)_d\),
\(S=\sum_{q\le Y,\ q\nmid 2d}A_q(Z_q)\). For each prime over a counted
\(p\) there is a single \(u_{\mathfrak p}\in U\) such that
\(Z_q=\psi(q)^{u_{\mathfrak p}}\) for all these \(q\), by comparing
the two identifications of \(\mu_d\) with the roots in \(\mathbb F_p\).
Thus \(S+b=\log W_p+O_d(L^{-2})\) by invariance under \(U\), for one
of finitely many shifts \(b\) from the omitted primes dividing \(2d\).

Every nonconstant Fourier monomial in the retained coordinates
averages to \(O_d(X^{-1/2}L^{17})\). Indeed for exponents
\(0\le j_q<d\), not all zero, put \(g=\gcd(d,(j_q)_q)\),
\(m=d/g\), \(u=\prod q^{j_q/g}\). The monomial is a nontrivial
character of \(K(u^{1/m})/K\). At primes above \(q\nmid 2d\)
the valuations show that \(u\) has order \(m\) modulo \(m\)-th
powers. This cyclic extension has degree \(m\), and the polynomial
discriminant of \(X^m-u\) gives \(\log D\ll_d Y\).
Here \(\log u\le d\sum_{q\le Y}\log q\ll_d Y\).
Apply the same Chebotarev bound, discarding \(O_d(\sqrt X)\) primes of
higher degree and dividing by \(\asymp_d X/L\).

Put \(C=\log(4^n\sqrt d)+30n\sqrt d\) and \(T=L/(8C)\).
For \(|t|\le T\) the sum of absolute Fourier coefficients of
\(e^{(2+it)S}\) is at most \(e^{CT}=X^{1/8}\).
Indeed the Fourier norm on one coordinate is submultiplicative and at most
\(\sqrt d\) times the supremum norm. Each factor costs at most
\(4^n\sqrt d\) for \(q\le T\) and \(\exp(6n\sqrt d\,T/q)\) otherwise by
expanding the exponential, since \(|A_q|\le 2n/q\) and
\(\sum_{T<q\le Y}1/q\le5\) by Mertens. Thus its average differs by \(O_d(X^{-1/4})\)
from the model with independent uniform \(Z_q\in\mu_d\).
There \(\mathbb E e^{2S}\ll_d1\), since each mean is \(1+O_d(q^{-2})\)
by cancellation of the linear term. Under this normalized weight each
atom at each prime has mass \(\gg_d1\). For
\(4n|t|\le q\le8n|t|\), the phases at \(1,-1\) differ in absolute value by
\(n|t|\log((q+1)/(q-1))\in[1/4,2/3]\) for large \(|t|\).
Hence the weighted transform decays as
\(O_d(\exp(-c'_d|t|/\log(2+|t|)))\) up to \(T\) by the prime number theorem.

Its integral in absolute value over \([-T,T]\) is therefore bounded
also for the prime average. The Fej\'er kernel
\((\sin(Tx/2)/(Tx/2))^2\) gives weighted mass \(O_d(1/T)\)
on any interval of radius \(1/T\). Around \(n\log\pi+\log m-b\)
the weight \(e^{2S}\gg_d m^2\). Summing \(O_d(1/(Tm^2))\)
over \(m\) and the finitely many shifts proves the result.
\end{proof}


\section{Real subfields by a single lattice estimate}\label{sec:real}

For the other congruence class the characters of exact order \(d\)
are even. We can treat six degrees together by using the computation
below \(2^{31}\) in place of separate small-prime regulator calculations.

\begin{theorem}\label{thm:real}
For \(3\le d\le8\) and \(p\equiv1\bmod 2d\),
\[
  \left|\bigoplus_{a\in(\Z/d\Z)^\times} A_{a(p-1)/d}(p)\right|
                 \le p^{\varphi(d)/2-1}.
\]
Thus the entire block vanishes for \(d=3,4,6\).
\end{theorem}

\begin{proof}
Write \(K=\Q(\zeta_p)\), and let \(F\) be its degree-\(d\) subfield,
with cyclic group generated by \(\sigma\). Put \(r=\varphi(d)\).
On \(\R^d\) with cyclic shift \(\sigma\), let \(H=\ker\Phi_d(\sigma)\)
be the real subspace of characters of exact order \(d\), and
\(\Lambda=H\cap\Z^d\). Then
\[
  \operatorname{covol}(\Lambda)^{1/r}
   =\left(\frac{d^r}{|\operatorname{disc}\Phi_d|}\right)^{1/(2r)}
   =c_d,\qquad c_d=\prod_{q\mid d,\ q\ {\rm prime}} q^{1/(2(q-1))}.
\]
Indeed the orthogonal projection of \(\Z^d\) to \(H\) is the dual of
\(\Lambda\), by primitivity. Fourier transformation identifies this
projection with \(\Z[\zeta_d]\) with squared norm
\(d^{-1}\operatorname{Tr}(x\bar x)\). Now take discriminants.

Let \(\mathcal E\) be the intersection of \(H\) with the log lattice
of units of \(F\), using all real embeddings. Let
\(\theta=N_{K/F}(1-\zeta_p)\). The map
\[
 T b=\tfrac12\sum_{i=0}^{d-1} b_i\operatorname{Log}(\sigma^i\theta)
\]
takes \(\Lambda\) into \(\mathcal E\). Indeed \(\sum b_i=0\), and
each \(\sigma^i\theta/\theta\) is the square of a norm from \(K^+\)
to \(F\) of a real circular unit. For a lift \(a\) of \(\sigma^i\)
use \(\zeta_p^{(1-a)/2}(1-\zeta_p^a)/(1-\zeta_p)\), with the exponent
read modulo \(p\). Thus \(T\Lambda\) comes from circular units of \(K^+\).
By the circular-unit index theorem \cite[Thm.~15.16]{wash}, the order
of the block divides \([\mathcal E:T\Lambda]\). Indeed the projector to
order \(d\) characters is integral at \(p\). The degree \([K^+:F]\)
is prime to \(p\), so extension and norm identify
\(\mathcal E\otimes\Z_p\) with the full order \(d\) part of the
units of \(K^+\) modulo torsion, and the subgroup being divided out
is contained in the circular part.

The absolute Fourier multipliers of \(T\) on \(H\) are
\(\sqrt p\,|L(1,\chi)|/2\) for the \(r\) characters of order \(d\).
Indeed expand \(\log|1-t\zeta_p^a|\) for \(0<t<1\), sum using the
Gauss sum and pass to \(t=1\). If the block has order at least
\(p^{r/2}\), Hermite's inequality gives a nonzero \(w=\operatorname{Log}u\)
in \(\mathcal E\) satisfying
\begin{equation}\label{eq:real-upper}
 \|w\| \le \sqrt{\gamma_r}\,\operatorname{covol}(\mathcal E)^{1/r}
 \le \tfrac12\sqrt{\gamma_r}\,c_d\max_{\operatorname{ord}\chi=d}|L(1,\chi)|.
\end{equation}

Every nonzero vector in \(H\) has trivial stabilizer, so \(u\) generates
\(F\). Order the \(w_i\) decreasingly, and let \(s\) count pairs of
conjugates of \(u\) of opposite signs. Since
\(|\operatorname{disc}(F)|=p^{d-1}\), bounding each conjugate difference
by the larger absolute value, with a factor two for opposite signs, gives
\[
 (d-1)\log p\le 2s\log2+\sum_{i=1}^d(d+1-2i)w_i
 \le 2s\log2+\sqrt{d(d^2-1)/3}\,\|w\|.
\]
Take \(s\le s_d=\lfloor d^2/4\rfloor\), with the improvement \(s_6=8\).
In degree six the operator \(1+\sigma^2+\sigma^4\) kills \(H\).
Hence the relative norm of \(u\) to the quadratic subfield is a sign.
Its norm down to \(\Q\) is \(+1\), so an even number of conjugates
are negative. This rules out a split of three against three.

For \(p<2^{31}\) use \cite{hart}. Otherwise put \(x=\log p\).
The Dirichlet instance of ERH and \cite[Thm.~1, (2)]{LT} give the bound
\[
 L(x)=2e^{\gamma}\left(\log x-\log2+\tfrac12+\frac1{\log x}\right)
\]
for the maximum in \eqref{eq:real-upper}, with Euler's constant
\(\gamma\). Thus \(x\le b_d+h_d L(x)\), where
\[
 b_d=\frac{2s_d\log2}{d-1},\qquad
 h_d=\frac{c_d\sqrt{\gamma_r}}2\sqrt{\frac{d(d+1)}{3(d-1)}}.
\]
At \(x_0=31\log2>21.487\), \(L(x_0)<11.401\), using
\(3.0674<\log x_0<3.0675\) and \(e^\gamma<1.7811\).
The classical values of the Hermite constants \cite{CS} \(\gamma_2=2/\sqrt3,\ \gamma_4=\sqrt2,\
\gamma_6=2/3^{1/6}\) give the following upper bounds rounded outwards.
\[
\begin{array}{c|rrrrrr}
d&3&4&5&6&7&8\\ \hline
 b_d+11.401h_d &12.80&14.77&15.20&21.30&18.05&20.93
\end{array}
\]
This is impossible at \(x_0\) and remains impossible since
\(h_d<1.68\) and \(L'(x)<3.57/x\) for \(x\ge x_0\).
\end{proof}


\subsection{A pair of congruence classes in one formula}\label{sec:slice-k}

\begin{theorem}\label{thm:joined}
Fix \(d\in\{4,6,8\}\). For \(p>d+1\) prime, \(p\equiv1\bmod d\), set
\[
 N=\frac{p-1}{d},\qquad
 B_d(p)=\bigoplus_{\substack{1\le a<d\\(a,d)=1}}
        K_{4\lfloor aN/2\rfloor}(\Z)/p .
\]
If \(N\) is even, \(\dim_{\F_p}B_d(p)<\varphi(d)/2\) for every such \(p\).
For the full progression the number of primes up to \(X\) violating
this strict inequality is \(O_d(X/(\log X)^2)\).
In particular, for \(d=4,6\) every summand vanishes outside this
exceptional set. For \(d=8\) the total dimension outside that set is at most one.
\end{theorem}

\begin{proof}
By Proposition~\ref{input:comparison} the summand at \(a\) has character
\(-2\lfloor aN/2\rfloor\) modulo \(p-1\). For even \(N\) this is
\((d-a)N\), so Theorem~\ref{thm:real} bounds the order of the block
before reduction. For odd \(N\) every \(a\) is odd and the character is
\(1-aN\equiv p-aN\bmod p-1\). Theorem~\ref{thm:erh-slice} applies.
\end{proof}

For example \(d=4\) concerns the two indices
\(4\lfloor(p-1)/8\rfloor\) and \(4\lfloor3(p-1)/8\rfloor\).
The assertion concerns their reductions at the varying prime \(p\).
It gives no claim that either integral \(K\)-group vanishes.


\section*{Use of artificial intelligence}
At the authors' request, Gemini and Codex reconstructed arguments
from the Lean sources of Alp\"oge and Claude. The two systems carried
out much of the mathematical investigation, the computational work
and the drafting of this paper.



\end{document}